\PassOptionsToPackage{expansion=false,nopatch=footnote}{microtype}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,tabularx}
\usepackage{xcolor,enumitem,fancyhdr,needspace,etoolbox,placeins}
\usepackage{xr-hyper}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black,filecolor=blue!40!black]{hyperref}
\usepackage{bookmark,xurl}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Law}{\mathcal L}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\codim}{codim}
\renewcommand{\sf}{\operatorname{sf}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=20pt}

\hypersetup{
 pdftitle={Sharp Poisson approximation and second-order correction for long multiplicative runs},
 pdfauthor={Brice Pouly},
 pdfsubject={Random multiplicative functions, Poisson approximation, hereditary stopping, arithmetic dependencies},
 pdfkeywords={Random multiplicative functions; long runs; sharp Poisson approximation; factorial cumulants},
 bookmarksdepth=2}
\allowdisplaybreaks[1]
\usepackage{xparse}
\hypersetup{hypertexnames=false}
\makeatletter
\newcommand{\HXtocfile}{articlecontents}
\AddToHook{begindocument/end}[HXcontents]{%
 \let\HXoriginaladdtocontents\addtocontents
 \let\HXoriginalstarttoc\@starttoc
 \renewcommand{\addtocontents}[2]{%
  \ifstrequal{#1}{toc}{\HXoriginaladdtocontents{\HXtocfile}{#2}}{\HXoriginaladdtocontents{#1}{#2}}}
 \def\@starttoc#1{%
  \ifstrequal{#1}{toc}{\HXoriginalstarttoc{\HXtocfile}}{\HXoriginalstarttoc{#1}}}}

\AddToHook{begindocument/end}[HXtitles]{%
 \let\HXkernelmaketitle\maketitle
 \let\HXkernelatmaketitle\@maketitle
 \let\HXkerneltitle\title
 \let\HXkernelauthor\author
 \let\HXkerneldate\date
 \let\HXkernelthanks\thanks
 \let\HXkerneland\and
 \def\HXrepeatmaketitle{%
  \HXkernelmaketitle
  \global\let\maketitle\HXrepeatmaketitle
  \global\let\@maketitle\HXkernelatmaketitle
  \global\let\title\HXkerneltitle
  \global\let\author\HXkernelauthor
  \global\let\date\HXkerneldate
  \global\let\thanks\HXkernelthanks
  \global\let\and\HXkerneland}
 \let\maketitle\HXrepeatmaketitle}

\newcommand{\HXbibprefix}{article}
\newcommand{\HXciteone}[1]{%
 \edef\HXkey{\zap@space#1 \@empty}%
 \HXciteseparator
 \ifcsname HXbib@\HXbibprefix @\HXkey\endcsname
  \hyperlink{HXbib.\HXbibprefix.\HXkey}{\csname HXbib@\HXbibprefix @\HXkey\endcsname}%
 \else
  \PackageError{hexagon-source}{Unknown citation \HXkey}{Missing frozen bibliography key}%
 \fi
 \def\HXciteseparator{,\penalty10000\space}}
\AddToHook{begindocument/end}[HXbibliographies]{%
 \RenewDocumentCommand{\cite}{o m}{%
  \begingroup\upshape[\def\HXciteseparator{}%
  \forcsvlist{\HXciteone}{#2}%
  \IfNoValueF{#1}{,\space#1}%
  ]%
  \endgroup}
 \RenewDocumentCommand{\bibitem}{o m}{%
  \IfNoValueTF{#1}{\item}{\item[{#1}]}%
  \hypertarget{HXbib.\HXbibprefix.#2}{}}}
\makeatother
\expandafter\def\csname HXbib@article@agg1989\endcsname{1}
\expandafter\def\csname HXbib@article@agw1990\endcsname{2}
\expandafter\def\csname HXbib@article@barbour1987\endcsname{3}
\expandafter\def\csname HXbib@article@barboureagleson1987\endcsname{4}
\expandafter\def\csname HXbib@article@bkn2014\endcsname{5}
\expandafter\def\csname HXbib@article@bretwngxu2026\endcsname{6}
\expandafter\def\csname HXbib@article@dohmen1999\endcsname{7}
\expandafter\def\csname HXbib@article@godbole1991\endcsname{8}
\expandafter\def\csname HXbib@article@naimanwynn1997\endcsname{9}
\expandafter\def\csname HXbib@article@najnudel2020\endcsname{10}
\expandafter\def\csname HXbib@article@pouly2026c\endcsname{11}
\expandafter\def\csname HXbib@article@zeilberger1997\endcsname{12}
\expandafter\def\csname HXbib@article@cekanaviciusvellaisamy2015\endcsname{13}
\expandafter\def\csname HXbib@article@chhaibietal2020\endcsname{14}
\expandafter\def\csname HXbib@article@cekanaviciusvellaisamy2020\endcsname{15}
\expandafter\def\csname HXbib@article@basaknathzaharescu2024\endcsname{16}
\expandafter\def\csname HXbib@article@shparlinskisleiman2026\endcsname{17}
\expandafter\def\csname HXbib@article@kempkemp1965\endcsname{18}
\expandafter\def\csname HXbib@companion@bkn2014\endcsname{1}
\expandafter\def\csname HXbib@companion@binyaminicluckersnovikov2024\endcsname{2}
\expandafter\def\csname HXbib@companion@bretwngxu2026\endcsname{3}
\expandafter\def\csname HXbib@companion@erdosturk1984\endcsname{4}
\expandafter\def\csname HXbib@companion@heathbrown2012\endcsname{5}
\expandafter\def\csname HXbib@companion@munsch2026\endcsname{6}
\expandafter\def\csname HXbib@companion@pila1995\endcsname{7}
\expandafter\def\csname HXbib@companion@reuss2014\endcsname{8}
\expandafter\def\csname HXbib@companion@salberger2023\endcsname{9}
\expandafter\def\csname HXbib@companion@zacharovashwang2010\endcsname{10}
\expandafter\def\csname HXbib@companion@griesmer1960\endcsname{11}
\expandafter\def\csname HXbib@companion@cilleruelogaraev2011\endcsname{12}
\expandafter\def\csname HXbib@companion@tao2026anatomy\endcsname{13}
\expandafter\def\csname HXbib@companion@shparlinskisleiman2026\endcsname{14}
\expandafter\def\csname HXbib@companion@binyaminicluckerskato2025\endcsname{15}
\expandafter\def\csname HXbib@companion@bretkurlbergshparlinski2021\endcsname{16}

\title{\bfseries Sharp Poisson approximation\\and second-order correction\\for long multiplicative runs}
\author{Brice Pouly\\[5pt]
 \small With mathematical and editorial assistance from ChatGPT (GPT-6 Astra)}
\date{}

\begin{document}
\pdfbookmark[0]{Main article}{HXarticle}

\maketitle
\thispagestyle{plain}
\begin{abstract}
Let \(f\) be completely multiplicative with independent fair signs
at primes. We count starts of constant runs of length at least
\(L\) in \([N,2N)\), with \(L=\log_2N+O(1)\) and both signs
included. The total variation distance to the Poisson law with
nominal or exact mean has an explicit equivalent of order
\(LN^{-2/3}\), with a coefficient depending on \(N2^{-L}\) and
\(L\bmod3\). After retaining the exact mean and second factorial
cumulant, the quadratic Poisson--Charlier approximation has optimal
error power \(4/3\): for every fixed \(\varepsilon>0\), its
\(\ell^1\) error lies between constant multiples of
\(N^{-4/3-\varepsilon}\) and \(N^{-4/3+\varepsilon}\), uniformly
in each fixed critical band.

The leading correction comes from rational pairs. Keeping all
channels up to a fixed height \(h\) gives an explicit distance
equivalent with power \(h/(h+1)\), determined by the first omitted
height. The third factorial cumulant has optimal power \(41/30\).
The proof expands around the exact Bernoulli marginals and stops at
the first excluded dependent configuration. Arithmetic bounds for
fixed configurations and a separate uniform tail estimate control
the resulting positive boundary mass. Short square relations and
a common algebraic curve bound the triple interactions; a fourth
Charlier test detects the two-pair contribution that makes the
quadratic exponent optimal.
\end{abstract}

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}
\label{p1:intro}

A long constant run in independent fair signs starts with probability
\(2^{-L}\). Thus \(N\) possible starts have a bounded expected count
when \(L=\log_2N+O(1)\). A completely multiplicative sign sequence
has the same rare-event scale, but its distant windows share prime
signs. The resulting dependencies leave an explicit signature in the
Poisson approximation.

The first signature comes from pairs of windows in the ratio \(2:3\).
Their total contribution has size \(LN^{-2/3}\). We determine its
coefficient and then ask how accurately the whole counting law can be
recovered after the exact pair correction is retained. The answer has
optimal power \(4/3\): two pair interactions survive at fourth order,
whereas the total triple activity decays with power \(41/30\).
The gap \(41/30-4/3=1/30\) is enough, provided that the expansion
also controls configurations whose cardinality grows with \(N\).

\subsection{Model and principal results}
\label{p1:intro:model}

Choose independent fair signs \(f(\ell)\), indexed by primes, and set
\[
 f(n)=\prod_{\ell}f(\ell)^{v_\ell(n)}\qquad(n\ge1).
\]
The function \(f\) is completely multiplicative; in particular,
\(f(n^2)=1\). Fix \(C>0\). Throughout, \(N\ge2\) and \(L\ge1\)
are integers satisfying
\begin{equation}
 I_N=[N,2N)\cap\Z,\qquad
 |L-\log_2N|\le C,\qquad B=L+1,\qquad
 p=2^{-L},\qquad \lambda_N=Np.
 \label{p1:eq:critical}
\end{equation}
All logarithms without a subscript are natural. The nominal mean
\(\lambda_N\) remains in a compact subinterval of \((0,\infty)\),
but need not converge. Define
\begin{equation}
 J_x=\ind_{\{f(x-1)=-f(x),\
                 f(x)=f(x+1)=\cdots=f(x+L-1)\}},
 \qquad Z_N=\sum_{x\in I_N}J_x.
 \label{p1:eq:model}
\end{equation}
Both signs of the run are included. The left boundary condition counts
a long run once, at its start. A retained run may continue beyond
\(2N\), and a run starting before \(N\) is not counted.

Write
\[
 p_x=\E J_x,\qquad \mu_N=\E Z_N,\qquad
 \alpha_N=\Var(Z_N)-\mu_N.
\]
The exact marginals \(p_x\) need not equal \(p\).
For a signed measure \(\nu\) on \(\N=\{0,1,\ldots\}\), let
\(\|\nu\|_1=\sum_{k\ge0}|\nu\{k\}|\); total variation between
probabilities is \(\TV(P,Q)=\frac12\|P-Q\|_1\).
Set \(\Pi_\mu=\Pois(\mu)\) and \(\Delta=\delta_1-\delta_0\).
Products of measures are convolutions. For $r\ge1$, write
$(z)_r=z(z-1)\cdots(z-r+1)$, with $(z)_0=1$, and set
$\Delta^{*0}=\delta_0$. The quadratic reference is
\begin{equation}
 Q_{\mu,\alpha}
   =\Pi_\mu+\frac{\alpha}{2}\Pi_\mu*\Delta^{*2}.
 \label{p1:eq:Q}
\end{equation}
It has total mass one and, in the range of the theorem below, is
also nonnegative.

\begin{theorem}[Optimal quadratic approximation with exact parameters]
\label{p1:thm:main}
Fix \(C>0\). For every \(\varepsilon>0\), there are positive
constants \(c_{C,\varepsilon}\), \(C_{C,\varepsilon}\) and a threshold
\(N_0(C,\varepsilon)\) such that, for all \(N\ge N_0\) and every
\(L\) satisfying \eqref{p1:eq:critical},
\begin{equation}
 c_{C,\varepsilon}N^{-4/3-\varepsilon}
 \le \left\|\Law(Z_N)-Q_{\mu_N,\alpha_N}\right\|_1
 \le C_{C,\varepsilon}N^{-4/3+\varepsilon}.
 \label{p1:eq:main}
\end{equation}
Moreover,
\(\mu_N-\lambda_N=O_{C,\varepsilon}(N^{-1+\varepsilon})\),
and \(Q_{\mu_N,\alpha_N}\) is a probability measure for all
sufficiently large \(N\), uniformly in the same band.
\end{theorem}

The theorem determines the optimal power of the remainder, with an
arbitrary fixed power margin. It does not determine its logarithmic
factor or leading constant. The exact mean matters: replacing it by
\(\lambda_N\) can have a larger cost of order \(N^{-1+o(1)}\).
Proposition~\ref{p13:optimal:nominal} makes this distinction precise.

The pair calculation gives a full leading equivalent. If
\(r\in\{0,1,2\}\) is the residue of \(L\) modulo \(3\), then
\begin{equation}
 \alpha_N\sim
 \frac{r+2}{18\,2^{r/3}}\lambda_N^{5/3}L N^{-2/3}.
 \label{p1:eq:alpha-leading}
\end{equation}
Here and below, an equivalent with moving parameters means that the
ratio tends to one uniformly over the fixed critical band.

\begin{corollary}[Exact Poisson total variation scale]
\label{p1:cor:tv}
For every \(\varepsilon>0\), uniformly under \eqref{p1:eq:critical},
\begin{equation}
 \TV(\Law(Z_N),\Pi_{\lambda_N})
 =\frac{\alpha_N}{4}\|\Pi_{\lambda_N}*\Delta^{*2}\|_1
       +O_{C,\varepsilon}(N^{-1+\varepsilon}).
 \label{p1:eq:tv-main}
\end{equation}
Consequently,
\begin{equation}
 \TV(\Law(Z_N),\Pi_{\lambda_N})
 \sim\frac{r+2}{72\,2^{r/3}}\lambda_N^{5/3}
       \|\Pi_{\lambda_N}*\Delta^{*2}\|_1\,L N^{-2/3}.
 \label{p1:eq:tv-equiv}
\end{equation}
With \(\Pi_{\mu_N}\) as the reference, the first formula holds with
\(\mu_N\) in the difference norm and error
\(O_{C,\varepsilon}(N^{-4/3+\varepsilon})\); the equivalent is
unchanged.
\end{corollary}

Thus the power \(2/3\), the factor \(L\), and the leading coefficient
are determined for both specified Poisson means. No minimization over
all possible means is asserted.

\begin{example}[A fixed phase]
\label{p1:ex:unit}
Take \(N=2^{3k}\) and \(L=3k\). Then \(\lambda_N=1\), \(r=0\),
and \(\|\Pi_1*\Delta^{*2}\|_1=3/e\). Hence
\begin{equation}
 \TV(\Law(Z_N),\Pi_1)
       \sim\frac{1}{12e}\,L N^{-2/3}.
 \label{p1:eq:unit-example}
\end{equation}
The constant combines the arithmetic coefficient \(1/9\), the
second-difference norm \(3/e\), and the factor \(1/4\) from the
cumulant and total variation conventions.
\end{example}

A rational channel $a:b$ has coprime integers $a<b<2a$ and height $b$.
An explicit reference can retain the complete contributions of all
channels up to a fixed integer $h\ge3$. The following table distinguishes
the resulting approximation statements. All errors are measured in
total variation, uniformly in the fixed critical band; $h$ and every
margin $\varepsilon>0$ are fixed before $N\to\infty$.

\begin{center}
\small
\begin{tabularx}{\linewidth}
  {@{}p{.20\linewidth}p{.25\linewidth}X@{}}
\toprule
Reference & Parameters retained & Precision established here\\
\midrule
Poisson
& Nominal mean $\lambda_N$ or exact mean $\mu_N$
& Explicit equivalent of order $LN^{-2/3}$
  (Corollary~\ref{p1:cor:tv}).\\[3pt]
Exact quadratic
& $\mu_N,\alpha_N$
& Optimal power $4/3$, with arbitrary fixed power margins
  (Theorem~\ref{p1:thm:main}).\\[3pt]
Explicit quadratic
& Nominal mean and complete channel sums of heights $\le h$
& Explicit equivalent of order $LN^{-h/(h+1)}$
  (Theorem~\ref{p13:channels:hierarchy}).\\[3pt]
Exact Hermite
& $\mu_N,\alpha_N$
& Upper bound $O_{C,\varepsilon}(N^{-4/3+\varepsilon})$;
  optimality is not established
  (Corollary~\ref{p1:cor:compound}).\\
\bottomrule
\end{tabularx}
\end{center}

For $h=4$, the explicit quadratic reference retains the $2:3$ and $3:4$
channels and has optimal power $4/5$.
Theorem~\ref{p13:third:main} also determines the optimal power $41/30$
of the third factorial cumulant; its positive witness consists of
triples in the ratio $10:12:15$.

\subsection{How the first channel produces its scale}
\label{p1:intro:mechanism}

The interval selects the first interior ratio. If \(x\in I_N\),
then \(2x\notin I_N\), so the ratio \(1:2\) has no macroscopic
family of interior placements. The next ratio, \(2:3\), does.
For \(L=3m\), the windows at \(2t\) and \(3t\) contain the matched
values \(2(t+j)\) and \(3(t+j)\), \(0\le j<m\). For \(j\ne k\),
\[
 f(2(t+j))f(2(t+k))=f(3(t+j))f(3(t+k)).
\]
The canonical matching has rank \(m-1\) when there are no further
square relations. Its prescriptions are compatible because the
predecessor signs do not occur in these matches. Such a pair has
\[
 \P(J_{2t}=J_{3t}=1)=2^{-2L+m-1},
\]
rather than the independent weight \(2^{-2L}\).

Allowing the offset \(2y-3x\) to vary over a range of length
\(O(L)\) gives \(O(NL)\) placements. Their typical joint weight is
\(N^{-5/3}\), which explains the product
\[
             (NL)N^{-5/3}=LN^{-2/3}.
\]
This calculation identifies the mechanism. To obtain the coefficient,
one must sum the exact endpoint and parity conditions and bound pairs
with extra relations. Theorem~\ref{p1:arith:pairs} performs that
calculation. The complete finite \(2:3\) contribution matters:
its next term, of order \(N^{-2/3}\), is larger than the leading
\(3:4\) contribution of order \(LN^{-3/4}\). Successive channels
are therefore isolated by subtracting complete finite expressions.

\subsection{From arithmetic interactions to the whole law}
\label{p1:intro:strategy}
\label{p1:intro:dependencies}

The reference is first a sum of independent Bernoulli variables with
the exact probabilities \(p_x\). This retains every one-window effect,
including repeated indices. Each event is an affine condition on the
prime signs over \(\F_2\). Effective square-class spaces record its
constraints after local relations have been removed. A homogeneous
joint probability then dominates the exact rank weights, actual joint
probabilities and absolute centered activities, so a single geometric
estimate can control several terms in the expansion.

The finite stopping identity in Section~\ref{p1:stop:section} retains
a hereditary class of configurations with a computable probability.
It stops at the first excluded prefix and leaves the remaining
indicators inside a positive conditional measure. The resulting error
is controlled by the mass of that boundary. Fixed configurations are
handled by conditional arithmetic counts. A separate certificate
argument sums the large-cardinality tail. Bounded moments at every
fixed order do not replace this uniform estimate.

For
\[
 A_3=\sum_{\substack{T\subseteq I_N\\|T|=3}}
       \left|\E\prod_{x\in T}(J_x-p_x)\right|,
\]
Theorem~\ref{p13:transfer:reconstruction} gives
\[
 \|\Law(Z_N)-Q_{\mu_N,\alpha_N}\|_1
       \ll_{C,\varepsilon}N^\varepsilon A_3
                            +N^{-4/3+\varepsilon}.
\]
The arithmetic problem is therefore to place \(A_3\) below the
power \(4/3\). For a pair with sufficiently large shared rank, short
relations produce a common curve and force many integer points in a
logarithmic offset grid. A degree-uniform point estimate rules out this
rank for nonaligned pairs. Combining this restriction
with the explicit geometry of aligned triples gives
\(A_3\ll N^{-41/30+\varepsilon}\).
Taking a sufficiently small fixed margin yields
\[
 N^\varepsilon A_3
   \ll N^{-4/3-(1/30-2\varepsilon)},
 \qquad 0<\varepsilon<1/60.
\]
This is the arithmetic gain that closes the upper bound.

For the lower bound, two pair interactions have size
\(\alpha_N^2=N^{-4/3+o(1)}\). A fourth Charlier polynomial detects
the corresponding term in the true law. The proof keeps a
nonnegative compatible contribution and bounds the incompatible
part before applying independently proved fixed-moment estimates.
This establishes noncancellation for the specified quadratic
reference. The exact Hermite reference already contains a fourth-order
pair-pair term, so the same lower bound does not apply to it.

\subsection{Context and organization}

For independent signs, long runs and rare patterns have a classical
Poisson theory; see Arratia, Gordon, and Waterman \cite{agw1990}
and Godbole \cite{godbole1991}. In the multiplicative model,
Najnudel \cite[Lemma~3.1 and Proposition~6.3]{najnudel2020}
describes consecutive values through valuation relations and proves
almost-sure frequencies of fixed words. Fixed-length frequencies do
not supply the uniform rare-event estimates needed when
\(L\asymp\log N\). The binary completely multiplicative model is
also distinct from the squarefree-supported convention for a
Rademacher multiplicative function; the former is called extended
Rademacher in de la Bret\`eche, Wang, and Xu \cite{bretwngxu2026}.

Basak, Nath, and Zaharescu
\cite[Theorem~1]{basaknathzaharescu2024} prove related Poisson behavior
for chains of quadratic non-residues. Their statistic counts successful
disjoint blocks in moving windows of block indices, for almost all primes
in a short interval. The block length tends to infinity at most as fast
as four iterated logarithms of the prime scale. This differs from the
random run starts and critical length regime considered here.

Pouly \cite[Theorem~1.1]{pouly2026c} establishes a Poisson
approximation for the sign-resolved run field and already uses the \(2:3\)
interaction in a lower bound \cite[Section~3.6, (3.22)]{pouly2026c}.
Here the observable is the scalar count with both signs included.
Its finer approximation requires the complete pair coefficient,
control of the law below that coefficient, and a lower bound
for the residual after correction.

Poisson approximation for dependent indicators has a general
Chen--Stein framework \cite{agg1989}; asymptotic refinements include
\cite{barbour1987,barboureagleson1987}.
The reference \(Q_{\mu,\alpha}\) is explicit in Barbour and Eagleson
\cite[Theorem~1, p.~588]{barboureagleson1987}.
The Poisson--Charlier organization by factorial cumulants is classical
\cite[Sections~5 and~8.1]{bkn2014}.
\v{C}ekanavi\v{c}ius and Vellaisamy
\cite[Theorems~3.1--3.2]{cekanaviciusvellaisamy2015} distinguish
quadratic and exponential corrections in a locally dependent setting.
Their later lower bound
\cite[Theorem~2.1, (2.3)]{cekanaviciusvellaisamy2020}
exhibits the squared second-factorial-cumulant obstruction.
These local-dependence hypotheses do not cover the separated arithmetic
windows here. Our contribution is the arithmetic asymptotics of the
parameters and the uniform control and noncancellation needed for the
optimal remainder power.

The distance-equivalent theorem of
Chhaibi, Delbaen, M\'eliot, and Nikeghbali
\cite[Theorem~3.11]{chhaibietal2020} uses a diverging parameter and
regular Fourier residues; our Poisson means stay in a compact
subset of \((0,\infty)\). This restriction belongs to that theorem:
the finite bounds of \cite[Theorem~5.1]{bkn2014} also treat bounded
Poisson means once the required residue estimates are available.

The finite stopping identity is a specialization of the abstract
lace expansion \cite{zeilberger1997}. Its application here depends
on a retained class adapted to rational pairs and on arithmetic
bounds for its boundary. Those bounds, the explicit channel
coefficients and the noncancellation argument give the stated
precision for multiplicative runs.

This article and its \emph{Technical companion} form one work.
References beginning with T belong to the companion. The article
develops the exact finite expansion, states the arithmetic estimates
it consumes, and carries out reconstruction and optimality. The
companion proves the arithmetic and uniform counting estimates.
Every error margin, fixed order and channel height is chosen before
\(N\to\infty\); any growing range has a separate uniform estimate.
\label{p1:intro:notation}

\section{Exact events and their relation spaces}
\label{p13:exact:section}

The optimal remainder is smaller than \(N^{-1}\), the cost of deleting
all irregular windows. We therefore keep every event with nonzero
probability from the outset. Its effective square-class space records
all local relations once, and its actual probability is the correct
centering parameter.

Let \(\mathcal I_N=\{x\in I_N:p_x>0\}\), where \(p_x=\E J_x\).
An event outside \(\mathcal I_N\) is identically zero and can be
removed without changing \(Z_N\). For every \(x\in I_N\), let
\(S_x\) be the image of the even selections of
\(V_x=\{x-1,\ldots,x+L-1\}\) in
\(\mathbb Q^\times/\mathbb Q^{\times2}\), regarded as a vector
space over \(\F_2\). Write \(d_x=\dim S_x\).
The even-selection space has dimension $L$. Its kernel consists of
local even square relations. The following bound makes the possible
effective ranks explicit.

Lemma~\ref{p1:limits:local-rigidity} in the companion proves that
the local even square-relation code has dimension at most one in the
critical band. Its proof combines a short-interval square-product bound
with the binary Griesmer bound.

For an admissible window the affine prescription is consistent. Its
probability is $2^{-d_x}$, as the character expansion in
Section~\ref{p1:alg:section} also shows. The lemma therefore gives
\begin{equation}
 d_x\in\{L-1,L\},\qquad p_x=2^{-d_x}\in\{p,2p\},
 \qquad p_*:=\max_{x\in\mathcal I_N}p_x\ll_C N^{-1}.
 \label{p13:exact:marginals}
\end{equation}
The assertion about \(d_x\) holds for all sufficiently large \(N\)
in a fixed critical band. A local square relation may instead
contradict the run prescription; that is precisely the case
already removed by \(p_x=0\).

For a finite \(I\subseteq\mathcal I_N\), put
\begin{align}
 \rho_{\mathrm{rel}}(I)
  &=\sum_{x\in I}d_x-\dim\sum_{x\in I}S_x,
       & d_{xy}&=\dim(S_x\cap S_y),\label{p13:exact:rank}\\
 q(I)&=\E\prod_{x\in I}J_x,
       & w(I)&=2^{\rho_{\mathrm{rel}}(I)}
                         \prod_{x\in I}p_x,\label{p13:exact:weights}\\
 c(I)&=\E\prod_{x\in I}(J_x-p_x).
 \label{p13:exact:center}
\end{align}
The empty products are one. We have \(q(I)=w(I)\) when the
affine prescriptions are jointly compatible, and \(q(I)=0\)
otherwise. Write $G_N=\{x\in I_N:d_x=L\}$ for the regular set.
On $G_N$, these definitions agree
with the homogeneous-marginal notation used in the companion.
Outside \(G_N\), \(\rho_{\mathrm{rel}}\) counts dependencies
between effective spaces; it does not count local relations a
second time.

The notions of directness, connectedness, and primitive family
refer to the direct-sum decomposition of the effective spaces
proved below. A family is direct when its
effective spaces are in direct sum, and connected when it has just one
canonical direct component. In particular, a primitive
family has a nonzero relation and every proper subfamily is
direct. Every nonzero relation of a primitive family has a
nonzero projection in each of its blocks. A connected family
need not have a relation with this property on its entire
support. This distinction matters in the conditional count below.

For fixed \(r\ge2\), define
\begin{equation}
 A_r=\sum_{\substack{I\subseteq\mathcal I_N\\|I|=r}}|c(I)|,
 \qquad
 K_3^+=\sum_{\substack{|T|=3,\ T\text{ connected}\\q(T)>0}}c(T).
 \label{p13:exact:activities}
\end{equation}
The nonnegativity in the definition of \(K_3^+\) will be proved
in Proposition~\ref{p13:activity:kappa3}.
The exact second and third factorial cumulants satisfy
\begin{align}
 \alpha_N&=2\sum_{|e|=2}c(e)-\sum_xp_x^2,
 \label{p13:exact:alpha}\\
 \kappa_{3,N}
   &=6\sum_{|T|=3}c(T)
       -6\sum_{e=\{x,y\}}(p_x+p_y)c(e)
       +2\sum_xp_x^3.
 \label{p13:exact:kappa3}
\end{align}
These identities follow by expanding the first three factorial
moments. They display the repeated-index terms that an
independent Bernoulli reference will retain exactly.

\paragraph{Fixed sources on effective spaces.}
The fixed-source estimates stated in
Propositions~\ref{p1:fixed:targets} and~\ref{p1:fixed:propagation}
apply on
\(\mathcal I_N\), with the new conditional rank
\[
 \delta_z=\dim\bigl(S_z\cap\textstyle\sum_{x\in I}S_x\bigr)
\]
and weight \(p_z2^{\delta_z}\). To see this, choose in each
even-selection space a linear complement to its local kernel.
The valuation map is injective on that complement and maps it
onto \(S_x\). Every label regularization, prime row, and disjoint
square equation in the proofs is applied to this linear
realization. Restriction to a complement restricts the allowed
binary selections within the same physical coordinates; it does
not enlarge any prime support.
The factor \(p_z\) is at most \(2p\), and the number of sources
and targets is fixed in those propositions. Thus their constants
change by a fixed factor. The same reasoning applies to
homogeneous prescriptions. In particular, for fixed \(s,m\) and
\(\varepsilon>0\),
\begin{equation}
 \sum_{\substack{T\subseteq\mathcal I_N\setminus I\\|T|=m}}
       q(I\cup T)\ll_{s,m,C,\varepsilon}N^\varepsilon q(I)
 \quad (|I|=s),
 \label{p13:exact:propagation}
\end{equation}
and the analogous homogeneous bound holds with \(q\) replaced
by \(w\). If \(q(I)=0\), every summand on the left is zero.
No estimate here is asserted for \(s\) or \(m\) growing with \(N\).

\subsection{Affine structure and centered coefficients}
\label{p1:alg:section}

The arithmetic estimates naturally count relations, whereas the
approximation problem concerns a signed difference of laws.
We introduce the exact identities linking these two objects.
They will be used with a stopping rule, so that large connected
families outside the required nullity range never need to be
summed in absolute value.

Throughout this section $I\subseteq\mathcal I_N$, and
$\rho_{\mathrm{rel}}(I)$ is the effective relative nullity.
Write $b_x=\delta_0+p_x\Delta$. The identities below hold for
heterogeneous marginals. On the regular set $G_N$, one has $p_x=p$ and $d_x=L$.
The same identities therefore cover both regular and irregular windows.

\subsubsection{An exact expansion around independent Bernoulli variables}

Set
\[
 Y_x=J_x-p_x,\qquad c(I)=\E\prod_{x\in I}Y_x,
 \qquad c(\varnothing)=1.
\]

\begin{proposition}[Centered Bernoulli expansion]
\label{p1:alg:centred}
For every \(N\),
\begin{equation}
 \Law(Z_N)=\sum_{I\subseteq\mathcal I_N}
       c(I)\Delta^{*|I|}*\mathop{*}_{x\notin I}b_x .
 \label{p1:alg:centred-identity}
\end{equation}
The complementary convolution products are deterministic probabilities.
The terms of sizes zero and two are
\[
 \mathop{*}_{x}b_x+
 \sum_{|e|=2}c(e)\Delta^{*2}*\mathop{*}_{x\notin e}b_x.
\]
Terms of size one vanish.
\end{proposition}

\begin{proof}
For an indicator,
\(\delta_{J_x}=b_x+Y_x\Delta\). Expand the finite convolution
product over \(\mathcal I_N\) and take expectations. No independence
assumption is used in this identity.
\end{proof}

Each \(s\in S_x\) is a square-class vector. Let
\(\chi_s\) be its character on the prime signs, and let
\(\eta_x(s)\in\{\pm1\}\) be the affine sign prescribed by
the run-start event. The local prescription is consistent on
\(\mathcal I_N\), so its affine character \(\eta_x\) is well defined
on the effective space. Thus
\[
 J_x=p_x\sum_{s\in S_x}\eta_x(s)\chi_s,\qquad \eta_x(0)=1.
\]

\begin{lemma}[Full-support Fourier formula]
\label{p1:alg:fourier}
For nonempty \(I\subseteq\mathcal I_N\),
\begin{equation}
 c(I)=\Bigl(\prod_{x\in I}p_x\Bigr)
   \sum_{\substack{s_x\in S_x\setminus\{0\}\ (x\in I)\\
                         \sum_xs_x=0}}
                 \prod_{x\in I}\eta_x(s_x).
 \label{p1:alg:fourier-identity}
\end{equation}
Consequently,
\[
 |c(I)|\le\Bigl(\prod_{x\in I}p_x\Bigr)(2^{\rho_{\mathrm{rel}}(I)}-1)
           \le\Bigl(\prod_{x\in I}p_x\Bigr)2^{\rho_{\mathrm{rel}}(I)}.
\]
If \(c(I)\ne0\), there is a relative relation meeting
every block of \(I\).
\end{lemma}

\begin{proof}
Subtracting \(p_x\) removes the zero character from each
factor. The expectation of a character product is zero
unless the sum of its indices vanishes. The kernel of
\(\bigoplus_{x\in I}S_x\to\sum_{x\in I}S_x\) has
\(2^{\rho_{\mathrm{rel}}(I)}\) elements. The displayed sum omits its
zero element and possibly others. Every affine
coefficient has modulus one.
\end{proof}

We extend the same formulas for $q(I)$, $c(I)$ and relative nullity
to arbitrary original window families when stating the next lemma.

\begin{lemma}[A common homogeneous envelope]
\label{p2:homogeneous:envelope}
For a nonempty family $I\subseteq I_N$ of original windows, set
\[
 q_0(I)=2^{-\dim(\sum_{x\in I}S_x)},\qquad
 w(I)=\Bigl(\prod_{x\in I}p_x\Bigr)2^{\rho_{\mathrm{rel}}(I)}.
\]
Then
\begin{equation}
 q_0(I)=2^{\rho_{\mathrm{rel}}(I)}\prod_{x\in I}2^{-d_x},
 \qquad w(I),\ q(I),\ |c(I)|\le q_0(I).
 \label{p2:homogeneous:domination}
\end{equation}
These assertions allow locally inconsistent start prescriptions and
zero marginals. In the critical band, for all sufficiently large $N$,
\begin{equation}
 q_0(I)\le 2^{|I|}p^{|I|}2^{\rho_{\mathrm{rel}}(I)}.
 \label{p2:homogeneous:nominal}
\end{equation}
\end{lemma}

\begin{proof}
Rank--nullity gives the displayed factorization. A consistent affine
prescription has the same probability as the corresponding homogeneous
system; an inconsistent one has probability zero. Thus
$p_x\le2^{-d_x}$ and $q(I)\le q_0(I)$, proving the assertions for
$w(I)$ and $q(I)$.
If some $p_x=0$, then $J_x=0$ almost surely and $c(I)=0$.
Otherwise the full-support Fourier formula in
Lemma~\ref{p1:alg:fourier} gives $|c(I)|\le w(I)$.
Finally, local rigidity gives $d_x\ge L-1$ uniformly on $I_N$ in
the critical band, so $2^{-d_x}\le2p$ and the last inequality follows.
\end{proof}

The homogeneous quantity is an actual probability: it prescribes zero
for every relative bit. It can be positive even when an original start
is impossible. Its finite domination is valid at every cardinality;
absorbing the factor $2^{|I|}$ into a constant requires a fixed cardinality.

\subsubsection{The nullity that survives affine compatibility}

Define
\begin{equation}
 \rho_*(I)=\max\{\rho_{\mathrm{rel}}(A):A\subseteq I,\ q(A)>0\},
 \qquad q(\varnothing)=1,\quad\rho_{\mathrm{rel}}(\varnothing)=0 .
 \label{p1:alg:compatible-nullity}
\end{equation}
This parameter records the largest rank loss in a
compatible subfamily. It can be smaller than the
nullity of the whole family.

\begin{lemma}[Compatible-nullity majorant]
\label{p1:alg:compatible}
For every \(I\subseteq\mathcal I_N\),
\begin{equation}
 |c(I)|\le 2^{|I|}\Bigl(\prod_{x\in I}p_x\Bigr)2^{\rho_*(I)},\qquad
 \rho_*(I)\le\rho_{\mathrm{rel}}(I).
 \label{p1:alg:compatible-bound}
\end{equation}
Equality holds in the second inequality when \(q(I)>0\).
\end{lemma}

\begin{proof}
The exact inclusion-exclusion formula is
\[
 c(I)=\sum_{A\subseteq I}(-1)^{|I|-|A|}q(A)
                       \prod_{x\in I\setminus A}p_x.
\]
A compatible term has absolute value
\(\bigl(\prod_{x\in I}p_x\bigr)2^{\rho_{\mathrm{rel}}(A)}\), and an incompatible term is
zero. There are at most \(2^{|I|}\) terms.
Nullity increases under inclusion, because adding the block
\(S_x\) increases the total rank by at most \(d_x\). This proves the other assertions.
\end{proof}

\subsubsection{Canonical direct components}

A partition \(\mathcal P\) of \(I\) is called direct if
the spaces \(V_C=\sum_{x\in C}S_x\), \(C\in\mathcal P\),
are in direct sum. Its finest such partition is the
canonical direct decomposition of \(I\).
We call a nonempty family \emph{connected} if this
partition has only one part.

\begin{lemma}[Existence, uniqueness, and factorization]
\label{p1:alg:components}
Every finite family \(I\) has a unique finest direct
partition \(\mathcal P(I)\). For it,
\begin{equation}
 q(I)=\prod_{C\in\mathcal P(I)}q(C),\qquad
 c(I)=\prod_{C\in\mathcal P(I)}c(C),\qquad
 \rho_{\mathrm{rel}}(I)=\sum_{C\in\mathcal P(I)}\rho_{\mathrm{rel}}(C).
 \label{p1:alg:factorization}
\end{equation}
\end{lemma}

\begin{proof}
If \(\mathcal P,\mathcal Q\) are direct partitions,
their nonempty intersections form a direct partition.
Indeed, inside each \(P\in\mathcal P\), the spaces
\(\sum_{x\in P\cap Q}S_x\) lie in the mutually direct
spaces \(V_Q\), and sum to \(V_P\). The direct sum over
\(P\) proves the claim. Intersecting the finitely many
direct partitions gives the unique finest one.

Characters indexed by mutually direct subspaces of
the finite prime-sign vector space are independent
uniform character families. Events, and centered
variables, depending on different \(V_C\) are therefore
independent. This proves both probability identities;
rank additivity proves the last one.
\end{proof}

Connectedness here is defined by all relative
relations. A minimal dependent family of original
blocks is primitive, but primitive block supports
alone do not determine the canonical components:
an additional relation can join a third block to
an already dependent pair. Exact pair compression
will retain this possibility.

\section{Pair and triple scales}
\label{p2:scales}

The first deviation from Poisson is determined by rational coincidences
between two separated windows. We keep the complete finite coefficient:
its lower-order terms matter before the next channel becomes visible.
The counting estimates behind this calculation are proved in
Sections~\ref{p1:arith:appendix} and~\ref{p1:arith:section}.
For the pair profiles write $\rho(I)=|I|L-\dim\sum_{x\in I}S_x$
and let $\eta(I)$ indicate affine compatibility, so that
$q(I)=p^{|I|}\eta(I)2^{\rho(I)}$. This raw nullity includes local
kernels and is distinct from the effective relative nullity used in
Section~\ref{p13:exact:section}.

\subsection{The two leading rational channels}

An exact unit of the reduced channel $a:b$, $a<b$, is a pair of values
$(at,bt)$ in the two windows.  A relative rational relation selects an even
number of these units.  If the first and last units are $t$ and $t+d$, the
number of selections is
\[
 A_1=1,\qquad A_d=2^{d-2}\quad(d\geq2).
\]
Summing over positions in one window gives $L+1-D$ for a selection of
diameter $D$.  Retaining the predecessor sign changes this to
\begin{equation}\label{p1:arith:diametersign}
 g_L(D)=(L-1-D)\ind_{\{0\leq D\leq L\}}.
\end{equation}
Indeed exactly one of the $L+1-D$ placements has its first selected vertex
at the predecessor; its sign changes from $+1$ to $-1$.  The value
$g_L(L)=-1$ is part of the formula.

Define
\begin{align*}
 U_{a,b}(L)&=\sum_{d=1}^{\lfloor L/b\rfloor}
            A_d(L+1-ad)(L+1-bd),\\
 S_{a,b}(L)&=\sum_{d=1}^{\lfloor L/b\rfloor}
            A_d(L-1-ad)(L-1-bd).
\end{align*}
For $L=bm+r$, $0\leq r<b$ and $m\geq1$, both sums are evaluated by
\begin{equation}\label{p1:arith:channelidentity}
 \begin{split}
 &\sum_{d=1}^{m}A_d(L+s-ad)(L+s-bd)\\
 &\quad=2^{m-1}\big[(b-a)(b+r+s)m+(r+s)^2
                   +(a+b)(r+s)+3ab\big]\\
 &\qquad\quad -(a+b)(L+s)-ab,\qquad s\in\{-1,1\}.
 \end{split}
\end{equation}
When $m=0$ the defining sums are empty and equal to zero.
To verify the identity for $m\geq1$, expand the product and use
\[
 \sum A_d=2^{m-1},\quad
 \sum dA_d=(m-1)2^{m-1}+1,\quad
 \sum d^2A_d=(m^2-2m+3)2^{m-1}-1.
\]
In particular, for $m\geq1$,
\begin{align}
 S_{2,3}(L)&=2^{m-1}\big[(r+2)m+r^2+3r+14\big]-5L-1,
       &&L=3m+r,\quad0\leq r<3,\label{p1:arith:S23}\\
 S_{3,4}(L)&=2^{m-1}\big[(r+3)m+r^2+5r+30\big]-7L-5,
       &&L=4m+r,\quad0\leq r<4.\label{p1:arith:S34}
\end{align}

\begin{theorem}[Complete pair profile]\label{p1:arith:pairs}
The sums below are over ordered separated pairs in $I_N$:
\begin{align}
 \sum_{|x-y|>L}(2^{\rho(x,y)}-1)
 &=\frac N3\{U_{2,3}(L)+U_{3,4}(L)\}
      +O_{C,\varepsilon}(N^{6/5+\varepsilon}),\label{p1:arith:positiveprofile}\\
 \sum_{|x-y|>L}(\eta(x,y)2^{\rho(x,y)}-1)
 &=\frac N3\{S_{2,3}(L)+S_{3,4}(L)\}
      +O_{C,\varepsilon}(N^{6/5+\varepsilon}).\label{p1:arith:signedprofile}
\end{align}
Writing $\mu_N=\E Z_N$ and $\alpha_N=\operatorname{Var}(Z_N)-\mu_N$, one has
\begin{equation}\label{p1:arith:cumulantexpansion}
 \alpha_N=\frac{\lambda_N^2}{3N}\{S_{2,3}(L)+S_{3,4}(L)\}
            +O_{C,\varepsilon}(N^{-4/5+\varepsilon}).
\end{equation}
Thus, with $r_3=L\bmod3$,
\begin{equation}\label{p1:arith:leadingphase}
 \alpha_N\sim
 \frac{r_3+2}{18\,2^{r_3/3}}\lambda_N^{5/3}L N^{-2/3}.
\end{equation}
After the entire first-channel term is removed, the next term is
\begin{equation}\label{p1:arith:secondphase}
 \alpha_N-\frac{\lambda_N^2}{3N}S_{2,3}(L)
 \sim\frac{r_4+3}{24\,2^{r_4/4}}\lambda_N^{7/4}L N^{-3/4},
 \qquad r_4=L\bmod4.
\end{equation}
\end{theorem}

The exact-unit calculation gives the displayed channel sums. Both
orientations of each of the channels $2:3$ and $3:4$ have a translation
interval of total length $N/3+O(B)$. Private prime coordinates identify
their rational kernels; the exceptional normalizations and all remaining
channels have the stated residual mass. Section~\ref{p14:comp:complete-profile}
gives the complete proof, including the endpoint, contact, and
mean-transfer estimates.

The subtraction in \eqref{p1:arith:secondphase} must retain the whole finite
expression $S_{2,3}(L)$.  Its own term of size $N^{-2/3}$ without the factor
$L$ is larger than $LN^{-3/4}$.  The two exact channel polynomials together
depend on $L\bmod12$.

\subsection{A computable two-channel reference}

An entirely explicit reference has a different optimal rate.
Retain the complete \(2:3\) and \(3:4\) channel sums, and set
\begin{equation}
 \widehat\alpha_N=\frac{\lambda_N^2}{3N}
             \{S_{2,3}(L)+S_{3,4}(L)\}.
 \label{p1:eq:alpha-explicit}
\end{equation}
The sums have been defined above and are evaluated by
\eqref{p1:arith:S23}--\eqref{p1:arith:S34}.

\begin{corollary}[An explicit probability reference]
\label{p1:cor:explicit}
For every \(\varepsilon>0\), uniformly in the critical band,
\begin{equation}
 \left\|\Law(Z_N)-\Pi_{\lambda_N}
       -\frac{\widehat\alpha_N}{2}
          \Pi_{\lambda_N}*\Delta^{*2}\right\|_1
       \ll_{C,\varepsilon}N^{-4/5+\varepsilon}.
 \label{p1:eq:explicit-law}
\end{equation}
For all sufficiently large \(N\), the reference
\(Q_{\lambda_N,\widehat\alpha_N}\) is a probability measure.
Its mass at \(k\ge0\) is
\begin{equation}
 e^{-\lambda_N}\frac{\lambda_N^k}{k!}
 \left[
  1+\frac{\widehat\alpha_N}{2}
       \left\{\frac{k(k-1)}{\lambda_N^2}
                    -\frac{2k}{\lambda_N}+1\right\}
 \right].
 \label{p1:eq:explicit-masses}
\end{equation}
All parameters in this reference are determined by \(N,L\).
\end{corollary}

\begin{proof}
Theorem~\ref{p1:arith:pairs} gives
\(\alpha_N-\widehat\alpha_N=O_{C,\varepsilon}(N^{-4/5+\varepsilon})\).
Since \(\|\Pi_{\lambda_N}*\Delta^{*2}\|_1\le4\), replacing the
coefficient costs at most \(2|\alpha_N-\widehat\alpha_N|\).
Apply Theorem~\ref{p1:thm:main}.
The replacement of \(\mu_N\) by \(\lambda_N\) costs
\(O(N^{-1+\varepsilon})\), which is absorbed here.
The finite formulas give
\(\widehat\alpha_N\sim\alpha_N>0\) and
\(\widehat\alpha_N\to0\), uniformly in the band.
The positivity criterion in Lemma~\ref{p1:close:positivity}
therefore applies, since \(\lambda_N\) remains in a compact
subinterval of \((0,\infty)\).
\end{proof}

The exponent \(4/5\) in \eqref{p1:eq:explicit-law} is optimal
for this two-channel reference. Its leading error is half the
height-five contribution times
\(\|\Pi_{\lambda_N}*\Delta^{*2}\|_1\), as proved in
Corollary~\ref{p13:channels:height-five}.
The explicit parameters do not supply a numerical value of
the constant in the remainder or a numerical threshold for \(N\).
The same two-channel coefficient also gives a positive Hermite
reference; see Corollary~\ref{p1:cor:compound}.

\paragraph{The probability of no retained start.}
Evaluating \eqref{p1:eq:explicit-law} at zero gives the immediate
consequence
\begin{equation}
 \P(Z_N=0)=e^{-\lambda_N}
       \left(1+\frac{\widehat\alpha_N}{2}\right)
       +O_{C,\varepsilon}(N^{-4/5+\varepsilon}),
 \label{p1:eq:no-start}
\end{equation}
because \((\Pi_{\lambda_N}*\Delta^{*2})\{0\}=e^{-\lambda_N}\).
The positive correction shows an effect of the arithmetic pairs
that is absent from the mean alone. Here \(Z_N=0\) means that
no retained run start lies in \(I_N\). A run starting before
\(N\) may still intersect the interval, and a run starting in
\(I_N\) may continue beyond \(2N\).
The exact-parameter refinement is Corollary~\ref{p13:optimal:zero}.

\subsection{Why triple interactions are smaller}

The third factorial cumulant is
\begin{equation}
 \kappa_{3,N}=\E(Z_N)_3-3\mu_N\E(Z_N)_2+2\mu_N^3.
 \label{p13:third:definition}
\end{equation}
It is distinct from the ordinary third cumulant, which equals the mean
for a Poisson variable.

\begin{theorem}[Optimal power of the third factorial cumulant]
\label{p13:third:main}
For each fixed critical band $C>0$, there is a constant $c_C>0$ such
that, for all sufficiently large $N$,
\begin{equation}
 c_C N^{-41/30}\leq\kappa_{3,N}
              \ll_{C,\varepsilon}N^{-41/30+\varepsilon}
              \qquad(\varepsilon>0).
 \label{p13:third:two-sided}
\end{equation}
Both bounds are unconditional.  Thus $41/30$ is the optimal power
exponent for this factorial cumulant.  The theorem does not assert an
asymptotic equivalent or identify a logarithmic factor for the full
cumulant.
\end{theorem}

The complete proof is given in Section~\ref{p13:third:section}.
It bounds all admissible triples, with the exact marginals retained.
The following form is the input to the reconstruction.

\begin{corollary}[Absolute third-order activity]
\label{p13:third:activity}
For every $\varepsilon>0$,
\begin{equation}
 A_3:=\sum_{|T|=3}|c(T)|
            \ll_{C,\varepsilon}N^{-41/30+\varepsilon}.
 \label{p13:third:absolute}
\end{equation}
\end{corollary}

\begin{proof}
Equation~\eqref{p13:activity:kappa-comparison} gives
$A_3=K_3^++O(N^{-3/2+\varepsilon'})$.
Use the upper bound of Theorem~\ref{p13:third:main} and reduce the internal margin.
\end{proof}

The geometric step in the upper bound changes the scale at which points
are counted. Write $d_{xy}=\dim(S_x\cap S_y)$ and suppose
$d_{xy}>((2/3)\log2+\delta)B$ for a fixed $\delta>0$.
Short-relation extraction yields a space of dimension $\gg_\delta B$
and a common curve through $(x,y)$, of degree
$D\le B^{a+o(1)}$ for some fixed $a<1/2$.
For the relations in a subspace of codimension at most one, the
associated products are squares in the curve's function field.
At a selected noncritical offset $u$, the simple zeros of $X+u$
must therefore be matched by zeros of factors $Y+v$ from the
other window. After $O(D^2)$ exceptional offsets
are removed, these fibres give $\gg_\delta B$ integer points in
$[-B,B]^2$. Their coordinates are logarithmic-size offsets, although
the original centres have size $N$. For $D\ge2$, the degree-uniform
point bound gives only $o(B)$ points, a contradiction. For $D=1$,
matching the roots gives a small rational slope and an alignment.
Thus nonaligned pairs obey the rank bound of
Theorem~\ref{p13:rig:nonaligned}; the full argument is in
Section~\ref{p13:rig:section}.

The configuration $10t,12t,15t$ explains the third-order power.
Multiplication by $6,5,4$ gives a common center $60t$ and offset
steps $6,5,4$. The canonical relative nullity is
\[
 \rho_L=\left\lfloor\frac{L-1}{6}\right\rfloor+
 \left\lfloor\frac{L-1}{3}\right\rfloor+
 \left\lfloor\frac{L-1}{5}\right\rfloor-
 \left\lfloor\frac{L-1}{15}\right\rfloor
 =\frac{19}{30}L+O(1).
\]
A compatible triple with no additional square relations therefore has
weight $N^{-71/30+o(1)}$. For a concrete phase, take $L=30m$ and $N=2^L$.
Then
\[
 \begin{aligned}
 \rho_L&=(5m-1)+(10m-1)+(6m-1)-(2m-1)=19m-2,\\
 q(\{10t,12t,15t\})&=p^3 2^{\rho_L}=\frac14N^{-71/30}.
 \end{aligned}
\]
There are $N/30+O(1)$ translations in the dyadic interval.
Proposition~\ref{p13:third:lower} shows that all but $N^{1/2+o(1)}$
of them have private prime coordinates and compatible predecessor
signs. On this population, the largest pair exponent subtracted in
the centered coefficient is $10m-1$, so $c(T)=q(T)(1+o(1))$.
This family thus contributes $(1/120+o(1))N^{-41/30}$ to $K_3^+$;
the coefficient is specific to this family, not to the full cumulant.
The upper bound also needs pair rigidity and an exhaustive partition
of the other triples. It is not a consequence of this example alone.

The distinction between pairs and triples is decisive:
$\alpha_N^2=N^{-4/3+o(1)}$, whereas
$A_3\ll N^{-41/30+\varepsilon}$ and $41/30-4/3=1/30$.
The reconstruction will retain the first pair term and allow its
square in the error. The fourth-order test will prove that this
remaining scale cannot be improved in power for the quadratic reference.

\section{Stopping the expansion at its first excluded prefix}
\label{p1:stop:section}

The leading correction comes from retaining one dependent pair.
An expansion of the entire counting law would also retain every
possible interaction after that pair.  Taking absolute values at
that stage can be expensive, even when the interactions that first
leave the retained class have small total probability.  We therefore
stop each term at its first excluded prefix and leave all subsequent
indicators inside a probability kernel.

The first identity is finite and does not require independence.
Its exact-marginal application will reduce the approximation problem to
families whose effective nullity is at most $2L$.
The first-excluded-prefix identity is a specialization of
Zeilberger's abstract lace expansion
\cite[formula~(*)]{zeilberger1997}. The broader inclusion--exclusion
context includes the abstract-tube identities
\cite{naimanwynn1997,dohmen1999}. We give the prefix proof and its
convolution form; the model-specific estimates concern the retained
arithmetic class and its full boundary.

\subsection{An identity for an arbitrary hereditary class}

Let $G$ be a finite totally ordered set.  A family
$\mathscr D\subseteq 2^G$ is hereditary if $I\in\mathscr D$ and
$J\subseteq I$ imply $J\in\mathscr D$.  Assume throughout that
$\varnothing\in\mathscr D$.  Its \emph{ordered boundary} is
\begin{equation}
 \partial\mathscr D
 =\{I\subseteq G:I\notin\mathscr D,\ 
           I\setminus\{\max I\}\in\mathscr D\}.
 \label{p1:stop:boundary}
\end{equation}
This definition records the first excluded prefix in the prescribed
order.  It is not the family of all inclusion-minimal excluded sets:
an element of $\partial\mathscr D$ can contain a smaller excluded
subset which is not a prefix.

\begin{lemma}[Expansion at the first excluded prefix]
\label{p1:stop:polynomial}
Let $(u_x)_{x\in G}$ belong to a commutative unital algebra.
Then, as a polynomial identity,
\begin{equation}
 \prod_{x\in G}(1+t u_x)
 =\sum_{I\in\mathscr D}t^{|I|}\prod_{x\in I}u_x
  +\sum_{I\in\partial\mathscr D}
       t^{|I|}\prod_{x\in I}u_x
       \prod_{\substack{y\in G\\y>\max I}}(1+t u_y).
 \label{p1:stop:polynomial-identity}
\end{equation}
\end{lemma}

\begin{proof}
Expand the product on the left and index its monomials by
$S\subseteq G$.  If $S\notin\mathscr D$, read the elements of $S$
in their prescribed order.  There is a unique first prefix
$I\notin\mathscr D$.  Its preceding prefix belongs to $\mathscr D$,
so $I\in\partial\mathscr D$, and every element of $S\setminus I$
is larger than $\max I$.

Conversely, take $I\in\partial\mathscr D$ and
$T\subseteq\{y\in G:y>\max I\}$.  Every proper prefix of $I$
belongs to $\mathscr D$, by heredity.  The set $I\cup T$ is
excluded, since it contains $I$, and its first excluded prefix is
$I$.  Thus the pairs $(I,T)$ partition the monomials indexed by
$S\notin\mathscr D$.  Summing these monomials proves the identity.
\end{proof}

To identify the specialization explicitly, define \(\ell(S)=S\)
for \(S\in\mathscr D\), and otherwise let \(\ell(S)\) be its
first excluded prefix. This is a lace map: \(\ell(S)\subseteq S\);
\(\ell(T)=\ell(S)\) whenever \(\ell(S)\subseteq T\subseteq S\);
and equal images of two sets remain unchanged under their union.
Its fixed points are \(\mathscr D\cup\partial\mathscr D\).
The compatible-extension set is empty for \(I\in\mathscr D\),
and equals \(\{y\in G:y>\max I\}\) for
\(I\in\partial\mathscr D\). Zeilberger's formula~(*) with
\(Y_x=t u_x\) is therefore exactly
\eqref{p1:stop:polynomial-identity}.

For indicators $(J_x)_{x\in G}$, write
\[
 Z=\sum_{x\in G}J_x,\qquad
 q(I)=\E\prod_{x\in I}J_x,\qquad q(\varnothing)=1.
\]
Let $\Delta=\delta_1-\delta_0$, and use the convention
$\Delta^{*0}=\delta_0$.  The measure retained by $\mathscr D$ is
\begin{equation}
 T_{\mathscr D}
       =\sum_{I\in\mathscr D}q(I)\Delta^{*|I|}.
 \label{p1:stop:retained}
\end{equation}
It has total mass one, although its individual masses need not
be nonnegative.

\begin{proposition}[A positive remainder kernel]
\label{p1:stop:measure}
For arbitrary dependence among the indicators,
\begin{align}
 \Law Z-T_{\mathscr D}
   &=\sum_{I\in\partial\mathscr D}\Delta^{*|I|}*\nu_I,
       \label{p1:stop:measure-identity}\\
 \nu_I
   &=\E\left[
        \left(\prod_{x\in I}J_x\right)
        \delta_{\sum_{y>\max I}J_y}
        \right].
       \notag
\end{align}
The measure $\nu_I$ is positive and has mass $q(I)$.  Consequently,
\begin{equation}
 \|\Law Z-T_{\mathscr D}\|_1
       \le \sum_{I\in\partial\mathscr D}2^{|I|}q(I).
 \label{p1:stop:norm}
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{p1:stop:polynomial} in the convolution algebra
of finite signed measures, with unit $\delta_0$ and $t=\Delta$.
For an indicator,
\[
 \delta_0+J_x\Delta=\delta_{J_x},
 \qquad
 \mathop{*}_{y>\max I}(\delta_0+J_y\Delta)
       =\delta_{\sum_{y>\max I}J_y}.
\]
The expectation of the complete product is $\Law Z$.
Taking expectations in \eqref{p1:stop:polynomial-identity}
therefore gives \eqref{p1:stop:measure-identity}.
Positivity and the mass formula for $\nu_I$ follow directly
from its definition.  Finally,
$\|\Delta^{*|I|}\|_1=2^{|I|}$ and the convolution norm is
submultiplicative, which proves \eqref{p1:stop:norm}.
\end{proof}

If $q(I)>0$, the normalized measure $\nu_I/q(I)$ is the law
of the suffix count conditioned on the activity of every member
of $I$.  This conditional law can differ substantially from its
unconditional version.  The proof uses only its total mass,
so no independence between the prefix and suffix is required.
In particular, it incurs no factor exponential in the number
of suffix indicators.
The use of the ordinary $\ell^1$ norm matters: an exponential
weight would also charge the suffix count.

\begin{example}[A suffix that remains fully dependent]
\label{p1:stop:example}
Take $G=\{1,2,3\}$ in its natural order, and retain only the empty
set and the singletons.  Then
\[
 \partial\mathscr D=\{\{1,2\},\{1,3\},\{2,3\}\},
 \qquad
 T_{\mathscr D}=\delta_0+(q_1+q_2+q_3)\Delta,
\]
and the exact remainder is
\[
 \Law Z-T_{\mathscr D}
 =\Delta^{*2}*
   \left(\E[J_1J_2\delta_{J_3}]
               +(q_{13}+q_{23})\delta_0\right).
\]
For $J_1=J_2=J_3=H$, where $\P(H=1)=\theta$, the conditional
suffix following $\{1,2\}$ is identically one.  The formula becomes
\[
 \Law(3H)-(\delta_0+3\theta\Delta)
    =\theta\Delta^{*2}*(2\delta_0+\delta_1).
\]
The remainder has norm $6\theta$, while
\eqref{p1:stop:norm} gives the valid bound $12\theta$.
The mechanism is the positive kernel of mass $3\theta$, not
a comparison of the conditional suffix with an independent one.
This finite example explains the stopping identity; the remaining
task in our model is to prove that the appropriate boundary has
small weighted mass.
\end{example}

\section{Reconstructing the law with every marginal retained}
\label{p13:transfer:section}

At a precision finer than $N^{-1}$, removing the exceptional windows is
too expensive. We retain their exact marginals instead. This also keeps
the repeated occurrence of a single Bernoulli variable inside the
reference law, where it can be evaluated exactly. The remaining task is
to control interactions between distinct windows and to sum the expansion
without applying a fixed-order estimate at an order growing with $N$.

We use the full admissible set $\mathcal I_N=\{x\in I_N:p_x>0\}$,
the exact marginals $p_x=\E J_x$, the centered coefficients
$c(I)=\E\prod_{x\in I}(J_x-p_x)$, and the relative nullity defined in
Section~\ref{p13:exact:section}. Throughout this section we abbreviate
$\rho_{\mathrm{rel}}(I)$ to $\rho(I)$; this convention uses the effective
local ranks and does not add the local rank defects again. Put
\[
 A_2=\sum_{|e|=2}|c(e)|,\qquad
 A_3=\sum_{\substack{|T|=3\\T\text{ connected}}}|c(T)|,
 \qquad p_* =\max_{x\in\mathcal I_N}p_x.
\]
The marginal and pair estimates give
$p_*\leq2p\ll_C N^{-1}$, $\mu=\sum_xp_x=O_C(1)$, and
$A_2\ll_{C,\varepsilon}N^{-2/3+\varepsilon}$.
The connection between the arithmetic estimates and the distribution is
the following bound:
\begin{equation}
 \|\Law(Z_N)-Q_{\mu_N,\alpha_N}\|_1
 \ll_{C,\varepsilon}N^\varepsilon A_3+N^{-4/3+\varepsilon}.
 \label{p13:transfer:announced-bound}
\end{equation}
We prove it in Theorem~\ref{p13:transfer:reconstruction}. The two terms
have different origins: the first records a genuinely connected
three-window interaction, while the second permits two pair interactions.

\paragraph{Three errors in the reconstruction.}
For $e=\{x,y\}$ write $S_e=S_x+S_y$.
The retained class \(\mathscr D_2\) consists of direct families and
families \(e\cup U\) with a dependent pair \(e\) for which
\(S_e\) and the spaces \((S_z)_{z\in U}\) form a direct sum.
The dependent pair is then unique. Write
\(T_{\mathscr D_2}=\sum_{I\in\mathscr D_2}q(I)\Delta^{*|I|}\).
With the covariance-corrected Bernoulli measure \(B_2\) defined in
\eqref{p13:transfer:B2}, the proof separates
\[
 \begin{aligned}
 \|\Law(Z_N)-Q_{\mu_N,\alpha_N}\|_1
 &\le \|\Law(Z_N)-T_{\mathscr D_2}\|_1
       +\|T_{\mathscr D_2}-B_2\|_1\\
 &\qquad +\|B_2-Q_{\mu_N,\alpha_N}\|_1.
 \end{aligned}
\]
The first term is the stopping boundary, with the unexpanded suffix
kept in a positive conditional measure. The second consists of the
independent and pair deficits in
\eqref{p13:transfer:retained-difference}; the covariance signs are
retained before taking norms. In particular, an incompatible pair
is allowed in \(\mathscr D_2\): its joint probability is zero,
but its covariance is still present in \(B_2\).
The last term costs \(O(N^{-5/3+\varepsilon})\) by
Lemma~\ref{p13:transfer:conversion}; that rate concerns the full
measure \(B_2\), including every covariance.
Theorem~\ref{p13:transfer:finite} assembles the three estimates,
using fixed orders and the separately uniform tail of
Proposition~\ref{p13:transfer:uniform-tail} for the boundary.

\subsection{The exact Bernoulli reference and its conversion}

For any finite family of Bernoulli variables, without an independence
assumption, define $b_i=\delta_0+p_i\Delta$ and
\begin{equation}
 B_2=\mathop{*}_{i\in\mathcal I_N}b_i
       +\sum_{|e|=2}c(e)\Delta^{*2}*
                     \mathop{*}_{i\notin e}b_i.
 \label{p13:transfer:B2}
\end{equation}
This is a signed measure. Its first term is the law of a sum of
independent Bernoulli variables with the exact individual marginals;
its second term restores every covariance once.

\begin{lemma}[Conversion with heterogeneous marginals]
\label{p13:transfer:conversion}
Let $s_j=\sum_i p_i^j$, $C_2=\sum_{|e|=2}c(e)$, and
$\alpha=2C_2-s_2$. If $\mu\leq M$ and $p_*\leq1/4$, then
\begin{equation}
 \|B_2-Q_{\mu,\alpha}\|_1
 \leq C_M\{s_3+s_2^2+A_2(s_2+p_*)\}.
 \label{p13:transfer:conversion-bound}
\end{equation}
For the present model this is $O_{C,\varepsilon}(N^{-5/3+\varepsilon})$.
\end{lemma}

\begin{proof}
In the convolution algebra of finite signed measures, the series for
$\log_*(\delta_0+p_i\Delta)$ converges absolutely, since
$\|p_i\Delta\|_1=2p_i\leq1/2$. Summing it gives
\[
 \log_*\left(\mathop{*}_ib_i\right)
   =\mu\Delta-\frac{s_2}{2}\Delta^{*2}+E,
 \qquad \|E\|_1\leq\sum_{j\geq3}\frac{2^js_j}{j}
                   \leq\frac{16}{3}s_3.
\]
Exponentiation and $\exp_*(\mu\Delta)=\Pi_\mu$ imply
\[
 \left\|\mathop{*}_ib_i-\Pi_\mu
              +\frac{s_2}{2}\Pi_\mu*\Delta^{*2}\right\|_1
 \leq C_M(s_3+s_2^2).
\]
The product omitting a pair $e=\{i,j\}$ differs from
$\Pi_{\mu-p_i-p_j}$ by $O_M(s_2)$ in norm, and
\[
 \|\Pi_{\mu-p_i-p_j}-\Pi_\mu\|_1\leq2(p_i+p_j).
\]
Replacing each such product in \eqref{p13:transfer:B2} by $\Pi_\mu$
therefore costs $O_M(A_2(s_2+p_*))$. The exact identity
$\Var Z-\E Z=2C_2-s_2$ proves the lemma.
Here $s_2\leq p_*\mu=O_C(N^{-1})$ and
$s_3\leq p_*^2\mu=O_C(N^{-2})$, giving the stated application.
\end{proof}

\paragraph{Algebraic form of the conversion.}
The estimate in Lemma~\ref{p13:transfer:conversion} also holds for
arbitrary real pair weights $c(e)$ in \eqref{p13:transfer:B2}, with
$C_2=\sum_e c(e)$, $A_2=\sum_e|c(e)|$ and $\alpha=2C_2-s_2$.
The mean and marginal bounds are unchanged. The two approximations
in its proof and the triangle inequality give this algebraic form;
only the interpretation $\alpha=\Var Z-\E Z$ uses actual covariances.

\subsection{Arithmetic estimates used in the assembly}

The proof below uses three estimates proved in
Section~\ref{p2:technical-transfer} of the companion. They separate
fixed geometry from the growing number of windows.
For each fixed $r\ge4$, the total connected activity is
\[
 \sum_{\substack{|I|=r\\I\text{ connected}}}|c(I)|
 \ll_{r,C,\varepsilon}N^\varepsilon A_3+N^{-4/3+\varepsilon},
\]
and its incompatible part is $O(N^{-3/2+\varepsilon})$.
The independent deficit of all pair extensions is
$O(N^{-3/2+\varepsilon})$ at every cardinality.
Finally, the connected activity beyond the fixed size $256$,
up to the logarithmic boundary cutoff and with compatible nullity
at most $2L$, is $O(N^{-4/3+\varepsilon})$; the corresponding
primitive tail has the same bound without a cardinality cutoff.
These are Proposition~\ref{p13:transfer:fixed-activities},
Proposition~\ref{p13:transfer:pair-deficit} and
Proposition~\ref{p13:transfer:uniform-tail}, respectively.

The last estimate has a separate proof. It uses small-kernel counts,
moderate congruence certificates and a graph with small incoming and
outgoing degrees. It does not let the order in the first estimate
grow with $N$. The choice $256$ is sufficient for these estimates;
no optimality is attached to that cutoff.

\paragraph{Dependencies of the reconstruction.}
The table separates the arithmetic inputs by the quantity they control.
The fixed-order estimates and the uniform tails enter different parts
of the stopped expansion; the lower bound uses the independently proved
moment estimate.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.26\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.24\linewidth}@{}}
\toprule
Quantity & Main inputs in the companion & Use in the article\\
\midrule
Complete pair coefficient
& Sections~\ref{p1:arith:appendix}--\ref{p1:arith:supplement}
& Theorem~\ref{p1:arith:pairs}\\[5pt]
Rank of a nonaligned pair
& \ref{p13:rig:short-basis}--\ref{p13:rig:nonaligned};
  norm estimate in \ref{p13:rig:two-witnesses}
& Theorem~\ref{p13:third:main}\\[5pt]
Absolute triple activity
& Section~\ref{p13:activity:section};
  \ref{p13:third:rational-rank}--\ref{p13:third:lower}
& Corollary~\ref{p13:third:activity}\\[5pt]
Connected activity at fixed orders
& \ref{p13:transfer:dense-targets},
  \ref{p13:transfer:primitive},
  \ref{p13:transfer:fixed-deficit},
  \ref{p13:transfer:fixed-activities}
& Theorem~\ref{p13:transfer:reconstruction}\\[5pt]
Pair deficit at every cardinality
& \ref{p13:transfer:independent-deficit}--\ref{p13:transfer:pair-deficit}
& Equation~\eqref{p13:transfer:retained-error}\\[5pt]
Uniform tails
& Section~\ref{p14:cert:section};
  \ref{p13:transfer:independent-deficit},
  \ref{p13:transfer:independent-tail}--\ref{p13:transfer:uniform-tail}
& Theorems~\ref{p13:transfer:finite}--\ref{p13:transfer:reconstruction}\\[5pt]
Quadratic lower bound
& Theorem~\ref{p1:fixed:moments}; incompatible part of
  Proposition~\ref{p13:transfer:fixed-activities}
& \ref{p13:lower:quartic}--\ref{p13:lower:optimal}\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{The stopped expansion and its finite input}

Let $\mathscr D_2$ consist of the direct families and the families
$e\cup U$ for which $e$ is any dependent pair and $S_e,(S_z)_{z\in U}$
are direct. Affine incompatibility of $e$ is allowed. This class is
hereditary; every non-direct member contains exactly one dependent pair.
For a fixed ordering of $\mathcal I_N$, its boundary contains the first
excluded prefixes. A boundary family has relative nullity at most $2L$:
its retained predecessor has at most $L$, and adding one block adds
at most $L$. In particular every subfamily of a boundary family has
compatible nullity at most $2L$.

\begin{theorem}[Finite transfer to the complete law]
\label{p13:transfer:finite}
Fix $1<\beta\leq4/3$. Suppose that, for each of the fixed integers
$3\leq r\leq256$ and every $\varepsilon>0$,
\begin{equation}
 \sum_{\substack{|I|=r,\ I\text{ connected}\\\rho_*(I)\leq2L}}
                   |c(I)|\ll_{r,C,\varepsilon}N^{-\beta+\varepsilon}.
 \label{p13:transfer:finite-hypothesis}
\end{equation}
Then
\begin{equation}
 \|\Law(Z_N)-Q_{\mu_N,\alpha_N}\|_1
                  \ll_{C,\varepsilon}N^{-\beta+\varepsilon}.
 \label{p13:transfer:finite-conclusion}
\end{equation}
Only these $254$ fixed orders are assumed in
\eqref{p13:transfer:finite-hypothesis}; the larger orders are supplied
by Proposition~\ref{p13:transfer:uniform-tail}.
\end{theorem}

\begin{proof}
Fix a weight $w>0$. The hypothesis at sizes at most $256$ and
\eqref{p13:transfer:connected-tail} give, for $K_N=o(L)$,
\begin{equation}
 T:=\sum_{\substack{I\text{ connected},\ 3\leq|I|\leq K_N\\
                             \rho_*(I)\leq2L}}
                  w^{|I|}|c(I)|\ll N^{-\beta+\eta}.
 \label{p13:transfer:connected-range}
\end{equation}
The finitely many factors $w^r$ at $r\leq256$ only change constants.
For a primitive $P$, $\rho(P)\leq L$ and
$\prod_{x\in P}p_x\leq|c(P)|$, because
$c(P)=q(P)-\prod_Pp_x$ and $q(P)$ is either zero or at least twice
the independent product. Together with
\eqref{p13:transfer:primitive-tail}, this gives
\begin{equation}
 \sum_{\substack{P\text{ primitive}\\|P|\geq3}}
                     w^{|P|}|c(P)|\ll N^{-\beta+\eta}
 \label{p13:transfer:all-primitives}
\end{equation}
over all cardinalities.

Put $T_{\mathscr D_2}=\sum_{I\in\mathscr D_2}q(I)\Delta^{*|I|}$.
The finite expansion of $B_2$ yields the identity
\begin{equation}
 T_{\mathscr D_2}-B_2
 =-\sum_{I\notin\mathscr D_2}\Delta^{*|I|}
       \left[\prod_{i\in I}p_i+
          \sum_{\substack{e\subset I\\|e|=2}}
                   c(e)\prod_{i\in I\setminus e}p_i\right].
 \label{p13:transfer:retained-difference}
\end{equation}
For the independent term, choose a primitive subfamily of a discarded
family. If it has at least three members, use
\eqref{p13:transfer:all-primitives}; if it is a pair $e$, the complement
must be a non-direct extension of $S_e$, and
$\prod_{i\in e}p_i\leq|c(e)|$.
The pair terms in \eqref{p13:transfer:retained-difference} are bounded
by the same all-cardinality pair deficit. Free complements have total
weight at most $e^{2\mu}$. Consequently
\begin{equation}
 \|T_{\mathscr D_2}-B_2\|_1\ll N^{-\beta+\eta}.
 \label{p13:transfer:retained-error}
\end{equation}

Take $K_N=(5+o(1))\log N/\log\log N$.
The exact stopping identity from Section~\ref{p1:stop:section} gives
\[
 \|\Law(Z_N)-T_{\mathscr D_2}\|_1
       \leq\sum_{I\in\partial\mathscr D_2}2^{|I|}q(I).
\]
For $|I|\leq K_N$, expand $q(I)$ in centered coefficients. The terms
of size zero and two are the independent and pair deficits already
bounded. Every remaining nonzero centered term has either a connected
component of size at least three or at least two pair components.
Canonical factorization, \eqref{p13:transfer:connected-range}, and
the free independent complements bound their sum by a constant times
\[
 e^{4A_2+T}-1-4A_2=O(T+A_2^2).
\]
Here $T=o(1)$ and $A_2^2\ll N^{-4/3+\eta}$; the centered coefficient
of a singleton is zero. This is where the linear contribution of one
pair is subtracted before taking an absolute bound.

On the larger boundary, $q(I)\leq2^{2L}\prod_Ip_x$, so
\[
 \sum_{\substack{I\in\partial\mathscr D_2\\|I|>K_N}}2^{|I|}q(I)
 \ll_C N^2\sum_{r>K_N}\frac{(2\mu)^r}{r!}=N^{-3+o(1)}.
\]
Combining these bounds, \eqref{p13:transfer:retained-error}, and
Lemma~\ref{p13:transfer:conversion} proves
\eqref{p13:transfer:finite-conclusion}. All internal margins are chosen
after the final $\varepsilon$; none is made to vary with $N$.
\end{proof}

\begin{theorem}[Reconstruction from triple activity]
\label{p13:transfer:reconstruction}
With the exact mean and second factorial cumulant,
\begin{equation}
 \|\Law(Z_N)-Q_{\mu_N,\alpha_N}\|_1
       \ll_{C,\varepsilon}N^\varepsilon A_3+N^{-4/3+\varepsilon}.
 \label{p13:transfer:reconstruction-bound}
\end{equation}
In particular the arithmetic triple estimate gives the upper bound
$O_{C,\varepsilon}(N^{-4/3+\varepsilon})$ for the full model.
\end{theorem}

\begin{proof}
In the proof of Theorem~\ref{p13:transfer:finite}, replace the finite
activity input by Proposition~\ref{p13:transfer:fixed-activities}.
At sizes $3,\ldots,256$ its total cost is
$N^{\varepsilon'}A_3+N^{-4/3+\varepsilon'}$; the larger sizes have the
second cost by Proposition~\ref{p13:transfer:uniform-tail}.
The primitive deficits, pair deficits, and boundary expansion obey
the same bounds. In the component generator,
\[
 T\ll N^{\varepsilon'}A_3+N^{-4/3+\varepsilon'},\qquad
 e^{4A_2+T}-1-4A_2=O(T+A_2^2).
\]
The established arithmetic estimate makes $T=o(1)$, so this passage
loses no new fixed power of $N$. The large boundary costs $N^{-3+o(1)}$
and conversion costs $N^{-5/3+\varepsilon'}$.
To make the choices explicit, denote the requested final margin by
$\varepsilon_{\mathrm{out}}=\varepsilon$ and choose
$0<\tau<\min(\varepsilon_{\mathrm{out}}/4,1/960)$.
Invoke each completed fixed-order estimate with sufficiently small fixed
input margins that its total displayed loss is at most $\tau$.
For example, use the pair estimate with loss $\tau/2$ before squaring
$A_2$. Only the fixed orders $3,\ldots,256$ occur in this choice;
the larger orders use the uniform certificate bounds, not constants
from a fixed-order theorem. With $\varepsilon'=\tau$ the preceding
argument proves \eqref{p13:transfer:reconstruction-bound}, since
$\tau<\varepsilon_{\mathrm{out}}$.

Finally invoke Corollary~\ref{p13:third:activity} with loss $\tau$.
The triple term is then at most $N^{-41/30+2\tau}$, and
\[
 \frac{41}{30}-2\tau-\frac43=\frac1{30}-2\tau>0.
\]
The conversion and large-boundary exponents exceed $4/3$ by $1/3$
and $5/3$, respectively. These comparisons give the announced upper
bound. All accuracy choices, source counts and fixed activity orders used here
are fixed before $N$; the growing cardinality cutoff $K_N$ is controlled
separately.
\end{proof}

\paragraph{Power margins.}
The strict power savings used in the last stages are recorded below.
Each margin compares complete contributions, after coefficient choices,
propagation and rank factors have been included.
\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}Xcl@{}}
\toprule
Comparison & Exact margin & Location\\
\midrule
Nonaligned target above a rational pair versus dominant triples
& $11/8-41/30=1/120$
& \eqref{p13:third:unaligned-target-cost}\\[4pt]
Incompatible triples versus the third factorial cumulant
& $3/2-41/30=2/15$
& \eqref{p13:activity:kappa-comparison}\\[4pt]
Third activity versus the quadratic remainder
& $41/30-4/3=1/30$
& \eqref{p13:transfer:reconstruction-bound}\\[4pt]
Low-nullity uniform tail versus the quadratic remainder
& $27/20-4/3=1/60$
& \eqref{p13:transfer:low-rank-tail}\\[4pt]
Quartic signed error versus $\alpha_N^2$
& $3/2-4/3=1/6$
& \eqref{p13:lower:positive-quartic}\\
\bottomrule
\end{tabularx}
\end{center}
The smallest displayed margin is $1/120$. In contrast, two pair
activities have size $A_2^2\ll N^{-4/3+\eta}$ and are retained at
the target scale. They have no strict power saving to spend.
For a prescribed final accuracy $\varepsilon_0>0$, one may choose
$0<\tau<\min(\varepsilon_0/4,1/960)$ and invoke completed auxiliary
estimates with total loss at most $\tau$ each. Their own input margins
are chosen smaller as needed; in a product, divide the allotted loss
between the factors. Thus the same symbol $\varepsilon$ in successive
statements never requires the same numerical value at every stage.
Rank thresholds and fixed geometric degrees have separate roles.
The fixed connected-activity estimates in reconstruction are used only
through order $256$; larger cardinalities have the uniform certificate estimate and a factorial
boundary bound.

\section{Why the quadratic approximation stops at the fourth-order scale}
\label{p13:lower:section}

The quadratic reference retains the second factorial cumulant linearly.
Two independent pair contributions therefore leave a fourth-order term of
size $\alpha_N^2$. To turn this observation into a lower bound, one must
check that incompatible arithmetic configurations cannot cancel that term.
The half-exponent count supplies this missing sign information.
The formal term \(\alpha_N^2\Pi_{\mu_N}*\Delta^{*4}/8\)
is classical in Poisson--Charlier expansions
\cite{bkn2014,cekanaviciusvellaisamy2015}.
Lower bounds with a squared second-cumulant contribution are known
for locally dependent sums
\cite[Theorem~2.1, (2.3)]{cekanaviciusvellaisamy2020}.
The issue here is its
arithmetic size, the sign of the other fourth-order contributions,
and the passage from an unbounded polynomial test to the full norm.
Throughout this section $\mu=\mu_N$, $\alpha=\alpha_N$, and all marginals
and centered coefficients are those of the full admissible set.

\subsection{Cancellation of the disconnected pair terms}

Write
\[
 C_2^{\mathrm s}=\sum_{|e|=2}c(e),\qquad
 K_4=\sum_{\substack{|I|=4\\I\text{ connected}}}c(I),\qquad
 K_4^+=\sum_{\substack{|I|=4\\I\text{ connected},\ q(I)>0}}c(I).
\]
Compatibility makes every character on the relation space positive, so
$K_4^+\geq0$.

\begin{lemma}[The fourth factorial cumulant]
\label{p13:lower:quartic}
For every fixed critical band and every $\varepsilon>0$,
\begin{equation}
 \kappa_4=24K_4+O_{C,\varepsilon}(N^{-5/3+\varepsilon}),\qquad
 K_4=K_4^++O_{C,\varepsilon}(N^{-3/2+\varepsilon}).
 \label{p13:lower:quartic-identities}
\end{equation}
Consequently
\begin{equation}
 \kappa_4+3\alpha^2
 =3\alpha^2+24K_4^++O_{C,\varepsilon}(N^{-3/2+\varepsilon}).
 \label{p13:lower:positive-quartic}
\end{equation}
\end{lemma}

\begin{proof}
Expanding the first four factorial moments with the individual $p_i$
gives the exact identity
\begin{align}
 \kappa_4={}&24\sum_{|I|=4}c(I)-12(C_2^{\mathrm s})^2
 -24\sum_{|T|=3}\Bigl(\sum_{i\in T}p_i\Bigr)c(T)\notag\\
 &+24\sum_{e=\{i,j\}}(p_i^2+p_ip_j+p_j^2)c(e)
 -6\sum_i p_i^4.
 \label{p13:lower:exact-cumulant}
\end{align}
For example, first write
\[
 \E(1+t)^Z=\prod_i(1+p_it)
 \left[1+\sum_{2\leq|I|\leq4}
       \frac{c(I)t^{|I|}}{\prod_{i\in I}(1+p_it)}+O(t^5)\right],
\]
then take $24$ times the coefficient of $t^4$ in its formal logarithm.
This is a finite coefficient calculation; no analytic logarithm of the
true generating function is required.

Canonical direct decomposition gives
$\sum_{|I|=4}c(I)=K_4+D_{22}$, where $D_{22}$ sums
$c(e)c(f)$ over unordered disjoint pairs of edges whose spaces are direct.
In $(C_2^{\mathrm s})^2/2-D_{22}$ only repeated edges, edges sharing a
vertex, and disjoint edges with a nonzero intersection remain.
The positive propagation estimate, together with the product of the
marginals, implies
\[
 \sum_{y\ne x}|c(x,y)|\ll_{C,\eta}p_xN^\eta.
\]
Repeated edges and shared vertices consequently have total absolute
weight $O(p_*A_2N^\eta)=O(N^{-5/3+2\eta})$.

Apply the pair partition of Lemma~\ref{p13:activity:pair-partition} with
a small fixed parameter $\eta$. A product involving a weak or exceptional
edge has total weight at most
$A_2(A_{\mathrm w}+A_{\mathrm s})
\ll N^{-5/3+O(\eta)}$.
For two good edges from the remaining finite family of channels, fix the
first edge and the offset pattern of the second compression. There are
$NB^{O(1)}$ choices for the first edge. A nonzero intersection imposes
an exceptional target of fixed width, giving $N^{1/2+o(1)}$ choices for
the second compressed center by the elementary exceptional-target count
in Proposition~\ref{p1:arith:fixed-branching}. The proof of that count
uses only a fixed width and applies to this compression as well.
Each product has weight at most $N^{-10/3+o(1)}$. Hence this last cost is
$N^{-11/6+o(1)}$, and
\[
 D_{22}=(C_2^{\mathrm s})^2/2+O(N^{-5/3+\varepsilon}).
\]
The remaining terms of \eqref{p13:lower:exact-cumulant} are bounded by
$O(p_*A_3+p_*^2A_2+p_*^3\mu)$.
The triple estimate in Corollary~\ref{p13:third:activity} gives
$A_3\ll N^{-41/30+\eta}$, so each is smaller than the stated error.
This proves the first identity.

The incompatible part of Proposition~\ref{p13:transfer:fixed-activities}
at the fixed order \(r=4\) gives
\[
 |K_4-K_4^+|
 \le\sum_{\substack{|I|=4,\ I\text{ connected}\\q(I)=0}}|c(I)|
 \ll_{C,\varepsilon}N^{-3/2+\varepsilon}.
\]
Compatible coefficients are nonnegative. This proves the second identity
and then \eqref{p13:lower:positive-quartic}.
\end{proof}

\subsection{A Charlier polynomial detects the remaining mass}

\begin{theorem}[Optimal power for the exact quadratic reference]
\label{p13:lower:optimal}
For every $C>0$ and $\varepsilon>0$, there are
$c_{C,\varepsilon}>0$ and $N_0(C,\varepsilon)$ such that
\begin{equation}
 \|\Law(Z_N)-Q_{\mu_N,\alpha_N}\|_1
 \geq c_{C,\varepsilon}N^{-4/3-\varepsilon}
 \label{p13:lower:norm}
\end{equation}
whenever $N\geq N_0$ and $|L-\log_2N|\leq C$.
Together with Theorem~\ref{p13:transfer:reconstruction} and the triple
activity bound, this identifies the optimal power as $4/3$.
It does not assert an asymptotic constant or a logarithmic factor for
the remainder.
\end{theorem}

\begin{proof}
The arithmetic coefficient estimate gives
$\alpha\asymp_C LN^{-2/3}>0$ uniformly in the critical band.
The sign argument has the margin $3/2-4/3=1/6$.
Choose a fixed total error loss $\tau<1/6$ in
\eqref{p13:lower:positive-quartic}; then
\[
 \frac{N^{-3/2+\tau}}{\alpha^2}
 \ll_C L^{-2}N^{-1/6+\tau}\longrightarrow0.
\]
Positivity therefore yields
\[
 \kappa_4+3\alpha^2\geq (3-o_C(1))\alpha^2.
\]
The fourth Charlier polynomial is
\[
 H_4(z;\mu)=(z)_4-4\mu(z)_3+6\mu^2(z)_2-4\mu^3z+\mu^4
          =4![t^4]e^{-\mu t}(1+t)^z.
\]
Its integral against $Q_{\mu,\alpha}$ vanishes, because the factorial
generating function of that reference is
$e^{\mu t}(1+\alpha t^2/2)$. On the true law its expectation equals
$\kappa_4+3\alpha^2$. Thus, with
$R=\Law(Z_N)-Q_{\mu,\alpha}$,
\[
 \left|\int H_4\,dR\right|\gg_C L^2N^{-4/3}.
\]

The test is unbounded, so a moment argument is needed before it gives
a norm estimate. For every fixed integer $k>1$, the fixed moments from
Theorem~\ref{p1:fixed:moments} give
$\int |H_4(z;\mu)|^k\,d\Law(Z_N)(z)\ll_{C,k}1$.
The same bound holds for $|Q_{\mu,\alpha}|$, since $\mu$ stays in a
compact subset of $(0,\infty)$, $\alpha=O_C(1)$, and
\[
 |Q_{\mu,\alpha}|
 \leq\Pi_\mu+\frac{|\alpha|}{2}
       \Pi_\mu*(\delta_2+2\delta_1+\delta_0).
\]
Consequently H\"older's inequality for the positive measure $|R|$ gives
\[
 \left|\int H_4\,dR\right|
 \ll_{C,k}\|R\|_1^{1-1/k},\qquad
 \|R\|_1\gg_{C,k}(L^2N^{-4/3})^{k/(k-1)}.
\]
After $\varepsilon$ has been prescribed, choose the integer $k$ so that
$4/[3(k-1)]\leq\varepsilon$. It remains fixed as $N$ tends to infinity,
and proves \eqref{p13:lower:norm}. The upper bound follows from the
reconstruction and $A_3\ll N^{-41/30+\eta}$, since $41/30>4/3$.
\end{proof}

The obstruction is specific to the quadratic reference. The Hermite law
with the same first two factorial cumulants already contains the term
$\alpha^2\Pi_\mu*\Delta^{*4}/8$. The fourth Charlier test against that
law sees $\kappa_4$ instead of $\kappa_4+3\alpha^2$, so the lower bound
above does not establish an optimal Hermite approximation rate.

\section{Completing the approximation and its consequences}
\label{p14:reference:section}

The reconstruction is carried out in the algebra of signed measures.
For the parameters of the model its final reference is a probability.
The following positivity and continuity facts are elementary and do not
depend on the law approximation. The deduction of
Corollary~\ref{p1:cor:tv} from the main theorem is given below.

\subsection{Continuity of the reference}

For nonnegative $\mu,\mu'$,
\begin{equation}
 \|\Pi_\mu-\Pi_{\mu'}\|_1\le2|\mu-\mu'|.
 \label{p1:close:poisson-lipschitz}
\end{equation}
For example, if $\mu'=\mu+h$, couple by adding an independent
Poisson variable of mean $h$.  Its probability of being nonzero
is $1-e^{-h}\le h$, proving the inequality.
It follows that
\begin{equation}
 \|Q_{\mu,\alpha}-Q_{\mu',\alpha'}\|_1
 \le2(1+2|\alpha|)|\mu-\mu'|+2|\alpha-\alpha'|.
 \label{p1:close:reference-lipschitz}
\end{equation}
Here we have expanded the difference with coefficient $\alpha$
on $\Pi_\mu-\Pi_{\mu'}$ and used
$\|\Pi_{\mu'}*\Delta^{*2}\|_1\le4$.

\subsection{Positivity and the coefficient of total variation}
\label{p1:close:positivity-section}

The signed representation of the reference is useful in the
proof, but for the parameters of the theorem it is eventually
a probability.  The following exact criterion also specifies
its domain for general parameters.

\begin{lemma}[Positivity of the quadratic Poisson correction]
\label{p1:close:positivity}
Let $\mu>0$, $\alpha\in\mathbb R$, and
$\theta=\mu-\lfloor\mu\rfloor$.  Then $Q_{\mu,\alpha}$ is a
probability measure if and only if
\begin{equation}
 0\le\alpha\le
       \frac{2\mu^2}{\mu+\theta(1-\theta)}.
 \label{p1:close:positivity-range}
\end{equation}
Its masses are
\begin{equation}
 Q_{\mu,\alpha}\{k\}
 =e^{-\mu}\frac{\mu^k}{k!}
   \left[1+\frac{\alpha}{2\mu^2}
                    \bigl((k-\mu)^2-k\bigr)\right],
 \qquad k\ge0.
 \label{p1:close:charlier-masses}
\end{equation}
\end{lemma}

\begin{proof}
Formula \eqref{p1:close:charlier-masses} follows by expressing
the Poisson masses at $k-1$ and $k-2$ relative to the mass
at $k$; negative-index masses are taken to be zero.
The total mass is one because $\Delta^{*2}$ has total mass
zero.

If $\alpha<0$, the bracket is negative for all sufficiently
large $k$, so positivity is impossible.
For $\alpha\ge0$, minimize the quadratic
$f(k)=(k-\mu)^2-k$ over nonnegative integers.
Its successive difference is $f(k+1)-f(k)=2(k-\mu)$.
If $\mu$ is not an integer, the minimum is attained at
$k=\lceil\mu\rceil$; if $\mu$ is an integer, it is attained
at both $k=\mu$ and $k=\mu+1$.  In either case its value is
$-\mu-\theta(1-\theta)$.  Nonnegativity of the bracket
is therefore exactly \eqref{p1:close:positivity-range}.
\end{proof}

In the theorem, $\alpha_N>0$ for large $N$ and $\alpha_N\to0$,
while $\mu_N$ and $\lambda_N$ stay in a compact subinterval
of $(0,\infty)$.  Both corrected references are therefore
probabilities for all sufficiently large $N$.
The norm estimate simultaneously controls all their masses;
it is not only a pointwise assertion at each fixed count.

Define, for $\lambda>0$,
\begin{equation}
 \mathcal C(\lambda)
   =\frac14\|\Pi_\lambda*\Delta^{*2}\|_1
   =\frac14\E\left|
       1-\frac{2P_\lambda}{\lambda}
          +\frac{P_\lambda(P_\lambda-1)}{\lambda^2}
                   \right|,
 \qquad P_\lambda\sim\operatorname{Pois}(\lambda).
 \label{p1:close:charlier-constant}
\end{equation}
The coefficient is explicit even when $\lambda_N$ does not
converge. A summable signed sequence of total mass zero has
$\ell^1$ norm at least twice any positive coefficient. The mass
$e^{-\lambda}$ at zero of $\Pi_\lambda*\Delta^{*2}$ and its
convolution norm therefore give
\begin{equation}
 \frac{e^{-\lambda}}2\le\mathcal C(\lambda)\le1.
 \label{p1:close:constant-bounds}
\end{equation}

\subsection{Completion of the main theorem}
\label{p13:optimal:section}

The arithmetic and probabilistic estimates now meet at a
single quantity, the absolute third-order activity.
We complete the main theorem, then record what its precision
allows for unbounded scalar observables and for the choice
of mean.

\begin{proof}[Proof of Theorem~\ref{p1:thm:main}]
Write $\varepsilon_{\mathrm{out}}=\varepsilon$ for the requested
final margin and choose
$0<\tau<\min(\varepsilon_{\mathrm{out}}/4,1/960)$.
Invoke Theorem~\ref{p13:transfer:reconstruction} with accuracy $\tau$
and Corollary~\ref{p13:third:activity} with accuracy $\tau$.
The triple contribution is
\[
 N^\tau A_3\ll N^{-41/30+2\tau}
       =N^{-4/3-(1/30-2\tau)}.
\]
Since $1/30-2\tau>0$ and the other reconstruction term is
$N^{-4/3+\tau}$, this proves the upper bound.
Theorem~\ref{p13:lower:optimal} gives the lower bound for the same
exact parameters, using its own fixed Charlier interpolation order.

The mean estimate is Proposition~\ref{p1:arith:core}.
The pair asymptotic \eqref{p1:eq:alpha-leading} shows
that \(\alpha_N>0\), \(\alpha_N\to0\), and \(\mu_N\)
stays in a compact subset of \((0,\infty)\).
Lemma~\ref{p1:close:positivity} therefore makes the
reference a probability measure for sufficiently large \(N\).
Every auxiliary accuracy parameter and fixed order was chosen after
\(C,\varepsilon\) and before \(N\). The conclusion
is uniform on the entire fixed critical band.
\end{proof}

\subsection{Polynomial weights and fixed moments}

\begin{corollary}[Every fixed polynomial weight]
\label{p13:optimal:weighted}
For every fixed integer \(m\ge0\) and \(\varepsilon>0\),
\begin{equation}
 \sum_{k\ge0}(1+k)^m
   \left|\P(Z_N=k)-Q_{\mu_N,\alpha_N}\{k\}\right|
       \ll_{C,m,\varepsilon}N^{-4/3+\varepsilon}.
 \label{p13:optimal:weighted-bound}
\end{equation}
For every fixed \(r\ge2\), consequently,
\begin{equation}
 \E(Z_N)_r
 =\mu_N^r+\binom r2\mu_N^{r-2}\alpha_N
           +O_{C,r,\varepsilon}(N^{-4/3+\varepsilon}).
 \label{p13:optimal:moments}
\end{equation}
The equalities for \(r=0,1,2\) hold without a remainder
when the right side is interpreted in its natural form.
\end{corollary}

\begin{proof}
Let \(R=\Law Z_N-Q_{\mu_N,\alpha_N}\).
For every fixed integer \(v>1\), H\"older gives
\[
 \sum_k(1+k)^m|R\{k\}|
 \le\|R\|_1^{1-1/v}
       \left(\sum_k(1+k)^{mv}|R\{k\}|\right)^{1/v}.
\]
The second factor is uniformly bounded.
For the true law this follows from the independent
fixed-moment proof in Theorem~\ref{p1:fixed:moments};
for the reference it follows by dominating its variation
by a fixed sum of shifted Poisson laws, as in
Theorem~\ref{p13:lower:optimal}.
Choose \(v\) sufficiently large after \(\varepsilon\)
and then a sufficiently small margin in the main theorem.
This proves \eqref{p13:optimal:weighted-bound}.
The factorial generating function of \(Q_{\mu,\alpha}\)
is \(e^{\mu t}(1+\alpha t^2/2)\); its coefficient of
\(t^r\), multiplied by \(r!\), gives the moment formula.
\end{proof}

This interpolation concerns the scalar count and fixed polynomial degrees.

\begin{corollary}[No retained start]
\label{p13:optimal:zero}
Uniformly in a fixed critical band,
\[
 \P(Z_N=0)
   =e^{-\mu_N}\left(1+\frac{\alpha_N}{2}\right)
          +O_{C,\varepsilon}(N^{-4/3+\varepsilon}).
\]
\end{corollary}

\begin{proof}
Evaluate the approximation at zero, using
\((\Pi_\mu*\Delta^{*2})\{0\}=e^{-\mu}\).
\end{proof}

The event is the absence of a retained start in \(I_N\).
It does not exclude a long run that started before \(N\).

\subsection{Why the mean must be specified at this precision}

\begin{proposition}[The quantized mean bias]
\label{p13:optimal:nominal}
Let \(\eta_x\) indicate one-window compatibility and put
\(h_x=L-\dim S_x\). Then
\begin{equation}
 \mu_N-\lambda_N=pM_{N,L},\qquad
 M_{N,L}=\sum_{x\in I_N}(\eta_x2^{h_x}-1)\in\Z.
 \label{p13:optimal:integer-mean}
\end{equation}
Thus either \(\mu_N=\lambda_N\) or
\(|\mu_N-\lambda_N|\ge p\asymp_C N^{-1}\).
Keeping the same exact \(\alpha_N\), one has
\[
 \|\Law Z_N-Q_{\lambda_N,\alpha_N}\|_1
       \ll_{C,\varepsilon}N^{-1+\varepsilon}.
\]
On every sufficiently large admissible pair \((N,L)\)
for which \(M_{N,L}\ne0\),
\begin{equation}
 \|\Law Z_N-Q_{\lambda_N,\alpha_N}\|_1
       \asymp_C|\mu_N-\lambda_N|.
 \label{p13:optimal:nominal-distance}
\end{equation}
No assertion that \(M_{N,L}\ne0\) at infinitely many
scales is included.
\end{proposition}

\begin{proof}
Sum the one-window formula
\(\E J_x=\eta_xp2^{h_x}\) over the exactly \(N\)
centres to obtain \eqref{p13:optimal:integer-mean}.
For two means in the compact range in question,
\eqref{p1:close:reference-lipschitz} gives
\[
 \|Q_{\mu,\alpha_N}-Q_{\lambda,\alpha_N}\|_1
 \ll_C|\mu-\lambda|.
\]
The reverse bound follows from the mass at zero,
\(e^{-\theta}(1+\alpha_N/2)\), by the mean value theorem.
The upper bound for the nominal reference follows
from the main theorem and
\(|\mu_N-\lambda_N|\ll N^{-1+\varepsilon}\).

If \(M_{N,L}\ne0\), the mean difference is at least \(p\).
Choose a fixed margin less than \(1/3\) in the main
theorem; its remainder is then \(o(p)\).
The triangle and reverse triangle inequalities transfer
the two-sided reference comparison to
\eqref{p13:optimal:nominal-distance}.
\end{proof}

Irregular compatible and incompatible windows contribute
with opposite signs to \(M_{N,L}\). Their presence alone
does not prove a nonzero total bias.

\subsection{The total-variation coefficient}
\label{p14:comp:tv}

\begin{proof}[Proof of Corollary~\ref{p1:cor:tv}]
Theorem~\ref{p1:thm:main} and the reverse triangle
inequality first give
\[
 \TV(\Law Z_N,\Pi_{\mu_N})
 =\alpha_N\mathcal C(\mu_N)
            +O_{C,\varepsilon}(N^{-4/3+\varepsilon}).
\]
Use \(|\mu_N-\lambda_N|\ll N^{-1+\varepsilon}\) and
\eqref{p1:close:reference-lipschitz} to obtain
\[
 \Law Z_N-\Pi_{\lambda_N}
   =\frac{\alpha_N}{2}\Pi_{\lambda_N}*\Delta^{*2}
          +O_{\ell^1,C,\varepsilon}(N^{-1+\varepsilon}).
\]
The reverse triangle inequality, followed by the factor
$1/2$ converting the $\ell^1$ norm to total variation,
yields
\begin{equation}
 \TV(\Law Z_N,\Pi_{\lambda_N})
      =\alpha_N\mathcal C(\lambda_N)
          +O_{C,\varepsilon}(N^{-1+\varepsilon}).
 \label{p1:close:tv-exact-parameter}
\end{equation}
The pair asymptotic from
Theorem~\ref{p1:arith:pairs} now gives
\begin{equation}
 \TV(\Law Z_N,\Pi_{\lambda_N})
 \sim \mathcal C(\lambda_N)
       \frac{r_N+2}{18\,2^{r_N/3}}\,
       \lambda_N^{5/3}L N^{-2/3},
 \qquad r_N=L\bmod3.
 \label{p1:close:tv-asymptotic}
\end{equation}
The lower bound in \eqref{p1:close:constant-bounds} is uniform
on the fixed critical band, and the remainder is
$o(LN^{-2/3})$.  This proves the sharp order asserted in the
corollary.  The equivalence is relative to the displayed
oscillating expression; no convergence of its phase or
intensity factors is required.
\end{proof}

Replacing $\alpha_N$ by its leading equivalent proves
\eqref{p1:close:tv-asymptotic}.  It does not by itself preserve
the error $O(N^{-1+\varepsilon})$ in
\eqref{p1:close:tv-exact-parameter}, which uses the exact
second factorial cumulant.

Proposition~\ref{p1:discussion:charlier-norm} gives
$\|\Pi_1*\Delta^{*2}\|_1=3/e$, hence $\mathcal C(1)=3/(4e)$.
Along $N=2^L$ with $3\mid L$, the pair coefficient therefore gives
\begin{equation}
 \TV(\Law Z_N,\Pi_1)
       \sim \frac1{12e}\,L N^{-2/3}.
 \label{p1:close:dyadic-example}
\end{equation}
This is the coefficient in the example announced in the introduction.

The total-variation asymptotic uses the exact-marginal reconstruction
and the explicit pair coefficient. The independent positivity and
reference-continuity estimates do not use the reconstruction.

\section{Explicit references and the first omitted channel}
\label{p13:channels:section}

The exact second factorial cumulant retains every pair interaction.  An
explicit reference can instead retain the complete contributions of all
rational channels up to a chosen height.  The first omitted height then
determines its error, including the leading coefficient.  This gives a
different optimal exponent for each finite truncation, even though all
these references approximate the same random variable.

For coprime integers $b/2<a<b$, $b\geq3$, retain the finite sums
$S_{a,b}(L)$ from \eqref{p1:arith:channelidentity} and put
\begin{equation}
 \begin{split}
 w_{a,b}&=\frac{2(2a-b)}{ab},\qquad
 T_b(L)=\sum_{\substack{b/2<a<b\\(a,b)=1}}w_{a,b}S_{a,b}(L),\\
 \widehat\alpha_N^{(\leq h)}
   &=\frac{\lambda_N^2}{N}\sum_{b=3}^{h}T_b(L),\qquad h\geq3.
 \end{split}
 \label{p13:channels:definitions}
\end{equation}
The factor two in $w_{a,b}$ counts the two orientations of a pair.
Here and throughout this section, the integer $h$ is fixed before $N$.
In particular,
$\widehat\alpha_N^{(\leq4)}=\widehat\alpha_N$ from
\eqref{p1:eq:alpha-explicit}.

\begin{theorem}[The optimal error of every fixed height truncation]
\label{p13:channels:hierarchy}
Fix $h\geq3$ and $C>0$, and write $b=h+1$ and $r=L\bmod b$.
For every $\varepsilon>0$, uniformly in the critical band,
\begin{align}
 \alpha_N-\widehat\alpha_N^{(\leq h)}
  &=\frac{\lambda_N^2}{N}T_b(L)
       +O_{h,C,\varepsilon}(N^{-b/(b+1)+\varepsilon}),
       \label{p13:channels:cumulant-remainder}\\
 \Law(Z_N)-Q_{\lambda_N,\widehat\alpha_N^{(\leq h)}}
  &=\frac{\lambda_N^2T_b(L)}{2N}\Pi_{\lambda_N}*\Delta^{*2}
       +O_{\ell^1,h,C,\varepsilon}(N^{-b/(b+1)+\varepsilon}).
       \label{p13:channels:law-remainder}
\end{align}
Define the positive number
\begin{equation}
 c_b(r)=\frac{b+r-1}{b^2\,2^{r/b}}
       \sum_{\substack{b/2<a<b\\(a,b)=1}}
                    \frac{(2a-b)(b-a)}a .
 \label{p13:channels:phase-constant}
\end{equation}
The reference is a probability measure for all sufficiently large $N$, and
\begin{equation}
 \TV\bigl(\Law(Z_N),Q_{\lambda_N,\widehat\alpha_N^{(\leq h)}}\bigr)
 \sim \frac{c_b(r)}4\lambda_N^{2-1/b}
       \|\Pi_{\lambda_N}*\Delta^{*2}\|_1\,
       L N^{-1+1/b}.
 \label{p13:channels:tv-equivalent}
\end{equation}
The ratio tends to one uniformly over the critical band with the displayed
moving parameters retained.  Thus the optimal power exponent of this
specified reference is $h/(h+1)$.
\end{theorem}

Before proving the theorem, we account for the nonaligned pairs.  The
unweighted count alone would not suffice: a pair carrying many relations
has a correspondingly larger joint probability.

\begin{lemma}[Weighted nonaligned pairs]
\label{p13:channels:weighted-nonaligned}
For every $\varepsilon>0$,
\begin{equation}
 \sum_{\substack{x,y\in G_N,\ |x-y|>L\\(x,y)\ {\rm nonaligned}}}
             (2^{\rho(x,y)}-1)
       \ll_{C,\varepsilon}N^{1+\varepsilon}.
 \label{p13:channels:nonaligned-weight}
\end{equation}
Consequently the sum of the absolute covariances on these pairs is
$O_{C,\varepsilon}(N^{-1+\varepsilon})$.
\end{lemma}

\begin{proof}
Use the large-prime component decomposition
\eqref{p1:arith:graphbound}, so that
$\rho(x,y)\leq D(x,y)+c(x,y)$ and $D(x,y)=o(B)$ uniformly.
Fix $\eta>0$ temporarily.  On $c(x,y)<\eta B$, the weight is
at most $2^{\eta B+o(B)}$.  A pair in $G_N$ with $\rho(x,y)>0$
has a nonzero intersection between its two effective spaces.  The pair
count of Corollary~\ref{p13:half:pairs} therefore bounds the contribution
of this sector by $N^{1+\eta+\varepsilon'+o(1)}$.
On $c(x,y)\geq\eta B$, Lemma~\ref{p1:arith:dense} already bounds the
entire weighted sum by $N^{1+\varepsilon'}$.  Choose $\eta$ and then
$\varepsilon'$ inside the prescribed margin.

On $G_N$ both marginals are $p$.  The affine identity
\eqref{p1:arith:affine} gives
$|\Cov(J_x,J_y)|\leq p^2(2^{\rho(x,y)}-1)$, including incompatible
pairs.  Since $p\asymp_C N^{-1}$, this proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p13:channels:hierarchy}]
We first prove, for every fixed integer $m\geq3$,
\begin{equation}
 \alpha_N-\widehat\alpha_N^{(\leq m)}
       =O_{m,C,\varepsilon}(N^{-m/(m+1)+\varepsilon}).
 \label{p13:channels:coarse-truncation}
\end{equation}
The regular-set transfer in Proposition~\ref{p1:arith:core}, justified
by the independent fixed-moment bound of Theorem~\ref{p1:fixed:moments},
changes the second factorial cumulant by $O(N^{-1+\varepsilon})$.
On $G_N$, that cumulant is the sum of covariances over ordered distinct
pairs minus $|G_N|p^2$.  The last term is $O(N^{-1})$.

Strict contacts are incompatible and number $O(NB)$, so their covariance
mass is $O(B/N)$.  At separation exactly $L$, the union of the two
windows lies in an interval of length $O(B)$ and has formal rank
$2L-o(L)$, by Lemma~\ref{p1:arith:defects}; this band has the same
$N^{-1+o(1)}$ cost.  Lemma~\ref{p13:channels:weighted-nonaligned}
treats the separated nonaligned pairs.

For aligned separated pairs, reduced slopes are unique for sufficiently
large $N$: their separation is at least $B^{-6}$, whereas the allowed
offset changes the ratio of the starts by only $B^{O(1)}/N$.
There are $NB^{O(1)}$ aligned hosts altogether.  A slope of height one
has no exact unit for separated windows and hence only residual nullity
$o(L)$ by Lemma~\ref{p1:arith:alignedrank}.  The slope $1:2$ is confined
to $B^{O(1)}$ pairs at the dyadic endpoints; its total mass is at most
$N^{-3/2+o(1)}$.  Every remaining reduced slope is an interior channel
$b/2<a<b$, $b\geq3$.

For each fixed channel of height at most $m$, normalize to
$bV_x\cup aV_y$.  Lemma~\ref{p1:arith:fixed-channel-mass} gives its
ordered contribution
$p^2Nw_{a,b}S_{a,b}(L)+O_{m,C,\varepsilon}(N^{-1+\varepsilon})$.
Changing from the good-pair joint mass to the covariance costs at most
$O_m(p^2NB)$.  The omitted pairs of bad normalization have total weight
$N^{-3/2+1/b+o(1)}$, as in that lemma's proof, and are smaller still.
Only finitely many channels have been retained.

For all remaining heights $b\geq m+1$, including heights varying up to
$B^3$, the uniform aligned rank bound gives
$\rho(x,y)\leq L/(m+1)+o(L)$.  Their total contribution, in absolute
value, is at most
\[
 p^2 NB^{O(1)}2^{L/(m+1)+o(L)}
      =N^{-m/(m+1)+o(1)}.
\]
This proves \eqref{p13:channels:coarse-truncation}.  Apply it at $m=h+1$
and separate the last retained term to obtain
\eqref{p13:channels:cumulant-remainder}.

The mean estimate of Proposition~\ref{p1:arith:core} gives
$|\mu_N-\lambda_N|\ll N^{-1+\varepsilon'}$.  Coupling Poisson variables
shows $\|\Pi_u-\Pi_v\|_1\leq2|u-v|$.  Since $\alpha_N=o(1)$,
\[
 \|Q_{\mu_N,\alpha_N}-Q_{\lambda_N,\alpha_N}\|_1
      \ll |\mu_N-\lambda_N|.
\]
Theorem~\ref{p1:thm:main}, this estimate, and the exact linearity of
$Q_{\lambda,a}$ in $a$ give \eqref{p13:channels:law-remainder}.
Both the mean error of power one and the exact-reference error of power
$4/3$ are smaller than $N^{-b/(b+1)+\varepsilon}$ for this fixed $b$.

To identify the leading term, write $L=bq+r$, $0\leq r<b$.
The finite identity \eqref{p1:arith:channelidentity}, with $s=-1$, yields
\[
 S_{a,b}(L)
  =2^{q-1}\bigl[(b-a)(b+r-1)q+O_b(1)\bigr]+O_b(L).
\]
As $q\sim L/b$ and
$2^q=2^{-r/b}(N/\lambda_N)^{1/b}$, summation gives
\begin{equation}
 \frac{\lambda_N^2}{N}T_b(L)
  \sim c_b(r)\lambda_N^{2-1/b}L N^{-1+1/b}.
 \label{p13:channels:omitted-equivalent}
\end{equation}
Every summand in \eqref{p13:channels:phase-constant} is positive, and
$a=b-1$ is always present.  The phase ranges over a fixed finite set
and $\lambda_N$ over a compact subset of $(0,\infty)$.
Taking $\varepsilon<1/(b(b+1))$ makes the error in
\eqref{p13:channels:law-remainder} negligible relative to its leading
term.  The reverse triangle inequality then gives the norm equivalent;
division by two gives \eqref{p13:channels:tv-equivalent}.
The factor $1/4$ combines this division with the quadratic coefficient
$1/2$.

Finally, $\widehat\alpha_N^{(\leq h)}\sim\alpha_N>0$ and tends to
zero.  The positivity criterion of Lemma~\ref{p1:close:positivity}
therefore applies uniformly on the compact range of $\lambda_N$.
The leading coefficient in \eqref{p13:channels:tv-equivalent} is bounded
above and away from zero, since
$\|\Pi_{\lambda_N}*\Delta^{*2}\|_1\geq e^{-\lambda_N}$.
This proves optimality of the stated power for the specified reference.
\end{proof}

\subsection{What the first omitted height contributes}

The four channels of heights at most five are $2:3$, $3:4$, $3:5$,
and $4:5$.  Thus the next explicit correction after
\eqref{p1:eq:alpha-explicit} has a short closed formula.

\begin{corollary}[The error of the two-channel reference]
\label{p13:channels:height-five}
Write $L=5q+r$, $0\leq r<5$, and, for $q\geq1$, set
\begin{equation}
 \begin{split}
 M_5(N,L)&=\frac{\lambda_N^2}{N}
             \left\{\frac2{15}S_{3,5}(L)+\frac3{10}S_{4,5}(L)\right\}\\
 &=\frac{\lambda_N^2}{30N}
   \left\{2^{q-1}\bigl[17(r+4)q+13r^2+87r+620\bigr]
                              -113L-127\right\}.
 \end{split}
 \label{p13:channels:M5}
\end{equation}
Then
\begin{align}
 \Law(Z_N)-Q_{\lambda_N,\widehat\alpha_N}
   &=\frac{M_5(N,L)}2\Pi_{\lambda_N}*\Delta^{*2}
                +O_{\ell^1,C,\varepsilon}(N^{-5/6+\varepsilon}),
                \label{p13:channels:two-channel-law}\\
 \TV(\Law(Z_N),Q_{\lambda_N,\widehat\alpha_N})
   &\sim\frac{17(r+4)}{1200\,2^{r/5}}\lambda_N^{9/5}
       \|\Pi_{\lambda_N}*\Delta^{*2}\|_1\,L N^{-4/5}.
                \label{p13:channels:two-channel-tv}
\end{align}
The four-channel coefficient is
$\widehat\alpha_N^{(\leq5)}=\widehat\alpha_N+M_5(N,L)$.
Its reference has optimal exponent $5/6$, with leading phase constant
$c_6(r)=(r+5)/(45\,2^{r/6})$, where now $r=L\bmod6$.
\end{corollary}

\begin{proof}
The finite identity gives
\begin{align*}
 S_{3,5}(L)&=2^{q-1}\bigl[2(r+4)q+r^2+6r+38\bigr]-8L-7,\\
 S_{4,5}(L)&=2^{q-1}\bigl[(r+4)q+r^2+7r+52\bigr]-9L-11.
\end{align*}
Their weighted sum proves \eqref{p13:channels:M5}.
Theorem~\ref{p13:channels:hierarchy} at $h=4$ gives the first two
conclusions.  At height six the only reduced interior channel is $5:6$;
substitution in \eqref{p13:channels:phase-constant} gives $c_6$ and the
assertion for the four-channel reference.
\end{proof}

For example, if $N=2^L$ and $5\mid L$, the error of the two-channel
reference is asymptotic in total variation to
$17LN^{-4/5}/(100e)$, because
$\|\Pi_1*\Delta^{*2}\|_1=3/e$.
The table records how successive complete channels change the error.

\begin{center}
\begin{tabular}{@{}clcl@{}}
\toprule
Height $h$ & Retained channels & Optimal power & First omitted channels\\
\midrule
3 & $2:3$ & $3/4$ & $3:4$\\
4 & $2:3,\ 3:4$ & $4/5$ & $3:5,\ 4:5$\\
5 & $2:3,\ 3:4,\ 3:5,\ 4:5$ & $5/6$ & $5:6$\\
$h$ fixed & all reduced interior heights $\leq h$
   & $h/(h+1)$ & height $h+1$\\
\bottomrule
\end{tabular}
\end{center}

The full coefficient in \eqref{p13:channels:definitions} has a phase
dividing $\operatorname{lcm}(3,\ldots,h)$, whereas its leading omitted
term uses only $L\bmod(h+1)$, together with $\lambda_N$.
The theorem permits any fixed height, with constants depending on that
height.  It makes no assertion for a height growing with $N$.
In particular it does not identify an obstruction of power one for
other explicit references: the stated optimality concerns precisely the
finite truncations defined in \eqref{p13:channels:definitions}.

\subsection{Positive Hermite references}

The classical Hermite distribution \cite{kempkemp1965} has generating
function
\[
 \exp\{(\mu-\alpha)(z-1)+(\alpha/2)(z^2-1)\}.
\]
For \(0\le\alpha\le\mu\), it is the law of a Poisson variable
of mean \(\mu-\alpha\) plus twice an independent Poisson variable
of mean \(\alpha/2\).

\begin{corollary}[Hermite approximation with single and double jumps]
\label{p1:cor:compound}
For all sufficiently large \(N\), let \(U_N,V_N\) be independent
Poisson variables with means \(\mu_N-\alpha_N\) and
\(\alpha_N/2\), respectively. Then
\[
 \TV\bigl(\Law(Z_N),\Law(U_N+2V_N)\bigr)
       \ll_{C,\varepsilon}N^{-4/3+\varepsilon}.
\]
For every fixed \(h\ge3\), the entirely explicit reference
\[
 \widehat U_N+2\widehat V_N,\qquad
 \widehat U_N\sim\Pois(\lambda_N-\widehat\alpha_N^{(\le h)}),\qquad
 \widehat V_N\sim\Pois(\widehat\alpha_N^{(\le h)}/2),
\]
with independent summands has optimal power \(h/(h+1)\)
and the same leading distance equivalent as the corresponding
quadratic reference in Theorem~\ref{p13:channels:hierarchy}.
In particular the two-channel choice \(h=4\) has
error \(O(N^{-4/5+\varepsilon})\).
No matching lower bound is asserted here for the
exact-parameter Hermite reference.
\end{corollary}

\begin{proof}
Both means are nonnegative for large \(N\).
In the convolution algebra, the law of \(U_N+2V_N\) is
\[
 \exp_*\left(\mu_N\Delta+\frac{\alpha_N}{2}\Delta^{*2}\right).
\]
Expanding the second exponential to first order gives
\(Q_{\mu_N,\alpha_N}\) with an \(\ell^1\) error
\(O_C(\alpha_N^2)\). Indeed \(\|\Delta^{*2}\|_1=4\),
and the exponential remainder is bounded by
\(\frac12(2\alpha_N)^2e^{2\alpha_N}\).
Since \(\alpha_N^2=N^{-4/3+o(1)}\), the main theorem
proves the claim.
For each fixed-height explicit reference, the coefficient
is positive and tends to zero uniformly in the critical band, while
\(\lambda_N\) stays bounded away from zero. Thus both proposed
Poisson means are nonnegative for all sufficiently large \(N\).
Repeat the same expansion with parameters
\((\lambda_N,\widehat\alpha_N^{(\le h)})\), and apply
Theorem~\ref{p13:channels:hierarchy}. The additional norm
error is \(O_C((\widehat\alpha_N^{(\le h)})^2)
=N^{-4/3+o(1)}\), smaller than the positive first omitted
channel term of order \(LN^{-h/(h+1)}\).
The reverse triangle inequality preserves its equivalent
and hence its optimal exponent.
\end{proof}

The double jump represents the leading pair interaction at
the level of the scalar law. The contribution here is the
precision of the Hermite approximation for \(Z_N\).
Its double jump intensity uses either the exact second
factorial cumulant or a complete finite channel sum.
This is a representation of the reference law; it does not
decompose the actual run starts into independent components.
Keeping only the leading equivalent of that coefficient
does not preserve the precision of a fixed-height truncation.
The exact Hermite law already contains the quartic term
\(\alpha_N^2\Pi_{\mu_N}*\Delta^{*4}/8\), so the lower
bound for the quadratic reference does not transfer to it.

This distinction is already present in the locally dependent
setting of \v{C}ekanavi\v{c}ius and Vellaisamy
\cite[Theorem~3.1, (3.5), and Theorem~3.2, (3.6)]{cekanaviciusvellaisamy2015}.
Their quadratic reference is
\(\Pi_{\Gamma_1}*(\delta_0+\Gamma_2\Delta^{*2})\), whereas
the exponential reference is
\(\exp_*(\Gamma_1\Delta+\Gamma_2\Delta^{*2})\), with
\(\Gamma_2=(\Var Z-\E Z)/2\).
The quadratic estimate contains an additional squared error term
that is absent from the exponential estimate.
These results concern sums reduced to one-dependence under
specified moment conditions. We use this comparison to place the
references in context; the arithmetic estimates here provide
their approximation to the multiplicative run count.

\section{What the proof makes reusable}
\label{p1:discussion}

The exponent \(4/3\) results from the relation between two scales:
the leading pair mass is \(N^{-2/3+o(1)}\), and the quadratic
reference omits a contribution formed from two such interactions.
The arithmetic work shows that all other terms relevant to the
reconstruction can be controlled at this precision. The proof also
separates several choices that can be made in other rare-event
problems.

\subsection{Choose a reference before estimating the error}

The independent Bernoulli reference retains every exact marginal.
Its centered expansion has no one-site term, and repeated indices
are already accounted for. The retained pair correction then
removes the complete second-order contribution. This makes the
quantity to be bounded a residual interaction, with a specified
sign and normalization.

A homogeneous envelope provides a second useful reduction. The
joint probability of the homogeneous constraints bounds the actual
joint probability, the exact marginal rank weight and the absolute
centered activity. Geometric counting can therefore be performed
once and used for each of these weights. At a fixed arity \(r\),
the comparison with the nominal weight costs at most \(2^r\).
That fixed factor can be absorbed into the constant of a fixed-order
estimate. The estimates that sum over unbounded arities keep their
own weights and quantifiers.

Resultants and degree-uniform curve bounds also appear in Shparlinski
and Sleiman's count of consecutive multiplicatively dependent triples
\cite[Theorem~1.1 and Section~3]{shparlinskisleiman2026}.
The additional feature used here is the simultaneous placement of a
large space of square-class relations on one common curve, together
with the integer fibres that those relations force in the offset grid.
This converts geometric information about logarithmic windows into a
bound for their shared rank.

\subsection{Stop where the remaining dependence is still positive}

The specialization of the abstract lace expansion
\cite{zeilberger1997} in Section~\ref{p1:stop:section} retains a
hereditary class of subsets with computable joint probabilities.
At the first excluded prefix, all later variables remain in a
positive conditional measure. Its total mass is the joint
probability of the prefix. The boundary therefore has a direct
probabilistic weight even though the retained expansion is signed.
Incompatible pair and triple terms must still be combined before
absolute values are taken.

To use this identity in another model, one needs a retained class
that matches the chosen reference and quantitative control of the
first excluded configurations. Here compression makes a dependent
pair one affine block. Conditional arithmetic counts control a
fixed number of blocks, and congruence certificates control the
large-cardinality part. The reconstruction estimate records exactly
what these inputs accomplish:
\[
 \|\Law(Z_N)-Q_{\mu_N,\alpha_N}\|_1
       \ll N^\varepsilon A_3+N^{-4/3+\varepsilon}.
\]
The finite identity itself does not give the arithmetic bounds
needed on its right-hand side.

\subsection{Separate fixed orders from a uniform tail}

A fixed-order theorem allows its constant and scale threshold to
depend on the order. It cannot be summed up to an order growing
with \(N\) without further information. The proof instead chooses
a finite cutoff after the desired accuracy, treats the finitely
many lower orders by their individual estimates, and uses one
uniform weighted tail above that cutoff.

Proposition~\ref{p1:uniform:full-support} illustrates this
arrangement. Finite layers give a half power for each effective
block, while the independent tail gives every power strictly below
\(2\). Their combination yields the exponent
\(\min(s/2,2)\), with an arbitrary fixed margin and a common
constant for all \(s\ge2\). This is a bound on a deterministic
sum of independent counting weights. It is not an exponential-tail
statement for the law of \(Z_N\).

The independent fixed-moment proof has a different use: it turns a
polynomial test into a norm lower bound and gives fixed polynomially
weighted consequences of the main theorem. The finite-difference
example in Section~\ref{p1:moment-obstruction} shows why even very strong information at
each fixed moment order does not by itself provide a polynomial
rate for the complete law.

\subsection{Test the approximation that was actually retained}

The fourth Charlier polynomial detects
\(\kappa_{4,N}+3\alpha_N^2\) after subtraction of the quadratic
reference. The nonnegative compatible part of the quartic identity
prevents cancellation at the scale of \(\alpha_N^2\).
For the exact Hermite reference the same test instead detects
\(\kappa_{4,N}\), because its exponential already contains the
two-pair term. A lower bound is therefore tied to a specified
reference, not just to the underlying dependent count.

The full equivalent for the exact quadratic remainder, the full
constant for the third factorial cumulant, and the sharp error of
the exact Hermite reference remain open in this work. So do the
errors after cubic or quartic correction and the optimization of
total variation over all Poisson means. The explicit channel
coefficients determine reference laws, but the constants in the
asymptotic remainders and the thresholds in \(N\) are not supplied
numerically. Applying the method elsewhere requires counterparts
of the conditional counts, compatibility cancellations and uniform
boundary estimate; the stopping identity alone does not impose a
universal approximation exponent.

\section*{Formal proofs and reproducibility}
\addcontentsline{toc}{section}{Formal proofs and reproducibility}
The accompanying
\href{https://github.com/Vulkin-prog/paper-p1-lean}{Lean development}
provides proofs for the 118 numbered results in the article and companion
(26 and 92, respectively). Its
\href{https://github.com/Vulkin-prog/paper-p1-lean/blob/e564207ab543c7c0967e34b52f3d456d7a8f302c/docs/manuscript-results-publication-2026-11-12.json}{statement index}
records the correspondence of clauses, definitions and inherited
hypotheses, including the conditional premise of
Theorem~\ref{p13:transfer:finite}.
The documentation of the recorded replay is fixed at commit
\href{https://github.com/Vulkin-prog/paper-p1-lean/tree/a1c8092f7e25acf7f3b78283039cfbd69491f88e}{\texttt{a1c8092f7e25}}.
The linked
\href{https://github.com/Vulkin-prog/paper-p1-lean/blob/a1c8092f7e25acf7f3b78283039cfbd69491f88e/docs/validation/v2.0/proof-source-manifest.json}{source manifest}
and
\href{https://github.com/Vulkin-prog/paper-p1-lean/blob/a1c8092f7e25acf7f3b78283039cfbd69491f88e/docs/validation/v2.0/validation.json}{validation record}
identify the proof source used for the recorded full replay as
\href{https://github.com/Vulkin-prog/paper-p1-lean/tree/aa12e797ce895f6b7aef6e4f1f0c6e5e9a58aab4}{\texttt{aa12e797ce89}}.
That record specifies Lean~4.36.0-rc2 and Mathlib commit
\href{https://github.com/leanprover-community/mathlib4/tree/9d581dfff2e41de989072ea63abf3daf69311520}{\texttt{9d581dfff2e4}},
and includes compilation results, extracted statement types and the
kernel-axiom audit. The documentation snapshot and the replayed proof
source have distinct roles.

The correspondence between the written and formal statements was
examined with AI assistance. It is not a machine translation of the
written proofs or a substitute for independent human review.
The conditional-sum and propagation clauses of
Proposition~\ref{p1:fixed:propagation} allow homogeneous prescriptions;
its small-contact clause uses the original run-start events. The formal
interfaces distinguish these scopes as well.

\Needspace{14\baselineskip}
The final five-dossier allocation selects 42 formal statements covering every
clause of the article's 26 numbered results. It preserves the four issued
registrations and merges the two previously unregistered remainder scopes.
The allocation is as follows, with numbers referring to the article:
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}Xlr@{}}
\toprule
Dossier & Main results & Statements\\
\midrule
Quadratic approximation and Poisson scales & 1.1--1.2, 7.2--7.4 & 10\\
Cumulants and optimality & 3.3--3.4, 6.1--6.2 & 8\\
Pair profiles and channel hierarchy & 3.1--3.2, 8.1--8.3 & 13\\
Stopping, conversion and reconstruction & 4.1--4.2, 5.1--5.3 & 8\\
Uniform support and positive reference limits & 2.1--2.5, 7.1, 8.4 & 3\\
\bottomrule
\end{tabularx}
\end{center}
The last dossier uses three compound statements, retaining all thirteen
remaining main-result clauses and directly selecting companion
Propositions~T13.1 and~T15.1, with
the latter's displayed sequence corollary. The former controls the weighted
full-support sum at all cardinalities with one threshold before every subset
and minimum size. The latter shows that fixed factorial moments and uniform
exponential-moment control cannot replace growing-order estimates for a
polynomial total-variation rate; no multiplicative realization of that
counterexample is claimed. The other companion results supply proof
dependencies, without being claimed as all directly registered.
The \href{https://github.com/Vulkin-prog/paper-p1-lean/blob/eeda0e055bc16afa6bb6402727afe733ace9961e/palomar/REGISTRATION_PLAN_FINAL.json}{exact clause allocation} fixes these scopes.

\Needspace{6\baselineskip}
As of 13 November 2026, all five entries are published, in table order:
\par\smallskip\noindent
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-12-000013\&version=1}{\texttt{PALOMAR-2026-11-12-000013}};\quad \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-13-000001\&version=1}{\texttt{PALOMAR-2026-11-13-000001}};\\
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-13-000002\&version=1}{\texttt{PALOMAR-2026-11-13-000002}};\quad \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-13-000008\&version=1}{\texttt{PALOMAR-2026-11-13-000008}};\\
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-13-000020\&version=1}{\texttt{PALOMAR-2026-11-13-000020}}.

The first entry fixes source \href{https://github.com/Vulkin-prog/paper-p1-lean/tree/f9a2d213265a6833318745dd7f2d74c02090ab19}{\texttt{f9a2d213265a}}; entries 2--4 fix \href{https://github.com/Vulkin-prog/paper-p1-lean/tree/d6a0f6c5109886127526677603eb6b74e8c0cd82}{\texttt{d6a0f6c51098}}; the final dossier fixes \href{https://github.com/Vulkin-prog/paper-p1-lean/tree/eeda0e055bc16afa6bb6402727afe733ace9961e}{\texttt{eeda0e055bc1}}.
The final interface has a separate audit of 111 declarations and fresh statement comparison under the same Lean and Mathlib pins. Individual public entries provide the actual mechanical reports, rendered statements, preserved sources and published warnings.

\Needspace{11\baselineskip}

\section*{Statement on AI assistance}
\addcontentsline{toc}{section}{Statement on AI assistance}
ChatGPT (GPT-6 Astra) was used to organize the research material,
develop and rewrite mathematical arguments, inspect references,
and prepare the article and its technical companion.
Parallel AI-assisted reviews examined selected identities, constants,
proof dependencies and the exposition. The associated
Lean development also used AI assistance for proof construction and
statement comparison. AI-assisted review and machine checking are
distinct from independent human verification. The author remains
responsible for the mathematical claims, their correspondence with
the formal statements, and any submission.

\Needspace{6\baselineskip}

\clearpage
\renewcommand{\HXtocfile}{companioncontents}
\renewcommand{\HXbibprefix}{companion}
\pagenumbering{arabic}
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{subsubsection}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\setcounter{footnote}{0}
\newcommand{\PoneTechnicalCompanion}{}
\makeatletter
\patchcmd{\l@section}{1.5em}{2.3em}{}{\PackageError{p1}{Could not widen contents numbers}{}}
\makeatother
\renewcommand{\thesection}{T\arabic{section}}
\renewcommand{\theHsection}{T.\arabic{section}}
\title{\bfseries Sharp Poisson approximation\\and second-order correction\\for long multiplicative runs\\[9pt]\large Technical companion}
\author{Brice Pouly\\[5pt]
 \small With mathematical and editorial assistance from ChatGPT (GPT-6 Astra)}
\date{}

\pdfbookmark[0]{Technical companion}{HXcompanion}

\maketitle
\thispagestyle{plain}
\begin{abstract}
This companion supplies the arithmetic and uniform counting estimates
for the article \emph{Sharp Poisson approximation and second-order
correction for long multiplicative runs}. The two texts prove the
explicit Poisson distance equivalent, the optimal quadratic error
power $4/3$, the third factorial cumulant power $41/30$, and the
hierarchy of errors for rational channels of fixed height.

The proofs are organized by the estimates they supply: exact pair
profiles, fixed-source and half-power counts, confinement and pair
rigidity, positive triple masses, and independent certificate tails.
A common homogeneous probability bounds the several weights used
in these arguments. The resulting consequences include positive Palm
costs for arbitrary target windows and a support count uniform in
its lower cardinality. Fixed-order and growing-cardinality estimates
retain distinct hypotheses throughout.
\end{abstract}
\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage
\section*{How the estimates fit together}
\addcontentsline{toc}{section}{How the estimates fit together}
The model, exact marginals, effective relation spaces and centered
coefficients are defined in Sections~\ref{p1:intro:model}
and~\ref{p13:exact:section} of the article. References without a
T prefix refer to that article. Both documents are needed for the
complete proof.

\paragraph{Pair coefficients and independent fixed moments.}
Sections~\ref{p1:arith:appendix}--\ref{p1:arith:supplement}
give the arithmetic pair estimates. The elementary residual power
$6/5$ suffices for the first pair profile; its later quasi-linear
strengthening is not used to prove itself. Section~\ref{p1:fixed:section}
establishes the fixed moments independently of the approximation of
the law. The good-pair compression estimate remains necessary in this
moment proof.

\paragraph{The gain below the quadratic scale.}
Short-selection counts, conditional half-counts, confinement and
pair rigidity culminate in the triple analysis of
Section~\ref{p13:third:section}. Its positive and signed estimates
give $A_3\ll N^{-41/30+\varepsilon}$. The all-target Palm estimate
is a consequence of the positive connected-triple mass and the
absolute marginal bias. It is not used as a premise for that mass.

\paragraph{Summing the entire expansion.}
The elementary certificates of Section~\ref{p14:cert:section}
are used in Section~\ref{p2:technical-transfer}. The latter proves
separate finite-order estimates and a uniform tail beyond order
$256$. Its homogeneous primitive estimate rests on the geometric
dense-host construction and the half-count, not on a law approximation.
The article applies these estimates to its finite stopped expansion.

\paragraph{Two useful consequences.}
The uniform support estimate in Section~\ref{p1:uniform:appendix}
combines finitely many half-power layers with one independent tail.
Its threshold and constant are uniform in the lower support size.
The final finite-difference example explains why estimates at all
fixed moment orders alone cannot supply a polynomial distance rate.

In every asymptotic assertion, the critical-band constant, accuracy
parameters, fixed source counts and fixed channel heights precede
the scale threshold. Growing degrees and cardinalities occur only
in estimates that state their uniform range explicitly.

\section{Uniform arithmetic estimates}
\label{p1:arith:appendix}

This section supplies the uniformity needed when the window length grows.
The degree parameters in the determinant arguments are fixed before $N$
tends to infinity.  Dependence on such fixed parameters is permitted;
dependence on a squarefree coefficient of size $N^{O(1)}$ is not.

\subsection{Split products, defects, and the regular set}

Products in short intervals have a long history; see
Erd\H{o}s and Turk~\cite{erdosturk1984}.  The polynomial square-root
argument for a fixed even number of distinct factors appears in the
proof of Munsch, Shparlinski, Sun, and Xiao~\cite[Lemma~3.3]{munsch2026}.
We record an explicit bound uniform in the degree, as required when the
number of selected factors grows.  No constant depending implicitly on
that degree is used in the following lemma.

\begin{lemma}[A split-product bound uniform in the degree]\label{p1:arith:runge}
Let $d=2k\geq2$ and let $\gamma_1,\ldots,\gamma_d$ be distinct integers
with $|\gamma_i|\leq R$, $R\geq1$.  If $U\geq2R$ is an integer and
$\prod_i(U+\gamma_i)$ is a square, then
\[
 U\leq(64R)^d.
\]
\end{lemma}

\begin{proof}
Write $G(T)=\prod_i(T+\gamma_i)$ and
\[
 \phi(z)=\prod_i(1+\gamma_i z)^{1/2}=\sum_{j\geq0}c_jz^j,
 \qquad P(T)=\sum_{j=0}^k c_jT^{k-j}.
\]
The branches equal one at the origin.  Cauchy's bound on $|z|=(2R)^{-1}$
gives $|c_j|\leq(3/2)^{d/2}(2R)^j$ and, for $j\leq k$,
$|c_j|\leq2^dR^j$.  Comparing coefficients in $\phi^2$ inductively gives
$2^{2j-1}c_j\in\mathbb Z$ for $j\geq1$, so $2^dP\in\mathbb Z[T]$.
For $U>4R$ the tail satisfies
\[
 |\sqrt{G(U)}-P(U)|\leq4\,3^{d/2}R^{k+1}/U.
\]
If this difference is nonzero, it is at least $2^{-d}$, whence
$U\leq(8R)^d$.  If it vanishes, the nonzero integer polynomial
$Q=2^{2d}(P^2-G)$ has root $U$.  It is nonzero because $G$ has simple roots.
Keeping the homogeneous powers of $R$ in the coefficient products gives
\[
 |[T^{d-j}](P^2-G)|\leq(d+2)4^dR^j\leq8^dR^j,
 \qquad H(Q)\leq(32R)^d.
\]
The integral-root bound gives $U\leq1+H(Q)\leq(64R)^d$.
The range $2R\leq U\leq4R$ already satisfies the conclusion.
\end{proof}

The following coefficient-uniform count is classical; see
Cilleruelo and Garaev~\cite[Section~3, Lemma~4 and Proposition~1]{cilleruelogaraev2011}
and the directly comparable formulation of
Tao~\cite[Lemma~2.10]{tao2026anatomy}.  When $ab$ is not a square,
the substitution $(au)^2-abv^2=ah$ reduces it to the former lemma;
the square case is a divisor count.  We include a proof to keep the
polynomial coefficient range explicit.

\begin{lemma}[Uniform quadratic equation count]\label{p1:arith:pell}
Fix $A_0>0$.  Uniformly for positive integers $a,b$ and nonzero integers $h$
with $a,b,|h|\leq N^{A_0}$, the number of positive solutions to
\[
 au^2-bv^2=h,\qquad u,v\leq N^{A_0},
\]
is $N^{o_{A_0}(1)}$.
\end{lemma}

\begin{proof}
If $ab$ is a square, multiply the equation by $a$ and factor the resulting
difference of squares; the divisor bound suffices.  Otherwise write
$ab=Ds^2$ with $D$ squarefree and nonsquare.  Each solution gives the
algebraic integer
$\xi=au+sv\sqrt D$ of norm $ah$ in the maximal order of
$\mathbb Q(\sqrt D)$.  Its principal ideal has norm $|ah|$.
The number of ideals of this norm is at most $\tau(|ah|)$: at a split prime
there are at most $e+1$ ideals of norm $\ell^e$, and at an inert or ramified
prime there are no more.  Elements generating the same ideal differ by a
unit.  A real quadratic unit greater than one is at least
$(1+\sqrt5)/2$, as follows from its integral trace and norm $\pm1$.
The positive values of $\xi$ arising here lie in $[1,N^{O(A_0)}]$;
there are therefore $O_{A_0}(\log N)$ possibilities in each ideal class
of generators.  Finally $\tau(|ah|)=N^{o_{A_0}(1)}$.  This argument makes
the coefficient uniformity explicit and requires no bound for a fundamental
unit or a class number.
\end{proof}

\begin{lemma}[Local and global defect counts]\label{p1:arith:defects}
Suppose $B\asymp\log N$ and $H\asymp B$, with fixed comparison constants.
Any interval of diameter $O(B)$ in $[cN,CN]$ contains
$O(B/\log B)$ $H$-defective integers.  Moreover
\begin{align}
 \#\{n\leq CN:K_H(n)=1\}&\leq N^{1/2+o(1)},\label{p1:arith:onedfect}\\
 \#\{x\in I_N:V_x\text{ contains two }H\text{-defective integers}\}
   &\leq N^{o(1)}.\label{p1:arith:twodefect}
\end{align}
All statements remain valid after fixed dilations and translations of the
intervals.
\end{lemma}

\begin{proof}
For $D$ defective integers in a short interval, form the binary matrix with
their small-prime valuation columns and an additional parity row.  Its
kernel has redundancy at most $\pi(H)+1$.  A nonzero word selects an even
square product, so Lemma~\ref{p1:arith:runge} gives minimum distance
$\delta\gg\log N/\log B$.  Choose
$t\asymp\log N/\log B$ with $2t<\delta$.  The Hamming bound gives
\[
 \sum_{j=0}^t\binom Dj\leq2^{\pi(H)+1}.
\]
If $D\geq2t$, use $\binom Dt\geq(D/t)^t$.  Since
$(\pi(H)+1)/t=O(1)$, this proves $D=O(B/\log B)$; the other case is
immediate.

Write a defective integer uniquely as $n=a^2c$, where $c$ is squarefree
and $H$-smooth.  Then
\[
 \#\{n\leq CN:K_H(n)=1\}
 \leq\sqrt{CN}\prod_{\ell\leq H}(1+\ell^{-1/2})
 \leq\sqrt{CN}\exp(O(\sqrt H)).
\]
For two distinct defective values in one window, write
$x+i=c_1a^2$, $x+j=c_2b^2$.  The offsets and the squarefree smooth parts
have $B^2 4^{\pi(H)}=N^{o(1)}$ choices.  All their heights are polynomial
in $N$, and $c_1a^2-c_2b^2=i-j\ne0$.
Lemma~\ref{p1:arith:pell} supplies $N^{o(1)}$ possibilities.  This proves
\eqref{p1:arith:twodefect} and the stated uniform versions.
\end{proof}

\subsection{Two small kernels with their smooth coefficients retained}

The following form of the approximate determinant method is needed because
the small-prime parts are fixed separately and may be polynomially large.
It is an extension of the proof of \cite[Sections~2.1--2.3]{reuss2014},
rather than an application of its fixed-coefficient statement.

\begin{lemma}[Uniform determinant estimate]\label{p1:arith:reuss}
Fix $A_0,\delta,\varepsilon>0$.  Suppose $1\leq c_1,c_2\leq3N$,
$0<|h|\leq(\log N)^{A_0}$, and
\[
 c_1D^2U\asymp c_2E^2V\asymp N,\quad
 D,E\ll\sqrt N,\quad c_1c_2(DE)^2\geq N,
 \quad\log(DE),\log(UV)\geq\delta\log N.
\]
The comparison constants are fixed.  The number of positive solutions
$d\asymp D,e\asymp E,u\asymp U,v\asymp V$ to
$c_2e^2v-c_1d^2u=h$ is
\begin{equation}\label{p1:arith:reussbound}
 \ll_{A_0,\delta,\varepsilon}N^\varepsilon
 \min\{(DE\mathcal M)^{1/2}+D+E,
          (UV\mathcal M)^{1/2}+U+V\},
 \qquad
 \log\mathcal M=\frac98\frac{\log(DE)\log(UV)}{\log N}.
\end{equation}
Fixed or polylogarithmic factors in the lower bound for $c_1c_2(DE)^2$
can be absorbed by decreasing the error margin.
\end{lemma}

\paragraph{Parameters in the determinant argument.}
Here and in the proof, height of a polynomial means the maximum absolute
value of its integer coefficients.  The ledger below distinguishes the
fixed auxiliary degrees from the coefficients that vary with $N$.
The symbols $A,B_0,\kappa,L_1,T_1$ are specified in Steps~2--3.
\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.23\textwidth}>{\raggedright\arraybackslash}p{.19\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Object and dimension & Degree & Point or box scale & Coefficient height\\
\midrule
Input hypersurface in $\mathbb A^4$, dimension $3$
& Total degree $3$
& $(D,E,U,V)$, each $O(N)$
& $c_1,c_2\leq3N$; $|h|\leq(\log N)^{A_0}$\\
Auxiliary curve in $\mathbb P^1\!\times\!\mathbb P^1$, dimension $1$
& Bidegree $(a,b)\leq(A,B_0)$, fixed
& Primitive pairs of heights $L_1,T_1\leq N^C$
& $\|G\|\leq N^\kappa$ after the lattice changes\\
Eliminant curve in $\mathbb A^2$, when $a=1$ or $b=1$
& Bounded in terms of $A,B_0$
& The same primitive boxes
& Resultants and nonzero right-hand sides $N^{O(\kappa)}$\\
\bottomrule
\end{tabularx}
\end{center}
All displayed height exponents, including $C$, are fixed, uniformly over
the input boxes.
The relative chart has errors $\alpha=O(M^{-1})$ and
$\beta=O(|h|/N)$, with $M=N^\zeta\mathcal M$; no coefficient ratio
is charged to the latter error.  Choose the final $\varepsilon$ first,
then a sufficiently small $\zeta$, then $A,B_0$ and $\kappa$, and finally
the curve-count exponent $\epsilon'$ so that
$(C+\kappa)\epsilon'\leq\zeta$.  Only after these choices does $N$
tend to infinity.  In particular, the factor $\|G\|^{\epsilon'}$
in Heath-Brown's bound is explicitly included in this budget.
The coefficient uniformity in this ledger is established below;
Reuss's stated theorem allows its constant to depend on the fixed shift
$h$ and does not itself assert this extension.

\begin{proof}
The proof has four steps.  They identify separately the determinant
scale, the uniform count on each auxiliary curve, and the two lattice
summations.  Only the last step sums over the short intervals.

\medskip\noindent
\textbf{Step 1: primitive pairs and relative normalization.}
If $g=\gcd(d,e)$ and $q=\gcd(u,v)$, then $g^2q\mid h$.
Divide by $g^2q$ and replace the four dyadic scales accordingly.
Both pairs are now primitive.  The effective size $N/(g^2q)$ and the
hypotheses on the scales change only by polylogarithmic factors;
in particular the lower bound for $c_1c_2(DE)^2$ has the permitted
polylogarithmic loss.  There are only polylogarithmically many reductions,
which will be summed at the end.  We keep the notation $N,D,E,U,V,h$
for a reduced box.

Set $s=d/e$, $t=v/u$.  The exact curve approximation is
\[
 t=(c_1/c_2)s^2+h/(c_2e^2u).
\]
On a relative interval of length $M^{-1}$ write
\[
 s=s_0(1+\alpha),\qquad
 t=t_0(1+2\alpha+\alpha^2+\beta),\qquad
 t_0=(c_1/c_2)s_0^2\asymp V/U.
\]
Then $|\alpha|\ll M^{-1}$ and $|\beta|\ll|h|/N$, uniformly in
$c_1,c_2$.  The relevant vertical error is relative to $t_0$;
its bound therefore contains no additional factor $c_1/c_2$.

\medskip\noindent
\textbf{Step 2: the determinant with variable coefficients.}
For the auxiliary monomials $s^at^b$, $0\leq a\leq A$,
$0\leq b\leq B_0$, the row denominator is $e^Au^{B_0}$.
Extracting $s_0^at_0^b$ from the columns leaves the same logarithmic
denominator cost as in the normalized calculation:
\[
 A\log E+B_0\log U+\frac A2\log(D/E)+\frac{B_0}2\log(V/U)
 =\frac A2\log(DE)+\frac{B_0}2\log(UV).
\]
Take $M=N^\zeta\mathcal M$, with a small fixed $\zeta>0$, and use
$N/|h|$ for the vertical approximation scale.  The strict determinant
inequality in \cite[Section~2.1, Lemma~7]{reuss2014} then holds, with
degrees fixed in terms of $\zeta,\delta$.  The resulting integer
polynomial has coefficient height $N^{\kappa(\zeta,\delta)}$.
The exponent is uniform in $c_1,c_2$: their sizes, and the rational
column scalings, are polynomial in $N$, while the degrees are fixed.

To check the allowed scale, put $z=\log(DE)/\log N$ and
$w=1-\log(c_1c_2)/(2\log N)$.  Then
\[
 \frac{\log(UV)}{\log N}=2w-2z+O(1/\log N),\qquad
 \frac{\log\mathcal M}{\log N}=\frac94z(w-z)+o(1)
                    \leq\frac9{16}+o(1).
\]
Thus $M\leq N/|h|$ for sufficiently small $\zeta$.
The two logarithmic size ratios stay in a compact subset of the positive
quadrant, so the degree choices are uniform over all boxes.
The parameter order is: choose $\zeta$ from the final error margin,
then the auxiliary degrees and the height exponent $\kappa$, and only
then the internal exponent in the curve count below.

\medskip\noindent
\textbf{Step 3: fibres and the count on one auxiliary curve.}
Apply the two unimodular lattice changes of
\cite[Section~2.2]{reuss2014} to $(d,e)$ and $(v,u)$.
Write the resulting primitive pairs as $\lambda=(\lambda_1,\lambda_2)$
and $\tau=(\tau_1,\tau_2)$, in boxes of side lengths
$L_1\geq L_2$ and $T_1\geq T_2$, respectively.  The changes of
coordinates have polynomial height; enlarging $\kappa$ absorbs their
contribution to the heights of the original and auxiliary equations.
The original equation still has bidegree $(2,1)$.

An auxiliary factor of degree zero in $(d,e)$ fixes only boundedly
many primitive $(u,v)$; Lemma~\ref{p1:arith:pell} counts the remaining
quadratic equation uniformly.  For degree zero in $(u,v)$, fix $(d,e)$
and set $g_f=\gcd(c_1d^2,c_2e^2)$.  Solvability requires $g_f\mid h$.
The step of the resulting one-dimensional lattice in $u$ is
$c_2e^2/g_f$; the step in $v$ is $c_1d^2/g_f$.  Its intersection
with the box has at most
\[
 O\left(1+\frac{Ng_f}{c_1c_2(DE)^2}\right)
 \leq O\left(1+\frac{N|h|}{c_1c_2(DE)^2}\right)
\]
points.  This is polylogarithmic by the stated lower bound.

For an absolutely irreducible factor of bidegree $(a,b)$,
$a,b\geq1$, \cite[Lemma~2]{heathbrown2012} bounds primitive solutions by
$O_{a,b,\epsilon'}(X^{2/b+\epsilon'}\|G\|^{\epsilon'})$ when the
first pair has height at most $X$; the second pair has no height
restriction.  Thus $b\geq2$ gives the required bound in $L_1$, and
$a\geq2$ gives the bound in $T_1$ after exchanging the pairs.
Choose $\epsilon'$ after $\kappa$ so that the coefficient-height
factor costs at most the chosen power $N^{O(\zeta)}$.

The missing bound when one bidegree is one follows directly by
elimination.  In bidegree $(1,b)$ write
$\lambda_1F_1(\tau)+\lambda_2F_2(\tau)=0$.
Primitivity gives
$q\lambda_1=F_2(\tau)$, $q\lambda_2=-F_1(\tau)$ for a nonzero integer
$q$.  The two dehomogenizations of the coprime forms $F_1,F_2$ give
nonzero resultants $R,R'$ of height $N^{O(\kappa)}$ and
\[
 q\mid R\tau_1^m,\qquad q\mid R'\tau_2^{m'}.
\]
Since $(\tau_1,\tau_2)=1$, prime by prime $q$ divides $RR'$.
There are $N^{o(1)}$ possibilities, uniformly in the coefficients.
Substitution into the original equation gives
$F_3(\tau_1,\tau_2)=hq^2$, where $F_3$ is homogeneous of fixed degree
$2b+1$.  If $F_3$ is zero there is no solution.  Otherwise
$F_3-hq^2$ is a nonzero polynomial.  Fixing the first coordinate leaves
boundedly many second coordinates, except for boundedly many full
fibres, each of length $O(T_2)$.  As $T_2\ll T_1$, the count is
$O(T_1)$.  This includes powers of a linear form and needs no uniform
height-free bound for a Thue equation.  Exchanging the pairs handles
bidegree $(a,1)$ with count $O(L_1)$ and right-hand side $hq$.

These cases prove, with arbitrarily small internal losses, the local
bound of \cite[Lemma~8]{reuss2014} in both orientations.  Reducible
auxiliary polynomials have boundedly many factors.  Rational points on
an irreducible factor that is not geometrically integral lie in its
bounded-degree conjugate intersections.  The resulting local count is
therefore uniform in all the variable coefficients.

\medskip\noindent
\textbf{Step 4: the two short-vector summations.}
We give the scale check behind \cite[Section~2.3]{reuss2014}.
For the first lattice, use intervals with
$s_0=(D/E)x_3/M$, $x_3\asymp M$.  A shortest primitive vector
$(x_1,x_2)$ in a box with $L<L_1\leq2L$ satisfies
\[
 x_2x_3=(ME/D)x_1+O(E/L),\qquad
 |x_1|\ll D/L,\quad |x_2|\ll E/L,
 \quad L\gg(DE/M)^{1/2}.
\]
If $x_1x_2\ne0$, the integer product $x_2x_3$ has $O(E/L)$
choices for each of $O(D/L)$ choices of $x_1$.  The divisor bound gives
$N^{o(1)}DE/L^2$ intervals.  Their local contributions sum to
$N^{O(\zeta)}DE/L$; summing the dyadic $L$ gives
$N^{O(\zeta)}(DE M)^{1/2}$.  The primitive axis vectors have one
coordinate equal to $\pm1$ and give the additional costs $D+E$.

For the other lattice choose $U=N/(c_1D^2)$ and $V=N/(c_2E^2)$
within the dyadic comparison constants.  Then
\[
 t_0=(c_1/c_2)(D/E)^2(x_3/M)^2
     =(V/U)(x_3/M)^2.
\]
Replace this by the grid point $(V/U)x_4/M$, where
$x_4=\lfloor x_3^2/M\rfloor$.  The change is within the allowed
interval width.  Since $x_3\asymp M$, this discretization has bounded
multiplicity and $x_4\asymp M$.  In particular no factor $c_1/c_2$
remains.  The same divisor summation gives
$N^{O(\zeta)}\{(UV M)^{1/2}+U+V\}$.
Finally take $\zeta$ and the internal margins sufficiently small,
replace $M$ by $N^\zeta\mathcal M$, and sum the primitive reductions.
This proves \eqref{p1:arith:reussbound}.
\end{proof}

\begin{lemma}[Two small odd kernels]\label{p1:arith:twokernel}
Uniformly for $B\asymp\log N$, fixed $0<\beta<1$, and $\varepsilon>0$,
\[
 G_2(N,N^\beta):=
 \#\{x\in I_N:\#\{n\in V_x:K_B(n)\leq N^\beta\}\geq2\}
 \ll_{\beta,C,\varepsilon}N^{\max(\beta,7/12)+\varepsilon}.
\]
For $7/12\leq\beta<1$ this exponent is sharp in the sense
$G_2(N,N^\beta)=N^{\beta+o(1)}$.
\end{lemma}

\begin{proof}
Two selected integers have the unique forms
$n=c_1d^2u$ and $n+h=c_2e^2v$, where $1\leq h<B$,
$u,v\leq T=N^\beta$, and $c_1,c_2$ are squarefree and $B$-smooth.
There are $N^{o(1)}$ choices for $c_1,c_2,h$.
Fix them and dyadically subdivide $d,e$.  With $D,E$ fixed,
$U\asymp N/(c_1D^2)$ and $V\asymp N/(c_2E^2)$.
The elementary congruence count, for fixed $d,e$, gives in this box
\begin{equation}\label{p1:arith:elementarybox}
 \ll\frac{N|h|}{c_1c_2DE}+DE
 \ll (\log N)^{O(1)}T+DE.
\end{equation}
Indeed the common divisor of the two moduli divides $h$, and
$DE\gg N/(\sqrt{c_1c_2}T)$.
If $c_1c_2(DE)^2<N$, then $DE<\sqrt N$ and
\eqref{p1:arith:elementarybox} suffices.  It also suffices for
$DE\leq N^\delta$, with a small fixed $\delta$.
For $UV\leq N^\delta$ fix $u,v$ and apply
Lemma~\ref{p1:arith:pell}.  These edge regimes cost
$N^{\max(\beta,1/2)+O(\delta)}$.

In the other boxes apply Lemma~\ref{p1:arith:reuss}.  In its notation the
main exponents are
\[
 f_1(z,w)=z/2+\tfrac98z(w-z),\qquad
 f_2(z,w)=w-z+\tfrac98z(w-z).
\]
They meet at $z=2w/3$; $f_1$ is increasing to the left of that point and
$f_2$ decreasing to its right.  Since $0\leq w\leq1+o(1)$,
\[
 \min(f_1,f_2)\leq w/3+w^2/4\leq7/12+o(1).
\]
The remaining terms satisfy $D+E\ll N^{1/2}$ and $U+V\ll T$.
Sum the polylogarithmic boxes and reduce the internal margins.

For the lower bound let $D\asymp\sqrt{N/T}$ with a fixed sufficiently
large comparison constant, and take coprime $d,e\in[D,2D]$.
The conditions $n\equiv0\pmod{d^2}$, $n+1\equiv0\pmod{e^2}$ have
$\gg N/D^4$ solutions in a fixed interior subinterval of $[N,2N)$,
because $\beta>1/2$.  Both remaining cofactors are at most $T$.
The total number of incidences is $\gg D^2N/D^4\asymp T$.
A fixed $n$ is counted at most $\tau(n)\tau(n+1)=N^{o(1)}$ times.
The two neighboring integers lie in a common window, proving the claim.
\end{proof}

\begin{lemma}[A large selected kernel]\label{p1:arith:anchor}
For any fixed $0<\tau<1/2$ and $1\leq T\leq3N$, the number of separated
pairs possessing a mixed square relation with a selected vertex whose
$B$-kernel exceeds $T$ is at most
\[
 N^{3/2+o(1)}T^{-1/2+\tau}.
\]
Also the number of windows containing one vertex with kernel at most $T$
is at most $N^{1/2+o(1)}T^{1/2}$.
\end{lemma}

\begin{proof}
Write $n=a^2cr$, with $c$ squarefree and $B$-smooth and $r=K_B(n)$.
The one-kernel assertion follows from
\[
 \sum_{\substack{n\leq3N\\K_B(n)\leq T}}1
 \leq\sqrt{3N}\prod_{\ell\leq B}(1+\ell^{-1/2})
                       \sum_{r\leq T}r^{-1/2}
 \leq N^{1/2+o(1)}T^{1/2},
\]
with a factor $B$ for its placements.
For the first assertion anchor a selected value $n=x+i$ with $K_B(n)>T$.
Every prime of its kernel must occur at one of the $B$ offsets of the other
window.  There are at most $B^{\omega(r)}$ assignments; each specifies a
residue class modulo $r$.  Since $r\leq3N$, there are $O(N/r)$ possible
other starts, including $r>N$.  Summation over anchors is bounded by
\[
 B N^{3/2}\prod_{\ell\leq B}(1+\ell^{-1/2})
       \sum_{\substack{r>T\ {\rm squarefree}\\\ell\mid r\Rightarrow\ell>B}}
           B^{\omega(r)}r^{-3/2}.
\]
Rankin's inequality bounds the last sum by
\[
 T^{-1/2+\tau}\prod_{\ell>B}(1+B\ell^{-1-\tau})
 =T^{-1/2+\tau}\exp(O_\tau(B^{1-\tau})).
\]
Both products and the placement factor are $N^{o(1)}$.
\end{proof}

\subsection{Multiquadratic surfaces and the curves that can survive}

We use two uniform determinant estimates.  A geometrically integral affine
surface of degree $d$ in $\mathbb A^3$ has, outside
$O_{d,\varepsilon}(H^{2/\sqrt d+\varepsilon})$ integral points of height
at most $H$, a covering by
$O_{d,\varepsilon}(H^{1/\sqrt d+\varepsilon})$ curves of bounded degree
\cite[Lemma~2]{salberger2023}.  An integral curve of degree $e$ in fixed
affine space has $O_{e,n,\varepsilon}(H^{1/e+\varepsilon})$ integral
points in the same box \cite[Theorem~A]{pila1995}.  These constants do
not depend on the defining coefficients.  For a curve irreducible over
$\mathbb Q$ but not geometrically integral, its rational points lie in the
intersection of distinct conjugate components and have bounded cardinality.

Consider equations
\begin{equation}\label{p1:arith:surfaceequations}
 w_\nu^2=d_\nu P_\nu(X)Q_\nu(Y),\quad
 P_\nu(X)=\prod_{i\in I_\nu}(X+i),\quad
 Q_\nu(Y)=\prod_{j\in J_\nu}(Y+j),\quad1\leq\nu\leq k,
\end{equation}
where $I_\nu,J_\nu$ are nonempty, disjoint within each list, and
$|I_\nu|+|J_\nu|\leq K$.  The offsets are $O(B)$ and the nonzero
coefficients $d_\nu$ are squarefree and $O(B)$-smooth.  Constants $k,K$
are fixed.

\begin{lemma}[The uniform geometric counts]\label{p1:arith:geometric}
Fix $A_0,K,\varepsilon>0$.  For sufficiently large fixed $k$, a system
of the form \eqref{p1:arith:surfaceequations}, with arbitrary nonzero integer
coefficients $|d_\nu|\leq N^{A_0}$, has
$O_{A_0,K,\varepsilon}(N^{1/2+\varepsilon})$ integral hosts
$X,Y\asymp N$ at which the even-selection square-class maps on the
two actual sets of selected values are injective and their images are
in direct sum.  If every $Q_\nu$ has degree one, the bound is
$O_{A_0,K,\varepsilon}(N^\varepsilon)$.  If the degrees of the $P_\nu$
vary, select sufficiently many equations of one of their finitely many
possible degrees before applying the assertion.
These estimates are uniform in the coefficients and do not require their
smoothness; any enumeration of such coefficients is a separate cost.
They remain valid after other fixed centers have been specialized into
the $d_\nu$.

For one variable, a bounded-degree system of split-product square equations
with polynomial-height coefficients has $N^{o(1)}$ possible integer values
as soon as its disjoint root sets include at least two distinct selected
offsets.  This includes either one equation of degree at least two or
two equations with disjoint nonempty root sets.

The following graph consequences hold, with the number of component
equations chosen sufficiently large after the stated fixed parameters.
\begin{enumerate}
\item For any $\eta,\varepsilon>0$, pairs of separated nonaligned
logarithmic windows with at least $\eta B$ nontrivial unpinned components
number $O_{\eta,C,\varepsilon}(N^{1/2+\varepsilon})$.
\item For every fixed integer $a\geq1$ and $\varepsilon>0$, there is
$k_a$ such that $k_a$ components having $a$ vertices in one window and
one in the other have $O_{a,C,\varepsilon}(N^\varepsilon)$ dyadic hosts.
For $a=1$ aligned hosts are excluded; for $a\geq2$ no such exclusion
is required.
\item After one start is fixed, a component with at least two vertices
in the other window has $N^{o(1)}$ possible partners, uniformly for a
fixed bound on the component size and polynomial coefficient heights.
\end{enumerate}
\end{lemma}

\paragraph{Parameters in the geometric counts.}
The external estimates are applied in the following embeddings.  Write
$m=\binom{D+2}{2}+k-1$ for the ambient dimension of the affine Veronese chart,
and $q=(a+1+A_0)/2$ in the degree-$(a,1)$ case.
\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.23\textwidth}>{\raggedright\arraybackslash}p{.23\textwidth}>{\raggedright\arraybackslash}p{.15\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
External count & Dimension and degree & Point height & Coefficient height\\
\midrule
Surface covering, Steps~1--4
& Surface in $\mathbb A^3$; $2^k\leq d_{\rm im}$,
$d_{\rm im}=O_{k,K}(1)$
& $H\ll N^D$
& Polynomial in $N$; no coefficient-height dependence in the covering constant\\
Lifted curves, Steps~2--4
& Curves in $\mathbb A^m$; $2D\leq e=O_{D,k,K}(1)$
& $H\ll N^D$
& No bound on the coefficients of the covering curves is required\\
Degree-$(a,1)$ surface covering, Steps~5--6
& Surface in $\mathbb A^3$; $2^k\leq d_{\rm im}$,
$d_{\rm im}=O_{k,a}(1)$
& $H\ll N^q$
& Polynomial in $N$; the same coefficient-uniform covering estimate\\
Degree-$(a,1)$ lifted curves, Steps~5--6
& Curves in $\mathbb A^{k+2}$; $E+1\leq e=O_{k,a}(1)$
& $H\ll N^q$
& No coefficient-height bound is required by the curve estimate\\
\bottomrule
\end{tabularx}
\end{center}
The curve rows concern components that can contain the hosts being counted;
Steps~3 and~5--6 exclude the lower degrees.  The input coefficients satisfy
$|d_\nu|\leq N^{A_0}$, and the offsets are $O(\log N)$.
Thus the defining equations and the projected surface equations have
polynomial height with fixed exponents, while the external constants depend
only on the fixed dimensions, degrees and internal error margins.
For the first bound choose $A_0,K,\varepsilon$, then
$D\geq(K+A_0)/2$, then $k$, and finally the internal margin in the
surface and curve counts.  For the degree-$(a,1)$ bound choose $q$, then
$E$ with $q/(E+1)<\varepsilon/8$, then $k$ satisfying the two conditions
in Step~6, and finally that internal margin.  All these choices precede
$N\to\infty$.  The count for one system is uniform over arbitrary
coefficients in the stated height range; the $N^{o(1)}$ enumeration in
the graph application uses smoothness separately.

\begin{proof}
We first count one fixed system, keeping the coefficient height visible;
only afterwards do we sum the patterns arising from the graph.
We will retain a sufficiently large fixed number \(k\) of equations,
chosen after the height parameter \(D\) below.  All degrees and
ambient dimensions below depend on that number and on the fixed parameters,
not on the values of the coefficients.

\medskip\noindent
\textbf{Step 1: geometric integrality and the finite affine projection.}
Over an algebraically closed field of characteristic zero, the square classes on the
right of \eqref{p1:arith:surfaceequations} are independent: the valuation
along a factor $X+i$ detects exactly its own equation.  The coordinate
ring is free of rank $2^k$ over the polynomial ring in $X,Y$, and its
generic localization is a field.  It is therefore integral.

The affine projection $(X,Y,w)\mapsto(X,Y,\sum_\nu w_\nu)$ is finite
and birational onto its image.  Finiteness follows from integrality over
$\mathbb Q[X,Y]$.  Birationality follows because no nontrivial sign change
fixes the sum: the individual radicals are independent basis elements of
the multiquadratic extension.  The image surface in $\mathbb A^3$ has
degree at least $2^k$ and degree bounded in terms of $k,K$.
The projection need not extend across the projective boundary; only its
affine finiteness is used when curves are lifted.

\medskip\noindent
\textbf{Step 2: projective degrees and the height of integral points.}
Choose an integer $D\geq(K+A_0)/2$ before choosing $k$, and homogenize
in the weighted ring
\[
 \mathbb Q[X,Y,Z,W_1,\ldots,W_k]/
 \left(W_\nu^2-d_\nu Z^{2D-|I_\nu|-|J_\nu|}
       \prod_{i\in I_\nu}(X+iZ)\prod_{j\in J_\nu}(Y+jZ)\right),
\]
with $\deg X=\deg Y=\deg Z=1$, $\deg W_\nu=D$.
Its $D$th Veronese ring is generated in degree one by the degree-$D$
monomials in $X,Y,Z$ and the $W_\nu$.  This embeds an integral projective
surface finite of degree $2^k$ over $\mathbb P^2$.  The hyperplane bundle
is the pullback of $\mathcal O_{\mathbb P^2}(D)$, so its degree is
$2^kD^2$ and every integral curve $C$ satisfies
\begin{equation}\label{p1:arith:curvedegree}
 \deg C=D\deg\sigma(C)\,[\mathbb Q(C):\mathbb Q(\sigma(C))].
\end{equation}

Here $\sigma$ is the finite map to $\mathbb P^2$.
At an integral point in the dyadic region,
$|w_\nu|\ll N^{(K+A_0)/2}$.  In the chart $Z=1$, the Veronese
coordinates are integers of height $H\ll N^D$, including the $W_\nu$.
The same bound holds for the affine projection in Step~1.  Thus both
applications of the determinant estimates use one common height bound.

\medskip\noindent
\textbf{Step 3: excluding the curves of smallest possible degree.}
A curve of degree $D$ maps with degree one to a line.  A vertical or
horizontal line meeting the positive region is impossible: a nonconstant
product of distinct linear factors in the other variable would have to be
a rational square.  On an oblique line, square products force every root
on one side to match exactly one root on the other.  Two component
equations give two distinct exact units, hence a positive rational
alignment of height $O(B)$.  Thus a nonaligned point is on no curve of
degree $D$; by \eqref{p1:arith:curvedegree}, its curves have degree at least
$2D$.

In the direct-sum formulation the
exceptional degree-$D$ curves are excluded for a more intrinsic reason:
their two exact units give nonempty even selections, two values on each
side, with equal square classes.  Injectivity makes both classes nonzero,
contradicting the direct sum.  Thus the argument does not require absence
of geometric alignment when the actual spaces are already in direct sum.

\medskip\noindent
\textbf{Step 4: the surface covering and the first graph consequence.}
Apply the surface covering, lift its curves by the finite affine map, and
take their closures in this embedding.  Their numbers of components and
degrees are bounded in terms of the fixed parameters by B\'ezout.
Pila's estimate and the degree lower bound $2D$ give, per pattern,
\[
 O\big(N^{2D2^{-k/2}+\varepsilon'}
        +N^{1/2+D2^{-k/2}+\varepsilon'}\big).
\]
Choose $k$ large enough after $D,\varepsilon$ and reduce the internal
margin $\varepsilon'$.  This proves the per-system bound.

For the graph consequence, smoothness gives $|d_\nu|\leq N^{A_0}$ for a
fixed $A_0$.  At least half the components in a population $c\geq\eta B$ have size
at most $K=\lceil4/\eta\rceil$.  Select $k$ of them.
The offsets and smooth coefficients have
$B^{O_K(k)}2^{k\pi(O(B))}=N^{o(1)}$ patterns.  Choosing $k$ large after
$D,\varepsilon$, and summing these patterns, proves the first assertion.

\medskip\noindent
\textbf{Step 5: reduced fibres for equations of type $(a,1)$.}
For the stronger degree-one assertion we exclude all curves of a fixed
degree at most $E$, before making $k$ large.  For this part use the
ordinary affine embedding with coordinates $X,Y,w_1,\ldots,w_k$.
Write the equations as
$w_\nu^2=d_\nu P_\nu(X)(Y+j_\nu)$ with $\deg P_\nu=a$.
On the normalization of an integral curve of degree $e\leq E$,
the coordinate functions $X,Y$ have degrees $m_X,m_Y\leq e$ and the
genus is at most $(e-1)(e-2)/2$.  Neither function can be constant:
otherwise the many distinct roots in the other variable would all be
branch values, contradicting Riemann--Hurwitz.
Discard equations having a branch value among their selected roots, or a
finite fibre meeting the pole divisor of the other coordinate.
At most
\[
 (2g-2+2m_X)+(2g-2+2m_Y)+m_X+m_Y\leq2e^2
\]
equations are lost.  For each remaining equation all finite fibres are
reduced and avoid the poles.  Parity of divisors gives
\[
 F_Y(-j_\nu)=\sum_{i\in I_\nu}F_X(-i),\qquad m_Y=am_X.
\]
In fact
\[
 \operatorname{div}\!\left(\frac{P_\nu(X)}{Y+j_\nu}\right)
       =F_Y(\infty)-aF_X(\infty),
\]
independently of $\nu$.  For two good equations the quotients therefore
differ by a nonzero constant.  Eliminating this common quotient gives
$Y=R(X)$ with $\deg R\leq a$.  Since
$m_Y=(\deg R)m_X=am_X$, the degree is exactly $a$.

\medskip\noindent
\textbf{Step 6: interpolation on the offsets and exclusion of low-degree curves.}  If
$k\geq4(E+1)^2$, there are at least three good equations.
Their $3a$ distinct grid points $(-i,-j_\nu)$ lie on the graph of $R$:
the reduced-fibre identity shows that $R$ is finite and equals $-j_\nu$
at each selected $-i$.  These grid points determine $R$.
Choose $2a+1$ of them.  Rational interpolation, using maximal minors of
the integer evaluation matrix, gives coprime integer polynomials
$P,Q$ of degrees at most $a$, coefficients $B^{O_a(1)}$, and $R=P/Q$.
The kernel of this interpolation system is one-dimensional: two solutions
would have cross-product of degree at most $2a$ vanishing at $2a+1$
distinct abscissae.  Since the reduced rational function has degree exactly
$a$, no nonconstant polynomial multiple of its coprime numerator and
denominator still has both degrees at most $a$.
This makes the coefficient uniformity explicit: the interpolation data
are the offsets, so their height bound is independent of the $d_\nu$.

If $Q$ is nonconstant, the nonzero integer resultant
$\operatorname{Res}(P,Q)$ has size $B^{O_a(1)}$ and $Q(X)$ divides it
at an integral point.  Thus $|X|\leq B^{O_a(1)}$.  If $Q$ is constant
and $a\geq2$, then $|Y|\gg |X|^a/B^{O_a(1)}$, impossible for
$X,Y\asymp N$.  If $a=1$ and $Q$ is constant, the graph is a rational
line; its grid points give an exact positive alignment.  Thus every
remaining dyadic nonaligned point lies on a curve of degree greater than
$E$.

In the ordinary affine embedding the height is $H\ll N^q$ for a fixed
$q=(a+1+A_0)/2$.  Choose $E$ so that $q/(E+1)<\varepsilon/8$, then
$k\geq4(E+1)^2$ so that $2q2^{-k/2}<\varepsilon/8$.
The same finite projection, surface covering and curve estimate now give
$N^\varepsilon$ per fixed coefficient pattern.  For $a=1$, its exceptional
line is also excluded under the direct-sum hypothesis: two grid matches
give the forbidden even selections on the two actual blocks.  Hence the
degree-one per-system estimate is proved with arbitrary polynomial-height
coefficients.  In the graph application one sums the $N^{o(1)}$ smooth
patterns, proving the second graph assertion, including $a=1$.

\medskip\noindent
\textbf{Step 7: fixing one center and reducing to a quadratic equation.}
For the last assertion fix the first start and the component data.  The
other start satisfies $\prod_{j\in J}(Y+j)=ev^2$, with fixed squarefree
$e\leq N^{O(1)}$ and $|J|\geq2$.  Outside primes dividing
$e\prod_{i\ne j}(i-j)$, every selected factor has even valuation.
Fixing the squarefree parts of two factors costs
$2^{O(\omega(e\prod_{i\ne j}(i-j)))}=N^{o(1)}$ for fixed $|J|$.
Their difference is a nonzero fixed offset, so
Lemma~\ref{p1:arith:pell} gives $N^{o(1)}$ starts.  This is a
bounded-height argument; no height-free theorem for all integral points
is being invoked.
The one-variable assertion with two separate equations follows in exactly
the same localization: take one selected factor from each equation and
put the prime divisors of both coefficients and both within-equation
discriminants into the exceptional prime set.  Outside it each chosen
factor has even valuation.  The two distinct offsets again give one
quadratic equation counted by Lemma~\ref{p1:arith:pell}.
\end{proof}

\begin{lemma}[The dense weighted sector]\label{p1:arith:dense}
For every fixed $\eta,\varepsilon>0$,
\[
 \sum_{\substack{x,y\in I_N,\ |x-y|>L\\
        (x,y)\ {\rm nonaligned},\ c(x,y)\geq\eta B}}
       (2^{\rho(x,y)}-1)
 \ll_{C,\eta,\varepsilon}N^{1+\varepsilon}.
\]
The same bound holds for the full value kernel, without block-parity rows.
\end{lemma}

\begin{proof}
Let $t_2,t_3$ count nontrivial unpinned components with two and three
vertices.  If either exceeds a sufficiently large fixed threshold,
Lemma~\ref{p1:arith:geometric}(2), in both orientations for size three,
gives $N^\varepsilon$ hosts.  Their weight is at most
$2^{B+o(B)}=N^{1+o(1)}$, since each other component needs two vertices
and the number of defective vertices is $o(B)$.
Otherwise $t_2,t_3=O(1)$ and the vertex budget gives
$4c-2t_2-t_3\leq2B$, hence $c\leq B/2+O(1)$.
Lemma~\ref{p1:arith:geometric}(1) gives $N^{1/2+\varepsilon}$ hosts,
each of weight at most $2^{B/2+o(B)}=N^{1/2+o(1)}$.
Reduce the internal margins in both estimates.
\end{proof}

\begin{lemma}[Uniform residual rank on an aligned pair]\label{p1:arith:alignedrank}
For separated aligned windows with reduced height
$b=\max(a,b)\leq B^3$, let $u$ be the number of exact units.  Then
\[
 \rho(x,y)\leq(u-1)_++o(B)\leq L/b+o(B),
\]
uniformly over the channels. For fixed channel height $b$ and fixed
$D\ge6b$, an enlarged prime cutoff $6bB\le H\le DB$ leaves
residual $O_{C,b,D}(B/\log B)$.
\end{lemma}

\begin{proof}
Normalize the two windows to $bV_x$ and $aV_y$, and merge equal values.
All remaining distinct integers lie in an interval of diameter $O(B^4)$
centered at an integer at least $N$.  Remove prime rows $\ell\leq B$
and rows with $\ell\mid ab$.  Every other prime row meets at most two
distinct normalized vertices, since it occurred at most once in each
original window.  Its equations again leave one variable per unpinned
component.  Let $c_K$ count these components of size at most a fixed $K$.

For these components, the removed prime rows and one total-parity row
form a binary matrix of redundancy at most
$s=\pi(B)+\omega(ab)+1=O(B/\log B)$.  A nonzero kernel word gives
an even square product of distinct normalized integers.  By
Lemma~\ref{p1:arith:runge}, it uses at least
$\delta\gg\log N/\log B$ vertices, and hence at least $\delta/K$
components.  The Hamming argument in Lemma~\ref{p1:arith:defects} yields
$c_K=O_{C,K}(B/\log B)$.  Components larger than $K$ number at most
$2B/K$.  Since $K$ can be chosen arbitrarily large before $N$, the
dimension of the value kernel on the distinct normalized set is $o(B)$.

The kernel of the merging map on the original relative selections is
exactly the even-selection space of the $u$ exact units, of dimension
$(u-1)_+$.  Its image lies in the value kernel just bounded, proving
the first assertion.  For fixed height the normalized interval has
diameter $O(B)$.  Private primes above a sufficiently large fixed multiple
of $B$ leave only $O(B/\log B)$ defective normalized vertices, directly
by Lemma~\ref{p1:arith:defects}; this gives the last assertion.
\end{proof}

\subsection{Asymmetric extensions and homogeneous seeds}

\begin{lemma}[An asymmetric pair profile]\label{p1:arith:asymmetric}
Fix integers $D,Q\geq1$ and $D_{\rm cut}\geq2D+1$.
Let $B=L+1$ and $|L-\log N/\log2|\leq C$.
For each $N\leq X<N+QN$, let $U_X$ be any subset of
$X+[-DB,DB]$, and let $V_z$ be a new window with $z\in I_N$.
Choose an integer cutoff
$(2D+1)B\leq H\leq D_{\rm cut}B$.
For this asymmetric comparison call $(X,z)$ aligned at radius $D$ if
there are coprime positive integers $r,s\leq B^3$ such that
$|rz-sX|\leq D(r+s)B$; use its complement in the sum below.
Let $\delta^*(X,z)$ be the dimension of the even selections
of $V_z$ whose prime valuations above $H$ belong to the value space of
$U_X$.  Then
\[
 \sum_{\substack{N\leq X<N+QN,\ z\in I_N\\
                 (X,z)\ {\rm nonaligned\ at\ radius}\ D}}
       (2^{\delta^*(X,z)}-1)
 \ll_{C,D,D_{\rm cut},Q,\varepsilon}N^{31/24+\varepsilon}.
\]
The choice $Q=1$ gives the two-dyadic-window version.
Adding prime coordinates at most $H$ to the old data leaves
$\delta^*$ unchanged.
\end{lemma}

\begin{proof}
All alignments in this proof use the radius $DB$ of the old enclosing
interval.  The cutoff lower bound is larger than both interval diameters,
so a prime above $H$ occurs at most once in each block.
The fixed expanded old-centre range changes only constants in the
biform support estimates and the bounded-degree graph counts.
For the graph above $H$, let $D_z$ be the number of new defective vertices
and let $c$ count nontrivial unpinned components.  Projection to the new
block gives $\delta^*\leq\min(L,D_z+c)$, with $D_z=o(B)$.
A nonzero even selection uses at least two new vertices.  If it uses no
old vertex, the new window has two defects and contributes $N^{1+o(1)}$
hosts after the old parameter is chosen.  Otherwise it uses at least one
old and two new vertices.  Set $T=N^{5/12}$.
If all their kernels are at most $T$, Lemmas~\ref{p1:arith:twokernel}
and~\ref{p1:arith:anchor} give
\[
 N^{7/12+\varepsilon'}N^{1/2+5/24+o(1)}=N^{31/24+\varepsilon'+o(1)}.
\]
If one kernel exceeds $T$, the same CRT anchor proof gives
$N^{3/2+o(1)}T^{-1/2+\tau}=N^{31/24+(5/12)\tau+o(1)}$.
All these arguments concern the large-prime valuations only, so they do
not impose parity on the old selection.  They are unchanged at the
fixed enlarged threshold $H$.

For $c<\eta B$, the weight is at most $2^{\eta B+o(B)}$, and the support
bound suffices.  For $c\geq\eta B$, the proof of
Lemma~\ref{p1:arith:geometric}(1) applies to the unequal fixed widths and
gives $N^{1/2+\varepsilon'}$ hosts.  Fix a large integer $K$.  Components
with one new vertex and more than $K$ old vertices number $O_D(B/K)$.
A sufficiently large fixed population of any other type $(a,1)$,
$1\leq a\leq K$, has only $N^{\varepsilon'}$ hosts by
Lemma~\ref{p1:arith:geometric}(2).  On this exceptional set use
$2^{\delta^*}\leq2^L\ll N$.  Else the number $c_1$ of one-new-vertex
components is $O_D(B/K)+O_K(1)$, and $2c-c_1\leq B$.  Thus
$\delta^*\leq B/2+O_D(B/K)+o(B)$ and the remaining dense mass is
$N^{1+O_D(1/K)+\varepsilon'}$.
Choose $K$, then $\eta,\tau,\varepsilon'$ after the required margin.
Finally shrinking the old set only decreases $\delta^*$, and prime bits
at most $H$ have already been forgotten.
\end{proof}

\paragraph{Alignment convention for asymmetric applications.}
The enlarged radius in this lemma follows the actual old interval.
Original pairs of equal windows retain the alignment convention in
Section~\ref{p1:arith:section}.  Whenever a source is compressed or an enclosing
interval is enlarged below, its aligned sector is enlarged at the
same time; that sector still has $NB^{O(1)}$ hosts and is treated by
the separate aligned-rank estimates.  The radius-one assertion with
arbitrary $D$ is false, as the following family shows.

\paragraph{Necessity of the enlarged alignment radius.}
In Lemma~\ref{p1:arith:asymmetric}, the alignment radius follows the
old enclosing interval $X+[-DB,DB]$: the exclusion is
$|rz-sX|\le D(r+s)B$. The centres satisfy
$N\le X<N+QN$, $z\in I_N$, with fixed $Q\ge1$, and the cutoff satisfies
$(2D+1)B\le H\le D_{\rm cut}B$. The weighted bound for $2^{\delta^*}-1$ has power $31/24$.
A shifted $2:3$ family with
$L=3k$, $B=3k+1$, $X=2t$, $z=3t+3B$ and
$U_X=[X,X+3B]\cap\Z$ has $\delta^*\ge k-1$. It is nonaligned at
radius one for $t>5B^4$ but aligned at radius two; its dyadic mass
of order $N^{4/3}$ refutes a radius-one estimate for arbitrary $D$.
Compressed-source applications use the same enlarged radius on both
sides of the alignment partition.

\begin{lemma}[Aligned loss above a rational pair]\label{p1:arith:palmrank}
Fix a geometrically good pair in channel $a:b=2:3$ or $3:4$, regardless
of its affine compatibility.  Among targets $z$ with
$|z-x|,|z-y|\geq L$ and distinct from the two sources, there are
$B^{O(1)}$ aligned targets per source.  Except for $B^{O(1)}$ source
pairs at dyadic endpoints, their additional relative rank loss modulo
the old value space is at most
\[
 L/3+o(L)\quad(a:b=2:3),\qquad
 L/2+o(L)\quad(a:b=3:4).
\]
The result allows the prime bits of $a,b$ in the old information.
\end{lemma}

\begin{proof}
Represent the source by $x=at-i_0$, $y=bt-j_0$ and put $X=abt$.
The true old normalized values form a subset of
$X+[-bB,bB]$.  Applying the residual argument of
Lemma~\ref{p1:arith:alignedrank} to a fixed-width enclosing interval and
the new interval leaves $o(B)$ dimensions after exact units are removed.
If an exact unit of the enlarged graph uses an old value absent from the
true set, its new nondefective vertex is pinned in the true graph.
Consequently the remaining loss is at most the number of new vertices
matched to actual old values, plus $o(B)$.

Write an aligned target as $z=(ct+h)/d$, with $c,d$ positive coprime,
$c,d\leq B^{O(1)}$ and $h/d=O(B)$.  A match to the first old family
requires
$h+dk\equiv0\pmod{c/(c,a)}$; the second family requires the same
condition modulo $c/(c,b)$.  Their intersection is the class modulo $c$,
because $(a,b)=1$.  Thus the union has at most
\begin{equation}\label{p1:arith:matchdensity}
 B\frac{(c,a)+(c,b)-1}{c}+O(1)
\end{equation}
new offsets.  Conditions on the true intervals can only reduce this count.

For $2:3$, the source range is
$N/2-O(B)\leq t\leq2N/3+O(B)$, so $3/2\leq c/d\leq4$ apart
from endpoint errors of order $B/N$.  A distinct rational of polynomial
height cannot cross either endpoint by such a small amount.
For $c\geq7$ the density in \eqref{p1:arith:matchdensity} is at most
$1/3$ (check $7\leq c\leq12$, then bound the numerator by four).
For $c=5$ it is $1/5$.  The cases $c/d=2,3$ physically reproduce one
old family.  Their supports intersect the new support in at most one
integer, because the starts are at distance at least $L$.  The other
family supplies at most $B/3+O(1)$ units, counted in its actual window
of width $B$.  The only remaining possibilities with $c\leq6$ are
$c/d=4,3/2$; these force $t=N/2+O(B)$ or $t=2N/3+O(B)$.
They account for only $B^{O(1)}$ source pairs.

For $3:4$, one has $N/3-O(B)\leq t\leq N/2+O(B)$ and
$2\leq c/d\leq6$.  The density is at most $1/2$ for $c\geq9$
(check $9\leq c\leq12$, then use numerator at most six), and also
for $c=5,7,8$.  The physical cases $c/d=3,4$ leave at most one unit
in one old family and $B/4+O(1)$ in the other.  The remaining fractions
$2,6$ force $t=N/2+O(B)$ or $N/3+O(B)$ and are endpoint sources.
Finally the canonical slopes and displacements have polynomially many
choices in $B$, proving the target count.
\end{proof}

\begin{proposition}[Homogeneous seeds for fixed extensions]
\label{p1:arith:fixed-homogeneous-seeds}
Let $\mathcal A_{\rm raw}$ be the geometric good-edge family obtained by
omitting the compatibility condition in the definition of $\mathcal E_N$.
For a finite set $I\subset G_N$ put
\[
 W(I)=p^{|I|}2^{\rho(I)}.
\]
All configurations in the following sums have distinct, pairwise separated
starts.  For every $\varepsilon>0$:
\begin{enumerate}
\item The sum of $W(\{x,y\})$ over dependent pairs outside
$\mathcal A_{\rm raw}$ is $O_{C,\varepsilon}(N^{-4/5+\varepsilon})$.
Moreover $\sum_{e\in\mathcal A_{\rm raw}}W(e)\ll_C LN^{-2/3}$.
\item For a geometric good source $e\in\mathcal A_{\rm raw}$ in channel
$a:b\in\{2:3,3:4\}$, sum over targets $z$ for which
$S_z\cap\sum_{x\in e}S_x\ne\{0\}$. Then
\[
 \sum_{e,z}W(e\cup\{z\})\ll_{C,\varepsilon}N^{-41/30+\varepsilon}.
\]
\item For two distinct geometric good edges, whose union has three or
four starts,
\[
 \sum_{e\ne f}W(e\cup f)
 \ll_C L^2N^{-4/3}.
\]
\end{enumerate}
These are rank bounds without any affine compatibility restriction.
\end{proposition}

\begin{proof}
The homogeneous indicators
$H_x=\ind_{\{f(x-1)=\cdots=f(x+L-1)\}}$ have zero affine target, so
$\E\prod_{x\in I}H_x=W(I)$. The first assertion follows from the
positive profile and the exceptional-channel estimates in
Theorem~\ref{p1:arith:pairs}; on a dependent pair,
$2^\rho\le2(2^\rho-1)$.

For (2), the good source is dependent, so positive crossing gives a
connected triple.
The separated homogeneous variant in
Section~\ref{p14:comp:third:aligned-family}, with at most three marked
source pairs per triple, gives $O(N^{-41/30+\varepsilon})$.

\paragraph{Two interacting raw edges.}
Write $W_e=\sum_{x\in e}S_x$ and sum over ordered pairs:
\[
 \mathfrak I_N=
 \sum_{\substack{e,f\in\mathcal A_{\rm raw},\ e\ne f\\
                  e\cup f\ {\rm separated},\ W_e\cap W_f\ne\{0\}}}W(e\cup f).
\]
We prove $\mathfrak I_N\ll_{C,\varepsilon}N^{-41/30+\varepsilon}$.
If the two edges share a vertex, their union is a connected triple;
the same homogeneous estimate, with bounded marking multiplicity, applies.

For disjoint edges first treat nonaligned compressed blocks, using
a fixed radius enclosing both true value sets in the alignment test.
Its complementary enlarged aligned sector is retained below.  Write
$r_f=|U_f|-1\geq5L/3-O(1)$ and let $\delta^*$ be the loss of the
even-selection rank on $U_f$ after the old normalized values and small
primes have been exposed.  The excess above $W(e)W(f)$ is at most
$W(e)W(f)(2^{\delta^*}-1)$.
The weak-component support proof of Lemma~\ref{p1:arith:asymmetric}
still applies to two subsets of fixed-width logarithmic intervals:
it needs two selected new values and one selected old value.
It gives $N^{31/24+\varepsilon}$ hosts.  In this sector
$W(e)W(f)\leq N^{-10/3+o(1)}$, so its mass is
$N^{-49/24+\varepsilon}$.

In the dense sector, the multiquadratic argument gives
$N^{1/2+\varepsilon}$ hosts.  A fixed large population of components
with one new vertex and boundedly many old vertices has only
$N^\varepsilon$ hosts, by Lemma~\ref{p1:arith:geometric}(2).
On that exceptional population use $W(f)2^{\delta^*}\leq1$ and
$W(e)\leq N^{-5/3+o(1)}$.  Otherwise all but
$O(B/K)+O_K(1)$ components use two new vertices.  Hence
\[
 \delta^*\leq|U_f|/2+O(B/K)+o(B),\qquad
 W(f)2^{\delta^*}\leq N^{-5/6+O(1/K)+o(1)}.
\]
The remaining dense mass is $N^{-2+\varepsilon}$.
The entire nonaligned excess is therefore $N^{-5/3+\varepsilon}$.
On an interacting pair let $\delta=\dim(W_e\cap W_f)>0$.
Since $2^\delta\le2(2^\delta-1)\le2(2^{\delta^*}-1)$, the same
nonaligned excess bound controls its full homogeneous mass.

For disjoint edges with aligned compressed centres, the fixed channel,
offset and alignment codes leave $NB^{O(1)}$ quadruples. Choose $z\in f$.
If $S_z\cap W_e\ne0$, the triple $e\cup\{z\}$ is connected.
For each such triple the mate of $z$ in $f$ has $O(B)$ choices,
because the raw good-edge graph has degree $O(B)$. Since
$W(e\cup f)\le W(e\cup\{z\})$, the homogeneous triple bound applies.
If $S_z\cap W_e=0$, instead
$W(e\cup f)\le W(e\cup\{z\})=W(e)p\le N^{-\kappa_b-1+o(1)}$.
The host count gives $N^{-\kappa_b+o(1)}$ in this case.
This includes a positive intersection between the two pair spaces
even when both individual target crossings vanish.
Thus all sectors satisfy the asserted bound for $\mathfrak I_N$.

Finally, pairs with disjoint effective spaces factor exactly. Hence
\[
 \sum_{\substack{e,f\in\mathcal A_{\rm raw},\ e\ne f\\e\cup f\ {\rm separated}}}
       W(e\cup f)
 \le \Bigl(\sum_{e\in\mathcal A_{\rm raw}}W(e)\Bigr)^2+\mathfrak I_N.
\]
The first assertion bounds the squared sum by $O_C(L^2N^{-4/3})$.
Fix an internal margin below $1/30$; since $41/30>4/3$,
the interaction term is absorbed into that scale with a fixed
constant. This proves (3).
\end{proof}

\subsection{Support and branching at a fixed number of blocks}

\begin{lemma}[Small-kernel counts for fixed-width blocks]
\label{p1:arith:small-kernels}
Let $U_X\subset X+[-DB,DB]$ with $D$ fixed and $X\asymp N$, and let
$H\asymp B$ exceed the diameter.  Uniformly for $1\leq T\leq CN$,
the number of translations containing one value with $K_H(n)\leq T$
is at most $N^{1/2+o(1)}T^{1/2}$.  For fixed $0<\theta<1$, the number
containing two such distinct values with $T=N^\theta$ is
$O_{C,D,\theta,\varepsilon}(N^{\max(\theta,7/12)+\varepsilon})$.
In particular it is $O(N^{\theta+\varepsilon})$ for $\theta\geq7/12$.
\end{lemma}

\begin{proof}
Enlarge the selected set to its interval.  The proofs of
Lemmas~\ref{p1:arith:anchor} and~\ref{p1:arith:twokernel} use only a
fixed logarithmic width and a prime threshold of that order.  In particular
$2^{\pi(H)}=N^{o(1)}$, the smooth parts have fixed polynomial height,
and all changes of offset count are powers of $B$.
\end{proof}

Here a projection is an element of the effective even-selection image
in the square-class space, rather than a formal coordinate vector.

\begin{proposition}[A relative relation meeting several blocks]
\label{p1:arith:fixed-support}
Fix integers $r\geq s\geq2$.  For $r$ separated logarithmic windows,
the number of tuples having a relative square relation whose projection
is nonzero in at least $s$ blocks is
\[
 O_{C,r,\varepsilon}\left(N^{r-s/2+\varepsilon}\right).
\]
The same assertion holds for effective even-selection images on subsets
of fixed-width logarithmic intervals, including the compressed good edges,
with only $B^{O_r(1)}$ choices of fixed offsets and fixed dilation factors.
\end{proposition}

\begin{proof}
Choose $s$ blocks on which a witnessing relation has nonzero effective
projection, and fix the other $r-s$ centres. Their values generate the
old space in Theorem~\ref{p13:half:conditional}. The selected $s$
nonzero projections sum into that old space; they need not remain
nonzero modulo it. The theorem therefore gives
$O(N^{s/2+\varepsilon'})$ choices for the selected centres.
Summing the $O_r(1)$ choices of blocks and $O(N^{r-s})$ other centres
gives $O(N^{r-s/2+\varepsilon'})$.

The same theorem permits the effective images of all fixed-width blocks
in its stated height range. Fixed dilations preserve that range, and
the $B^{O_r(1)}$ offset and motif choices are absorbed by reducing
$\varepsilon'$. Injectivity of the local selection maps is unnecessary:
the projections must be nonzero in their own effective images, even when
they vanish modulo the old space. Formal vectors with zero local image
are not counted.
\end{proof}

\begin{proposition}[A fixed number of exposed source windows]
\label{p1:arith:fixed-branching}
Fix $j\geq1$ and source starts $x_1,\ldots,x_j\in I_N$.
Outside a deterministic set of $N^{1/2+o_{C,j}(1)}$ possible starts,
the new relative vector is uniform and independent of every value in
the old windows.  An explicit bound for the exceptional set is
\[
 j(2L+1)+B\sqrt{3N}\exp(2\sqrt{m_{j,N}}),\qquad
 m_{j,N}=\left\lceil\pi(B)+\frac{jB\log(3N)}{\log B}\right\rceil.
\]
Fixed dilations, subsets, and fixed enlarged logarithmic windows satisfy
the same $N^{1/2+o(1)}$ conclusion.
\end{proposition}

\begin{proof}
Let $\mathcal P$ contain all primes at most $B$ and all primes dividing
an old value.  It has at most $m_{j,N}$ members.
The number of integers at most $3N$ whose squarefree part is supported
on $\mathcal P$ is at most
\[
 \sqrt{3N}\prod_{\ell\in\mathcal P}(1+\ell^{-1/2})
 \leq\sqrt{3N}\exp(2\sqrt{|\mathcal P|}),
\]
because the $i$th distinct prime is at least $i$.
Discard overlapping starts and windows containing two such values;
the stated estimate follows even by charging each such window to one
of its values and multiplying by $B$.
If a nonzero new relative combination belonged to the old value space,
its even selection would contain at least two integers.  Every large
odd prime of each selected integer is private inside the new window,
so it would have to divide an old value.  Both selected integers would
have squarefree part supported on $\mathcal P$, contrary to the retained
set.  The new rank therefore increases by exactly $L$ over the old
value space, which proves the asserted conditional uniformity.
For fixed $j$, $m_{j,N}=O_{C,j}((\log N)^2/\log\log N)$.
\end{proof}

\subsection{Products grouped by their ternary support}

\begin{proposition}[A ternary group budget]\label{p1:arith:ternary-budget}
Let $U_i\subset X_i+[-DB,DB]$, $X_i\asymp N$, be three sets with
injective even-selection square-class maps whose images are pairwise
in direct sum.  The width constant and the number of offset patterns
are fixed.  Choose $H$ greater than the three diameters.  For an offset
triple $u=(u_1,u_2,u_3)$ let
\[
 G_u=\prod_{\substack{\ell>H\ {\rm prime}\\
       v_\ell(X_i+u_i)\ {\rm odd}\ (i=1,2,3)}}\ell.
\]
Retain the groups greater than one and write their decreasing values
$G_{(1)}>G_{(2)}>\cdots$.  Put
$\mathcal G_k=\prod_{i=1}^kG_{(i)}$, or zero if fewer than $k$ exist.
For every fixed $k\geq3$, $\varepsilon>0$, and $1\leq T\leq N$,
\begin{equation}\label{p1:arith:ternarycount}
 \#\{\text{tuples}:\mathcal G_k>T\}
 \ll_{C,D,k,\varepsilon}N^\varepsilon
      (N^3/T^2+N^{6/5}).
\end{equation}
\end{proposition}

\begin{proof}
A prime larger than $H$ has only one occurrence in each block, so the
groups are pairwise coprime and
$G_u\mid\gcd(X_1+u_1,X_2+u_2,X_3+u_3)$.
Two groups satisfy $G_uG_v\ll NB$.
If they share an occurrence this follows from divisibility of that
integer.  Otherwise choose two blocks in which the offsets differ.
Their product divides a determinant $nm'-n'm$ of size $O(NB)$.
Its vanishing would give a nonzero relative relation on those two
blocks, contrary to their direct sum.

Three groups with product greater than a sufficiently large constant
times $NB^2$ force their three value vectors to have zero determinant.
The corresponding offset triples cannot be collinear.  Indeed, writing
$u_j=u_1+t_jd$, with $d$ a primitive integer vector and $t_j$ integers,
in the collinear case, all three coprime groups divide
$d\times(X+u_1)$.  If this vector is nonzero, its size $O(NB)$ gives a
contradiction.  If it is zero, two positive value vectors are proportional
with distinct coordinates in every block, again giving a forbidden pair
relation.  Thus the centers lie on a genuine plane
\[
 ((u_2-u_1)\times(u_3-u_1))\cdot X
 =-((u_2-u_1)\times(u_3-u_1))\cdot u_1.
\]
There are only $B^{O(1)}$ such planes, determined by the offsets alone.

For fixed $k$ group first by the squarefree product $Q=\mathcal G_k$.
The ordered factorizations cost $d_k(Q)\ll_{k,\varepsilon'}Q^{\varepsilon'}$,
and the supports cost $B^{3k}$.  CRT fixes one residue class modulo $Q$
for each center.  Summing $O((N/Q+1)^3)$ gives, for
$1\leq T\leq N\leq R\leq N^{O(1)}$,
\begin{equation}\label{p1:arith:groupcrt}
 \#\{T<\mathcal G_k\leq R\}
 \ll_{k,\varepsilon}N^\varepsilon(N^3/T^2+R).
\end{equation}
For $\mathcal G_3>R\gg NB^2$, use its forced plane.  The two largest
groups have product $P>R^{2/3}$ and $P\ll NB$.  Two free coordinates
are fixed by CRT modulo $P$; the plane determines the third.
Summing over the two positive group sizes and their offsets gives
\begin{equation}\label{p1:arith:planecrt}
 \#\{\mathcal G_3>R\}
 \ll_\varepsilon N^\varepsilon(N^2R^{-2/3}+N).
\end{equation}
Here one uses
$\sum_{ab>A}(ab)^{-2}\ll\log(2A)/A$,
$\sum_{ab\leq U}(ab)^{-1}\ll\log^2(2U)$, and
$\#\{ab\leq U\}\ll U\log(2U)$.
The third numerical group is not enumerated again: it certifies the
plane and the lower bound for $P$.

For $k=3$, take $R=N^{6/5}$ in
\eqref{p1:arith:groupcrt}--\eqref{p1:arith:planecrt}.
For induction on fixed $k$, the region
$T<\mathcal G_k\leq N^{6/5}$ is already covered by
\eqref{p1:arith:groupcrt}.  Beyond it,
$\mathcal G_{k-1}>N^{6(k-1)/(5k)}$.
At $k=4$ the preceding $N^3/T^2$ term is $N^{6/5}$; at $k=5$
it is smaller; for $k\geq6$ the threshold is at least $N$ and the
preceding tail at $N$ suffices.  Only a fixed number of induction steps
is taken.  This proves \eqref{p1:arith:ternarycount}.
\end{proof}

\subsection{The probability of two active good edges}

\begin{lemma}[A positive second moment for good edges]
\label{p1:arith:twogoodpositive}
Let $\Xi_N=\sum_{e\in\mathcal E_N}\prod_{x\in e}J_x$.
Then
\[
 \E(\Xi_N)_2=\beta_N^2+o_C(\beta_N^2)
 \ll_C L^2N^{-4/3}.
\]
In particular
$0\leq\beta_N-\P(\Xi_N\geq1)\leq\tfrac12\E(\Xi_N)_2$.
\end{lemma}

\begin{proof}
For compatible good edges put $q_e=q(e)=W(e)$ and
$W_e=\sum_{x\in e}S_x$. On pairs with $W_e\cap W_f=\{0\}$,
their original affine events factor exactly.
On an interacting separated pair,
\[
 |q(e\cup f)-q_eq_f|\le W(e\cup f):
\]
the joint is zero or $W(e\cup f)$, while $q_eq_f\le W(e\cup f)$.
The interaction estimate proved in
Proposition~\ref{p1:arith:fixed-homogeneous-seeds} therefore bounds
the total separated covariance by $O(N^{-41/30+\varepsilon})$.

The diagonal and strict-contact baseline products have only
$NB^{O(1)}$ hosts, using the geometric degree $O(B)$.
Each product is at most $N^{-10/3+o(1)}$, giving a total
$O(N^{-7/3+o(1)})$;
strict contacts have zero original joint probability. Thus
\[
 \E(\Xi_N)_2=\beta_N^2+O_{C,\varepsilon}(N^{-41/30+\varepsilon}).
\]
Choose $\varepsilon<1/30$ and use $\beta_N\asymp_C LN^{-2/3}$.
This gives the relative asymptotic and its fixed-constant upper bound.
Finally $(m-1)_+\le m(m-1)/2$ for integers $m\ge0$ gives the
stated Bonferroni inequality after expectation.
\end{proof}

\subsection{Local rank at critical length}

We apply the binary Griesmer bound
\cite[Section~2, equation~(2.10)]{griesmer1960} to the code of
local even square relations. The arithmetic input is its minimum
nonzero weight; the residual-code proof below keeps the dependence
on the parameters explicit.

\begin{lemma}[Local rigidity]
\label{p1:limits:local-rigidity}
Let $V=\{U,\ldots,U+B-1\}$, where $U\asymp N$ and $B=O(\log N)$.
Put
\[
 d_{N,B}=\left\lceil\frac{\log U}{\log(64B)}\right\rceil.
\]
If the relative square-relation code has dimension $r\ge t$, then
\begin{equation}
 \pi(B)+1\ge
 \sum_{i=0}^{t-1}\left\lceil d_{N,B}/2^i\right\rceil-t.
 \label{p1:limits:griesmer}
\end{equation}
Consequently $r\le1$ when $B=\log N/\log2+o(\log N)$.
More generally, if $B\sim c\log N$ and
$c<2-2^{1-t}$, then $r<t$ for all sufficiently large $N$.
For every fixed $\varepsilon>0$, the relative signs are exactly
independent in all windows with $B\le(1-\varepsilon)\log N$.
\end{lemma}
\begin{proof}
Every square relation is supported on the $D$ integers whose odd
prime valuations are all at primes at most $B$: a larger prime is
private in the window.  The even square-relation code on these
coordinates has redundancy at most $\pi(B)+1$.  Its minimum nonzero
weight is at least $d_{N,B}$ by Lemma~\ref{p1:arith:runge}.

For completeness, a binary linear code of length $D$, dimension $r$
and minimum distance $d$ has redundancy at least
$\sum_{i<t}\lceil d/2^i\rceil-t$ whenever $r\ge t$.
Choose a word of minimum weight $d_0\ge d$ and project outside its
support.  The kernel of this projection is its one-dimensional span:
another nonzero word supported there would have smaller weight.
The projected code has dimension $r-1$ and minimum distance at least
$\lceil d_0/2\rceil$, since one of two complementary lifts uses at
most $\lfloor d_0/2\rfloor$ coordinates on that support.  The
redundancy decreases by $d_0-1$.  Repeating $t$ times proves the
claim, and hence \eqref{p1:limits:griesmer}.

The prime number theorem gives
$\pi(B)\sim c\log N/\log\log N$, whereas
$d_{N,B}\sim\log N/\log\log N$ when $B\sim c\log N$.
Thus \eqref{p1:limits:griesmer} excludes dimension $t$ under the
stated strict inequality.  At critical length, $1/\log2<3/2$,
so $t=2$ applies.  The assertion for every smaller subcritical
window follows by including it in a window of length
$\lfloor(1-\varepsilon/2)\log N\rfloor$ and projecting.
\end{proof}

\section{Regular windows, pair profiles and compression}
\label{p1:arith:section}

The first correction to the Poisson law comes from two windows whose integer
arguments follow the same rational progression.  The relevant quantity is the
number of square relations, with their affine signs retained.  Counting only
the pairs that support a relation would lose both the size of the correction
and its dependence on the integer length.

Throughout this section, $I_N=[N,2N)\cap\mathbb Z$, $B=L+1$,
$p=2^{-L}$ and $\lambda=Np$, with $|L-\log_2N|\leq C$.
All constants are uniform in this band.  The square-class vector of a positive
integer $n$ is denoted by $v(n)$; its prime coordinates are $v_\ell(n)\bmod2$.
For $V_x=\{x-1,\ldots,x+L-1\}$, let $E_x$ be the space of even subsets of
$V_x$, and let $S_x$ be its image under the square-class map.  Thus $E_x$ has
dimension $L$.  A selection $A\in E_x$ has affine sign
$(-1)^{\ind_{\{x-1\in A\}}}$ for the run-start event $J_x=1$.

For the arithmetic profiles in this section, write
\[
 \rho(I)=|I|L-\dim\sum_{x\in I}S_x,\qquad
 q(I)=\P(J_x=1\text{ for every }x\in I).
\]
Here $\rho$ includes the local kernels. On the regular set it equals
$\rho_{\mathrm{rel}}$; on arbitrary windows the two quantities must be
distinguished. The exact-marginal probability argument uses
$\rho_{\mathrm{rel}}$.
The affine character on the kernel is either trivial or nontrivial.  Accordingly,
with $\eta(I)\in\{0,1\}$ denoting compatibility, finite Fourier inversion gives
\begin{equation}\label{p1:arith:affine}
 q(I)=p^{|I|}\eta(I)2^{\rho(I)}.
\end{equation}
This formula includes incompatible events.  In particular,
$|\eta(I)2^{\rho(I)}-1|\leq2^{\rho(I)}-1$ whenever the individual systems
have full rank.  For a pair, the same inequality holds even before this
restriction, since a zero-dimensional kernel has no compatibility obstruction.

\subsection{The regular set and the cost of its complement}

For $H\geq2$ put
\[
 K_H(n)=\prod_{\substack{\ell>H\ {\rm prime}\\v_\ell(n)\ {\rm odd}}}\ell.
\]
An integer with $K_H(n)=1$ will be called $H$-defective.  When the diameter of
an interval is less than $H$, every other integer in it has a prime coordinate
which occurs nowhere else in the interval.  Such a coordinate excludes that
integer from every square relation.

\begin{proposition}[Regular set]\label{p1:arith:core}
Let
\[
 G_N=\{x\in I_N:\dim S_x=L\},\qquad Z_N^\circ=\sum_{x\in G_N}J_x.
\]
Then $|I_N\setminus G_N|=N^{o(1)}$, and
\begin{equation}\label{p1:arith:coretransfer}
 d_{\rm TV}(\Law(Z_N),\Law(Z_N^\circ))+
 |\E Z_N-\lambda|+|\E Z_N^\circ-\lambda|
 \ll_C N^{-1+o(1)}.
\end{equation}
More generally, for every deterministic $A\subset I_N$ and every choice of
affine targets on its windows,
\begin{equation}\label{p1:arith:marginalsum}
 \sum_{x\in A}|\P(A_xX=b_x)-p|\leq pN^{o(1)}.
\end{equation}
If the fixed moments of $Z_N$ are uniformly bounded, then, for every fixed
integer $j\geq1$ and every $\varepsilon>0$,
\begin{equation}\label{p1:arith:momenttransfer}
 \big|\E Z_N^j-\E(Z_N^\circ)^j\big|
 \ll_{C,j,\varepsilon}N^{-1+\varepsilon}.
\end{equation}
In particular the second factorial cumulants have the same transfer bound.
\end{proposition}

The proof is given in Section~\ref{p14:comp:regular-transfer}.

\subsection{Sparse hosts and weighted nonaligned pairs}

For separated windows, $|x-y|>L$, a prime larger than $B$ occurs with odd
valuation at most once in either window.  Its equation either pins one
vertex to zero or joins two vertices.  After the pinned components are
removed, each remaining component has one binary degree of freedom.  If
$D(x,y)$ counts the defective vertices and $c(x,y)$ the other unpinned
components, then
\begin{equation}\label{p1:arith:graphbound}
 \rho(x,y)\leq D(x,y)+c(x,y),\qquad D(x,y)=o(B).
\end{equation}
The small prime equations and the two block parities can only reduce this
dimension.

A pair is called aligned if, in one orientation, it satisfies
$bx-ay=h$ for coprime positive $a,b\leq B^3$ and
$|h|\leq(a+b)B$.  Using this slightly enlarged definition includes every
alignment produced by two exact units.  Two different reduced slopes cannot
occur for the same dyadic pair once $N$ is large: distinct slopes are separated
by at least $B^{-6}$, whereas the allowed displacement changes the ratio of
the starts by $O(B^{O(1)}/N)$.

\begin{proposition}[Support and residual mass]\label{p1:arith:hosts}
For every $\varepsilon>0$,
\begin{align}
 \#\{(x,y)\in I_N^2:|x-y|>L,\ \rho(x,y)>0\}
   &\ll_{C,\varepsilon}N^{1+\varepsilon},
       \label{p1:arith:hostbound}\\
 \sum_{\substack{x,y\in I_N,\ |x-y|>L\\(x,y)\ {\rm nonaligned}}}
       (2^{\rho(x,y)}-1)
   &\ll_{C,\varepsilon}N^{1+\varepsilon}.
       \label{p1:arith:nonaligned}
\end{align}
\end{proposition}

The elementary proof in Section~\ref{p14:comp:sparse-hosts} first gives
the sufficient bound $N^{6/5+\varepsilon}$ in both displays.
The stronger bounds stated here are completed in
Section~\ref{p14:comp:confinement}, using the conditional half-count
and dense-pair confinement. That later strengthening is not an input
to either of those arguments; the elementary bounds suffice for the
earlier pair-profile calculation.

\subsection{Good edges, compression, and one additional window}

Let $\mathcal E_N$ consist of the unordered compatible dependent pairs in
the channels $2:3$ and $3:4$ for which the distinct normalized values have private
prime coordinates above the fixed threshold $H$.  Write
$q_e=\P(J_x=J_y=1)$ for $e=\{x,y\}$ and
$\beta_N=\sum_{e\in\mathcal E_N}q_e$.  The family is deterministic.

\begin{corollary}[The pair input for the expansion]\label{p1:arith:edgefamily}
One has $|\mathcal E_N|=O_C(NB)$ and, for an edge in channel $a:b$,
\[
 \rho(e)\leq L/b+O(1),\qquad q_e\leq p^2 2^{L/b+O(1)}.
\]
Moreover,
\begin{align}
 2\beta_N&=\alpha_N+O_{C,\varepsilon}(N^{-4/5+\varepsilon}),
    \label{p1:arith:edgemass}\\
 \sum_{\substack{x,y\in G_N,\ x\ne y\\\{x,y\}\notin\mathcal E_N}}
   |\E[(J_x-p)(J_y-p)]|
 &\ll_{C,\varepsilon}N^{-4/5+\varepsilon}+B/N.
    \label{p1:arith:badpairs}
\end{align}
In particular $\beta_N\asymp_C LN^{-2/3}$.
\end{corollary}

The proof is given in Section~\ref{p14:comp:good-edge-mass}.

\begin{lemma}[Exact compression of a good edge]\label{p1:arith:compression}
For a good edge in channel $a:b$, the joint homogeneous event space is the
injective square-class image of the even-selection space of
\[
 U_e=bV_x\cup aV_y,
\]
where repeated values are included only once.  In particular its rank is
\begin{equation}\label{p1:arith:compressedrank}
 \dim(S_x+S_y)=|U_e|-1\geq(2-1/b)L-O(1).
\end{equation}
After the endpoint offsets are fixed, $U_e$ is a subset of an interval of
length $O(B)$ depending on one integer translation parameter.  There are
only $B^{O(1)}$ offset patterns.
\end{lemma}

\begin{proof}
Multiplying every integer in a window by the same constant does not change
the square class of an even selection.  The two even-selection spaces on
$bV_x$ and $aV_y$ therefore map to the original event spaces.  They intersect
on at least one normalized value: dependence in the good family requires
at least two exact units.  The sum of the even-selection spaces of two
intersecting finite sets is the even-selection space of their union.  Its
square-class map is injective, because every distinct value in $U_e$ has a
private prime.  There are at most $L/b+O(1)$ repeated values, which proves
\eqref{p1:arith:compressedrank}.
\end{proof}

\subsection{Pair profiles and the regular-set estimates}
\label{p14:comp:pair-profiles}

This section supplies the estimates used in Section~\ref{p1:arith:section}.
The regular-set transfer is used for the explicit channel formulas and for
the independent fixed-moment argument. The scalar reconstruction with exact marginals
does not discard these exceptional windows.

\subsubsection{Regular-set transfer}
\label{p14:comp:regular-transfer}

\begin{proof}[Proof of Proposition~\ref{p1:arith:core}]
The one-window estimates proved in Lemma~\ref{p1:arith:defects} give
$m_B(x)=O_C(B/\log B)$ uniformly, and only $N^{o(1)}$ windows contain two
$B$-defective integers.  A nonzero relative relation is an even nonempty
selection.  Private prime coordinates therefore force it to use at least two
defects.  Its dimension is at most $m_B(x)$.  Consequently
\[
 \sum_{x\in I_N}(2^{L-\dim S_x}-1)=N^{o(1)}.
\]
Fourier inversion proves \eqref{p1:arith:marginalsum}.  The sum of the
probabilities of active discarded starts is at most $pN^{o(1)}$; the coupling
using the original prime signs proves the total-variation assertion.  On $G_N$
the marginal is exactly $p$, giving both assertions about the mean.

For the last statement, let $D=\{Z_N\ne Z_N^\circ\}$.  Since
$0\leq Z_N^\circ\leq Z_N$, H\"older's inequality gives, for any fixed $s>1$,
\[
 \E\big[Z_N^j\ind_D\big]
 \leq(\E Z_N^{js})^{1/s}\P(D)^{1-1/s}.
\]
Choose a sufficiently large integer $s$, and then use the fixed-moment bound.
This last step is used only after that bound has been established; a small
coupling error alone would not justify a variance transfer.
\end{proof}

\subsubsection{Sparse hosts and weighted residual mass}
\label{p14:comp:sparse-hosts}

\begin{proof}[The elementary bounds preceding Proposition~\ref{p1:arith:hosts}]
A relative relation that is internal to one window contributes at most
$N^{1+o(1)}$ hosts, by Proposition~\ref{p1:arith:core}.  Otherwise it selects
at least two vertices in each window.  Put $T=N^{3/5}$.  If all selected
kernels are at most $T$, each window contains two small kernels.  The estimate
\begin{equation}\label{p1:arith:twokernelused}
 \#\{x\in I_N:\#\{n\in V_x:K_B(n)\leq N^\beta\}\geq2\}
   \ll_{C,\beta,\varepsilon}N^{\max(\beta,7/12)+\varepsilon}
\end{equation}
proved in Lemma~\ref{p1:arith:twokernel} gives $N^{6/5+\varepsilon}$
choices.  If one selected kernel exceeds $T$, Lemma~\ref{p1:arith:anchor}
gives
$N^{3/2+o(1)}T^{-1/2+\tau}$, for every fixed $\tau>0$.
Choose $\tau$ sufficiently small.

For the weighted assertion, first restrict to $c(x,y)<\eta B$.
Equation~\eqref{p1:arith:graphbound} bounds the weight by
$2^{\eta B+o(B)}$; choose $\eta$ after the desired error exponent.
The complementary sector has total weight $O_{C,\eta,\varepsilon}(N^{1+\varepsilon})$
by Lemma~\ref{p1:arith:dense}.  The latter estimate uses the component
equations themselves, rather than just their support: many small components
put the pair on a multiquadratic surface, and its low-degree curves are either
aligned or absent from the dyadic region.
This proves both bounds with exponent $6/5+\varepsilon$, which is all
that the pair-profile proof below uses. The exponent $1+\varepsilon$
in the revised statement is proved later in
Section~\ref{p14:comp:confinement}; no late confinement estimate is
being inferred from this elementary calculation.
\end{proof}

\subsubsection{The complete pair profile}
\label{p14:comp:complete-profile}

\begin{proof}[Proof of Theorem~\ref{p1:arith:pairs}]
For the channel $2:3$, either orientation permits
$N/2\leq t<2N/3$, up to $O(B)$ endpoint changes.  For $3:4$ the corresponding
interval is $N/3\leq t<N/2$.  Both intervals have length $N/6+O(B)$.
The two orientations therefore give $N/3$ times the finite sums~\eqref{p1:arith:S23}--\eqref{p1:arith:S34}.
Translations near a boundary contribute $O(B^3 2^{L/b})$.

For either fixed channel choose $H$ a sufficiently large fixed multiple of
$B$ and normalize the values to $bV_x\cup aV_y$.  Its diameter is $O(B)$.
If its distinct values are all nondefective at level $H$, each has a private
prime and the only relations before normalization are the even selections
of exact units.  Lemma~\ref{p1:arith:defects} shows that the exceptional
channel pairs number $N^{1/2+o(1)}$.  Lemma~\ref{p1:arith:alignedrank} bounds
their nullity by $L/b+o(L)$.  Replacing the rational kernel by the full
arithmetic kernel consequently costs at most
$N^{1/2+1/b+o(1)}$, for either the positive or the signed sum.

There are $N B^{O(1)}$ aligned hosts altogether.  The slope of height two
forces both starts within $O(B)$ of the dyadic endpoints; its mass is
$N^{1/2+o(1)}$.  Height one has no exact unit in separated windows.
The only reduced slopes of heights three and four that occur in the interior
are $2:3$ and $3:4$.  Every remaining channel has height at least five and
nullity at most $L/5+o(L)$, again by Lemma~\ref{p1:arith:alignedrank}; its
total contribution is $N^{6/5+o(1)}$. The elementary version just
proved controls the nonaligned sector at the same sufficient scale.
The inequality following
\eqref{p1:arith:affine} permits exactly the same error estimates for the signed
sum.

At distances $1,\ldots,L-1$, two run starts are incompatible.  At distance
$L$, their edge systems form a tree on an interval of diameter $2L$;
Lemma~\ref{p1:arith:defects}, at threshold $2L+1$, bounds its nullity by
$o(L)$.  Hence the entire contact band changes the second factorial moment
by $O(N^{-1+o(1)})$.  Multiplying \eqref{p1:arith:signedprofile} by $p^2$,
and using $\mu_N-\lambda=O(N^{-1+o(1)})$, proves
\eqref{p1:arith:cumulantexpansion}.  Finally
$2^{(L-r)/b}=2^{-r/b}(N/\lambda)^{1/b}$ in
\eqref{p1:arith:S23}--\eqref{p1:arith:S34} gives the two equivalents.
\end{proof}

\subsubsection{The good-edge mass}
\label{p14:comp:good-edge-mass}

\begin{proof}[Proof of Corollary~\ref{p1:arith:edgefamily}]
Each start has $O(B)$ possible partners in a fixed channel.  The rational
kernel has dimension one less than the number of exact units when that
number is positive, giving the rank bound.  All pairs excluded from the good
family have precisely the error mass estimated in the proof of
Theorem~\ref{p1:arith:pairs}, together with the contact band.
For good compatible pairs the centered contribution is $q_e-p^2$.
Since $p^2|\mathcal E_N|=O(B/N)$, replacing it by $q_e$ has the stated cost.
The asymptotic follows from \eqref{p1:arith:leadingphase}.
\end{proof}

\section{Coefficient budgets, coordinate restrictions, and fixed channels}
\label{p1:arith:supplement}

The first two tools below do not depend on the critical-window scaling.
They control, respectively, the small-prime coefficients of selected
values and the repetition of coordinate forms in a binary relation space.
We then give the extension estimates for any fixed rational channel.
In that part, the channel and every finite family of channels are fixed
before \(N\) tends to infinity.

\subsection{A deterministic budget for the small-prime part}

For a positive integer \(n\), write
\[
 u_B(n)=\frac{\sf(n)}{K_B(n)}
       =\prod_{\substack{\ell\leq B\ {\rm prime}\\v_\ell(n)\ {\rm odd}}}\ell.
\]

\begin{lemma}[A small-prime coefficient budget]
\label{p1:arith:smallpart-budget}
Let \(V\) be any interval of \(B\geq2\) consecutive positive integers.
Then
\[
 \sum_{n\in V}\log u_B(n)\leq B\log B+O(B),
\]
with an absolute constant independent of the position of \(V\).
For every fixed \(A>0\), at most
\[
 \bigl(A^{-1}+O_A(1/\log B)\bigr)B
\]
of its values satisfy \(u_B(n)>B^A\).
\end{lemma}

\begin{proof}
Dropping the parity condition gives
\[
 \sum_{n\in V}\log u_B(n)
 \leq\sum_{\ell\leq B}
       \left(\left\lfloor\frac B\ell\right\rfloor+1\right)\log\ell
 \leq\log(B!)+\sum_{\ell\leq B}\log\ell.
\]
Here the sums are over primes.  Legendre's formula gives the second
inequality, and the elementary Chebyshev bound makes the last sum
\(O(B)\).  Finally \(\log(B!)\leq B\log B\).
Each value counted in the last assertion contributes more than
\(A\log B\) to the nonnegative sum.
\end{proof}

\subsection{Regularising coordinate forms by independent restrictions}

\begin{lemma}[Coordinate regularisation]
\label{p1:arith:coordinate-regularisation}
Let \(R\subset\F_2^V\) have dimension \(r\), put \(n=|V|\), and let
\(\ell_v\in R^*\) be the coordinate forms.  Suppose that \(s\) distinct
nonzero forms occur among them.  For integers \(K,d\geq1\), there is
\(D\subset V\) such that
\[
 R'=\{x\in R:x_v=0\text{ for every }v\in D\},\qquad
 \operatorname{codim}_R R'=|D|
 \leq\frac{n}{K+1}+\frac{s-r}{d+1},
\]
and the restricted coordinate forms have the following properties:
\begin{enumerate}
 \item every nonzero form has multiplicity at most \(K\);
 \item every nonzero form \(\ell\) has at most \(d\) unordered
 decompositions \(\ell=a+b\), where \(a,b\) are distinct nonzero
 coordinate forms present on \(R'\).
\end{enumerate}
Coordinates whose restricted forms vanish may then be removed without
any additional loss of dimension.
\end{lemma}

\begin{proof}
The coordinate forms span \(R^*\), and their restrictions continue to
span the dual of every subspace encountered below.
At an intermediate stage let \(S\) be the set of distinct nonzero forms
and let \(r_0\) be their rank.  Setting a present nonzero form \(\ell\)
equal to zero reduces the dimension by one and replaces the forms by
their images modulo \(\langle\ell\rangle\).
The form \(\ell\) disappears.  All other collisions are exactly the
disjoint unordered pairs \(\{a,a+\ell\}\subset S\).
If there are \(t(\ell)\) such pairs, then
\[
 |S_{\rm new}|=|S|-1-t(\ell),\qquad
 (|S|-r_0)_{\rm new}=|S|-r_0-t(\ell).
\]
Thus the nonnegative potential \(|S|-r_0\) never increases.

If a form has multiplicity greater than \(K\), set it equal to zero.
This permanently kills at least \(K+1\) previously nonzero coordinates.
There are at most \(n/(K+1)\) such steps, since these sets of killed
coordinates are disjoint.
When the multiplicity condition holds but a form has more than \(d\)
decompositions, set that form equal to zero instead.
Such a step decreases the potential by at least \(d+1\), so there are
at most \((s-r)/(d+1)\) of these steps.
Each step decreases the dimension, and the procedure therefore ends
with both required properties.

At every step select one coordinate carrying the form just killed.
Its restriction was nonzero before that step, so its original coordinate
form is independent of the previously selected forms.
The selected coordinates constitute \(D\), and consequently
\(\operatorname{codim}_R R'=|D|\).
\end{proof}

\begin{corollary}[Constraints meeting three blocks]
\label{p1:arith:ternary-degree}
Suppose \(V\) is partitioned into three blocks and each row of a family
of binary constraints annihilating \(R\) has at most one occurrence in
each block.  Apply Lemma~\ref{p1:arith:coordinate-regularisation} and
delete the coordinates whose forms on \(R'\) are zero.
Every remaining row has weight zero, two, or three.
A row of weight two joins equal nonzero forms.
A row of weight three has three distinct nonzero forms \(a,b,c\) with
\(a+b+c=0\).

The connected components formed by the rows of weight two have at most
\(K\) vertices.  After repeated rows with the same support are identified,
the number of ternary rows incident to any vertex is at most \(2dK^2\).
\end{corollary}

\begin{proof}
The sum of the forms on a row is zero, since that row annihilates \(R'\).
A row of weight one is therefore impossible.  At weight two its forms
are equal.  At weight three a repeated form would force the third form
to be zero, which has already been excluded.
Binary components stay inside a class of equal forms, of size at most
\(K\).  At a vertex of form \(\ell\), a ternary row chooses one of at
most \(d\) decompositions \(\ell=a+b\), then the other two coordinates
from classes of size at most \(K\).  Allowing their two assignments to
the remaining blocks gives the asserted \(2dK^2\) bound.
\end{proof}

\begin{remark}[Order of restrictions]
If some coordinates must first be killed for an arithmetic reason, do
this before applying the regularisation lemma.  A further restriction
after regularisation can identify previously distinct forms and destroy
both bounds.  The lemma is an existence statement about a subspace;
its proof does not enumerate possible relation spaces or histories of
restrictions.
\end{remark}

\subsection{A finite rank bound for every fixed channel}

Fix coprime integers \(a,b\) with
\[
 b\geq3,\qquad b/2<a<b.
\]
Let \(\mathcal G_{a:b}\) be the symmetric family of ordered separated
pairs in this channel with at least two exact units and with a private
prime coordinate on every distinct normalized value in
\(bV_x\cup aV_y\), above a fixed threshold \(H_{a,b}=C_{a,b}B\).
Choose the constant large enough for the fixed normalized widths.
For \(\alpha=(x,y)\) put
\[
 q_\alpha=\P(J_x=J_y=1),\qquad
 M_{a:b}=\sum_{\alpha\in\mathcal G_{a:b}}q_\alpha.
\]
Pairs of probability zero remain in the family and are omitted from
conditional expressions.  The private-prime condition makes the
relative kernel exactly the canonical even-selection kernel.

\begin{lemma}[Mass of a fixed channel]
\label{p1:arith:fixed-channel-mass}
With \(S_{a,b}(L)\) as defined before
\eqref{p1:arith:channelidentity}, and
\(w_{a,b}=2(2a-b)/(ab)\), one has
\[
 M_{a:b}=p^2Nw_{a,b}S_{a,b}(L)
          +O_{a,b,C,\varepsilon}(N^{-1+\varepsilon}).
\]
In particular \(M_{a:b}\asymp_{a,b,C}L N^{-1+1/b}\).
\end{lemma}

\begin{proof}
In either orientation the canonical parameter satisfies
\(N/a\leq t<2N/b\), up to fixed multiples of \(B\) at the endpoints.
The two orientations therefore supply \(Nw_{a,b}\) translations per
choice of the within-window placements.
The diameter and sign calculation giving
\eqref{p1:arith:channelidentity} applies for this fixed \(a,b\).

Removing the normalized defective pairs costs
\(N^{-3/2+1/b+o(1)}\): there are \(N^{1/2+o(1)}\) such hosts,
their nullity is at most \(L/b+o(L)\), and their weights include \(p^2\).
Endpoint errors are smaller.
On the retained dependent pairs the signed kernel contribution is
\(q_\alpha-p^2\).  Adding back \(p^2\) costs \(O_{a,b}(p^2NB)\),
because each start has \(O_{a,b}(B)\) possible partners.
This proves the displayed formula.
Its leading term is positive and of order \(L N^{-1+1/b}\), by the
finite identity, uniformly in the critical band.
\end{proof}

Define the finite, explicitly computable number
\begin{equation}\label{p1:arith:gamma-fixed-channel}
 \gamma_{a:b}=
 \max\left(
 \left\{\frac1b\right\}\cup
 \left\{\frac{(c,a)+(c,b)-1}{c}:
 \begin{array}{l}
 1\leq c\leq b(a+b-1),\ d\geq1,\ (c,d)=1,\\
 b/2<c/d<2a,\quad c\nmid a,\quad c\nmid b
 \end{array}\right\}\right).
\end{equation}
All variables in the second set are integers.

\begin{lemma}[Additional rank in a fixed channel]
\label{p1:arith:fixed-channel-rank}
One has \(\gamma_{a:b}\leq2/3\).
Apart from \(B^{O_{a,b}(1)}\) source pairs at the dyadic endpoints,
every aligned target \(z\ne x,y\) compatible with a source
\((x,y)\in\mathcal G_{a:b}\) satisfies
\[
 \delta_{x,y}(z):=
 L-\dim\frac{S_x+S_y+S_z}{S_x+S_y}
 \leq\gamma_{a:b}L+o_{a,b,C}(L).
\]
This definition includes any internal rank deficiency of the new window.
The bound remains true when the prime signs of \(a,b\) are included in
the old information.
\end{lemma}

\begin{proof}
The matching calculation before the two channel specializations in
the proof of Lemma~\ref{p1:arith:palmrank} applies to any fixed coprime
\(b/2<a<b\). Write \(x=at-i_0\), \(y=bt-j_0\), and an aligned target as
\(z=(ct+h)/d\), with \((c,d)=1\) and polynomially bounded data.
Away from the stated \(B^{O(1)}\) endpoint sources, dyadic positions
and rational separation give \(b/2<c/d<2a\).
Its residual estimate and \eqref{p1:arith:matchdensity} bound the loss
by the displayed matching count plus \(o(L)\), also after exposing
the prime bits of \(a,b\). Only matches to true old values are counted.

Suppose \(c\nmid a\) and \(c\nmid b\), and put \(g=(c,a)\), \(h_1=(c,b)\).
These numbers are coprime and \(gh_1\mid c\).
If one equals one, the other is a proper divisor of \(c\), giving
density at most \(1/2\).
Otherwise \(g,h_1\geq2\) and
\[
 \frac{g+h_1-1}{c}
 \leq\frac1g+\frac1{h_1}-\frac1{gh_1}\leq\frac23.
\]
The last maximum occurs at the smallest coprime pair \(\{2,3\}\).
When \(c>b(a+b-1)\), the density is less than \(1/b\).
All other nonphysical fractions are included in
\eqref{p1:arith:gamma-fixed-channel}.

If \(c\mid a\), a proper divisor has \(c\leq a/2<b/2\), which is
impossible here; thus \(c=a,d=1\).
Similarly \(c\mid b\) leaves only \(c=b,d=1\).
These are the physical fractions reproducing one old family.
Compatibility gives distance at least \(L\) from that source, so the
two true windows share at most one value.
Matches to the other old family have steps \(a,b\) in intervals of
width \(B\), and number at most \(B/b+O(1)\).
This proves the rank bound in these cases as well.
\end{proof}

\begin{proposition}[Palm mean for a fixed channel]
\label{p1:arith:fixed-channel-palm}
Put
\[
 \eta_{a:b}=\min\{17/24,1-\gamma_{a:b}\}\geq1/3.
\]
Then, with the sum over \(z\in I_N\setminus\{x,y\}\),
\[
 R_{a:b}:=
 \frac1{M_{a:b}}\sum_{\alpha=(x,y)\in\mathcal G_{a:b}}q_\alpha
 \sum_z\bigl(\P(J_z=1\mid J_x=J_y=1)-p\bigr)_+
 \ll_{a,b,C,\varepsilon}N^{-\eta_{a:b}+\varepsilon}.
\]
Moreover
\[
 \frac1{M_{a:b}}\sum_{\alpha=(x,y)\in\mathcal G_{a:b}}q_\alpha
 \E[Z_N-2\mid J_x=J_y=1]
 =\lambda+
 O_{a,b,C,\varepsilon}
 \bigl(N^{-\min(\eta_{a:b},1/2)+\varepsilon}\bigr).
\]
These bounds are not asserted to be optimal, or uniform in growing
channel height.
\end{proposition}

\begin{proof}
The source probability is \(O_{a,b,C}(p^2 2^{L/b})\).
For the compressed old interval choose a fixed enclosing radius \(DB\).
Use this same radius in the alignment test and the complementary
aligned-target sector; the large-prime cutoff is chosen accordingly.
The nonaligned asymmetric estimate
in Lemma~\ref{p1:arith:asymmetric}, with the fixed larger widths and
\(B^{O_{a,b}(1)}\) patterns, bounds the total positive excess by
\[
 p^3 2^{L/b}N^{31/24+\varepsilon'}.
\]
Division by \(M_{a:b}\asymp NLp^2 2^{L/b}\) gives
\(N^{-17/24+\varepsilon}\).

Each source has \(B^{O_{a,b}(1)}\) aligned targets.
Lemma~\ref{p1:arith:fixed-channel-rank} bounds their positive conditional
excess by \(pN^{\gamma_{a:b}+o(1)}\) per target.
The exceptional endpoint sources have total weight
\(B^{O(1)}p^2 2^{L/b}\).
Even bounding every conditional probability by one, their aligned
contribution after division by \(M_{a:b}\) is \(N^{-1+o(1)}\).
This proves the first assertion, including all new windows.

For the mean, Proposition~\ref{p1:arith:fixed-branching} with two
exposed source windows leaves at most \(N^{1/2+o(1)}\) exceptional
targets for each source.
Outside them the new relative vector is uniform and independent of
the old values, so its conditional probability is exactly \(p\).
The total negative deviation is therefore at most \(pN^{1/2+o(1)}\).
Combining it with the positive estimate and the removal of the two
sources, which costs \(2p\), proves the assertion.
\end{proof}

\subsection{The ternary mass generated by a finite family of pairs}

\begin{corollary}[Triples containing a good pair]
\label{p1:arith:finite-family-triples}
Let \(\mathcal F\) be a nonempty finite fixed family of admissible
channels, and set
\[
 M_{\mathcal F}=\sum_{a:b\in\mathcal F}M_{a:b},\qquad
 \nu_{\mathcal F}=
 \min\{1/2,\min_{a:b\in\mathcal F}\eta_{a:b}\}.
\]
The sum of \(q(\{x,y,z\})\) over all ordered triples of distinct starts
containing at least one good pair from this family is
\[
 3\lambda M_{\mathcal F}
 +O_{\mathcal F,C,\varepsilon}
    (M_{\mathcal F}N^{-\nu_{\mathcal F}+\varepsilon}).
\]
In particular, for fixed \(Q\geq5\), the triples containing a good
pair of height \(5\leq b\leq Q\) have total mass
\(O_{Q,C,\varepsilon}(N^{-4/5+\varepsilon})\).
\end{corollary}

\begin{proof}
Choose which two positions of an ordered triple form the designated
pair.  For each of the three choices,
Proposition~\ref{p1:arith:fixed-channel-palm} gives
\(\lambda M_{\mathcal F}
 +O(M_{\mathcal F}N^{-\nu_{\mathcal F}+\varepsilon})\).
The pair orientations are already included in \(M_{\mathcal F}\).

This designated-pair sum counts a triple once for each good pair that
it contains.  If the third window is independent of all old values
of the designated pair, it cannot form a dependent good pair with
either source.
Every overcount therefore has its third start in the exceptional set
of Proposition~\ref{p1:arith:fixed-branching}.
For each designated source, the conditional mass of this set is at most
\[
 pN^{1/2+o(1)}
 +\sum_z\bigl(\P(J_z=1\mid J_x=J_y=1)-p\bigr)_+.
\]
Its weighted average is
\(O_{\mathcal F,C,\varepsilon}(N^{-\nu_{\mathcal F}+\varepsilon})\).
This bounds the entire overcount, since a triple has at most three pairs.
The finite channel families are disjoint for large \(N\), by the separation
of distinct reduced slopes.
Finally, Lemma~\ref{p1:arith:fixed-channel-mass} gives
\(M_{\mathcal F}\ll_{Q,C}L N^{-4/5}\) for heights between five and \(Q\).
\end{proof}

The last corollary concerns the part of the third moment containing a
good pair.  It makes no assertion about the primitive remainder or about
a family whose heights grow with \(N\).

\section{Fixed sources, primitive families, and fixed moments}
\label{p1:fixed:section}

The boundary estimate will use large families, but its finitely
many small sizes require stronger arithmetic input. We establish
that input first. All numbers of sources and all moment orders
in this section are fixed before \(N\) tends to infinity.

For a family \(I\) of windows, let \(R(I)\) be the kernel
of the sum map on the effective spaces and put \(\rho_{\mathrm{rel}}(I)=\dim R(I)\).
For \(s\) fixed sources \(\boldsymbol x=(x_1,\ldots,x_s)\) and a
new centre \(z\), write
\begin{equation}
 \delta_z=\dim R(\boldsymbol x,z)-\dim R(\boldsymbol x)
          =\dim\operatorname{pr}_z R(\boldsymbol x,z).
 \label{p1:fixed:delta}
\end{equation}
If the prescribed affine events at the sources and target are
jointly compatible, their conditional probability is
\(p_z2^{\delta_z}\); it is zero otherwise. The same formula applies
to homogeneous prescriptions. The proofs on regular windows and their
effective-space extension in Section~\ref{p13:exact:section} establish
the following inputs without using a distributional approximation.

\subsection{Regularizing the coordinate labels}

The following linear-algebra lemma gives control of every short
circuit of coordinate labels, including repeated labels.

\begin{lemma}[Disjoint recovery]
\label{p1:fixed:recovery}
Let \(R\subseteq\F_2^V\), \(n=|V|\), and let
\(\ell_v\in R^*\) be its coordinate forms. For fixed integers
\(d\ge1\) and \(t\ge2\), there is a subspace \(R'\subseteq R\)
with
\begin{equation}
 \codim_R R'\le 2n t^{-1/d}
 \label{p1:fixed:recovery-cost}
\end{equation}
such that no nonzero \(a\in(R')^*\) has \(t\) representations
\[
 a=\sum_{v\in A_i}\ell_v|_{R'},\qquad
 1\le |A_i|\le d,
\]
by pairwise disjoint subsets \(A_1,\ldots,A_t\) of \(V\).
Each nonzero coordinate label occurs at most \(K=t-1\) times.
For \(1\le j\le d\), a nonzero label has at most
\(j!t^{j-1}\) representations as a sum of \(j\) distinct
linearly independent labels.
\end{lemma}

\begin{proof}
Start with \(W=0\subset R^*\). Whenever \(R^*/W\) has a
nonzero class with \(t\) such disjoint recovery sets, record
those sets and adjoin one representative \(\alpha_i\) of the
class to \(W\). Each step increases \(\dim W\) by one. Fix the
entire resulting sequence of \(m\) steps.

Select each coordinate independently with probability
\(u\in(0,1)\), obtaining \(A\subseteq V\). At step \(i\),
declare success if one of its recorded recovery sets is
contained in \(A\). On success,
\(\alpha_i\in\langle\ell_v:v\in A\rangle+W_{i-1}\).
The failure probability is at most \((1-u^d)^t\), since the
recorded sets at that step are disjoint. For each realization,
\[
 m\le |A|+\#\{\hbox{failed steps}\}.
\]
Taking expectations and choosing \(u=t^{-1/d}\) gives
\[
 m\le \frac{nu}{1-(1-u^d)^t}\le2nt^{-1/d}.
\]
The annihilator \(R'=W^\perp\) has the stated codimension
and satisfies the stopping condition.

The multiplicity bound follows by using singleton recovery sets.
To count independent \(j\)-term representations of a nonzero
\(a\), take a maximal disjoint family of their label supports.
It has fewer than \(t\) members. Its union has at most
\(j(t-1)\) labels and meets every representation. Removing
one of these labels reduces to a \((j-1)\)-term independent
representation of a nonzero vector: the removed label cannot
equal \(a\), because the remaining independent labels would
then sum to zero. Induction from \(j=1\) proves the last bound.
\end{proof}

\subsection{Uniformly few targets of large rank loss}

\begin{proposition}[Large rank loss after fixed sources]
\label{p1:fixed:targets}
For every fixed \(s\ge1\) and \(\eta,\varepsilon>0\),
\begin{equation}
 \sup_{x_1,\ldots,x_s\ {\rm distinct}}
 \#\{z\in I_N\setminus\{x_1,\ldots,x_s\}:
                   \delta_z\ge\eta L\}
       \ll_{s,C,\eta,\varepsilon}N^\varepsilon .
 \label{p1:fixed:targets-bound}
\end{equation}
The sources may be dependent or overlapping.
\end{proposition}

\noindent The complete proof is given in Section~\ref{p14:comp:fixed-targets}.

\begin{proposition}[Conditional sums and propagation]
\label{p1:fixed:propagation}
For every fixed \(s\ge1\) and \(\varepsilon>0\), uniformly
over compatible prescribed affine events at \(s\) distinct
sources,
\begin{equation}
 \sum_{z\notin\{x_1,\ldots,x_s\}}
 \P(J_z=1\mid J_{x_1}=\cdots=J_{x_s}=1)
       \ll_{s,C,\varepsilon}N^\varepsilon .
 \label{p1:fixed:conditional}
\end{equation}
If a family of ordered \(s\)-tuples has total positive joint mass \(W_{s,N}\),
the mass of its extensions to ordered distinct \(r\)-tuples,
for fixed \(r\ge s\), is
\begin{equation}
 W_{s\to r,N}\ll_{r,C,\varepsilon}N^\varepsilon W_{s,N}.
 \label{p1:fixed:propagate}
\end{equation}
Both \eqref{p1:fixed:conditional} and \eqref{p1:fixed:propagate}
also hold for homogeneous prescriptions.
For the original run-start events, the mass of fixed \(r\)-tuples
containing a local defect or a compatible contact is
\(O_{r,C,\varepsilon}(N^{-1+\varepsilon})\).
\end{proposition}

\begin{proof}
For \(\delta_z<\eta L\), the conditional sum is at most
\(2Np2^{\eta L}\ll_C N^\eta\). For
\(\delta_z\ge\eta L\), Proposition~\ref{p1:fixed:targets}
counts \(O(N^{\varepsilon/2})\) targets, each of conditional
probability at most one. Take \(\eta=\varepsilon/2\).
The proof uses only the rank loss and compatibility, so
it applies unchanged to homogeneous prescriptions.
For \(r=s\), \eqref{p1:fixed:propagate} is immediate.
For \(r>s\), iterating with margin \(\varepsilon/(r-s)\)
proves the bound. Allowing a seed at any positions
in the ordered tuple multiplies the estimate by a constant
depending on \(r\).

For the original run-start events, the local and contact seeds have positive masses
\(N^{-1+o(1)}\), by the regular-core estimates in
Section~\ref{p1:arith:section}. Contacts at distance
strictly less than \(L\) have zero joint probability.
Propagate the remaining seeds to obtain the last claim.
\end{proof}

\subsection{The correction to every fixed moment}

\begin{theorem}[Fixed factorial moments]
\label{p1:fixed:moments}
For every fixed integer \(r\ge2\) and every
\(\varepsilon>0\),
\begin{equation}
 \E(Z_N)_r
   =\mu_N^r+\binom r2\mu_N^{r-2}\alpha_N
       +O_{r,C,\varepsilon}(N^{-4/5+\varepsilon}).
 \label{p1:fixed:moment-expansion}
\end{equation}
Equivalently, one may use \(\lambda_N\) and
\(a_N=\E(Z_N)_2-\lambda_N^2\).
All fixed ordinary moments are bounded. More precisely,
with \(T_r(u)=\E[\Pois(u)^r]\),
\begin{equation}
 \E Z_N^r
    =T_r(\mu_N)+\frac{\alpha_N}{2}T_r''(\mu_N)
       +O_{r,C,\varepsilon}(N^{-4/5+\varepsilon}).
 \label{p1:fixed:ordinary}
\end{equation}
For every fixed \(r\ge3\), the \(r\)-th factorial
cumulant is \(O_{r,C,\varepsilon}(N^{-4/5+\varepsilon})\).
\end{theorem}

This first estimate is proved independently of the law approximation.
Its bounded-moment conclusion is used in the sharp lower bound of
Theorem~\ref{p13:lower:optimal} in the article.
After that reconstruction, Corollary~\ref{p13:optimal:weighted}
improves the scalar moment remainders to
\(O_{r,C,\varepsilon}(N^{-4/3+\varepsilon})\) when the exact
parameters are retained.

\noindent The complete proof is given in Section~\ref{p14:comp:fixed-moments}.

For \(r\ge2\), the first discrepancy in
\eqref{p1:fixed:moment-expansion} has the exact scale
\(L N^{-2/3}\), by \eqref{p1:eq:alpha-leading}.
The theorem fixes \(r\) first. Its proof does not
allow \(r\) to grow like \(\log N/\log\log N\).
The uniform certificate tools in Section~\ref{p14:cert:section} and the
large-order reconstruction in Section~\ref{p13:transfer:section}
supply that separate input.

\subsection{Fixed-source geometry and the independent moment proof}
\label{p14:comp:fixed}

The statements of the fixed-source estimates and the fixed-moment theorem
are in Section~\ref{p1:fixed:section}. This section supplies the geometric
count and the positive classification used in their proofs. The original
window estimates below use the regular-set convention $p=2^{-L}$;
Section~\ref{p13:exact:section} gives their extension to effective spaces.
The moment proof is independent of the reconstruction of the complete law.

\subsubsection{Uniformly few targets of large rank loss}

We first record the one-parameter geometric estimate in the
precise form needed here.

\begin{lemma}[Several disjoint square equations]
\label{p1:fixed:curve}
Fix \(K,A,D_0>0\) and \(\varepsilon>0\).
There is a fixed integer \(j\) such that the following holds.
Let \(P_1,\ldots,P_j\) be nonconstant products of distinct
linear factors \(Z+u\), of degrees at most \(K\), with
\(|u|\le D_0B\). Suppose their root lists are pairwise disjoint,
and let \(0<|D_\nu|\le N^A\) be integers. Then
\[
 \#\{z\asymp N:
       w_\nu^2=D_\nu P_\nu(z)\ (1\le\nu\le j)
       \text{ for some integers }w_\nu\}
       \ll_{K,A,D_0,\varepsilon}N^\varepsilon .
\]
The constants are uniform in the displayed coefficients and
offsets.
\end{lemma}

\begin{proof}
The square classes of the functions \(D_\nu P_\nu(Z)\) are
geometrically independent: a root of \(P_\nu\) has odd
valuation in that class and even valuation in every other
class. Thus the resulting curve is geometrically integral
and has degree \(2^j\) over the \(Z\)-line.

Choose an integer \(D\ge(K+A)/2\). Give \(T,S\) degree one
and each \(W_\nu\) degree \(D\), and use the equations
\[
 W_\nu^2
   =D_\nu S^{2D-\deg P_\nu}
       \prod_{u\in P_\nu}(T+uS).
\]
The graded ring is free of rank \(2^j\) over \(\mathbb Q[T,S]\);
its generic localization is a field. Its \(D\)-th Veronese
ring is generated in degree one by the monomials in \(T,S\)
of degree \(D\) and the \(W_\nu\). The corresponding
projective curve has degree \(D2^j\), since its hyperplane
bundle is the pullback of \(\mathcal O_{\mathbb P^1}(D)\).
On \(S=1\), the coordinates are integral and have height
\(O_{K,D}(N^D)\).

Pila's uniform curve estimate
\cite[Theorem~A]{pila1995} bounds their number by
\[
 O_{K,A,j,\varepsilon'}
 \bigl((N^D)^{1/(D2^j)+\varepsilon'}\bigr)
       =O(N^{2^{-j}+D\varepsilon'}).
\]
Choose \(j\) and then \(\varepsilon'\) to put this exponent
below \(\varepsilon\). Both choices precede \(N\).
\end{proof}

\begin{lemma}[A product certificate with fixed sources]
\label{p1:fixed:CRT}
Fix \(s,k\ge1\). Uniformly over sources
\(x_1,\ldots,x_s\in I_N\), the number of centres \(z\in I_N\)
for which there are pairwise coprime \(G_1,\ldots,G_k>1\)
satisfying
\[
 G_i\mid x_{a_i}+u_i,\qquad G_i\mid z+w_i,\qquad
 \prod_iG_i>N,
 \quad u_i,w_i\in\{-1,\ldots,L-1\},
\]
is \(O_{s,k,C,\varepsilon}(N^\varepsilon)\) for every
\(\varepsilon>0\).
\end{lemma}

\begin{proof}
There are \((sB)^kB^k=N^{o(1)}\) choices of positions.
For fixed positions, the product \(Q=\prod_iG_i\) divides
\(\prod_i(x_{a_i}+u_i)\le(3N)^k\). Its divisors and their
ordered factorizations into \(k\) factors have
\(N^{o(1)}\) possibilities. Coprimality fixes one residue
class for \(z\) modulo \(Q>N\), hence at most one centre
in \(I_N\). This counts the certificate without requiring
the groups to be fixed in advance.
\end{proof}

\subsubsection{Proof of Proposition~\ref{p1:fixed:targets}}
\label{p14:comp:fixed-targets}

\begin{proof}
Take \(H=D_0B\), with fixed \(D_0>1\). A prime exceeding
\(H\) has at most one occurrence of odd valuation in each
window. Apply Lemma~\ref{p1:fixed:recovery} to
\(R(\boldsymbol x,z)\), with \(d=s\), choosing \(t\) so that
the loss of dimension is at most \(\eta L/4\).
The surviving target projection has dimension at least
\(3\eta L/4\). Nonzero labels have multiplicity at most
\(K=t-1\).

For each prime \(q>H\) incident to an active target coordinate
whose label has odd multiplicity in the \(q\)-row, choose a
minimal circuit of distinct labels containing this label.
Such a circuit exists: a minimal zero-sum subset containing
the label cannot contain a proper zero-sum subset, because
it could be removed. Choose incident coordinates for its
other labels. They all belong to sources, because \(q\)
has only one target occurrence. Group primes according to
the selected physical support. These groups are pairwise
coprime. The number of supports through a fixed target
coordinate is at most
\[
 D=\max\left(1,\sum_{j=2}^{s}j!t^{j-1}K^j\right).
\]

Choose the integer \(j\) in Lemma~\ref{p1:fixed:curve}
for degree at most \(K\) and coefficient height
\(N^{A_0+2K+2}\), where
\(\prod_{q\le H}q\le N^{A_0}\).
Choose \(k\) large enough that
\(\theta=KD/k\le1\) and \(j\theta<\varepsilon/4\).
If the product of the \(k\) largest nontrivial groups
exceeds \(N\), Lemma~\ref{p1:fixed:CRT} applies. It remains
to count the complementary case.

Discard from selection the label classes meeting the target
positions of these \(k\) groups. At most \(k\) classes are
discarded; no further restriction of the relation space is
made. Every group incident to a remaining target class
has size at most \(N^{1/k}\).
For such a class \(A\), write
\[
 M_A=\prod_{v\in A\ {\rm at\ sources}} n_v,\qquad
 P_A(Z)=\prod_{v\in A\ {\rm at\ target}}(Z+w_v).
\]
Its squarefree product \(d_A=\sf(M_AP_A(z))\) can be
factored as
\[
 d_A=d_{0,A}d_{1,A}e_A,\qquad
 d_{0,A}\mid\prod_{q\le H}q,\quad
 d_{1,A}\mid M_A,\quad 1\le e_A\le N^\theta .
\]
Indeed, every remaining prime with odd multiplicity and
not dividing \(M_A\) lies in one of at most \(KD\) incident
groups. The choices of \(d_{0,A}\) and \(d_{1,A}\) are
\(N^{o(1)}\), uniformly for fixed source positions.

There are at least \(3\eta L/4-k\) available classes
meeting the target. Select \(j\) of them. Their target
polynomials have simple disjoint roots. After choosing
their positions and coefficients, the equations
\[
 w_\nu^2=d_{A_\nu}M_{A_\nu}P_{A_\nu}(z)
\]
are counted by Lemma~\ref{p1:fixed:curve}.
The positions cost \(B^{O(1)}\), and the coefficients cost
\(N^{j\theta+o(1)}\). The stated choices, with the error
margin split between these factors, give
\eqref{p1:fixed:targets-bound}.
Only the selected positions and coefficients have been
enumerated, not the possible relation spaces or their
regularizations.
\end{proof}
\subsubsection{Primitive families at a fixed order}

A family is \emph{primitive} if it has a nonzero relative
relation and every proper subfamily has none. Its relation
space projects injectively to each block. For original
windows its nullity is consequently at most \(L\).
For the homogeneous prescription define
\[
 W(I)=p^{|I|}2^{\rho(I)}.
\]
This is an actual joint probability, regardless of the
compatibility of the run-start prescriptions. Those have
joint probability either \(W(I)\) or zero.

\begin{corollary}[Primitive families at a fixed order]
\label{p1:fixed:primitive}
For every fixed $r\ge3$ and $\varepsilon>0$, the sum of the homogeneous
weights $p^r2^{\rho(I)}$ over ordered primitive $r$-tuples of separated
regular windows is $O_{r,C,\varepsilon}(N^{-r/2+\varepsilon})$.
The same bound holds for their actual joint mass and absolute centered mass.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{p13:transfer:primitive} on $G_N$, where
$q_0(I)=p^r2^{\rho_{\mathrm{rel}}(I)}$, and multiply by the fixed
ordering factor $r!$. The proposition uses the geometric half-count and
dense-host construction, independently of the moment proof below.
\end{proof}

The proof is homogeneous throughout. It therefore bounds
incompatible configurations as well as compatible ones.
This feature will be needed for centered Fourier coefficients.

\begin{proposition}[Fixed primitive mass after pair compression]
\label{p1:fixed:compressed}
Fix a channel \(a:b\in\{2:3,3:4\}\), and put
\(\kappa_b=2-1/b\). All original starts lie in \(G_N\) and are
distinct and pairwise separated. For every fixed \(r\ge3\) and
\(\varepsilon>0\), the total
homogeneous mass of primitive families consisting of
one exactly compressed pair in this channel and
\(r-1\) further original windows is
\begin{equation}
 O_{r,C,\varepsilon}
       (N^{-\kappa_b+\varepsilon}).
 \label{p1:fixed:compressed-bound}
\end{equation}
For a compressed geometric good pair and just one further original
window with positive relative rank loss, the mass is
\(O_{C,\varepsilon}(N^{-41/30+\varepsilon})\) in either channel.
The affine positive masses satisfy the same bounds.
\end{proposition}

\begin{proof}
Put $t=r-1\ge2$ and fix a compression motif. The compressed block
is the even-selection image of a genuine set of $O(B)$ values of
width $O(B)$; write $r_e$ for its rank.
Use its normalized centre $bx$; it lies above the original target
range and determines the source pair once the motif is fixed.
There are $B^{O(1)}$ motifs and $NB^{O(1)}$ source pairs.
For its homogeneous mass, Lemma~\ref{p1:arith:alignedrank} gives
$q_0(e)=2^{-r_e}\ll N^{-\kappa_b+\varepsilon'}$, including
affine-incompatible sources. Primitivity gives $\rho\le L$ and
the exact homogeneous weight $q_0(e)p^t2^\rho$.

Every primitive family has a nonzero effective projection in each
of its $t+1$ blocks. Theorem~\ref{p13:half:conditional}, with no old
sources, counts at most $N^{(t+1)/2+\varepsilon'}$ hosts,
including the compressed centre. For $t\ge3$, their total mass is
\[
 N^{(t+1)/2+\varepsilon'}N^{-\kappa_b-t+1+\varepsilon'}
   =N^{-\kappa_b+(3-t)/2+2\varepsilon'}
   \le N^{-\kappa_b+2\varepsilon'}.
\]
For $t=2$, the same count on $\rho\le L/4$ gives
$N^{-\kappa_b-1/4+2\varepsilon'}$.
On $\rho\ge L/4$, fix the compressed source image $W$.
Every proper subfamily is direct, so each target is disjoint from
$W$ and the two targets are direct. Lemma~\ref{p13:transfer:dense-targets}
therefore gives conditional homogeneous target mass
$O(N^{-1+\varepsilon'})$; the original targets are regular, so their
homogeneous marginals are exactly $p$.
The source sum is $\sum_e q_0(e)\ll N^{1-\kappa_b+2\varepsilon'}$,
giving total $O(N^{-\kappa_b+3\varepsilon'})$.
Reduce the margins and absorb the motif choices to obtain
\eqref{p1:fixed:compressed-bound}.

The one-target clause is part (2) of
Proposition~\ref{p1:arith:fixed-homogeneous-seeds}.
Original affine joint probabilities are bounded by the homogeneous ones.
\end{proof}

\subsubsection{Proof of Theorem~\ref{p1:fixed:moments}}
\label{p14:comp:fixed-moments}

\begin{proof}
Expand \(\E(Z_N)_r\) over ordered distinct centres.
We describe all configurations removed before evaluating
the two principal classes.

Local defects and contacts have mass \(N^{-1+\varepsilon}\)
after propagation. A dependent separated pair outside
the two retained channels has mass
\(N^{-4/5+\varepsilon}\), also after propagation.
Tuples containing a primitive original subfamily of
size at least three have that same bound, by
Corollary~\ref{p1:fixed:primitive}.
Two distinct good pairs, including pairs sharing a vertex, have
positive seed mass $O_C(L^2N^{-4/3})$ by
Proposition~\ref{p1:arith:fixed-homogeneous-seeds}(3): their union
belongs to the separated raw-edge population counted there, and
its affine mass is bounded by its homogeneous mass. Fixed-order
propagation preserves the required precision.

There remains the case of one good pair with an
additional relation. Compress this pair exactly.
A minimal dependent subfamily of the compressed
system has at least two blocks and contains the
compressed block, unless an original primitive family
has already been removed. Apply
Proposition~\ref{p1:fixed:compressed} to this seed and
then propagate. Each of its exponents exceeds \(4/5\).
This exhausts the dependent residual configurations:
after their removal the spaces are either all direct,
or one good pair is direct from all remaining
singletons.

The support estimate
of Proposition~\ref{p1:arith:fixed-support}, together with
the \(O_r(N^{r-1}B)\) contact tuples, shows that the
number of full-rank tuples is
\[
 N^r+O_{r,C,\varepsilon}(N^{r-4/5+\varepsilon}).
\]
Their joint probability is exactly \(p^r\), and their
contribution is \(\lambda_N^r+O(N^{-4/5+\varepsilon})\).

Let \(A_N\) be the ordered positive mass of good pairs.
The pair calculation gives
\[
 A_N=a_N+O_{C,\varepsilon}(N^{-4/5+\varepsilon}).
\]
Fix one such pair. After any fixed number of already
chosen windows, at most \(N^{1/2+o(1)}\) target centres
are dependent on their relative space, by
Proposition~\ref{p1:arith:fixed-branching}. Thus the number of
ordered direct extensions by \(r-2\) windows is
\[
 N^{r-2}\bigl(1+O_{r,C}(N^{-1/2+o(1)})\bigr),
\]
uniformly in the pair. Their joint weight is
\(q(e)p^{r-2}\). Placing the ordered pair in two of
the \(r\) positions gives contribution
\[
 \binom r2\lambda_N^{r-2}A_N
       +O_{r,C}(A_NN^{-1/2+o(1)}).
\]
Since \(A_N=O_C(LN^{-2/3})\), the last error is
smaller than the stated remainder. The two principal
classes give the formula with \((\lambda_N,a_N)\).
The mean transfer
\(\mu_N-\lambda_N=O(N^{-1+\varepsilon})\) and
\(\alpha_N-a_N=O(N^{-1+\varepsilon})\) give
\eqref{p1:fixed:moment-expansion}.

The Stirling-number identity
\(Z^r=\sum_{j=0}^r\left\{\begin{smallmatrix}r\\j\end{smallmatrix}\right\}(Z)_j\)
proves \eqref{p1:fixed:ordinary} and boundedness.
Finally, to any fixed formal order, the factorial
generating function equals
\[
 e^{\mu_N t}\left(1+\frac{\alpha_Nt^2}{2}\right)
       +O_{\rm coeff}(N^{-4/5+\varepsilon}).
\]
Taking its formal logarithm is legitimate at that
fixed order. Terms quadratic in \(\alpha_N\) are
\(O(N^{-4/3+o(1)})\), which proves the cumulant claim.
\end{proof}

\section{Square products with short selections}
\label{p13:short:section}

The conditional count in the next section must handle a relation
even when none of its selected integers has a large prime kernel.
For selections of at most a small multiple of \(\log\log N\),
we instead count square products through moments. The constants
in this argument are explicit in the selection size; a
fixed-degree result alone would not give the required range.

For a fixed number of unrestricted coordinates, global counts of
tuples whose product is a square were obtained by de~la~Bret\`eche,
Kurlberg, and Shparlinski
\cite[Theorem~2.2 and Corollary~2.4]{bretkurlbergshparlinski2021}.
Here the selections lie in short additive windows, and the ensuing
conditional estimates are uniform in arbitrary fixed source windows
even when the number of selected factors grows with $N$.

The quadratic kernel argument is related to the decomposition
in de la Bret\`eche, Wang, and Xu
\cite[Lemmas~6.2--6.3]{bretwngxu2026}. We give the estimates
needed here, including their dependence on the number and
location of the roots.

Write
\[
 P_A(X)=\prod_{a\in A}(X+a),\qquad
 A\subset[-DB,DB]\cap\Z,
 \qquad 2\le d=|A|\le c\log\log N,
\]
where $d$ is even and $D,c>0$ are fixed.  The interval of summation
has height and length comparable to $N$.

\begin{proposition}[Uniform moments for short split products]
\label{p13:short:moments}
For every fixed even integer \(v\ge2\), with the preceding notation,
\begin{equation}
 \E\left|\sum_{n\asymp N}f(P_A(n))\right|^v
 \le N^{v/2+c[v(v-1)+2]\log2+o(1)}.
 \label{p13:short:moment-bound}
\end{equation}
In particular, for each fixed \(v\) and \(\varepsilon>0\),
one may choose \(c>0\) so that the \(L^v\) norm is
\(O(N^{1/2+\varepsilon})\), uniformly in all the indicated
motifs. The summation interval may have any fixed comparable
length and positive height.
\end{proposition}

The proof, in Section~\ref{p14:comp:short:moments}, pairs the linear
factors into quadratics and controls the common kernel by their
resultant.  In the moment expansion, primes are assigned to the even
subsets of indices on which they occur.  Averaging the exposure order
then gives the exponent $v/2$.  The explicit term
$c[v(v-1)+2]\log2$ is what permits a growing selection size.

\begin{corollary}[Short projections in an old space]
\label{p13:short:old-space}
Fix \(r,s,D\) and \(\varepsilon>0\). Let \(V_{\rm old}\)
be generated by the square classes of all values in \(s\)
fixed blocks of diameter and cardinality \(O_D(B)\).
For a sufficiently small fixed \(c>0\), the number of
lists of \(r\) new centres admitting nonempty even
selections \(A_i\), \(|A_i|\le c\log\log N\), whose
square classes sum to an element of \(V_{\rm old}\), is
\(O_{r,s,D,C,\varepsilon}(N^{r/2+\varepsilon})\),
uniformly in the old blocks.
\end{corollary}

\begin{proof}
For a square class \(u\), let \(\chi_u(f)\) denote its
character, and put \(\Phi_V=\sum_{u\in V}\chi_u\), summing
over distinct classes. Character orthogonality gives
\[
 \Phi_V\ge0,\qquad \E\Phi_V=1,\qquad
 \|\Phi_V\|_a=2^{\dim V(1-1/a)}\quad(a\ge1).
\]
For fixed motifs, with \(X_i=\sum_z f(P_{A_i}(z))\),
the expectation \(\E(\Phi_{V_{\rm old}}\prod_iX_i)\)
counts exactly the required lists. For each list, a unique
old character cancels the new sum if it belongs to the old
space. All terms after expectation are zero or one.

Since \(\dim V_{\rm old}=O_{s,D}(B)\), choose a fixed
\(a>1\) sufficiently close to one that
\(\|\Phi_{V_{\rm old}}\|_a\le N^{\varepsilon'}\).
Next choose a fixed even \(v\ge ra/(a-1)\), and then choose
\(c\) by Proposition~\ref{p13:short:moments}.
H\"older gives
\[
 \left|\E\left(\Phi_{V_{\rm old}}\prod_iX_i\right)\right|
 \le N^{\varepsilon'}\prod_i
       \|X_i\|_{ra/(a-1)}
 \ll N^{r/2+(r+1)\varepsilon'}.
\]
The motifs have
\(\exp(O_{r,D}(c(\log\log N)^2))=N^{o(1)}\) choices.
Choose the internal margins in the stated \(\varepsilon\).
There is no enumeration of the \(2^{\dim V_{\rm old}}\)
old classes.
\end{proof}

\subsection{Short split products: kernels and moment enumeration}
\label{p14:comp:short}

This section proves the short-support moment input from
Section~\ref{p13:short:section}.  The degree is allowed to grow as a
sufficiently small multiple of $\log\log N$; all estimates below
retain that dependence.

\begin{lemma}[A quadratic kernel with a prescribed divisor]
\label{p13:short:quadratic}
Let \(1\le h\le2DB\), where \(D\) is fixed, and \(N\le n\le2N\).
Suppose \(N^\beta\le q=\sf(n(n+h))<2N^\beta\) and a fixed squarefree
integer \(e\) divides \(q\). Put \(\delta=\log e/\log N\).
Uniformly in these data, the number of \(n\) is at most
\[
 N^{c_2(\beta,\delta)+o(1)},\qquad
 c_2(\beta,\delta)=
 \min\{1,\beta-\delta,\max(\beta/2-\delta,1-\beta/2)\}
 \le \tfrac12+\tfrac\beta4-\tfrac\delta2.
\]
Every \(o(1)\) in this lemma is uniform and may be replaced
by an arbitrary fixed positive exponent.
The uncapped minimum without the entry \(1\) also gives a valid
counting exponent.  Its exact comparison with the affine expression
requires \(\beta-2\delta\le2\); the displayed capped comparison is
valid without this additional range restriction.
\end{lemma}

\begin{proof}
For a fixed \(q\), the equation \(n(n+h)=qv^2\) becomes
\((2n+h)^2-4qv^2=h^2\). Lemma~\ref{p1:arith:pell}
gives \(N^{o(1)}\) solutions, uniformly for the polynomial
heights in question. When \(q=1\), factor the difference of
squares instead. Summing over the \(O(1+N^\beta/e)\)
possible kernels gives the first exponent.

For the other estimate, \(v\asymp N^{1-\beta/2}\) and
\(ev^2\mid n(n+h)\). If
\(\rho_h(M)=\#\{a\bmod M:a(a+h)\equiv0\pmod M\}\), then
\[
 \rho_h(\ell^a)
 \le2\ell^{\min(v_\ell(h),\lfloor a/2\rfloor)},\qquad
 \rho_h(M)\le h\,2^{\omega(M)}.
\]
For \(a\le2v_\ell(h)\), a root is divisible by
\(\ell^{\lceil a/2\rceil}\); for larger \(a\), the two
separated roots give the displayed bound. The Chinese
remainder theorem proves the second inequality. Here
\(M=ev^2\le N^{2+o(1)}\), so summing residue classes gives
\[
 N^{o(1)}
 \sum_{v\asymp N^{1-\beta/2}}\left(\frac{N}{ev^2}+1\right)
 \le N^{o(1)}
       \{N^{\beta/2-\delta}+N^{1-\beta/2}\}.
\]
The trivial \(O(N)\) count supplies the entry \(1\) in the
minimum.  If \(\beta-\delta\ge1\), the maximum is
\(\beta/2-\delta\), and the capped exponent is at most
\[
 \min(1,\beta/2-\delta)
 \le \frac{1+\beta/2-\delta}{2}
 =\frac12+\frac\beta4-\frac\delta2.
\]
Otherwise the maximum is \(1-\beta/2\), and the minimum of this
number and \(\beta-\delta\) is at most their average, with the
same affine value.  This proves the exact comparison, including
admissible cases with \(\beta>2\).
\end{proof}

\paragraph{Necessity of the exponent cap.}
In Lemma~\ref{p13:short:quadratic}, the counting exponent is capped:
\[
 c_2(\beta,\delta)
   =\min\{1,\beta-\delta,\max(\beta/2-\delta,1-\beta/2)\}.
\]
Its affine upper bound is then valid for every real $\beta,\delta$.
The uncapped expression still gives a valid counting estimate, but
its exact affine comparison requires $\beta-2\delta\le2$ when
$\delta\ge0$. This restriction is necessary on actual positive-divisor
data: squarefree consecutive $N,N+1$ with $h=e=1$ give
$\beta=\log(N(N+1))/\log N>2$ and $\delta=0$.
The extra entry $1$ is supplied by the trivial $O(N)$ count.

\begin{lemma}[Kernels of a split product]
\label{p13:short:split}
Let
\[
 P_A(X)=\prod_{a\in A}(X+a),\qquad
 A\subset[-DB,DB]\cap\Z,\qquad
 2\le d=|A|\le c\log\log N,
\]
where \(d\) is even and \(D,c>0\) are fixed.
For a fixed squarefree \(e\), the number of \(n\asymp N\)
with \(q=\sf(P_A(n))\asymp N^\beta\) and \(e\mid q\) is at most
\begin{equation}
 N^{1/2+\beta/(2d)-\delta/d+c\log2+o(1)},
 \qquad \delta=\frac{\log e}{\log N}.
 \label{p13:short:split-count}
\end{equation}
For a fixed kernel \(q\), the fibre has at most
\(N^{2c\log2+o(1)}\) elements. All estimates are uniform in \(A\).
\end{lemma}

\begin{proof}
Pair the \(d\) linear factors into \(m=d/2\) quadratics
\(Q_j\), put \(q_j=\sf(Q_j(n))\), and write
\[
 D_A=\prod_{\substack{a,b\in A\\a<b}}|a-b|.
\]
Its logarithm is \(O_D(d^2\log B)=o(\log N)\).
Outside \(D_A\), the \(q_j\) are pairwise coprime, and
\begin{equation}
 \frac{\prod_jq_j}{q}\mid D_A^2.
 \label{p13:short:resultant}
\end{equation}
Indeed, a prime occurring in \(s\) of the \(q_j\) divides at
least \(s\) distinct linear factors. Its exponent in the
quotient is \(2\lfloor s/2\rfloor\), whereas its exponent
in \(D_A^2\) is at least \(2\binom{s}{2}\).

Remove the primes of \(D_A\) from \(e\), obtaining
\(e'=e/\gcd(e,\operatorname{rad}D_A)\).
There is a factorization \(e'=\prod_j e_j\), with
\(e_j\mid q_j\), such that the factors are pairwise coprime.
Set \(\beta_j=\log q_j/\log N\) and
\(\delta_j=\log e_j/\log N\). Then
\[
 \sum_j\beta_j=\beta+o(1),\qquad
 \sum_j\delta_j=\delta+o(1).
\]
For at least one \(j\),
\(\beta_j-2\delta_j\le(\beta-2\delta)/m+o(1)\).
Lemma~\ref{p13:short:quadratic} bounds its quadratic count
by \(N^{1/2+\beta/(2d)-\delta/d+o(1)}\).
We enumerate only that \(j\), the divisor \(e_j\mid e'\),
and its dyadic size. This costs at most
\(m\tau(e')O(\log N)\), not the number of all factorizations
of \(e'\). Since \(e'\le(C_DN)^d\), the product of its distinct
prime factors is at least \(\omega(e')!\). Stirling's estimate
therefore gives
\[
 \omega(e')\le(c+o(1))\log N,\qquad
 \tau(e')\le N^{c\log2+o(1)}.
\]
This proves \eqref{p13:short:split-count}.

For a fixed \(q\), choose two distinct offsets \(a,b\).
Both \(\sf(n+a)\) and \(\sf(n+b)\) divide
\(\operatorname{rad}(qD_A)\), so there are at most
\(4^{\omega(qD_A)}\le N^{2c\log2+o(1)}\) choices.
The effective coefficients \(u,v\) satisfy \(u,v\ll_D N\).
For each such choice,
\(us^2-vt^2=a-b\ne0\) has \(N^{o(1)}\) solutions by
Lemma~\ref{p1:arith:pell}, including its factorizable case.
Thus Pell is applied to coefficients of height \(O(N)\),
even though \(q\) itself may be as large as \(N^{O(d)}\).
\end{proof}

\subsubsection{Proof of Proposition~\ref{p13:short:moments}}
\label{p14:comp:short:moments}

\begin{proof}
The moment counts the tuples for which
\(\prod_iP_A(n_i)\) is a square. Write \(q_i=\sf(P_A(n_i))\).
There is a unique representation
\[
 q_i=\prod_{\substack{S\subseteq\{1,\ldots,v\}\\
                  |S|\ge2\text{ even},\ i\in S}}d_S
\]
with pairwise coprime squarefree \(d_S\). Fix dyadic size
classes for these numbers, and put
\(\alpha_S=\log d_S/\log N\) and
\(\beta_i=\sum_{S\ni i}\alpha_S\).
There are \(N^{o(1)}\) size profiles, since \(v\) is fixed.

Expose \(v-1\) of the integers in a chosen order. Before
exposing \(i\), the product of the \(d_S\) whose sets meet
an earlier index is a prescribed divisor \(e_i\mid q_i\).
If its exponent is \(\delta_i\), Lemma~\ref{p13:short:split}
gives the cost
\[
 N^{1/2+\beta_i/(2d)-\delta_i/d+c\log2+o(1)}.
\]
After choosing \(n_i\), assign the new prime factors of
\(q_i/e_i\) to the at most \(2^{v-1}\) possible sets \(S\).
Their number is at most
\(N^{c(v-1)\log2+o(1)}\); inconsistent assignments are
discarded. Every \(S\) has at least two members, so the last
kernel is now fixed and its fibre costs
\(N^{2c\log2+o(1)}\). The enumeration costs in total at most
\(N^{c[v(v-1)+2]\log2+o(1)}\).

For the remaining exponent, average over orders. A set \(S\)
of size \(a\) has coefficient
\[
 \frac1d\left(1-\frac a2+
               \frac12\ind_{\{\text{last index}\in S\}}\right)
\]
in \(\sum_{i\ne\mathrm{last}}(\beta_i/(2d)-\delta_i/d)\).
Its average is \(d^{-1}(1-a/2+a/(2v))\), which is
\(1/(dv)\) for \(a=2\) and nonpositive for \(a\ge4\).
As \(2\sum_{|S|=2}\alpha_S\le\sum_i\beta_i\le vd+o(1)\),
some order has total exponent at most \(v/2+o(1)\).
The order can depend on the size profile; its \(v!\) choices
do not affect the estimate. This proves
\eqref{p13:short:moment-bound}.
\end{proof}

\section{A half power for each new window}
\label{p13:half:section}

Relations with long selections require a different count.
The useful alternative is concrete: either several large odd
prime kernels determine another centre by congruences, or many
selected values have large smooth parts. Those smooth parts
then determine a rare centre by a modulus larger than \(N\).
Iterating this alternative reaches the square-root scale.

In this section the number of blocks and their widths are
fixed before \(N\). A block consists of distinct integers
in a translate of an interval of diameter \(O_D(B)\);
its values are comparable to \(N\), and its centre varies
in an interval of length \(O_D(N)\).
Repeated values in a normalized block are merged.
These conventions include original windows and the
fixed-width blocks obtained by compressing a rational pair.
Let \(S_z\) denote the image of its even selections.

\begin{theorem}[Conditional full-support count]
\label{p13:half:conditional}
Fix \(r\ge1\), \(s\ge0\), \(D>0\), and \(\varepsilon>0\).
Let \(V_{\rm old}\) be the space generated by all values
in \(s\) fixed source blocks. Uniformly in those sources,
the number of lists of distinct new centres \(z_1,\ldots,z_r\)
such that
\begin{equation}
 u_i\in S_{z_i}\setminus\{0\}\quad(1\le i\le r),
 \qquad \sum_i u_i\in V_{\rm old}
 \label{p13:half:condition}
\end{equation}
for some \(u_i\), is \(O_{r,s,D,C,\varepsilon}(N^{r/2+\varepsilon})\).
The \(u_i\) need not remain nonzero modulo \(V_{\rm old}\).
The source blocks may overlap or be dependent.
\end{theorem}

The condition asks for a nonzero projection in each new
effective space. It imposes neither affine compatibility
nor a separation condition on physical values.

For $H=C_DB$ larger than every block diameter, write
\[
 K_H(n)=\prod_{\substack{\ell>H\\v_\ell(n)\ {\rm odd}}}\ell.
\]
This is the odd prime kernel after the small primes have been removed.

\paragraph{Why the half power appears.}
For a fixed witness, short selections are counted by
Corollary~\ref{p13:short:old-space}.  A long selection either has many
large odd kernels, which determine another centre by congruences, or
has many large smooth parts, whose least common multiple exceeds the
length of the centre interval.  In the second case the centre lies in
a sparse deterministic set.

The complete proof in Section~\ref{p14:comp:half:iteration} iterates
these two alternatives.  At a stage indexed by $x_j\le1/2$, a surviving
source has at most $N^{1-x_{j-1}+o(1)}$ possibilities and its receiver
degree is at most $N^{x_j+o(1)}$.  Removing this source--receiver pair
and applying induction to the other $r-2$ blocks costs
$N^{r/2+x_j-x_{j-1}+o(1)}$.  Small fixed increments and a final
$N^{1/2+o(1)}$ exceptional source set give the theorem.
The induction is simultaneous in every fixed number of old sources,
so adding exposed blocks to that space introduces no dependence
assumption.

\begin{corollary}[Connected and primitive families at fixed order]
\label{p13:half:connected}
For every fixed \(r\ge2\), connected families of \(r\)
original windows have \(O(N^{r/2+\varepsilon})\) hosts.
Their independent mass, and in particular the independent
mass of primitive families, is \(O(N^{-r/2+\varepsilon})\).
\end{corollary}

\begin{proof}
A primitive family has a relation with nonzero projection
in each block, so Theorem~\ref{p13:half:conditional} applies
with no sources.
A connected family contains a minimal dependent subfamily;
expose it first. If \(A\) is the set already exposed,
connectedness implies
\[
 \left(\sum_{i\in A}S_i\right)
 \cap\left(\sum_{j\notin A}S_j\right)\ne\{0\}.
\]
Choose a minimal nonempty subset \(U\) of the complement
whose sum meets the old sum nontrivially.
A nonzero vector in that intersection has a representation
with all projections on \(U\) nonzero, by minimality.
The theorem counts these new blocks by
\(N^{|U|/2+\varepsilon'}\). Continue until the whole
family is exposed.
The group sizes sum to \(r\), and the number of possible
ordered partitions of the index set depends only on \(r\).
Their product count is \(N^{r/2+O_r(\varepsilon')}\).
Multiplying by \(\prod p_x\ll_C N^{-r}\) gives the mass.
\end{proof}

\begin{corollary}[Dependent pairs]
\label{p13:half:pairs}
The number of pairs of blocks with nonzero intersection
of their effective even-selection spaces is
\(O(N^{1+\varepsilon})\), uniformly for fixed logarithmic
widths and fixed normalizations.
\end{corollary}

\begin{proof}
Use Theorem~\ref{p13:half:conditional} with \(r=2,s=0\).
The two equal nonzero classes give the required relation.
\end{proof}

\paragraph{Sharpness and range.}
For \(r=2k\), take \(k\) pairs of adjacent windows,
with the pairs far apart. In each pair select the same
two consecutive values in the overlap. Their square
class is nonzero, since \(n(n+1)\) lies strictly between
\(n^2\) and \((n+1)^2\), and the equal projections cancel.
There are \(\gg N^k\) such lists.
Thus \(r/2\) is optimal for the general full-support
count at even orders. For \(k>1\) these examples can be
decomposable; they make no optimality claim for connected
or primitive subclasses. Every order and width in this
section remains fixed.

\subsection{Conditional half-counts and the certificate iteration}
\label{p14:comp:half}

We prove Theorem~\ref{p13:half:conditional} with its stated uniformity
in arbitrary fixed source blocks.  Blocks and effective spaces have the
meaning specified in Section~\ref{p13:half:section}; in particular,
the nonzero projections are required in the individual new spaces,
not in their quotients by the old space.

\subsubsection{Small kernels and smooth moduli}

Choose \(H=C_DB\) larger than every block diameter, and set
\[
 K_H(n)=\prod_{\substack{\ell>H\\v_\ell(n)\ {\rm odd}}}\ell.
\]
For \(q>0\), let \(\mathcal X_q\) be the set of centres
containing distinct values \(n_1,n_2\) with
\(K_H(n_1)K_H(n_2)\le N^q\).

\begin{lemma}[Two small kernels]
\label{p13:half:small-kernels}
For every fixed \(q>0\) and \(\varepsilon>0\),
\(\#\mathcal X_q\ll_{q,D,C,\varepsilon}N^{q+\varepsilon}\).
\end{lemma}

\begin{proof}
Write \(n_i=c_i k_i a_i^2\), where \(k_i=K_H(n_i)\)
and \(c_i\) is squarefree and supported on primes at most \(H\).
The \(c_i\) have \(2^{2\pi(H)}=N^{o(1)}\) choices, while
the pairs \(k_1k_2\le N^q\) have \(N^{q+o(1)}\) choices.
Fix the two distinct offsets. Their nonzero difference \(h\)
gives
\[
 c_1k_1a_1^2-c_2k_2a_2^2=h.
\]
The effective coefficients are \(O_D(N)\).
Lemma~\ref{p1:arith:pell} gives \(N^{o(1)}\) solutions,
including the factorizable case, and each solution determines
the centre. The \(O_D(B^2)\) offsets are absorbed.
\end{proof}

For \(Y=(\log N)^A\), with fixed \(A\ge2\), write
\[
 n=s_Y(n)a_Y(n)^2K_Y(n).
\]
Here \(s_Y(n)\) is the entire part supported on primes at most
\(Y\); \(a_Y(n)\) contains the halves of the valuations at
larger primes; and \(K_Y(n)\) is their odd squarefree part.

\begin{lemma}[A large smooth modulus]
\label{p13:half:smooth}
Fix \(t\), \(c>0\), and \(A\ge2\).
There is a deterministic set \(\mathcal M_Y\) of centres,
of cardinality \(O(N^{1-1/A+\varepsilon})\), with the
following property. If a selection has more than
\(c\log\log N\) values, its centre lies outside
\(\mathcal X_{1/2}\), and it contains fewer than \(t\)
values with \(K_Y(n)>N^{1/5}\), then its centre belongs
to \(\mathcal M_Y\).
\end{lemma}

\begin{proof}
Outside \(\mathcal X_{1/2}\), at most one value satisfies
\(a_Y(n)^2>N^{3/4+1/100}\): two such values would give
\[
 K_H(n_1)K_H(n_2)
 \le\frac{O_D(N^2)}{a_Y(n_1)^2a_Y(n_2)^2}<N^{1/2}.
\]
Remove this possible value and the at most \(t-1\)
large kernels. For sufficiently large \(N\), select
26 remaining values. Their smooth parts satisfy
\[
 s_i\gg_D N^{1-3/4-1/100-1/5}=N^{1/25}.
\]
Since \(\gcd(s_i,s_j)\le |n_i-n_j|=O_D(B)\),
\[
 \operatorname{lcm}(s_1,\ldots,s_{26})
 \ge\frac{\prod_i s_i}{\prod_{i<j}\gcd(s_i,s_j)}
 \ge N^{26/25-o(1)}>C_1N,
\]
where \(C_1N\) exceeds the length of the centre interval.
Multiply its prime factors, one at a time and with
multiplicity, until the first passage above \(C_1N\).
The resulting smooth modulus satisfies
\[
 C_1N<D_0\le C_1NY,\qquad
 D_0\mid\operatorname{lcm}(s_1,\ldots,s_{26}).
\]
For fixed \(1-1/A<\sigma<1\), Rankin's elementary bound
counts such moduli by
\[
 (C_1NY)^\sigma
       \prod_{\ell\le Y}(1-\ell^{-\sigma})^{-1}
 =N^{\sigma+o(1)}.
\]
Indeed the logarithm of the product is
\(O_\sigma(Y^{1-\sigma})=o(\log N)\).
Assign each maximal prime power of \(D_0\) to one of the
26 offsets on which it occurs. This costs
\(26^{\omega(D_0)}=N^{o(1)}\).
The Chinese remainder theorem determines at most one centre
in its interval, since \(D_0>C_1N\). The offsets themselves
have \(B^{26}=N^{o(1)}\) choices.
Choose \(\sigma\) sufficiently close to \(1-1/A\).
\end{proof}

\subsubsection{Several anchors force a congruence certificate}

\begin{lemma}[Incoming and outgoing certificate counts]
\label{p13:half:saturation}
Suppose a relation in \eqref{p13:half:condition} selects
\(t\) values in one new block whose kernels exceed \(N^b\),
where \(b=1/5\) and \(tb>r+s-1\).
Some other old or new block receives a congruence certificate
whose modulus exceeds a fixed multiple of \(NB\).
For fixed \(r,s,t,A\), the directed graph of these
source--receiver certificates has both incoming and outgoing
degrees at most \(N^{1/A+o(1)}\).
\end{lemma}

\begin{proof}
Represent the old vector by a selection of actual old values;
parity in the old blocks is not required. Together with the
new selections this is a square product.
Primes above \(Y\) cannot occur in two distinct values
of one block. The \(t\) anchor kernels are therefore
pairwise coprime, and their product \(Q\) satisfies
\(Q>N^{tb}\), \(Q\ll_D N^t\).
Assign each prime of \(Q\) to one of its other odd occurrences.
The \(r+s-1\) receiver moduli have product \(Q\).
For sufficiently large \(N\), at least one exceeds \(C_2NB\).

In that modulus keep the primes only up to its first passage
above \(C_2NB\). The retained list has at most
\[
 k=\left\lfloor\frac{\log(C_2NB)}{\log Y}\right\rfloor+1
\]
members. For a fixed source, the \(t\) offsets and a subset
of the \(O_t(\log N/\log Y)\) available primes cost
\(N^{o(1)}\). Assigning their destinations among \(O_D(B)\)
receiver positions costs at most
\(B^k=N^{1/A+o(1)}\). The congruences determine the receiver.

For a fixed receiver, its values contain
\(R=O_D(B\log N/\log Y)\) primes above \(Y\).
Choose at most \(k\) of them and assign each to an anchor:
the number of codes is at most
\[
 B^t\sum_{j\le k}\binom Rj t^j=N^{1/A+o(1)}.
\]
When \(R\ge2k\), use \((k+1)(etR/k)^k\);
when \(R<2k\), use \((1+t)^R=N^{o(1)}\).
The retained modulus again exceeds the source interval.
Forgetting all other primes enlarges the count and does not
remove the original full-support relation from the remaining
blocks.
\end{proof}

\subsubsection{The iteration}
\label{p14:comp:half:iteration}

\begin{proof}[Proof of Theorem~\ref{p13:half:conditional}]
We induct strongly on \(r\), simultaneously for every fixed
number \(s\) of sources. Put \(T_0=1\). The case \(r=1,s=0\)
is empty, since its sole projection is required to be nonzero.
For all other cases, choose
\[
 t=5(r+s-1)+1.
\]
First choose a small fixed step \(\delta>0\) within the
final error margin. Let
\[
 x_0=0,\qquad x_j=\min\{\tfrac12,x_{j-1}+\delta\},
 \qquad A_j=x_j^{-1},\qquad Y_j=(\log N)^{A_j}.
\]
There are \(J=\lceil1/(2\delta)\rceil\) stages.
All these numbers are fixed before \(N\); choose the
internal margins after \(J\).

Corollary~\ref{p13:short:old-space} counts lists possessing
a witness with all new selections short.
For every remaining list choose one witness, without
enumerating it. It has at least one long new selection.
At the start of stage \(j\), every surviving long new
source outside \(\mathcal X_{1/2}\) belongs to a set
of size \(N^{1-x_{j-1}+\varepsilon'}\).
This is trivial for \(j=1\).

If such a source selects \(t\) large \(K_{Y_j}\) kernels,
Lemma~\ref{p13:half:saturation} supplies a receiver.
When the receiver is new, count the source--receiver pair
by \(N^{1-x_{j-1}+x_j+O(\varepsilon')}\).
The other \(r-2\) projections are still nonzero in their
own spaces; their sum belongs to the old space enlarged
by these two fixed blocks. The induction hypothesis counts
them by \(N^{(r-2)/2+\varepsilon'}\).
The total is
\[
 N^{r/2+x_j-x_{j-1}+O(\varepsilon')}
 \le N^{r/2+\delta+O(\varepsilon')}.
\]
If the receiver is old, it is already fixed. The incoming
degree counts the new source by \(N^{x_j+O(\varepsilon')}\).
Adjoin that source to the old space and apply induction
to the \(r-1\) remaining targets. The cost is at most
\[
 N^{x_j+(r-1)/2+O(\varepsilon')}
 \le N^{r/2+O(\varepsilon')}.
\]
Only a fixed number of choices of roles is involved.

Remove all these saturated cases. Every surviving long
selection outside \(\mathcal X_{1/2}\) has fewer than \(t\)
large kernels, and Lemma~\ref{p13:half:smooth} places its
centre in a set of size \(N^{1-x_j+\varepsilon'}\).
This proves the stage invariant.
At the final stage every long source lies in
\(\mathcal X_{1/2}\cup\mathcal M_{Y_J}\), whose size is
\(N^{1/2+\varepsilon'}\).
Fix one such centre and use the induction hypothesis for
the other \(r-1\) targets. This costs
\(N^{1/2+\varepsilon'}N^{(r-1)/2+\varepsilon'}\).

Every application of induction uses fewer targets,
although the fixed number of old sources can increase.
Thus the simultaneous induction is legitimate. Choosing
\(\delta\) and then all internal margins within
\(\varepsilon\) proves the theorem.
\end{proof}

\section{Confining large common divisors}
\label{p13:conf:section}

At small relative rank, the host count already controls
triple probabilities. At macroscopic rank, many large
prime factors must be shared between the windows.
An interpolation argument confines the offsets of these
common divisors to a fixed-degree curve. Unless the pair
has an exact rational alignment, that curve contains too
few offsets to sustain many large groups.

Fix \(H=C_1B\) larger than the diameters and use the odd
kernel \(K_H\) from Section~\ref{p13:half:section}.
For this section, a pair is called aligned if two distinct
offset pairs give the same ratio of true values.
Equivalently, two points \((i,j)\) lie on a line through
\((-x,-y)\). Reducing the ratio bounds its height by
\(O(B)\); the enlarged height-\(B^3\) convention used
elsewhere in the paper includes these alignments.

The confinement lemma, proved in Section~\ref{p14:comp:confinement},
starts from pairwise coprime groups $g_a>N^\tau$ dividing
$x+i_a$ and $y+j_a$.  Determinants of bounded-degree monomials force
their offset points onto an algebraic curve.  Nonlinear components
have $o(B)$ grid points, while a line containing many groups must be
an exact alignment.  After removing these few groups, the surviving
coordinates have small odd kernels and the half-count machinery makes
their centres rare.  The argument never enumerates the auxiliary curve
or a chosen relation subspace.

For each fixed arity, we also use an anchored version:
after coordinate regularization, each active anchor value meets only
a fixed number of minimal prime supports. Confinement removes the
large supports at a cost of $o(B)$ anchor coordinates. Two remaining
small kernels make that centre rare. On a primitive family this
works at every window, giving $N^\varepsilon$ dense hosts and the
fixed-size weights in Proposition~\ref{p13:transfer:primitive}.
The arity and density proportion are fixed before $N$.
The same section completes the stronger pair profile of
Proposition~\ref{p1:arith:hosts} without using that profile as an input.

The two forms needed to partition compatible triples are as follows.
The argument also proves the primitive-triple and dense-pair versions,
Theorem~\ref{p13:conf:dense-primitive} and
Corollary~\ref{p13:conf:dense-pairs}.

\begin{proposition}[Dense triples with weak proper intersections]
\label{p13:conf:near-primitive}
Fix \(\eta>0\) and \(0<\theta<\eta/100\).
Admissible triples satisfying
\[
 \rho_{\mathrm{rel}}(T)\ge\eta B,\qquad
 d_{xy}\le\theta B\quad\text{for every pair}
\]
have \(O_{\eta,\theta,C,\varepsilon}(N^\varepsilon)\)
hosts and total homogeneous mass
\(O(N^{-2+\theta+\varepsilon})\).
\end{proposition}

Its proof is given in Section~\ref{p14:comp:confinement:near}.

\begin{proposition}[A strong nonaligned pair in a triple]
\label{p13:conf:strong-profile}
Fix \(\theta,\sigma,\varepsilon>0\).
Compatible connected triples with a nonaligned pair
of rank at least \(\theta L\), and
\(\rho_{\mathrm{rel}}(T)\le\sigma L\), have total
joint mass
\[
 O_{\theta,\sigma,C,\varepsilon}
       \bigl(N^{-\min\{3/2,\,3-\sigma\}+\varepsilon}\bigr).
\]
\end{proposition}

Its proof is given in Section~\ref{p14:comp:confinement:strong}.

The last proposition preserves the actual conditional
probabilities. Replacing them by independent weights
would lose the large-rank case. What remains is a
pointwise bound on the possible pair ranks and a separate
calculation for rationally aligned triples.

\subsection{Polynomial confinement and dense arithmetic profiles}
\label{p14:comp:confinement}

We use the block and alignment conventions of
Section~\ref{p13:conf:section}. The group argument treats nonaligned
pairs and primitive families at every fixed arity, then proves the
two triple interfaces stated there.

\begin{lemma}[Polynomial confinement of common divisors]
\label{p13:conf:groups}
Fix \(\tau>0\), \(0<\delta<1/2\), and \(C_0>0\).
Let \(x,y\asymp N\), and let pairwise coprime integers
\(g_a>N^\tau\) satisfy
\[
 g_a\mid x+i_a,\quad g_a\mid y+j_a,\qquad
 |i_a|,|j_a|\le C_0B.
\]
Suppose no line through \((-x,-y)\) contains two
distinct points among the \((i_a,j_a)\).
Then their number, with multiplicity, is
\(O_{\tau,\delta,C_0}(B^{1/2+\delta})=o(B)\).
The same estimate holds after points on exact alignments
have been removed.
\end{lemma}

\begin{proof}
Choose a fixed degree \(d\) such that, for
\(M=(d+1)(d+2)/2\), \((M-1)\tau>d\).
Let \(v_d(s,t)\) list the \(M\) monomials of total degree
at most \(d\), including \(1\).
If \(M\) of the vectors \(v_d(i_a,j_a)\) form a basis,
replace each row of that basis in turn by \(v_d(-x,-y)\).
Subtracting the new row from the other rows shows that
the resulting determinant is divisible by the product
of their \(M-1\) pairwise coprime divisors.
Its absolute value is at most
\[
 C_dN^dB^{d(M-1)}<N^{(M-1)\tau}.
\]
All the determinants vanish.
The vector \(v_d(-x,-y)\) would then belong to the
intersection of the \(M\) coordinate hyperplanes of
this basis, which is \(\{0\}\). Its constant coordinate
is one, a contradiction.

Thus a nonzero polynomial \(F(S,T)\) of degree at most
\(d\) vanishes on all the offset points.
For a geometrically integral component of degree at least
two, Pila's uniform estimate
\cite[Theorem~A]{pila1995} gives
\(O_d(B^{1/2+\delta})\) integer points of height \(O(B)\).
A rationally irreducible component that is not geometrically
integral has only \(O_d(1)\) rational points, by intersecting
two conjugate components.

A line through at least two distinct grid points has a
primitive equation \(aS+bT=c\) with
\(|a|,|b|\ll B\), \(|c|\ll B^2\).
Every group on it divides \(ax+by+c\).
This integer is nonzero by the hypothesis, and has size
\(O(NB)\). Coprimality bounds the number of these groups
by \(O_\tau(1)\). A line through only one grid point
needs no separate point count.
Finally, all groups at one point divide its true value
\(x+i_a=O(N)\); their multiplicity is \(O_\tau(1)\).
There are at most \(d\) components. These observations
prove the bound.
\end{proof}

The groups in this lemma can be composite. Only divisibility
and coprimality are used, and the auxiliary curve is not
enumerated. Its degree is chosen after \(\tau\) and before
\(N\).

\paragraph{An anchored small-kernel witness at fixed arity.}
\label{p18:conf:anchored}
Fix integers $r\ge2$, $t\ge2$ and real numbers $\eta,\tau>0$.
Let $M$ be a binary space of physical square relations on $r$ true
windows with centres in $I_N$: its words select an even set in each
window and their total product has even prime valuations.
Write $\ell_v\in M^*$ for the coordinate forms and call a position
active when $\ell_v\ne0$. Designate one window as the anchor.
Assume that:
\begin{itemize}
\item $\dim M\ge\eta L$ and the physical projection into the anchor
is injective;
\item no nonzero form on $M$ has $t$ representations by pairwise
disjoint coordinate sets of size between $1$ and $r-1$;
\item between the anchor and each other block, no two distinct pairs
of active offsets have the same ratio of true values.
\end{itemize}
For every cutoff $H\ge B=L+1$, the anchor then contains two distinct
values $n_1,n_2$ with $K_H(n_i)\le N^{D\tau}$, where
\[
 D=\sum_{j=1}^{r-1}j!(t-1)^{j-1}2^{j(t-1)}.
\]
One threshold, chosen after $r,t,C,\eta,\tau$, precedes the centres,
$M$ and $H$. No injectivity or nonalignment between the other
blocks is assumed.

\begin{proof}
The recovery-exclusion hypothesis gives multiplicity at most $t-1$
for every nonzero coordinate label, by considering singleton recovery
sets. The final counting argument of Lemma~\ref{p1:fixed:recovery}
also bounds the independent $j$-label representations of a nonzero
label by $j!(t-1)^{j-1}$: a maximal disjoint family of their supports
has fewer than $t$ members; its union, of size at most $j(t-1)$,
meets every representation, and induction removes a label. A zero
remaining sum is excluded by independence. Permitting every subset
of the $j$ label fibres gives at most $2^{j(t-1)}$ physical lifts.
Thus at most $D$ physical supports of size at most $r-1$ can
represent a fixed active anchor label.

A prime $\ell>H$ has at most one odd occurrence in each true window.
If it occurs at an active anchor position $v$, its parity row on
$M$ expresses $\ell_v$ as a sum of at most $r-1$ other labels.
Remove zero labels and choose a minimal subrepresentation.
Its labels are distinct, nonzero and independent: otherwise a
nonempty zero-sum subset could be removed without changing the
represented nonzero form. Choose their actual positions in the
prime row. The resulting support $A$ consists of $v$ and positions
in other blocks and uses only active coordinates.

Assign every prime with an active anchor occurrence to one such
support, and let $g_A$ be the product assigned to $A$. Distinct
nontrivial groups are coprime and divide every true value selected
by their support. Every anchor position meets at most $D$ groups,
and its entire odd kernel above $H$ divides their product.
Assign each group to one other block it meets.
For each of the $r-1$ choices, Lemma~\ref{p13:conf:groups} gives
$o(B)$ groups larger than $N^\tau$, with their full multiplicities.
Its no-line hypothesis is exactly the stated active-offset
condition. Equal projected points are covered by the multiplicity
bound in that lemma.

Impose zero only on the anchor positions touched by these large
groups. Each group has a unique anchor position, so the dimension
cost is at most the number of such groups, namely $o(B)$.
A nonzero space remains for large $N$ and its anchor projection
is still injective. A nonzero even projected word uses at least
two positions. Each of those positions was active on the original
space $M$ and met only groups at most $N^\tau$, so its odd kernel
is at most $N^{D\tau}$. The incidence bound is used on $M$ before
erasure; no recovery condition or prime-row classification on the
erased space is assumed.
\end{proof}

\paragraph{Dense primitive hosts and their exact weights.}
\label{p18:conf:fixed-primitive}
For each fixed $r\ge3$, $\eta>0$ and $\varepsilon>0$, primitive
families of $r$ true windows with
$\rho_{\mathrm{rel}}\ge\eta L$ have $O(N^\varepsilon)$ hosts.
Indeed, every effective relation-space projection is injective. Choose
linear sections of the local even-selection maps to lift that space
without increasing its dimension or adding local square kernels.
Lemma~\ref{p1:fixed:recovery}, with $d=r-1$ and $t$ chosen after
$r,\eta$, loses at most $2rB\,t^{-1/(r-1)}\le\eta L/4$ dimensions.
The surviving physical space has dimension at least $3\eta L/4$,
retains all injective projections, and has the required recovery
exclusion. Two exact
units between any pair would give equal nonzero even square classes
in those two blocks: the selected two-value products are nonsquares
by Lemma~\ref{p1:arith:runge}. This contradicts primitivity, since
the pair is a proper subfamily. Thus the active-offset condition
holds for each choice of anchor. Apply the witness with $H=B$ and
density parameter $\eta/2$ at each of the $r$ windows, with the same
fixed constant $D$.
Every centre lies in $\mathcal X_{2D\tau}$.
Lemma~\ref{p13:half:small-kernels} therefore counts at most
$N^{2rD\tau+r\varepsilon'}$ unordered families. Choose $\tau$ and
$\varepsilon'$ after $r,\eta,\varepsilon$ so that this exponent is
at most $\varepsilon$. No auxiliary support or chosen subspace is
enumerated in this last count.

The conversion of this host count to homogeneous probabilities and the
three original weights is given in Proposition~\ref{p13:transfer:primitive}.
That proposition uses the host count proved here, together with the
conditional half-count, and treats the weight comparison at fixed arity.

\begin{theorem}[Dense primitive triples]
\label{p13:conf:dense-primitive}
For fixed \(\eta,\varepsilon>0\), primitive triples of
true windows with \(\rho_{\mathrm{rel}}(T)\ge\eta B\)
have \(O_{\eta,C,\varepsilon}(N^\varepsilon)\) hosts.
Their homogeneous mass is \(O(N^{-2+\varepsilon})\).
The total absolute centered activity of all primitive
triples is \(O(N^{-3/2+\varepsilon})\).
\end{theorem}

\begin{proof}
Apply Proposition~\ref{p13:transfer:primitive} with $r=3$.
The dense condition $\rho_{\mathrm{rel}}(T)\ge\eta B$ implies
$\rho_{\mathrm{rel}}(T)\ge\eta L$, giving the host count and the
homogeneous mass $N^{-2+\varepsilon}$. The global absolute-centered
bound is $N^{-3/2+\varepsilon}$.
\end{proof}

Here homogeneous mass is the sum of the probabilities of the
homogeneous events, with zero right-hand side in place of the affine
start prescription.
It must be distinguished from a weight using the original marginals
$p_x$, which can vanish. For instance, a start at $x=3$ of length
$L=7$ is impossible: the square $4$ forces the common bit on
$3,\ldots,9$ to be zero, and $6=2\cdot3$ then forces the bit at $2$
to be zero, contradicting the left-boundary equation. The corresponding
homogeneous event is compatible and has positive probability.

\begin{corollary}[Dense nonaligned pairs]
\label{p13:conf:dense-pairs}
For fixed \(\eta,\varepsilon>0\), nonaligned pairs
with \(d_{xy}\ge\eta B\) have \(O(N^\varepsilon)\)
hosts.
\end{corollary}

\begin{proof}
Realize their effective relation space with injective
projections. Regularize with
Lemma~\ref{p1:fixed:recovery}, now with \(d=1\),
losing at most \(\eta B/4\).
Every active prime row has two equal labels.
A coordinate belongs to at most \(K=t-1\) active supports.
Confinement bounds the groups above \(N^\tau\) by \(o(B)\).
Kill both endpoints of every such group.
The remaining positive-dimensional space has two active
positions in each block, with kernels at most \(N^{K\tau}\).
The centres lie in \(\mathcal X_{2K\tau}\).
Their count is at most \(N^{4K\tau+2\varepsilon'}\);
choose \(\tau,\varepsilon'\) sufficiently small.
\end{proof}

\paragraph{Completion of the quasi-linear pair profile.}
\label{p18:conf:pair-profile}
We now prove the stronger bounds in Proposition~\ref{p1:arith:hosts},
retaining its full arithmetic nullity
$\rho(x,y)=2L-\dim(S_x+S_y)$.
If both windows are regular, positive $\rho$ is exactly a nonzero
effective intersection; Corollary~\ref{p13:half:pairs} counts these
pairs by $N^{1+\varepsilon'}$. A locally deficient coordinate gives
at most $2N\,|I_N\setminus G_N|=N^{1+o(1)}$ further ordered pairs.
This proves the support bound, even before imposing separation.

For the weighted nonaligned sum, split at
$d_{xy}=\eta L$ with fixed $\eta>0$. Local rigidity gives, uniformly,
\[
 \rho(x,y)=d_{xy}+(L-d_x)+(L-d_y)\le d_{xy}+2,
 \qquad \rho(x,y)\le L+2.
\]
In the low sector, the just proved support bound and
$2^{\eta L+2}\ll_C N^\eta$ give
$N^{1+\eta+\varepsilon'}$. In the high sector,
Corollary~\ref{p13:conf:dense-pairs}, with a smaller fixed density
parameter if necessary to replace $L$ by $B$, gives
$N^{\varepsilon'}$ hosts, each of weight $O_C(N)$.
Choose $\eta,\varepsilon'$ after the final $\varepsilon$.
This proves both assertions with $N^{1+\varepsilon}$ and with a
common threshold before all pairs. Only conditional half-counts,
local rigidity and confinement were used; the pair-profile theorem
and its elementary $6/5$ proof are not inputs to this completion.

\subsubsection{Proof of Proposition~\ref{p13:conf:near-primitive}}
\label{p14:comp:confinement:near}

\begin{proof}
The kernel of each projection of the relation space
has dimension at most \(\theta B\).
Intersect three complements to these kernels.
The resulting subspace loses at most \(3\theta B\)
dimensions and has all projections injective.
Use linear sections of the local even-selection maps to realize
this subspace in physical coordinates, preserving its dimension
and the injectivity of its block projections.

In a given pair, two exact units impose a reduced rational
alignment of height \(O(B)\). Two distinct such alignments
would bound the centres by \(O(B^3)\), which is impossible
at the present scale. The alignment is therefore unique.
If it has \(u\) units, their even-selection space has
dimension \(u-1\); its image loses at most one more
dimension by Lemma~\ref{p1:limits:local-rigidity}.
Thus \(u\le d_{xy}+2\le\theta B+2\).
Kill all the positions of these units in the three pairs,
at a cost of at most \(6\theta B+12\) dimensions.
The remaining space still has macroscopic dimension
and injective projections.

Apply Lemma~\ref{p1:fixed:recovery} with \(d=2\), choosing a fixed
integer \(t\ge2\) such that \(6t^{-1/2}\le\eta/8\).
There are at most \(3B\) physical coordinates, so this regularization
loses at most \(\eta B/8\) further dimensions. Denote the resulting
physical relation space by \(M\). For all sufficiently large \(N\),
\[
 \dim M\ge
 \left(\frac{7\eta}{8}-9\theta\right)B-12
 \ge\frac{\eta L}{2},
\]
since \(\theta<\eta/100\).

Apply the
\hyperref[p18:conf:anchored]{anchored small-kernel witness}
of Section~\ref{p14:comp:confinement} separately to each of the
three windows, using the same space \(M\), the fixed cutoff \(H\),
and density parameter \(\eta/2\).
Its block projections are injective, its coordinate labels satisfy
the recovery exclusion, and its active offsets have no remaining
exact alignments. Let \(D_*=D(3,t)\) be the support-incidence
constant in that witness. Each centre therefore belongs to
\(\mathcal X_{2D_*\tau}\), and
Lemma~\ref{p13:half:small-kernels} bounds the number of triples by
\[
 O\!\left(N^{6D_*\tau+3\varepsilon'}\right).
\]
Choose \(\tau,\varepsilon'>0\) after the requested \(\varepsilon\)
so that \(6D_*\tau+3\varepsilon'\le\varepsilon/2\).
In each application, the incidence bound is used before the final
anchor-coordinate erasure. No auxiliary subspace or deletion
history is enumerated.

Finally,
\(\rho_{\mathrm{rel}}(T)\le d_z+d_{xy}\le L+\theta B\).
The homogeneous weight is at most
\(N^{-2+\theta+o(1)}\). Absorbing the \(o(1)\) in the remaining
exponent margin proves the mass estimate.
\end{proof}

\subsubsection{Proof of Proposition~\ref{p13:conf:strong-profile}}
\label{p14:comp:confinement:strong}

\begin{proof}
Choose the strong pair \(e=\{x,y\}\). Put
\(\delta_z=\dim(S_z\cap(S_x+S_y))
 =\rho_{\mathrm{rel}}(T)-d_{xy}\).
Connectedness gives \(\delta_z>0\), and compatibility gives
\(q(T)=q(e)p_z2^{\delta_z}\).

For \(0<\delta_z<\eta'L\), the conditional count
in Theorem~\ref{p13:half:conditional} gives
\(N^{1/2+\varepsilon'}\) targets of weight at most
\(N^{-1+\eta'+o(1)}\).
Lemma~\ref{p1:arith:dense}, together with
Corollary~\ref{p13:half:pairs} for the independent
part, bounds the total joint mass of strong nonaligned
pairs by \(N^{-1+\varepsilon'}\).
This branch costs \(N^{-3/2+\eta'+O(\varepsilon')}\).

For \(\delta_z\ge\eta'L\), the effective-space form of
Proposition~\ref{p1:fixed:targets}, explained after
\eqref{p13:exact:kappa3}, gives \(N^{\varepsilon'}\)
targets after the fixed pair.
Corollary~\ref{p13:conf:dense-pairs} also gives
\(N^{\varepsilon'}\) source pairs.
Each triple has \(q(T)\ll N^{-3+\sigma+o(1)}\).
Choose \(\eta'\) and the internal margins after
\(\varepsilon\).
\end{proof}

\section{Short square relations and the rank of a pair}
\label{p13:rig:section}

A large intersection of the square-class spaces of two windows
contains many relations, but those relations need not initially have
short support.  We first extract a large subspace with a short basis.
Two independent basis vectors then produce an algebraic curve through
the two window centres.  A resultant argument puts the whole subspace
on one curve, while the relations force many integer points in the
small grid of offsets.  A point count uniform in the degree rules out
this configuration unless the centres lie on a rational alignment.
The distinction between a fixed degree and a growing degree is
essential: the basis supports grow with $L$ throughout the argument.

The combination of resultant elimination and degree-uniform curve
bounds also appears in Shparlinski and Sleiman's work on consecutive
multiplicatively dependent triples
\cite[Theorem~1.1 and Section~3]{shparlinskisleiman2026}.
Here the common curve must accommodate an entire space of square-class
relations and the integer fibres forced by that space in the offset grid.

All estimates in this section are uniform in
$x,y\in I_N$, $|L-\log_2N|\le C$, for fixed $C$, and we put
$B=L+1$.  A logarithm without a subscript is natural.
The conclusion used in the probability argument is
Corollary~\ref{p13:rig:triple}.

\subsection{Square classes on all windows}
\label{p13:rig:notation}

We use the true window
$V_x=\{x-1,x,\ldots,x+L-1\}$, including its left endpoint.
Let $E_x$ be the space of even selections from $V_x$, and let
\[
 \phi_x:E_x\longrightarrow
 \mathbb Q_{>0}^{\times}/\mathbb Q_{>0}^{\times2},
 \qquad I\longmapsto\left[\prod_{n\in I}n\right]
\]
be the square-class map.  Its image is the space $S_x$ already used
above.  Put $d_{xy}=\dim(S_x\cap S_y)$ and, for any finite set of
centres $T$, define the \emph{relative nullity}
\begin{equation}
 \rho_{\rm rel}(T)=\sum_{x\in T}\dim S_x-
                         \dim\left(\sum_{x\in T}S_x\right).
 \label{p13:rig:relative-nullity}
\end{equation}
On the regular set, where every $S_x$ has dimension $L$, this is
the earlier nullity $\rho(T)$.  Formula
\eqref{p13:rig:relative-nullity} also applies to the remaining
windows and separates their local rank defects from dependence
between distinct windows.

A \emph{complete relation} of a pair is a pair of even selections
with the same square class.  We represent its selections by offsets
$I,J\subset\{-1,0,\ldots,L-1\}$ and attach the polynomial
\begin{equation}
 F_w(X,Y)=\prod_{u\in I}(X+u)\prod_{v\in J}(Y+v),
 \qquad w=(I,J).
 \label{p13:rig:word-polynomial}
\end{equation}
Thus $F_w(x,y)$ is an integer square.  The word $w$ is a vector
over $\F_2$; addition means symmetric difference in each block.
The two blocks remain disjoint formal copies even when the actual
windows overlap.  Consequently, independent words give independent
classes of their polynomials in
$\mathbb Q(X,Y)^\times/\mathbb Q(X,Y)^{\times2}$: the factors
$X+u$ and $Y+v$ are distinct irreducible polynomials.

We call $x,y$ \emph{aligned} if there are coprime positive integers
$a,b\le B^3$ such that
\begin{equation}
                   |bx-ay|\le(a+b)B.
 \label{p13:rig:alignment}
\end{equation}
This definition includes nearby centres.  Otherwise they are
nonaligned.  Alignment is a property of the centres; compatibility
of their run events is a separate condition.

\subsection{Extracting short relations}

Primes larger than $10B$ meet each physical block at most once.  Their
parity equations therefore join positions into components; a component
meeting a prime only once is forced to zero.  Local square-product
separation shows that there are only $O_C(B/\log B)$ defective
positions.  Thus the number of free components meeting both blocks is
$d_{xy}+O_C(B/\log B)$; see
Lemmas~\ref{p13:rig:defective} and~\ref{p13:rig:components}.

For medium primes, columns of weight two can be kept as edges of a
graph.  Its short cycles cancel their equations.  Discarding only
columns of weight at least three costs one third of their total
weight, explaining the factor $2/3$ in the following extraction.

\begin{theorem}[A short basis with a controlled loss of dimension]
\label{p13:rig:short-basis}
For every fixed $a\in(0,1)$ there is a subspace $\mathcal K_a$
of complete relations of the pair, with injective projections
onto each physical block and onto the common square class,
such that
\begin{equation}
 \dim\mathcal K_a\ge d_{xy}-\frac23B\log(1/a)
                    -O_{a,C}\!\left(\frac B{\sqrt{\log B}}\right).
 \label{p13:rig:short-dimension}
\end{equation}
It has a basis whose vectors have total physical support at most
\begin{equation}
                    O_{a,C}\!\left(
                         \frac{B^a\log B}{\log\log B}\right).
 \label{p13:rig:short-support}
\end{equation}
Every nonzero vector selects a nonempty even set in each block
and has nonzero common square class.  Neither compatibility nor
nonalignment is assumed.
\end{theorem}

The full extraction proof, including the final small-prime equations
and projection injectivity, is in
Section~\ref{p14:comp:rigidity:short-basis}.

\subsection{One curve for a whole relation space}

Two independent short words first yield a nonzero polynomial through
the window centres.  Proposition~\ref{p13:rig:two-witnesses} constructs
it as the norm of a biquadratic auxiliary function, with degree and
logarithmic height linear in the support size.  Polynomial gcd removal
is performed before specialization, so vanishing at the integer point
does not destroy the norm argument.

The simultaneous step below is stronger than constructing a separate
curve for each word.  Pairwise resultants have quadratic height cost
in the support, independent of the number of basis vectors.

\begin{theorem}[A common curve]
\label{p13:rig:common-curve}
There is an absolute constant $c>0$ with the following property.
Let $V$ be a space of even formal words of dimension $t\ge2$,
with a basis $w_1,\ldots,w_t$ satisfying
$|I_{w_i}|,|J_{w_i}|\le2q_0$, where $1\le q_0\le B$.
Suppose all $F_{w_i}(x,y)$ are integer squares and
$x,y\in[N,2N)$.  If $N>(B+1)^{cq_0^2}$, there is a
primitive irreducible polynomial $C_0\in\Z[X,Y]$, depending
on both variables, such that
\begin{equation}
 C_0(x,y)=0,\qquad \deg C_0\le48q_0,
 \qquad H(C_0)\le(B+1)^{cq_0}.
 \label{p13:rig:common-degree-height}
\end{equation}
In the function field $K_0=\mathbb Q(C_0=0)$, the image of
\[
               V\longrightarrow K_0^\times/K_0^{\times2},
                  \qquad w\longmapsto[F_w]
\]
has dimension at most one.  The constant is independent of $t$.
\end{theorem}

The proof is given in Section~\ref{p14:comp:rigidity:common-curve}.
Its key point is that every norm polynomial must share the same
irreducible factor through $(x,y)$: otherwise a resultant would give
a nonzero polynomial of height $(B+1)^{O(q_0^2)}$ with integer root
$x\ge N$.  Primitivity of the auxiliary coefficients then forces the
functional square-class image to have dimension at most one.

\subsection{Functional squares force integer fibres}

The centres have size $N$, but the next step counts points
in a box of side $O(B)$.  The bridge is that a square
function has even valuation at every point of the normalized
curve.  A simple zero belonging to a selected first-block
offset must therefore be matched by a selected second-block
offset.

\begin{proposition}[Integer fibres in the offset grid]
\label{p13:rig:grid-fibres}
Under the hypotheses of Theorem~\ref{p13:rig:common-curve},
assume both physical projections of $V$ are injective.
Put $D=\deg C_0$, $d_X=\deg_XC_0$, $d_Y=\deg_YC_0$.
For an absolute constant $c$,
\begin{equation}
 \#\{(u,v)\in[-B,B]^2\cap\Z^2:C_0(-u,-v)=0\}
       \ge\max(d_X,d_Y)(t-1-cD^2).
 \label{p13:rig:grid-count}
\end{equation}
A negative right side may be replaced by zero.
\end{proposition}

\begin{proof}
The kernel $V_0$ of the map to functional square classes
has dimension at least $t-1$.  The leading coefficients
and discriminants of $C_0$ in each variable are nonzero
polynomials, of total degree $O(D^2)$ in the remaining
variable.  Exclude the offsets at which one of these
polynomials vanishes.  Requiring the corresponding
coordinates of a word to be zero leaves a subspace $V_1$
of dimension at least $t-1-cD^2$.

Let $\mathcal U_X$ be the union of first-block offsets used
by $V_1$.  Projection injectivity gives
$|\mathcal U_X|\ge\dim V_1$.
For $u\in\mathcal U_X$, select a word containing $X+u$.
The noncritical fibre $X=-u$ has exactly $d_Y$ distinct
affine roots on the geometric normalization.  At each,
$X+u$ has a simple zero and no other first-block factor
vanishes.  The product for the selected word is a square
function, so a selected factor $Y+v$ must vanish there.
Every root is thus an integer $-v$ in the offset interval.
Distinct $u$ give disjoint fibres, proving at least
$d_Y\dim V_1$ grid points.  Interchanging $X,Y$ proves
the bound with $d_X$ as well.
The argument may be performed after extension to
$\mathbb C$ and normalization of the components; geometric
integrality is not required.
\end{proof}

\subsection{The point count at growing degree}

We use the integer-point part of Binyamini--Cluckers--Novikov
\cite[Theorem~2, equation~(27), in the specified author
version]{binyaminicluckersnovikov2024}.

\begin{theorem}[Binyamini--Cluckers--Novikov]
\label{p13:rig:bcn}
For an integral algebraic curve $\mathcal C\subset\mathbb A^n_K$
of degree $D$, where $n>1$ and $K\subset\mathbb C$, there are
a constant $c(n)$ and an absolute constant $\kappa$ such that
\[
 \#\{z\in\mathcal C\cap\Z^n:\max_i|z_i|\le H\}
       \le c(n)D^2H^{1/D}(\log H)^\kappa,
       \qquad H>2.
\]
The constants are independent of the curve's coefficients
and degree.  Integrality over $K$ is sufficient.
\end{theorem}

For curves over $\mathbb Q$, a corresponding affine estimate is also
given by Binyamini, Cluckers, and Kato
\cite[Corollary~8, equation~(23)]{binyaminicluckerskato2025}.
The external theorem above asserts the existence of an absolute
logarithmic exponent. The admissible value $\kappa=17$ is supplied by
the pinned Lean declaration
\href{https://github.com/Vulkin-prog/paper-p1-lean/blob/a1c8092f7e25acf7f3b78283039cfbd69491f88e/PaperP1/Arithmetic/IntegralAffineCurvePointCount.lean}
{\texttt{article\_13\_4}}
in the namespace \texttt{PaperP1.IntegralAffineCurvePointCount}.
Only the existence of a fixed exponent is used below.

\begin{corollary}[Sublinear counts in the offset box]
\label{p13:rig:sublinear-grid}
Fix $0\le a<1/2$ and $c_0>0$. Let $D_{\max}=D_{\max}(B)$
be any fixed degree envelope such that, for every $\delta>0$,
$D_{\max}(B)\le B^{a+\delta}$ for all sufficiently large $B$.
Uniformly for integral plane curves of degree $2\le D\le D_{\max}(B)$,
\[
 \#(\mathcal C\cap[-c_0B,c_0B]^2\cap\Z^2)
 \ll_{c_0}(B^{1/2}+D_{\max}^2)(\log B)^\kappa=o(B).
\]
\end{corollary}

\begin{proof}
Set $H=\max(3,c_0B)$.  The logarithmic derivative of
$u^2H^{1/u}$ is $(2u-\log H)/u^2$, so its maximum on
$[2,M]$, $M\ge2$, is attained at an endpoint.
Put $M'=\max(M,\log H)$. Applying this observation on $[2,M']$,
and using $H^{1/M'}\le e$, gives, for every $2\le D\le M$,
\[
 D^2H^{1/D}
 \le 4H^{1/2}+e(M')^2
 \le4H^{1/2}+e\{M^2+(\log H)^2\}.
\]
The last logarithmic square is absorbed into $B^{1/2}$.
Apply Theorem~\ref{p13:rig:bcn} with $n=2$ and $M=D_{\max}(B)$.
Choose a fixed $\delta>0$ with $2(a+\delta)<1$. Both
$B^{1/2}(\log B)^\kappa$ and
$B^{2(a+\delta)}(\log B)^\kappa$ are $o(B)$.
The threshold is chosen after $c_0,a$, the envelope and the requested
error, and before the curve and its coefficients. No lower growth of
$D_{\max}$ is needed; bounded and polylogarithmic envelopes are included.
\end{proof}

This application uses the theorem's degree-uniform constant.
A bound with an unspecified constant depending on $D$ would
not give the conclusion of Corollary~\ref{p13:rig:sublinear-grid}.

\subsection{Nonaligned pairs have rank less than half a window}

\begin{theorem}[A uniform nonaligned rank bound]
\label{p13:rig:nonaligned}
For every fixed critical band,
\begin{equation}
 \limsup_{N\to\infty}\ 
 \sup_{\substack{x,y\in I_N\\x,y\ {\rm nonaligned}}}
             \frac{d_{xy}}B
       \le\frac23\log2<\frac12.
 \label{p13:rig:nonaligned-bound}
\end{equation}
Compatibility of the two events is not needed.
\end{theorem}

\begin{proof}
Suppose along a sequence that
$d_{xy}\ge((2/3)\log2+\delta)B$ for some fixed
$\delta>0$.  Choose a fixed $a<1/2$, sufficiently close to
$1/2$, that
$(2/3)\log(1/a)<(2/3)\log2+\delta/2$.
Theorem~\ref{p13:rig:short-basis} gives a space $V$
of dimension at least $\delta B/2-o(B)$ with injective
physical projections and a basis whose half-cardinalities
are at most $q_0=B^{a+o(1)}$.  The quantitative bridge to
the common-curve theorem is
\begin{equation}
              q_0^2\log(B+1)=B^{2a+o(1)}=o(B)=o(\log N).
 \label{p13:rig:threshold-bridge}
\end{equation}
Thus Theorem~\ref{p13:rig:common-curve} supplies an
irreducible $C_0$ through $(x,y)$ of degree
$D\le B^{a+o(1)}$ and logarithmic height $o(B)$, with
functional image of dimension at most one.

If $D\ge2$, Proposition~\ref{p13:rig:grid-fibres} gives
at least $\delta B/2-o(B)$ integer points in the offset
box, because $D^2=o(B)$.  Corollary~\ref{p13:rig:sublinear-grid}
gives $o(B)$ points, a contradiction.

If $D=1$, write $C_0=\alpha X+\beta Y+\gamma$.
Both $\alpha,\beta$ are nonzero.  Since
$H(C_0)=\exp(o(B))=N^{o(1)}$ and $x,y\ge N$, they have
opposite signs; otherwise $\gamma$ could not cancel the
two terms.  The line therefore has the form
$X=\lambda Y+\nu$ with $\lambda>0$.
The kernel of the functional-class map has positive
dimension.  Choose a nonzero word in it.  Each selection
is nonempty and even by projection injectivity.  On the
line, the distinct simple roots from the two blocks must
pair, each pairing giving $\nu+u=\lambda v$.
There are at least two pairings, hence
\[
 \lambda=\frac{u_1-u_2}{v_1-v_2}=\frac pq,
 \qquad (p,q)=1,\qquad 1\le p,q\le2B.
\]
Evaluating one pairing at the centres gives
$qx-py=pv-qu$, of absolute value at most $(p+q)B$.
This is an alignment as in \eqref{p13:rig:alignment},
contrary to the assumption.  Both degree cases are
impossible, and $\delta$ was arbitrary.
\end{proof}

The number $(2/3)\log2$ is a sufficient upper threshold
arising from the extraction and degree bounds.  No matching
rank construction is asserted for this constant.

\subsection{Aligned pairs and the exact contact distance}

For an aligned pair the line is already known.  Substitution into it
costs a height linear in the support, so the extraction exponent may
approach one without the quadratic resultant threshold.

\begin{proposition}[Rank on a known alignment]
\label{p13:rig:aligned}
Suppose $bx-ay=h$, where $(a,b)=1$, $1\le a,b\le B^3$,
and $|h|\le(a+b)B$.  For every fixed $\tau\in(0,1)$,
\begin{equation}
 d_{xy}\le\frac B{\max(a,b)}+\frac23B\log(1/\tau)
                    +O_{\tau,C}(B/\sqrt{\log B}).
 \label{p13:rig:aligned-quantitative}
\end{equation}
For distinct compatible centres this implies, uniformly
over aligned pairs,
$d_{xy}\le B/2+o_C(B)$.  If such a pair has an alignment
with $a=b=1$, then $d_{xy}=o_C(B)$.
\end{proposition}

The proof in Section~\ref{p14:comp:rigidity:aligned} counts the matched
linear factors on that line.  At height one, compatibility imposes
$|x-y|\ge L$; distance exactly $L=B-1$ leaves only one shared true
position.  A nonzero even relation needs at least two matches, so this
contact contributes no macroscopic intersection rank.  Thus the bound
includes the minimum compatible separation exactly.

\subsection{Uniform triple nullity and its probabilistic cost}

\begin{corollary}[Triple rank and maximum joint probability]
\label{p13:rig:triple}
Every compatible triple $T$ of distinct centres in the
fixed critical band satisfies
\begin{equation}
                 \rho_{\rm rel}(T)\le\frac32L+o_C(L).
 \label{p13:rig:triple-nullity}
\end{equation}
If any of its pairs is nonaligned, the stronger bound
$\rho_{\rm rel}(T)\le(1+(2/3)\log2)L+o_C(L)$ holds.
In particular, with $q(T)=\E\prod_{x\in T}J_x$,
\begin{equation}
                  \max_{\substack{T\subset I_N\\|T|=3}}q(T)
                            \le N^{-3/2+o_C(1)}.
 \label{p13:rig:max-triple}
\end{equation}
\end{corollary}

\begin{proof}
For three spaces of dimensions at most $L$, the dimension
identity and the intersection bound give
\[
 \begin{split}
 \rho_{\rm rel}(T)
 &=\dim(S_1\cap S_2)+\dim((S_1+S_2)\cap S_3)\\
 &\le L+\dim(S_1\cap S_2).
 \end{split}
\]
Permuting the indices gives
$\rho_{\rm rel}(T)\le L+\min_{i<j}d_{ij}$.
Every pair in a compatible triple is compatible.
Theorem~\ref{p13:rig:nonaligned} and
Proposition~\ref{p13:rig:aligned}, with $B=L+1$, prove
the stated nullity bounds.

For clarity, the passage to probabilities uses exact
affine constraints.  The prime signs induce a uniform
character on each finite square-class space.  The
constraints for $J_x=1$ have classes
$\{x-1,x\}$ and $\{x,x+j\}$, $1\le j<L$, with prescribed
values $-1$ and $+1$ respectively.  These selections span
$E_x$.  Thus an admissible window has
$p_x:=\E J_x=2^{-\dim S_x}$, and a compatible family has
\begin{equation}
 q(T)=2^{-\dim\sum_{x\in T}S_x}
                  =2^{\rho_{\rm rel}(T)}\prod_{x\in T}p_x.
 \label{p13:rig:exact-probability}
\end{equation}
Every local relation is supported on defective positions,
so Lemma~\ref{p13:rig:defective} implies
$L-O_C(B/\log B)\le\dim S_x\le L$.
Consequently $p_x=2^{-L+o_C(L)}$ for admissible windows;
inadmissible windows contribute zero.  Substitution in
\eqref{p13:rig:exact-probability} gives
$q(T)\le2^{-3L/2+o_C(L)}=N^{-3/2+o_C(1)}$ uniformly,
which is \eqref{p13:rig:max-triple}.
\end{proof}

The estimate \eqref{p13:rig:max-triple} is the arithmetic
input needed by the reconstruction from three-window
activities.  Its proof uses the true windows and exact
marginals, so no removal of locally exceptional windows
is required at this stage.

\subsection{The short-basis and common-curve constructions}
\label{p14:comp:rigidity}

The notation is that of Section~\ref{p13:rig:section}.  This section
supplies the complete local estimates, basis extraction, and algebraic
construction used by the main rank argument.  The final
degree-uniform point count and the nonaligned contradiction are proved
in this section.

\subsubsection{Local square relations and defective positions}

For primes larger than the window length, a local square relation
can use only positions having no odd valuation at any such prime.
The next elementary argument bounds those positions without an
admissibility assumption.

\begin{lemma}[A local square threshold]
\label{p13:rig:local-square}
Let $B\ge2$ be an integer, let $I\subset[-B,B]\cap\Z$ have positive even
cardinality $m$, and let $x$ be a positive integer.  If
$x>(B+1)^{5m}$, then $\prod_{a\in I}(x+a)$ is not an integer
square.
\end{lemma}

\begin{proof}
The assumed threshold implies $x\ge2B$.
If the product were a square, Lemma~\ref{p1:arith:runge},
with $R=B$ and $d=m$, would give $x\le(64B)^m$.
For $B\ge2$, we have $64B\le(B+1)^5$.
Thus $x\le(B+1)^{5m}$,
contrary to the hypothesis.
\end{proof}

\begin{lemma}[Few defective positions in every critical window]
\label{p13:rig:defective}
The number of $n\in V_x$ for which
\[
             \prod_{\substack{p>10B\\v_p(n)\ {\rm odd}}}p=1
\]
is $O_C(B/\log B)$, uniformly over all critical windows.
\end{lemma}

\begin{proof}
Apply the local assertion of Lemma~\ref{p1:arith:defects}
with $H=10B$ to $V_x$.
In the critical band its diameter is $O(B)$ and its values
lie in $[N/2,3N]$ for all sufficiently large $N$.
The comparison constants are uniform in $x$.
\end{proof}

We use the elementary bound $\pi(t)\ll t/\log t$.  For
completeness, the product of the primes in $(u,2u]$ divides
$\binom{2u}{u}\le4^u$ for integer $u$; dyadic summation gives
$\vartheta(t)=\sum_{p\le t}\log p\ll t$.  Splitting at
$\sqrt t$ gives the stated bound for $\pi(t)$.

We will also need the elementary prime harmonic estimate
\begin{equation}
 \sum_{B^a<p\le10B}\frac1p
       =\log(1/a)+O_a(1/\log B),\qquad 0<a<1\text{ fixed}.
 \label{p13:rig:mertens}
\end{equation}
Here is a derivation recording its error term.  Chebyshev's bound
above implies $\psi(t)=\sum_{p^j\le t}\log p\ll t$.
The identity
$\log(n!)=\sum_{d\le n}\Lambda(d)\lfloor n/d\rfloor$
then gives $\sum_{d\le t}\Lambda(d)/d=\log t+O(1)$.
The contribution of prime powers with exponent at least two is
bounded, so $A(t)=\sum_{p\le t}(\log p)/p=\log t+O(1)$.
Partial summation yields
\[
 \sum_{p\le t}\frac1p
 =\frac{A(t)}{\log t}+\int_2^t\frac{A(u)}{u(\log u)^2}\,du
 =\log\log t+c_0+O(1/\log t).
\]
The difference at $10B$ and $B^a$ proves
\eqref{p13:rig:mertens}.

\subsubsection{Large primes turn intersections into components}

Construct a graph on the disjoint formal copies of $V_x,V_y$.
A prime $p>10B$ has at most one occurrence of odd valuation
in either block.  If it has two occurrences, join their vertices;
if it has only one, mark that vertex as forced to zero.
The corresponding binary equation says that the endpoints of
an edge have equal coordinates, or that a marked coordinate is
zero.  A component is free when it contains no marked vertex.

\begin{lemma}[Free components]
\label{p13:rig:components}
Let $c$ be the number of free components containing an edge.
Then
\[
                         c=d_{xy}+O_C(B/\log B).
\]
Each such component meets both blocks and is selected in its
entirety or omitted in any solution to the large-prime equations.
\end{lemma}

\begin{proof}
The isolated unmarked vertices are precisely the defective
positions.  Their total number $D_0$ is $O_C(B/\log B)$ by
Lemma~\ref{p13:rig:defective}.  The kernel of the large-prime
equations has dimension $c+D_0$.  Imposing the remaining
prime equations and the two block parities costs at most
$\pi(10B)+2$ dimensions.  If $\mathcal R$ is the space of
complete relations and $k_x=\dim\ker\phi_x$, then the map
taking a relation to its common class gives an exact sequence
with kernel $\ker\phi_x\oplus\ker\phi_y$.  Hence
\[
 c+D_0-\pi(10B)-2\le\dim\mathcal R=k_x+k_y+d_{xy}
                                      \le c+D_0.
\]
A local relation can use only defective positions, so
$k_x+k_y\le D_0$.  These inequalities prove the assertion.
\end{proof}

\subsubsection{Proof of Theorem~\ref{p13:rig:short-basis}}
\label{p14:comp:rigidity:short-basis}

\begin{proof}
\emph{A graph estimate.}
A multigraph with $n$ vertices and $e/n\to\infty$ has a cycle
of length $O(1+\log(n+1)/\log(e/n))$.  Loops and parallel
edges give cycles of length one and two.  Otherwise delete
vertices of degree less than $t=\lfloor e/(2n)\rfloor$.
Not all vertices can disappear, since fewer than $nt\le e/2$
edges would then be deleted.  The remaining graph has minimum
degree at least $t$.  If its girth exceeds $2r+1$, a breadth
first search contains at least
$1+t\sum_{j<r}(t-1)^j$ vertices.  This bounds $r$ and proves
the estimate.

Consequently, when $n\ll B/\log B$ and $e\le B$, the binary
cycle space contains at least $e-O(B/\sqrt{\log B})$
independent cycles of length $O(\log B/\log\log B)$.
Indeed, while at least $B/\sqrt{\log B}$ edges remain,
record a short cycle and delete just one of its edges.
The recorded cycles are independent: the first deleted edge
belongs to no later cycle, and the same argument applies
successively to all deleted edges.

\emph{Medium-prime columns.}
Start with the free nontrivial components of
Lemma~\ref{p13:rig:components}, and discard those with more
than $M=\lfloor\log B\rfloor$ vertices.  This loses at most
$2B/(M+1)$ components.  The remaining number is
$d_{xy}+O_C(B/\log B)$.  Put $z=B^a$.  To each retained
component attach its parity column on the primes $z<p\le10B$,
and let $w_j$ be that column's Hamming weight.  Each nonzero
entry consumes a divisible position, whence
\[
 \sum_j w_j
 \le\sum_{z<p\le10B}\#\{n\in V_x\sqcup V_y:p\mid n\}
 \le2B\sum_{z<p\le10B}\frac1p+2\pi(10B)
 \le2B\log(1/a)+O_a(B/\log B).
\]
Discard only columns of weight at least three.  Their number
is at most one third of this sum, so at least
\[
                 e\ge d_{xy}-\frac23B\log(1/a)
                                   -O_{a,C}(B/\log B)
\]
columns remain.  There is no factor $M$ in this count: it
bounds the number of discarded columns, not their physical size.

Use the primes $z<p\le10B$ and one extra vertex $\infty$
as vertices of a multigraph.  A column of weight two joins its
two primes; a column of weight one joins its prime to $\infty$;
a zero column is a loop at $\infty$.  Its binary incidence
matrix has the same kernel as the parity matrix, because the
row at $\infty$ is the sum of the other rows.  The graph has
$n\le\pi(10B)+1\ll B/\log B$ vertices and $e\le B$ edges.
The preceding graph argument therefore supplies a space
$\mathcal U$ of dimension at least
$e-O(B/\sqrt{\log B})$ with a basis of short cycles.
Each basis vector uses
$O(\log^2 B/\log\log B)$ physical positions.

\emph{Small primes and parity.}
All large and medium primes already cancel on $\mathcal U$.
The primes at most $z$ and the two block parities impose at
most $s=\pi(z)+2\ll_a B^a/\log B+2$ further equations on its
cycle coordinates.  Their kernel is $\mathcal K_a$; since
$s=o(B/\sqrt{\log B})$, it has the dimension in
\eqref{p13:rig:short-dimension}.  A fundamental kernel basis
for a matrix with at most $s$ rows uses at most $s+1$ columns
per vector: express each nonpivot column in terms of pivot
columns.  Thus each resulting vector uses at most $s+1$
short cycles, giving \eqref{p13:rig:short-support}.

Finally, the original free nontrivial components are disjoint
and meet both blocks.  Every nonzero selection of them contains
a component carrying a large prime which occurs once in each
block and in no other component.  Its common square class is
therefore nonzero.  This also proves injectivity of both physical
projections and of the common-class map.  The imposed parity
equations complete the proof.
\end{proof}

\subsubsection{Two relations produce a polynomial of controlled height}

The short basis will have support $B^{a+o(1)}$.  We therefore
need an auxiliary polynomial whose degree and logarithmic
height grow linearly with the support, and a simultaneous
construction whose threshold is quadratic in that support.
The following elementary factor bound will keep the height
under control when common polynomial factors are removed.

\begin{lemma}[Height of a bivariate factor]
\label{p13:rig:factor-height}
Let $P\in\Z[X,Y]\setminus\{0\}$, with partial degrees
$d_X,d_Y$.  Every primitive integer factor $Q$ of $P$, and
the corresponding integer quotient, satisfy
\[
 H(Q)\le2^{d_X+d_Y}\|P\|_2
       \le2^{d_X+d_Y}\sqrt{(d_X+1)(d_Y+1)}\,H(P).
\]
\end{lemma}

\begin{proof}
The multivariate Mahler measure $M(P)$ is multiplicative,
at most $\|P\|_2$, and at least one for a nonzero integer
polynomial.  Jensen's formula in one variable, followed by
the leading coefficient in that variable, proves the last
assertion by iteration.  The one-variable coefficient bound
also iterates: integrating first in $X$ and then in $Y$ gives
\[
 |[X^iY^j]P|\le\binom{d_X}{i}\binom{d_Y}{j}M(P).
\]
Thus $H(Q)\le2^{\deg_XQ+\deg_YQ}M(Q)$; multiplicativity
and $M(P/Q)\ge1$ prove the result.  The quotient has the same
bound, with the integer content handled separately.
\end{proof}

\begin{proposition}[Two complete witnesses]
\label{p13:rig:two-witnesses}
There is an absolute constant $c>0$ with the following property.
Let $u,v$ be independent formal words, even in each block,
with offsets in $[-B,B]$.  For $w=u,v,u+v$, write
$|I_w|=2r_w$, $|J_w|=2s_w$, and assume
$\max(r_w,s_w)\le q$, where $1\le q\le B$.
Suppose that $F_u(x,y)$ and $F_v(x,y)$ are integer squares,
with $x,y\in[N,2N)$.  If $N>(B+1)^{cq}$, there is a
nonzero $R\in\Z[X,Y]$ such that
\begin{equation}
 R(x,y)=0,\qquad
 \deg_XR,\deg_YR\le12q,\qquad \deg R\le24q,
 \qquad H(R)\le(B+1)^{cq}.
 \label{p13:rig:two-polynomial}
\end{equation}
Moreover, $R$ is the norm of a biquadratic auxiliary function
whose four polynomial coefficients have no common nonconstant
factor.
\end{proposition}

\begin{proof}
Set $F_1=F_u$, $F_2=F_v$, $G=\gcd(F_1,F_2)$, with monic
gcd, and $F_3=F_{u+v}=F_1F_2/G^2$.
Formal independence makes
\[
 K=\mathbb Q(X,Y)(W_1,W_2),\qquad W_i^2=F_i,
\]
a degree-four extension.  With $W_0=1$ and
$W_3=W_1W_2/G$, the four $W_\chi$ form a basis.  At the
given integer point use positive square roots.  Then all
$W_\chi(x,y)$ are integers: $F_3(x,y)$ is an integer which
is a rational square, hence an integer square, and
$W_3(x,y)=\sqrt{F_1(x,y)}\sqrt{F_2(x,y)}/G(x,y)$.

\emph{The linear system at infinity.}
Put $r_0=s_0=0$, $k=3q$, and consider
\[
 \mathcal A=\sum_{\chi=0}^3A_\chi(X,Y)W_\chi,
 \qquad \deg_XA_\chi\le k-r_\chi,
 \quad \deg_YA_\chi\le k-s_\chi.
\]
There are
\[
 n=\sum_{\chi=0}^3(k-r_\chi+1)(k-s_\chi+1)
   \ge21q^2+18q+4
\]
unknown coefficients, and $n\le4(3q+1)^2$.
Writing $\xi=1/X$, $\eta=1/Y$, the positive formal branches
are
\[
 W_\chi=X^{r_\chi}Y^{s_\chi}
 \prod_{u\in I_\chi}(1+u\xi)^{1/2}
 \prod_{v\in J_\chi}(1+v\eta)^{1/2}.
\]
Thus $f(\xi,\eta)=\xi^k\eta^k\mathcal A$ is a formal
power series.  Require its coefficients of total degree at
most $2k$ to vanish.  This gives at most
\[
 t=\frac{(2k+1)(2k+2)}2=18q^2+9q+1,
 \qquad n-t\ge3q^2+9q+3,\qquad \frac t{n-t}<6
\]
homogeneous linear equations.

All coefficients required from the binomial series have
denominator dividing $4^{2k}$.  Cauchy's estimate on circles
of radius $(2B)^{-1}$ bounds their numerators, after this
common denominator is cleared, by $(B+1)^{c_0q}$ for an
absolute $c_0$.  An elementary pigeonhole form of Siegel's
lemma yields a nonzero integer solution of height
$(B+1)^{c_1q}$.  Indeed, if the integer matrix has height $A$,
the images of $\{0,\ldots,M\}^n$ take at most
$(2nAM+1)^t$ values.  Choosing
$M=\lceil(3nA)^7\rceil$ makes two images equal, because
$t/(n-t)<6$.  Their difference is a nonzero kernel vector;
$\log n=O(\log B)$ is absorbed in the stated height.

\emph{Primitive coefficients.}
Let $D$ be the primitive polynomial gcd of the four
$A_\chi$, omitting zero coefficients, and write
$A_\chi=DA'_\chi$.  The factor bound
of Lemma~\ref{p13:rig:factor-height} keeps
$H(A'_\chi)\le(B+1)^{O(q)}$.  Write
$a=\deg_XD$, $b=\deg_YD$, $e=\deg D$.  Then
\[
 f=\widetilde D f',\qquad
 \widetilde D=\xi^a\eta^bD(\xi^{-1},\eta^{-1}),\qquad
 f'=\xi^{k-a}\eta^{k-b}\sum_\chi A'_\chi W_\chi.
\]
These are power series, and
$\operatorname{ord}\widetilde D=a+b-e$ for total order.
Since order is additive in the power-series domain,
\begin{equation}
 \operatorname{ord}f'\ge2k+1-a-b+e
                          =(k-a)+(k-b)+e+1.
 \label{p13:rig:primitive-order}
\end{equation}
Thus removing $D$ preserves vanishing beyond the remaining
pole weight.  This is a formal division, never a division
by the possibly zero value $D(x,y)$.  Replace the auxiliary
by its primitive version from now on.

\emph{Integer separation and the norm.}
On the bidisc $|\xi|,|\eta|\le(4B)^{-1}$, the analytic
numerator is bounded by $(B+1)^{O(q)}$.  Cauchy's estimate
and the order of vanishing give, in the comparable range
$x,y\in[N,2N)$,
\begin{equation}
                  |\mathcal A(x,y)|\le
                                   \frac{(B+1)^{c_2q}}N.
 \label{p13:rig:integer-gap}
\end{equation}
To see the power of $N$ explicitly before removing $D$, the
tail of the numerator is bounded by its coefficient bound
times
\[
 \sum_{\ell\ge2k+1}(\ell+1)(4B/N)^\ell
       \ll(k+1)(4B/N)^{2k+1}.
\]
Multiplication by $x^ky^k\le(2N)^{2k}$ gives
\eqref{p13:rig:integer-gap}.  After removing $D$, both pole
weights decrease, and \eqref{p13:rig:primitive-order} gives
the same estimate with the new height bound.

The specialization $\mathcal A(x,y)$ is an integer, so it
vanishes for the stated threshold.  The auxiliary is nonzero
in $K$ by independence of the four characters.  Its norm is
therefore nonzero.  An explicit polynomial expression is
\[
 \begin{split}
 U&=A_0^2+A_1^2F_1-A_2^2F_2-A_3^2F_3,\\
 V&=A_0A_1-A_2A_3(F_2/G),\\
 R&=U^2-4F_1V^2.
 \end{split}
\]
Here $F_2/G$ is a polynomial.  The partial degrees of $U$
are at most $2k$, and those of $V$ are at most
$2k-r_1$, $2k-s_1$.  For the second term in $V$, use
$r_3=r_1+r_2-\deg_XG$ and its $Y$ analogue.
It follows that the partial degrees of $R$ are at most
$4k=12q$.  The coefficient $\ell^1$ norms of all factors
in this formula are $(B+1)^{O(q)}$, which proves the height
bound and completes \eqref{p13:rig:two-polynomial}.
\end{proof}

\subsubsection{Proof of Theorem~\ref{p13:rig:common-curve}}
\label{p14:comp:rigidity:common-curve}

\begin{proof}
For $i<j$, the half-cardinalities of $w_i,w_j,w_i+w_j$
are at most $q=\min(2q_0,B)$, since an even subset of
$[-B,B]\cap\Z$ has size at most $2B$.
Proposition~\ref{p13:rig:two-witnesses} gives a nonzero
polynomial $R_{ij}$ of degree at most $48q_0$ and height
$(B+1)^{O(q_0)}$, vanishing at $(x,y)$ and arising from
an auxiliary with primitive coefficients.
Choose an irreducible primitive factor $C_0$ of $R_{12}$
which vanishes at this point.  The factor-height lemma
preserves its height bound.  If $C_0$ depended on only one
variable, its integer root of size at least $N$ would
contradict Cauchy's root bound.  Thus it depends on both.

If $C_0$ failed to divide some $R_{ij}$, the resultant
$\operatorname{Res}_Y(C_0,R_{ij})$ would be a nonzero integer
polynomial vanishing at $x$.  Its height is
$(B+1)^{O(q_0^2)}$: its Sylvester matrix has size $O(q_0)$,
entries of coefficient norm $(B+1)^{O(q_0)}$, and
$O(q_0)!$ determinant terms.  This again contradicts the
root bound under the stated threshold.  Hence $C_0$ divides
every $R_{ij}$.

No factor $X+u$ or $Y+v$ vanishes identically on this curve,
since $C_0(x,y)=0$ with both coordinates larger than $B$.
The displayed square classes are therefore defined in
$K_0$.  If the classes of $F_{w_i},F_{w_j}$ were independent
there, they would still generate a degree-four field
extension.  Specializing the polynomial norm formula gives
zero, since $C_0\mid R_{ij}$; in a field this forces the
auxiliary to vanish.  Independence of its four characters
would force all four coefficient polynomials to be divisible
by $C_0$, contrary to their primitivity.  Thus the images
of every pair of basis vectors are dependent.  Over $\F_2$
this means that all nonzero images are equal, so the image
has dimension at most one.
\end{proof}

\subsubsection{Proof of Proposition~\ref{p13:rig:aligned}}
\label{p14:comp:rigidity:aligned}

\begin{proof}
Fix $\tau<1$.  Theorem~\ref{p13:rig:short-basis} gives a
space $V=\mathcal K_\tau$ of dimension
\[
 t\ge d_{xy}-\frac23B\log(1/\tau)
                     -O_{\tau,C}(B/\sqrt{\log B}),
\]
with a basis of half-cardinalities at most
$q_0=B^{\tau+o(1)}$.  The case $t<2$ is covered by
the displayed error term.  For $t\ge2$, apply
Proposition~\ref{p13:rig:two-witnesses} to each pair of
basis vectors.  Its threshold holds because
$q_0\log(B+1)=o(B)=o(\log N)$.

Put $\ell(X,Y)=bX-aY-h$.  Every resulting norm polynomial
$R_{ij}$ is divisible by $\ell$.  Otherwise, with
$d_Y=\deg_YR_{ij}$, the nonzero integer polynomial
\[
           a^{d_Y}R_{ij}\left(X,\frac{bX-h}{a}\right)
\]
would vanish at $x$.  Its height is $(B+1)^{O(q_0)}$
since $\max(a,b,|h|)\le2B^4$, contradicting the
integer root bound for $x\ge N$.
The primitive-norm argument in
Theorem~\ref{p13:rig:common-curve} now applies to this
line and shows that the image of $V$ in
$\mathbb Q(\ell=0)^\times/\mathbb Q(\ell=0)^{\times2}$
has dimension at most one.

Let $V_0$ be its kernel, of dimension at least $t-1$.
On the line, $X+u$ and $Y+v$ have the same root precisely when
\begin{equation}
                            h+bu=av.
 \label{p13:rig:line-matching}
\end{equation}
Every word of $V_0$ must pair all its first-block roots
with second-block roots.  The integer solutions of
\eqref{p13:rig:line-matching} advance by $(a,b)$ in two
intervals of $B$ consecutive offsets, so their number $r$
satisfies
\[
                        r\le1+\frac{B-1}{\max(a,b)}.
\]
Injectivity of the physical projection gives
$t-1\le\dim V_0\le r$, proving
\eqref{p13:rig:aligned-quantitative} after absorbing the
bounded terms.

For compatible distinct centres with $\max(a,b)\ge2$,
this gives $d_{xy}\le B/2+(2/3)B\log(1/\tau)+o_{\tau,C}(B)$.
Choose $\tau$ sufficiently close to one after fixing a
desired error margin, then let $N$ tend to infinity.
This order of choices proves the uniform $B/2+o_C(B)$ bound.

For $a=b=1$, compatibility implies $|x-y|\ge L$:
if $x<y<x+L$, the first run makes $f(y-1)=f(y)$,
whereas the second requires their signs to be opposite.
At distance exactly $L=B-1$, the true windows share one
position; at larger distance they are disjoint.  Thus
\eqref{p13:rig:line-matching} has at most one solution.
A nonzero word in $V_0$ would need at least two pairings,
because its selections are nonempty and even.  Consequently
$V_0=0$, $t\le1$, and the dimension estimate followed by
$\tau\uparrow1$ gives $d_{xy}=o_C(B)$.
\end{proof}

\section{Separating compatible triples from cancellations}
\label{p13:activity:section}

A count of hosts does not by itself control their probabilities:
compatibility multiplies an independent weight by
\(2^{\rho_{\mathrm{rel}}}\). For incompatible triples,
however, an exact centered identity removes this multiplier.
The remaining cost is a pair coefficient followed by a
dependent target. We estimate that cost before using signs.

\begin{proposition}[The independent cost of one target after a pair]
\label{p13:activity:deficit}
Define
\[
 D_{2,1}=
 \sum_{\substack{e=\{x,y\}\subseteq\mathcal I_N\\d_{xy}>0}}
 |c(e)|
 \sum_{\substack{z\in\mathcal I_N\setminus e\\
            S_z\cap(S_x+S_y)\ne\{0\}}}p_z.
\]
Then \(D_{2,1}\ll_{C,\varepsilon}N^{-3/2+\varepsilon}\).
\end{proposition}

The proof in Section~\ref{p14:comp:activity:deficit} partitions pairs
into finitely many fixed rational channels, weak pairs, and an
exceptional class.  A fixed-source half-count handles the last two
classes.  For a good channel, exact compression turns the pair and its
target into two logarithmic blocks; their total host count is
$N^{1+\varepsilon}$ and their individual weights give an even smaller
$N^{-5/3+\varepsilon}$ contribution.  This bound uses independent
weight only for the new target, while preserving the pair activity.

\begin{theorem}[Absolute activity of incompatible triples]
\label{p13:activity:incompatible}
For every \(\varepsilon>0\),
\[
 \sum_{\substack{T\subseteq\mathcal I_N,\ |T|=3\\q(T)=0}}
           |c(T)|\ll_{C,\varepsilon}N^{-3/2+\varepsilon}.
\]
Both signs of the centered coefficient are included.
\end{theorem}

\begin{proof}
A decomposable triple has a singleton component, hence
centered coefficient zero. For a connected incompatible
triple, expansion of its product gives exactly
\[
 c(T)=-\prod_{i\in T}p_i
       -\sum_{\substack{e\subset T\\|e|=2}}
                  c(e)\prod_{i\in T\setminus e}p_i.
\]
The first terms have total magnitude
\(O(N^{-3/2+\varepsilon'})\) by
Corollary~\ref{p13:half:connected}.
A direct pair has \(c(e)=0\); for any other pair in a
connected triple the remaining space meets its sum
nontrivially. The pair terms are therefore bounded by
three copies of \(D_{2,1}\).
Proposition~\ref{p13:activity:deficit} concludes.
\end{proof}

\begin{proposition}[The third cumulant and the positive activity]
\label{p13:activity:kappa3}
Every compatible triple has \(c(T)\ge0\), and
\begin{equation}
 \kappa_{3,N}=6K_3^++O_{C,\varepsilon}(N^{-3/2+\varepsilon}),
 \qquad
 A_3=K_3^++O_{C,\varepsilon}(N^{-3/2+\varepsilon}).
 \label{p13:activity:kappa-comparison}
\end{equation}
In the second equality the difference \(A_3-K_3^+\)
is nonnegative.
\end{proposition}

\begin{proof}
Order the pair ranks of a compatible triple as
\(a\ge b\ge c\). Their relation spaces show
\(\rho_{\mathrm{rel}}(T)\ge a+b\), so
\[
 \frac{c(T)}{\prod_{x\in T}p_x}
  =2^{\rho_{\mathrm{rel}}(T)}-2^a-2^b-2^c+2\ge0.
\]
If \(b=0\), this is immediate. Otherwise use
\((2^a-1)(2^b-1)\ge2^c-1\).
The same formula includes the primitive case \(a=b=c=0\).
Decomposable triples again have zero coefficient.

In \eqref{p13:exact:kappa3}, the repeated-index terms
are bounded by \(O(p_*A_2+p_*^2\mu_N)
=O(N^{-5/3+\varepsilon'})\).
Apply Theorem~\ref{p13:activity:incompatible} to the
other triples. This proves both formulas.
\end{proof}

For example, three mutually exclusive events have
\(c(T)=2p_xp_yp_z>0\) despite being incompatible.
Thus it is the absolute estimate for incompatible
triples, rather than an assumption on their sign,
that permits the reduction to \(K_3^+\).

\subsection{Pair partitions and the cost of one dependent target}
\label{p14:comp:activity}

The signed triple identities in Section~\ref{p13:activity:section}
use one quantitative input: the independent target deficit following
a pair.  We first prove the finite partition needed for that estimate.

\begin{lemma}[A finite partition of the pair activity]
\label{p13:activity:pair-partition}
For each fixed \(\eta>0\), dependent pairs can be partitioned
into good pairs from a finite fixed set of rational channels,
a weak class, and an exceptional class, with
\[
 A_{\rm w}\ll_{C,\eta,\varepsilon}N^{-1+\eta+\varepsilon},
 \qquad A_{\rm s}\ll_{C,\eta,\varepsilon}N^{-1+\varepsilon}.
\]
A good pair in a channel \(a:b\), \(b\ge3\), has
\[
 |c(e)|\ll_{a,b,C}N^{-(2-1/b)+o(1)}
\]
and an exact compression into a block of fixed logarithmic
width. Moreover \(A_2\ll_{C,\varepsilon}N^{-2/3+\varepsilon}\).
\end{lemma}

\begin{proof}
Choose \(Q\) with \(1/(Q+1)<\eta/2\), and retain the
channels \(3\le b\le Q\), \(b/2<a<b\), \((a,b)=1\).
Lemma~\ref{p1:arith:alignedrank} bounds the rank in all
larger aligned channels by \(L/(Q+1)+o(L)\).
Put these pairs, nonaligned pairs of rank at most a
sufficiently small fixed fraction of \(\eta L\), and
affinely incompatible pairs in the weak class.
Their coefficients have magnitude at most
\(N^{-2+\eta+o(1)}\).
Corollary~\ref{p13:half:pairs} counts their dependent hosts
by \(N^{1+\varepsilon'}\), proving the weak bound.

Nonaligned pairs of macroscopic rank have total activity
\(O(N^{-1+\varepsilon'})\) by Lemma~\ref{p1:arith:dense}.
The local defects contribute only bounded factors under
\eqref{p13:exact:marginals}.
Pairs meeting the irregular set have the same bound:
its marginal mass is \(N^{-1+o(1)}\), by
Proposition~\ref{p1:arith:core}, and fixed-source
propagation \eqref{p13:exact:propagation} bounds their
joint mass. The independent products have the same cost.
At each retained fixed height, normalized defective pairs
cost \(N^{-3/2+1/b+o(1)}\), as in the proof of
Lemma~\ref{p1:arith:fixed-channel-mass}.
Endpoint height-two pairs and non-strict height-one contacts
cost \(N^{-1+o(1)}\), by the same rank and endpoint estimates.
These are the exceptional class.
The remaining pairs have the private coordinates defining
the good fixed-channel compression. Its rank is at most
\(L/b+O(1)\), giving the stated individual weight.

The finite channel sums are \(O(N^{-2/3+\varepsilon'})\),
by Lemma~\ref{p1:arith:fixed-channel-mass}. Together with
the other two classes, for a sufficiently small fixed
\(\eta\), this also proves the assertion about \(A_2\).
\end{proof}

\subsubsection{Proof of Proposition~\ref{p13:activity:deficit}}
\label{p14:comp:activity:deficit}

\begin{proof}
After any fixed pair, Theorem~\ref{p13:half:conditional}
with one target counts at most \(N^{1/2+\varepsilon'}\)
centres. Their total independent mass is at most
\(N^{-1/2+\varepsilon'}\).
The weak and exceptional pair classes thus cost
\(N^{-3/2+\eta+O(\varepsilon')}\).

For a good pair in a fixed channel, multiply its two
windows by the channel coefficients and merge identical
values. An even selection in each original window is
multiplied by a square, so its square class is unchanged.
Merging cancels repeated occurrences and preserves total
even parity. Consequently every nonzero class in
\((S_x+S_y)\cap S_z\) is represented by a nonempty even
selection in the normalized block and in the target.
The normalized block has fixed logarithmic width.
Corollary~\ref{p13:half:pairs} counts these two centres
by \(N^{1+\varepsilon'}\).
The offsets and their inverse normalization have
\(B^{O_{a,b}(1)}\) multiplicity. Each host carries weight
at most \(N^{-(2-1/b)-1+o(1)}\), so its contribution is
\[
 N^{1+\varepsilon'}N^{-(2-1/b)-1+o(1)}
 \ll N^{-5/3+2\varepsilon'}.
\]
Sum over the finite channels, then choose \(\eta\) and
\(\varepsilon'\) within the final margin.
\end{proof}

\section{The third factorial cumulant and rational triples}
\label{p13:third:section}

The quadratic reference removes the first two factorial cumulants.  To
identify the remaining third-order contribution, two tasks remain distinct:
we must bound every compatible triple, and we must show that the positive
rational examples survive in the signed cumulant.  The incompatible
activity estimate in Section~\ref{p13:activity:section} supplies the second
step.  The first step combines rational overlap geometry with the
nonaligned pair bound proved above.

Recall the exact marginals $p_x=\E J_x$ and the relative nullity
\[
 \rho_{\mathrm{rel}}(T)=\sum_{x\in T}\dim S_x
                    -\dim\Bigl(\sum_{x\in T}S_x\Bigr).
\]
Write $d_{xy}=\dim(S_x\cap S_y)$ and
$c(T)=\E\prod_{x\in T}(J_x-p_x)$.  A triple is connected when its
spaces have no nontrivial direct-sum partition.  For compatible triples,
$q(T)=2^{\rho_{\mathrm{rel}}(T)}\prod_{x\in T}p_x$ and
$0\leq c(T)\leq q(T)$, by the identities established in
Section~\ref{p13:activity:section}.

The third factorial cumulant and its optimal exponent are stated in
Theorem~\ref{p13:third:main} of the article. We give the geometric
and probabilistic proof here.

\subsection{The largest canonical overlap of three rational windows}

Consider integer slopes $u<v<w$ with $(u,v,w)=1$ and $w<2u$.
In the common parameter, the three windows are intervals of lengths
$L/u,L/v,L/w$ on the lattices $u^{-1}\Z$, $v^{-1}\Z$, and
$w^{-1}\Z$.  Translation of a window moves its interval and leaves
the lattice origin fixed.  The densities of pairwise coincidence
lattices are $(u,v),(u,w),(v,w)$; the density of the triple coincidence
lattice is one.

Let $I_u,I_v,I_w$ denote the three parameter intervals.  Up to a bounded
endpoint error, the number of dimensions lost when equal values are
merged is at most
\begin{align*}
 &(u,v)|I_u\cap I_v|+(u,w)|I_u\cap I_w|
       +(v,w)|I_v\cap I_w|-|I_u\cap I_v\cap I_w|\\
 &\quad=(u,v)|I_u\cap I_v|+((u,w)-1)|I_u\cap I_w|\\
 &\qquad\quad+((v,w)-1)|I_v\cap I_w|
                         +|I_w\cap(I_u\cup I_v)|.
\end{align*}
All coefficients in the last expression are nonnegative.  Bounding its
four lengths by $L/v,L/w,L/w,L/w$ gives
\begin{equation}
 D(u,v,w)L+O(1),\qquad
 D(u,v,w)=\frac{(u,v)}v+\frac{(u,w)+(v,w)-1}{w}.
 \label{p13:third:density}
\end{equation}
Nested intervals attain the coefficient $D$.
The endpoint error is absolute: each of the four lattice counts has a
bounded rounding error, even when the integer slopes vary.

\begin{lemma}[A sharp rational overlap inequality]
\label{p13:third:rational-rank}
For all integers $u<v<w<2u$ with $(u,v,w)=1$,
\begin{equation}
 D(u,v,w)\leq\frac{19}{30}.
 \label{p13:third:1930}
\end{equation}
Equality holds for $(u,v,w)=(10,12,15)$.
This is an inequality for the canonical coincidence geometry; arithmetic
relations among the distinct normalized values require a separate bound.
\end{lemma}

\begin{proof}
If the reduced height of every pair is at least five, each pairwise
intersection density is at most $1/5$.  Dropping the subtracted triple
intersection in \eqref{p13:third:density} gives $D\leq3/5$.
Otherwise a pair has reduced ratio $2:3$ or $3:4$.  Reduced heights one
and two are impossible for distinct slopes whose extreme ratio is
strictly less than two.

For a pair $2:3$, write the three slopes before reordering as
$(2d,3d,c)$, with $(c,d)=1$ and $3/2<c/d<4$.
The pair itself contributes at most $L/3+O(1)$ lost dimensions.
In the third window, positions that can coincide with either old family
have density at most
\[
 \frac{(c,2)+(c,3)-1}{c}.
\]
This is at most $1/4$ except for the possible numerators $c=9,12$,
after removing physical repetitions and endpoint ratios.
For completeness, if $5\leq c\leq15$, direct evaluation of
$(c,2)+(c,3)-1$ leaves just $9,12$ above $c/4$; the numerator is at most
four for $c\geq16$.  The smaller numerators $2,3$ give physical
repetitions, and $4,6$ have no coprime denominator in the strict
interior range apart from endpoint cases.  The exceptional fractions
and their values of \eqref{p13:third:density} are
\[
 \begin{array}{c|c|c}
 c/d & (u,v,w)&D(u,v,w)\\ \hline
 9/4&(8,9,12)&11/18\\
 9/5&(9,10,15)&17/30\\
 12/5&(10,12,15)&19/30\\
 12/7&(12,14,21)&4/7.
 \end{array}
\]
Every other case has $D\leq1/3+1/4=7/12$.

For a pair $3:4$, write $(3d,4d,c)$ with $(c,d)=1$ and
$2<c/d<6$.  The new density is at most
$((c,3)+(c,4)-1)/c$.  It is at most $1/3$ except for $c=8,12$,
after the same exclusions: evaluating the integers $c\leq17$ suffices,
and the numerator is at most six for $c\geq18$.
The exceptional reduced fractions are $8/3$ and $12/5$, giving
$(8,9,12)$ and $(12,15,20)$, of densities $11/18$ and $3/5$.
All other cases have $D\leq1/4+1/3=7/12$.
The largest value in these cases is $19/30$.
\end{proof}

\subsection{All triples above a strong aligned pair}

A fixed rational pair can be compressed into its true normalized values
even when some of these values lack private prime coordinates.
Injectivity is not needed for the inclusion of event spaces.  This is
what allows the next estimate to cover all pairs in the chosen channels,
including the arithmetically exceptional ones.

\begin{proposition}[Triples meeting finitely many aligned channels]
\label{p13:third:aligned-family}
Fix a finite set $\mathcal F$ of reduced interior channels $a:b$, with
$b\geq3$ and $b/2<a<b$, before $N$.  Then
\begin{equation}
 \sum_{\substack{|T|=3,\ T\ {\rm connected},\ q(T)>0\\
            \text{some pair of }T\text{ is aligned in }\mathcal F}}q(T)
       \ll_{\mathcal F,C,\varepsilon}N^{-41/30+\varepsilon}.
 \label{p13:third:aligned-family-bound}
\end{equation}
The sum allows irregular admissible windows, bad normalization of the
source pair, and contacts at distance exactly $L$.
\end{proposition}

The complete normalization argument is in
Section~\ref{p14:comp:third:aligned-family}.  After exact merging, the
residual kernel has dimension $o(L)$ uniformly even when the last
rational coefficients have polynomial height in $B$.  Distinct
physical slopes then lose at most $19L/30+O(1)$ dimensions through
canonical coincidences, so each triple has probability at most
$N^{-71/30+o(1)}$.  Their $NB^{O(1)}$ hosts give
$N^{-41/30+\varepsilon}$.  The proof separately controls nonaligned
targets, repeated physical slopes, and dyadic endpoint populations;
none of these cases requires good normalization of the source pair.

\begin{corollary}[Strong aligned pairs]
\label{p13:third:aligned}
For every fixed $\theta>0$ and every $\varepsilon>0$,
\begin{equation}
 \sum_{\substack{|T|=3,\ T\ {\rm connected},\ q(T)>0\\
        \exists\{x,y\}\subset T\ {\rm aligned}:\ d_{xy}\geq\theta B}}
             q(T)\ll_{C,\theta,\varepsilon}N^{-41/30+\varepsilon}.
 \label{p13:third:strong-aligned-bound}
\end{equation}
\end{corollary}

\begin{proof}
The uniform bound $d_{xy}\leq L/b+o(L)$ forces $b\leq2/\theta$
for sufficiently large $N$.  Thus only a finite collection of heights
is relevant.  Heights at least three satisfy
Proposition~\ref{p13:third:aligned-family}.
Height two forces the source pair to the dyadic endpoints: there are
$B^{O(1)}$ pairs of weight at most $N^{-3/2+o(1)}$.
Proposition~\ref{p1:fixed:propagation} adds a third window with a loss
$N^{\varepsilon'}$, which is harmless.
At height one, compatible distinct windows have disjoint interiors
and at most one exact unit, so their relative intersection is $o(L)$.
They cannot reach the threshold $\theta B$.
\end{proof}

\subsection{A positive family that survives in the total cumulant}

The equality case $(10,12,15)$ of the overlap inequality also supplies
a population of actual compatible run starts.  Its role is stronger
than merely maximizing a geometric formula: its centered activity is
positive, and there are linearly many admissible translations.

\begin{proposition}[The rational lower bound]
\label{p13:third:lower}
For all sufficiently large $N$ in the critical band,
\begin{equation}
 K_3^+:=\sum_{\substack{|T|=3,\ T\ {\rm connected}\\q(T)>0}}c(T)
                  \gg_C N^{-41/30}.
 \label{p13:third:K3-lower}
\end{equation}
In particular $\kappa_{3,N}\geq c_C N^{-41/30}$ for a suitable
$c_C>0$.
\end{proposition}

\begin{proof}
Take integers $t$ with $N\leq10t<12t<15t<2N$.
There are $N/30+O(1)$ choices.  Multiplication of the three windows by
$6,5,4$ respectively gives the true normalized sets
\[
 U_1=60t+6\{-1,0,\ldots,L-1\},\quad
 U_2=60t+5\{-1,0,\ldots,L-1\},\quad
 U_3=60t+4\{-1,0,\ldots,L-1\}.
\]
Choose $H=10B$, larger than the diameter of their union.
By \eqref{p1:arith:onedfect}, only $N^{1/2+o(1)}$ integers in the
relevant range have $K_H(n)=1$.  For each of the $O(B)$ possible
normalized offsets there is at most one parameter $t$ per such integer.
Hence, outside $N^{1/2+o(1)}$ choices of $t$, every distinct value in
$U_1\cup U_2\cup U_3$ has a private prime above $H$.
Its square-class map is then injective.

The three sets meet at $60t$.  The sum of their even-selection spaces
is consequently the even-selection space of their union.
The pairwise intersection sizes are
\[
 1+\left\lfloor\frac{L-1}{6}\right\rfloor,\qquad
 1+\left\lfloor\frac{L-1}{3}\right\rfloor,\qquad
 1+\left\lfloor\frac{L-1}{5}\right\rfloor,
\]
and the triple intersection has size
$1+\lfloor(L-1)/15\rfloor$.
Inclusion--exclusion therefore gives the exact relative nullity
\begin{equation}
 \rho_L=\left\lfloor\frac{L-1}{6}\right\rfloor
        +\left\lfloor\frac{L-1}{3}\right\rfloor
        +\left\lfloor\frac{L-1}{5}\right\rfloor
        -\left\lfloor\frac{L-1}{15}\right\rfloor
       =\frac{19}{30}L+O(1).
 \label{p13:third:witness-nullity}
\end{equation}

The normalized predecessors have offsets $-6,-5,-4$, each belonging
to just one set.  Assign sign $-1$ to a private prime of each of these
three values and sign $+1$ to every other prime occurring in the
windows and multipliers.  The chosen primes are distinct and occur in
no other normalized value.  Each original predecessor then has sign
$-1$ and every internal value has sign $+1$.  This verifies affine
compatibility explicitly.  For all these parameters,
\begin{equation}
 q(\{10t,12t,15t\})=p^3 2^{\rho_L}.
 \label{p13:third:witness-probability}
\end{equation}

The three pair nullities are the first three floor terms in
\eqref{p13:third:witness-nullity}.  Since all marginals are $p$ on
this private-prime population, the centered identity is exact:
\begin{equation}
 \begin{split}
 c(\{10t,12t,15t\})=p^3\biggl\{2^{\rho_L}
  &-2^{\lfloor(L-1)/6\rfloor}-2^{\lfloor(L-1)/3\rfloor}\\
  &-2^{\lfloor(L-1)/5\rfloor}+2\biggr\}.
 \end{split}
 \label{p13:third:witness-centered}
\end{equation}
The largest subtracted exponent is $L/3+O(1)$, whereas the first
exponent is $19L/30+O(1)$.  Thus $c(T)\geq q(T)/2>0$ for large $N$.
This also ensures connectedness: a direct singleton split would make
the centered coefficient vanish.
All compatible connected triple coefficients are nonnegative, and
the triples obtained from distinct $t$ are different.  Consequently
\[
 K_3^+\gg Np^3 2^{19L/30}
                 \gg_C N^{-41/30}.
\]
Finally \eqref{p13:activity:kappa-comparison} gives
$\kappa_{3,N}=6K_3^++O(N^{-3/2+\varepsilon'})$.
Choose $\varepsilon'<3/2-41/30=2/15$ to make the error negligible.
\end{proof}

When $N=2^L$ and $L=30m$, the contribution of the private-prime
population in this proof to $K_3^+$ is
$(1/120+o(1))N^{-41/30}$, since $\rho_L=19m-2$.
This coefficient belongs to the displayed subfamily; it is not a
coefficient for the full cumulant.

\subsection{Partitioning every compatible triple}

\begin{proof}[Proof of Theorem~\ref{p13:third:main}]
Proposition~\ref{p13:third:lower} supplies the lower bound.
For the upper bound, fix $\eta=1/30$ and then a positive
$\theta<\eta/200$ for which
Proposition~\ref{p13:conf:near-primitive} applies.
All these parameters are fixed before $N$.
We bound $K_3^+$ by partitioning its compatible connected triples.

If $\rho_{\mathrm{rel}}(T)<\eta B$, the host bound of
Corollary~\ref{p13:half:connected} and $p_x\leq2p$ give
\[
 \sum q(T)\ll
        N^{3/2+\varepsilon'}N^{-3+\eta+o(1)}
       =N^{-22/15+\varepsilon'+o(1)}.
\]
If $\rho_{\mathrm{rel}}(T)\geq\eta B$ and every proper pair has
$d_{xy}<\theta B$, Proposition~\ref{p13:conf:near-primitive}
gives total homogeneous mass $O(N^{-2+\theta+\varepsilon'})$,
which bounds the compatible mass as well.

It remains to consider a pair with $d_{xy}\geq\theta B$.
If any such pair is aligned, Corollary~\ref{p13:third:aligned}
gives $O(N^{-41/30+\varepsilon'})$.
Otherwise choose a strong nonaligned pair.  Theorem~\ref{p13:rig:nonaligned}
gives
\[
 d_{xy}\leq\left(\frac23\log2+o(1)\right)L.
\]
For the third space,
\[
 \rho_{\mathrm{rel}}(T)
   =d_{xy}+\dim\bigl(S_z\cap(S_x+S_y)\bigr)
   \leq d_{xy}+L
   \leq\left(1+\frac23\log2+o(1)\right)L.
\]
Since $(2/3)\log2<1/2$, this is eventually at most $3L/2$.
Proposition~\ref{p13:conf:strong-profile}, with $\sigma=3/2$,
therefore bounds this sector by $O(N^{-3/2+\varepsilon'})$.
This is where the unconditional nonaligned-pair rigidity enters the
third-cumulant theorem.

Each exponent other than $41/30$ is strictly larger than $41/30$.
Shrink the internal error margins to obtain
$K_3^+\ll N^{-41/30+\varepsilon}$.
The identity \eqref{p13:activity:kappa-comparison} transfers the estimate to
$\kappa_{3,N}$, completing the upper bound on the full critical band.
\end{proof}

The gap $41/30-4/3=1/30$ explains why third-order activity is below
the optimal quadratic remainder scale.  This conclusion does not
identify the optimal error for a reference that also retains cubic or
quartic terms; such a reference requires its own reconstruction and
lower-bound argument.

The rank threshold $\eta=1/30$ and the weak-pair threshold
$\theta<\eta/200$ are distinct from the accuracy parameters.
Using the convention in Section~\ref{p1:intro:dependencies}, prescribe
$\varepsilon_{\mathrm{out}}>0$ and choose
$0<\tau<\min(\varepsilon_{\mathrm{out}}/4,1/960)$.
Allocate smaller internal losses so that each completed sector loses
at most $\tau$. The nonaligned target above a rational pair retains
$1/120-\tau>0$, and the incompatible-triple error retains
$2/15-\tau>0$. These budgets include offset choices and residual-rank
losses before $N$ is taken large. The latter error is therefore
negligible in the positive rational lower bound as well.

\subsection{All triples above finitely many rational pair channels}
\label{p14:comp:third}

The canonical overlap inequality and the positive $10:12:15$ witness
are proved in Section~\ref{p13:third:section}.  The remaining technical
input is uniformity of the upper bound across every triple above a
fixed finite set of aligned channels, including arithmetically
exceptional source pairs.  We prove that input here.

\subsubsection{Proof of Proposition~\ref{p13:third:aligned-family}}
\label{p14:comp:third:aligned-family}

\begin{proof}
Fix one channel $a:b$ and orient the source pair $e=\{x,y\}$.
Choosing $B^{O_{a,b}(1)}$ offsets, write
$x=at-i_0$, $y=bt-j_0$ and $X=abt$.
Merge repeated values in $bV_x\cup aV_y$ to obtain
$U_X\subset X+[-D B,D B]$, where $D$ depends only on the fixed channel.
Use radius $DB$ for alignment with this compressed source, and choose
the large-prime cutoff above $(2D+1)B$.  The old centre lies in a fixed
expanded interval starting at $N$, while the new centre remains in $I_N$,
as required by the expanded version of Lemma~\ref{p1:arith:asymmetric}.
Multiplying an even selection by a constant does not change its square
class, so
\begin{equation}
 S_x+S_y\subseteq
       \operatorname{span}\{v(n):n\in U_X\}.
 \label{p13:third:true-compression}
\end{equation}
This inclusion holds regardless of injectivity on $U_X$.
The uniform aligned rank bound of
Lemma~\ref{p1:arith:alignedrank} gives
\begin{equation}
 q(e)\leq N^{-\kappa_b+o(1)},\qquad
                   \kappa_b=2-\frac1b\geq\frac53.
 \label{p13:third:source-weight}
\end{equation}
For fixed height the residual defect is uniform, so the same bound
includes admissible local rank defects.

\paragraph{Targets not aligned with the compressed source.}
For $z\notin e$, put
$\delta=\dim(S_z\cap(S_x+S_y))$.
Connectedness of $T=e\cup\{z\}$ implies $\delta>0$.
The inclusion \eqref{p13:third:true-compression} bounds $\delta$ by
the asymmetric rank loss $\delta^*(X,z)$ of
Lemma~\ref{p1:arith:asymmetric}.  That lemma permits an arbitrary true
set $U_X$ of this fixed logarithmic width; it does not require injectivity.
It gives
\[
 \sum_{X,z\ {\rm nonaligned}}(2^{\delta^*(X,z)}-1)
                         \ll N^{31/24+\varepsilon'}.
\]
Since $q(T)=q(e)p_z2^\delta$, $p_z\leq2p$, and
$2^\delta\leq2(2^{\delta^*}-1)$, these targets have total mass at most
\begin{equation}
 N^{-\kappa_b-1+31/24+\varepsilon'+o(1)}
                     \ll N^{-11/8+\varepsilon}.
 \label{p13:third:unaligned-target-cost}
\end{equation}
The number of source-offset patterns is polynomial in $B$ and is
absorbed into the exponent margin.

\paragraph{The residual kernel for an aligned target.}
This sector includes every target aligned at the same enlarged radius
$DB$.  Enlarging that fixed radius changes only the constants in the
polynomial offset and height bounds below.
Write an aligned target as
$z=(ct+h)/d$, with $(c,d)=1$ and
$c,d,|h|\leq B^{O_{a,b}(1)}$, as in the proof of
Lemma~\ref{p1:arith:fixed-channel-rank}.
Before this final normalization, $U_X$ and $V_z$ each have fixed
logarithmic width.  Choose $H>C_D B$ larger than both diameters and
remove the prime rows at most $H$ and those dividing the normalization
multipliers.  Each remaining prime row meets at most one distinct old
value and at most one new value.  This uses the fact that repeated
old values were merged before the target was added.

After the common normalization, merge equal values once more.
There are at most $3B$ distinct integers, all at height at least a
constant multiple of $N$ and in an interval of diameter
$B^{O_{a,b}(1)}$.  The remaining prime rows have weight at most two,
and leave one variable per unpinned component.  We give the uniform
residual estimate, since the coefficients $c,d$ need not be fixed.

For a fixed integer $K$, restrict to components of at most $K$ vertices.
The removed prime rows and a total-parity row form a code on these
components of redundancy
\[
 s\leq\pi(H)+O_{a,b}(\log B)+1=O_{a,b}(B/\log B).
\]
A nonzero word in its kernel gives an even square product of distinct
normalized integers.  Lemma~\ref{p1:arith:runge}, applied with the
polynomial-in-$B$ diameter just specified, forces it to contain
$\gg_{a,b}\log N/\log B$ physical vertices and hence
$\gg_{a,b,K}\log N/\log B$ components.
If $c_K$ is the number of these components, the Hamming inequality with
$t\asymp_{a,b,K}\log N/\log B$ gives
\[
 \sum_{j=0}^{t}\binom{c_K}{j}\leq2^s,
 \qquad c_K=O_{a,b,K}(B/\log B).
\]
Here $t$ is chosen below half the component minimum distance.
Components larger than $K$ number at most $3B/K$.
Choosing $K$ arbitrarily large before $N$ therefore bounds the entire
value kernel on the distinct normalized set by $o_{a,b}(L)$,
uniformly over $c,d,h$.

The relevant map factors as
\[
 \bigoplus_{v\in T}E_v
   \longrightarrow\{\text{merged normalized coordinates}\}
   \longrightarrow\{\text{square classes}\}.
\]
Its nullity is at most the nullity of merging plus the residual $o(L)$
just proved.  Internal defects of the old windows are included in this
composition and do not require any assumption of good normalization.

\paragraph{Counting the exact coincidences.}
In the common parameter the physical coefficients are $ad,bd,c$.
Suppose first that they are distinct.  Divide by their common gcd
and order them as $u<v<w$.  Unless the parameter belongs to a
$B^{O_{a,b}(1)}$ endpoint population, dyadic geometry gives $w<2u$.
Indeed a rational ratio of polynomial height cannot cross two by
$B^{O(1)}/N$, and equality forces the extreme windows to the two
dyadic endpoints.
The lattice calculation \eqref{p13:third:density} and
Lemma~\ref{p13:third:rational-rank} show that merging loses at most
$19L/30+O(1)$ dimensions.  The residual estimate therefore gives
\[
 \dim(S_x+S_y+S_z)\geq\frac{71}{30}L-o(L),\qquad
 q(T)\leq N^{-71/30+o(1)}.
\]
There are $NB^{O_{a,b}(1)}$ aligned triples of this form, including the
choices of offsets and rational coefficients.  Their total mass is
$O(N^{-41/30+\varepsilon})$.

If two physical coefficients are equal, compatibility makes the
interiors of the corresponding parameter intervals disjoint, since
distinct compatible starts have separation at least $L$.
Their combined coincidences with the third lattice are bounded by the
length of that third interval: at most $L/a+O(1)$ or $L/b+O(1)$ units.
As $a\geq2$, the total merging nullity is at most $L/2+O(1)$.
Including the residual, this gives mass $O(N^{-3/2+\varepsilon})$.
Endpoint populations have only $B^{O_{a,b}(1)}$ source and target
choices; the bound $q(T)\leq q(e)$ from
\eqref{p13:third:source-weight} gives $O(N^{-5/3+\varepsilon})$.
These estimates include exact contacts.  Strict contacts are incompatible
and do not enter the sum.

The least of the exponents obtained is $41/30$.  Sum over the fixed
finite family $\mathcal F$ to conclude.
\end{proof}

\paragraph{Homogeneous variant for separated triples.}
The same $O_{C,\mathcal F,\varepsilon}(N^{-41/30+\varepsilon})$ bound
holds for the sum of
$q_0(T)=2^{-\dim\sum_{x\in T}S_x}$ over connected triples
$T\subset G_N$ with distinct, pairwise separated starts and containing
a source pair in $\mathcal A_{\rm raw}$ in one of the fixed channels.
Here $q_0$ is the homogeneous probability, even when the original affine
prescriptions are incompatible.

To see this, repeat the proof above with $q_0$ in place of $q$.
The source estimate \eqref{p13:third:source-weight} is a rank estimate
and holds for $q_0(e)$; the target marginal is exactly $p$ on $G_N$.
The nonaligned identity is
$q_0(T)=q_0(e)p2^\delta$, giving the same $N^{-11/8+\varepsilon}$ bound.
In the aligned sector all residual-kernel and merging estimates are
phase-free. When two physical coefficients coincide, the imposed
separation makes the corresponding interval interiors disjoint, so
the $N^{-3/2+\varepsilon}$ estimate still holds without compatibility.
The distinct-coefficient estimate is $N^{-41/30+\varepsilon}$, and the
endpoint estimate follows from $q_0(T)\le q_0(e)$ as before.
Exact contacts at distance $L$ remain allowed. This proves the stated
homogeneous variant independently of the moment and reconstruction theorems.

\subsection{Positive Palm costs on all target windows}

A good edge changes the law of a third start by introducing an additional
intersection of square-class spaces. Its positive effect can be bounded
by the same positive triple mass, even when the target is locally irregular.

\begin{proposition}[Positive Palm cost of a fixed channel]
\label{p1:arith:palm}
\label{p1:arith:palm-all-targets}
Fix a reduced interior channel $a:b$, with $0<a<b<2a$, and an integer
$D\ge6b$. Choose an integer private-prime threshold with
$6bB\le H\le DB$.
Let $\mathcal E_{a,b}$ be its compatible dependent good edges, write $J_e=\prod_{x\in e}J_x$ and
$q_e=\P(J_e=1)$, and put $\beta_{a,b}=\sum_{e\in\mathcal E_{a,b}}q_e$.
For a deterministic set of targets $G\subseteq I_N$, define
\begin{align*}
 M_{\mathrm{ex}}(G)
   &=\sum_{e\in\mathcal E_{a,b}}\sum_{z\in G\setminus e}
       \bigl(q(e\cup\{z\})-q_ep_z\bigr)_+,\\
 M_{\mathrm{nom}}(G)
   &=\sum_{e\in\mathcal E_{a,b}}q_e\sum_{z\in G\setminus e}
       \bigl(\P(J_z=1\mid J_e=1)-p\bigr)_+.
\end{align*}
For every fixed critical band and $\varepsilon>0$, uniformly in $G$
and in the stated range of $H$, for all sufficiently large $N$,
\begin{equation}
 \begin{split}
 &\beta_{a,b}>0,\qquad
 M_{\mathrm{ex}}(G)+M_{\mathrm{nom}}(G)
     \ll_{a,b,C,D,\varepsilon}N^{-41/30+\varepsilon},\\
 &\frac{M_{\mathrm{ex}}(G)+M_{\mathrm{nom}}(G)}{\beta_{a,b}}
     \ll_{a,b,C,D,\varepsilon}N^{-11/30-1/b+\varepsilon}.
 \end{split}
 \label{p2:palm:all-targets-bound}
\end{equation}
No regularity condition is imposed on the target windows.
\end{proposition}

\begin{proof}
For $z\notin e$, put
$d_e(z)=\dim(S_z\cap\sum_{x\in e}S_x)$.
The finite affine rank bound gives
\[
 q(e\cup\{z\})\le q_ep_z\,2^{d_e(z)}.
\]
The inequality includes incompatible joint prescriptions and zero
marginals. Thus $p_z=0$ forces $q(e\cup\{z\})=0$, and $d_e(z)=0$
makes the exact positive excess vanish.
A positive summand of $M_{\mathrm{ex}}$ therefore has
$d_e(z)>0$ and $q(e\cup\{z\})>0$.
Compatibility forces all three pairwise distances to be at least $L$,
including possible equality. The source is a dependent pair, so neither
source singleton can split off as a direct component. Positive crossing
prevents the target singleton from splitting off. The triple is connected.
Each summand is at most $q(e\cup\{z\})$, and a triple has at most three
choices of a marked source pair. Proposition~\ref{p13:third:aligned-family},
which includes irregular windows and exact contacts, gives
\[
 M_{\mathrm{ex}}(G)
 \le3\sum_{\substack{|T|=3,\ T\ \mathrm{connected},\ q(T)>0\\
              T\text{ contains a pair in the fixed channel}}}q(T)
 \ll N^{-41/30+\eta}
\]
for every fixed $\eta>0$.

All conditioned sources have $q_e>0$. The positive-part inequality gives
\[
 \bigl(q(e\cup\{z\})-q_ep\bigr)_+
 \le\bigl(q(e\cup\{z\})-q_ep_z\bigr)_+
      +q_e(p_z-p)_+.
\]
Using the marginal estimate~\eqref{p1:arith:marginalsum},
\[
 M_{\mathrm{nom}}(G)
 \le M_{\mathrm{ex}}(G)+\beta_{a,b}\sum_{z\in I_N}(p_z-p)_+
 \ll N^{-41/30+\eta}+\beta_{a,b}N^{-1+\eta}.
\]
Lemma~\ref{p1:arith:fixed-channel-mass} gives, in the stated cutoff range,
$\beta_{a,b}\asymp_{a,b,C,D}LN^{-1+1/b}>0$.
Each unordered compatible edge has two ordered orientations, so its
mass is half the ordered mass in that lemma. Monotonicity of the
private-prime condition sandwiches the mass between the phases at
$H=6bB$ and $H=DB$, proving uniformity throughout the stated range.
Since $b\ge3$, the second raw term is
$O(LN^{-2+1/b+\eta})$, smaller than the $41/30$ scale.
Division by the positive phase bounds the normalized sum by a constant
times
\[
 L^{-1}N^{-11/30-1/b+\eta}+N^{-1+\eta}.
\]
The second exponent is smaller because $11/30+1/b\le7/10<1$.
Choose the internal margin within $\varepsilon$ and enlarge the scale
threshold to absorb fixed factors. All parameters precede $N,L,H,G$.
\end{proof}

For the two principal channels, one common choice $24B\le H\le DB$
with fixed $D\ge24$ gives
\begin{align}
 \frac{M_{\mathrm{nom},2:3}(G)}{\beta_{2,3}}
     &\ll_{C,D,\varepsilon}N^{-7/10+\varepsilon},
     \label{p1:arith:palm23}\\
 \frac{M_{\mathrm{nom},3:4}(G)}{\beta_{3,4}}
     &\ll_{C,D,\varepsilon}N^{-37/60+\varepsilon}.
     \label{p1:arith:palm34}
\end{align}
These are bounds for positive increases in the target probabilities;
no optimality or absolute-discrepancy statement is asserted.

\section{Uniform certificate tools}
\label{p14:cert:section}

Fixed-order estimates leave a separate problem: summing orders that grow
with $N$. The arithmetic certificates below solve it by counting
congruences and graph components with explicit cardinality weights.
Their definitions concern the actual values in the windows and apply
before any affine prescription is imposed. In particular, the geometric
counts also permit irregular windows; replacing $p$ by $p_x\le2p$ only
changes a fixed weight. The final parameter choices for the optimal
reconstruction are made in Section~\ref{p13:transfer:section}.
The complete elementary proofs are collected in
Section~\ref{p14:comp:certificate-tools}.

\subsection{Small kernels and moderate congruence certificates}

For $Y\ge B$, write
\[
 K_Y(v)=\prod_{\substack{\ell>Y\ \mathrm{prime}\\v_\ell(v)\ \mathrm{odd}}}\ell.
\]
The following elementary form of the Rankin argument will be used with
its exponent fixed.

\begin{lemma}[Counting a small truncated squarefree kernel]
\label{p1:core:rankin}
For fixed $1/2<\sigma<1$, fixed $C_1>0$, and $T\ge1$,
\begin{equation}
 \#\{v\le C_1N:K_Y(v)\le T\}
 \ll_{\sigma,C_1}N^\sigma T^{1-\sigma}
       \exp(C_\sigma Y^{1-\sigma}).
 \label{p1:core:rankin-bound}
\end{equation}
\end{lemma}
\noindent The complete proof is given in Section~\ref{p14:comp:certificate-rankin}.

Fix
\begin{equation}
 A_0>1,\quad 0<\beta<1,\quad \tfrac12<\sigma<1,
 \quad A_0(1-\sigma)<1,
 \label{p1:core:parameter-conditions}
\end{equation}
and put $H=\log N$, $Y=H^{A_0}$, $T=N^\beta$ and
$\delta=(1-\sigma)(1-\beta)>0$. Mark a window if one of its values
has $K_Y(v)\le T$. Each value lies in at most $B$ windows, so the
number $M$ of marked centres satisfies
\begin{equation}
 M\le N^{1-\delta+o(1)}.
 \label{p1:core:marks}
\end{equation}
Here and below the $o(1)$ depends on the fixed parameters, but not on
the size of a family subsequently summed over.

Choose two distinct values in an unmarked anchor window. Their kernels
are coprime, because a prime exceeding $Y\ge B$ cannot divide their
nonzero difference. Thus their product $Q$ is squarefree and
$T^2<Q\le9N^2$. If a relation selects these values, each prime of $Q$
occurs to odd order in at least one other window. Assign it to one such
occurrence. For each receiving block $j$, let $D_j$ be the product of
the assigned primes. The $D_j$ are coprime and $\prod_jD_j=Q$.
Call the resulting certificate \emph{moderate} when every $D_j\le6NB$.
After specifying a certificate we may discard the relation itself:
the congruences alone bound the possible centres.

\begin{lemma}[Counting moderate certificates]
\label{p1:core:moderate}
Let $\mathcal U_r$ be the ordered lists of $r$ distinct original windows having
such a certificate, and set
$m=\lceil 2\log(3N)/\log Y\rceil$. Then
\begin{equation}
 |\mathcal U_r|
 \le36rB^4 2^{r-1}N^rT^{-2}(rB)^m.
 \label{p1:core:moderate-count}
\end{equation}
For every fixed $u>0$,
\begin{equation}
 \sum_{r\ge1}\frac{(up)^r}{r!}|\mathcal U_r|
 \le N^{-2\beta+4/A_0+o(1)}.
 \label{p1:core:moderate-baseline}
\end{equation}
\end{lemma}
\noindent The complete proof is given in Section~\ref{p14:comp:certificate-moderate}.

\subsection{Saturation has small degree in both directions}

Put a directed edge $x\to y$ when two values in window $x$ have a
kernel product possessing a divisor $D>6NB$ all of whose primes divide
values in window $y$. We impose no direct-sum condition on $S_x,S_y$.
Let $\Gamma$ be the underlying simple undirected graph.

\begin{lemma}[Incoming and outgoing saturation degrees]
\label{p1:core:degrees}
Uniformly in the fixed vertex,
\begin{equation}
 \deg^+(x),\deg^-(x)\le N^{2/A_0+o(1)},
 \qquad \Delta(\Gamma)\le N^{2/A_0+o(1)}.
 \label{p1:core:degree-bound}
\end{equation}
\end{lemma}
\noindent The complete proof is given in Section~\ref{p14:comp:certificate-degrees}.

If a primitive family has no moderate certificate, every unmarked
vertex has a neighbour in its induced saturation graph. To see this,
choose a nonzero relation, select two of its values at that vertex and
assign the primes to exterior occurrences. Some receiver must have
$D_j>6NB$. The choices made at different vertices need not agree.
Their existence in one deterministic graph is sufficient.

\begin{lemma}[A generating function with marked isolated vertices]
\label{p1:core:generator}
Let a simple graph have $n$ vertices, maximum degree $\Delta$ and
$M$ marked vertices. If $\mathcal F$ consists of the vertex sets
whose induced isolated vertices are all marked, then, for $z\ge0$,
\begin{equation}
 \sum_{D\in\mathcal F}z^{|D|}
 \le\exp\left\{Mz+nz\bigl((1+z)^\Delta-1\bigr)\right\}.
 \label{p1:core:generator-bound}
\end{equation}
More generally, for nonnegative vertex weights $w_v$ and marked set
$\mathcal M$,
\[
 \sum_{D\in\mathcal F}\prod_{v\in D}w_v
 \le \exp\left\{\sum_{v\in\mathcal M}w_v+
 \sum_vw_v\left(\prod_{u\sim v}(1+w_u)-1\right)\right\}.
\]
\end{lemma}
\noindent The complete proof is given in Section~\ref{p14:comp:certificate-generator}.

\subsection{Proofs of the uniform certificate tools}
\label{p14:comp:certificate-tools}

All definitions and parameter conditions are those of
Section~\ref{p14:cert:section}. The counts are geometric, and all
constants are uniform in the size of the family being summed.

\subsubsection{Proof of Lemma~\ref{p1:core:rankin}}
\label{p14:comp:certificate-rankin}

\begin{proof}
Write uniquely $v=k s a^2$, where $k=K_Y(v)$ and $s$ is the
squarefree product of the primes at most $Y$ occurring to odd order.
The inequality $1\le (C_1N/(ksa^2))^\sigma$ on the range being
counted gives an upper bound
\[
 (C_1N)^\sigma
 \left(\sum_{k\le T}k^{-\sigma}\right)
 \left(\sum_{a\ge1}a^{-2\sigma}\right)
 \prod_{\ell\le Y}(1+\ell^{-\sigma}).
\]
Enlarging the sum over $k$ to all positive integers only increases it.
The three factors are respectively $O_\sigma(T^{1-\sigma})$,
$\zeta(2\sigma)$, and at most
$\exp(\sum_{j\le Y}j^{-\sigma})$. This proves the bound.
\end{proof}

\subsubsection{Proof of Lemma~\ref{p1:core:moderate}}
\label{p14:comp:certificate-moderate}

\begin{proof}
There are at most $rNB^2$ choices for the anchor and its two offsets.
The product $Q$ has at most $m$ prime factors, and each has at most
$rB$ destinations. Once these assignments are fixed, the Chinese
remainder theorem leaves at most $1+N/D_j$ possibilities for centre
$j$. At most two of the $D_j$ exceed $N$, since $Q\le9N^2$.
For those two modules, replacing $1+N/D_j$ by $2N/D_j$ costs at most
$(6B)^2$. Therefore
\[
 \prod_{j\ne\mathrm{anchor}}(1+N/D_j)
 \le 2^{r-1}(6B)^2N^{r-1}T^{-2}.
\]
This proves \eqref{p1:core:moderate-count}; allowing collisions and
incompatible assignments only enlarges the count.

After multiplication by $(up)^r/r!$, the remaining series is, up to
a fixed factor,
\[
 N^{-2\beta}B^{m+4}\sum_{r\ge0}\frac{z^r r^{m+1}}{r!},
 \qquad z=2uNp=O_u(1).
\]
Since $r^{m+1}\le(m+1)!e^r$, this series is at most
$N^{-2\beta}B^{m+4}(m+1)!\exp(ez)$. Finally
\[
 m=\left(\frac2{A_0}+o(1)\right)\frac{H}{\log H},\qquad
 \log(B^m(m+1)!)=\left(\frac4{A_0}+o(1)\right)H.
\]
This yields \eqref{p1:core:moderate-baseline}. The factorial here
divides the orderings of a set of distinct windows; it is not an
assumption on the growth of a fixed-order arithmetic constant.
\end{proof}

\subsubsection{Proof of Lemma~\ref{p1:core:degrees}}
\label{p14:comp:certificate-degrees}

\begin{proof}
For an outgoing edge, choose two anchor offsets in $B^2$ ways. Each of
the at most $m$ primes is either unused or assigned to one of $B$
offsets in the receiver. A qualifying code has modulus $D>N$ and
therefore determines at most one receiving centre in $I_N$. This gives
$B^2(B+1)^m=N^{2/A_0+o(1)}$ possibilities.

For the incoming degree, fix the receiving window $y$ and let
$\Omega_y$ be the primes greater than $Y$ dividing any of its values.
Writing $R=\lceil B\log(3N)/\log Y\rceil$, we have $|\Omega_y|\le R$.
A code chooses two anchor offsets, at most $m$ primes from $\Omega_y$,
and one of the two offsets for each chosen prime. For a qualifying
code their product exceeds $N$, so its congruences determine at most
one anchor centre. Thus the number of possible incoming neighbours is
at most
\[
 B^2\sum_{j=0}^m\binom Rj2^j
 \le B^2(m+1)(2eR/m)^m
 =N^{2/A_0+o(1)}.
\]
The displayed binomial bound holds for large $N$, since $m\le R/2$.
Nonqualifying codes may be included in the number of codes; the
one-centre conclusion is applied only to qualifying ones. No receiving
offset needs to be chosen in this incoming count: the receiver has
already been fixed. Symmetrisation adds the two degree bounds.
\end{proof}

\subsubsection{Proof of Lemma~\ref{p1:core:generator}}
\label{p14:comp:certificate-generator}

\begin{proof}
Fix an admissible set $D$. Its isolated vertices are marked singletons.
On the other vertices choose an inclusion-minimal edge cover of the
induced graph. Every edge of this cover has an endpoint of degree one
in the cover, since otherwise that edge could be removed. Its
components are therefore nontrivial stars. Thus $D$ has a partition
into marked singletons and stars, each with one centre and a nonempty
subset of its neighbours as leaves.

Write $w(A)=\prod_{v\in A}w_v$. Choose one such partition for each $D$.
The product over all possible blocks of $1+w(A)$ contains a distinct
term of weight $w(D)$ for this chosen partition: its union recovers
$D$. Dropping disjointness only adds nonnegative terms. Since
$1+u\le e^u$ for $u\ge0$, the weighted sum is at most the exponential
of the total block weight. The singleton contribution is
$\sum_{v\in\mathcal M}w_v$. For a fixed star centre $v$, its leaf sum
is exactly
\[
 w_v\sum_{\varnothing\ne A\subseteq N(v)}\prod_{u\in A}w_u
   =w_v\left(\prod_{u\sim v}(1+w_u)-1\right).
\]
Counting the same two-vertex star from both centres is harmless.
This proves the heterogeneous assertion. Set $w_v=z$ and use
$\deg(v)\le\Delta$ to obtain \eqref{p1:core:generator-bound}.
There is no small-activity hypothesis. When $\Delta z<2$, the
elementary bound $e^u-1\le2u/(2-u)$ also gives the convenient
majorant $\exp\{Mz+2n\Delta z^2/(2-\Delta z)\}$.
\end{proof}

\section{Arithmetic estimates for the exact reconstruction}
\label{p2:technical-transfer}

We use the notation of Section~\ref{p13:transfer:section} of the article.
All original windows with $p_x>0$ remain present. In this section,
$\rho$ means the effective relative nullity $\rho_{\mathrm{rel}}$.
The estimates culminate in separate bounds for each fixed connected
order and for the entire remaining range of cardinalities. The article
then assembles them using the positive stopped expansion.

\subsection{Two dense targets above a prescribed space}

The independent counts do not control a large rank gain: a family of
nullity $d$ carries an additional factor $2^d$. We now isolate the
conditional geometric estimate that pays for this factor. Only two
centers remain free. Every prime circuit meeting at least three
physical blocks must then meet one of the fixed sources, which makes
its coefficient enumerable by a divisor bound.

\begin{lemma}[Conditional dense pair estimate]
\label{p13:transfer:dense-targets}
Fix a number $s$ of source windows and an effective subspace $W$ of
their value space. Suppose $S_y\cap W=S_z\cap W=0$, and write
\[
 d=\dim W+\dim S_y+\dim S_z-\dim(W+S_y+S_z).
\]
For every fixed $\eta,\varepsilon>0$ there exists a fixed $\theta>0$
such that, uniformly in the sources and $W$,
\begin{equation}
 \sum_{\substack{y\ne z,\ y,z\text{ outside the sources}\\
             d\geq\eta L\\
             (y,z)\text{ nonaligned or }\dim(S_y\cap S_z)\leq\theta L}}
         p_yp_z2^d\ll_{s,C,\eta,\varepsilon}N^{-1+\varepsilon}.
 \label{p13:transfer:dense-target-bound}
\end{equation}
In particular the hypothesis on the pair is satisfied when $S_y,S_z$
are direct. For a primitive family of fixed size $r\geq3$, with a
prescribed collection of $r-2$ sources having at most $N^{a+\varepsilon}$
possibilities, its dense homogeneous mass is at most
\begin{equation}
 \sum_{\rho\geq\eta L}\Bigl(\prod_{i\in I}p_i\Bigr)2^{\rho(I)}
          \ll N^{-(r-1)+a+\varepsilon}.
 \label{p13:transfer:restricted-dense}
\end{equation}
\end{lemma}

The kernel defining $d$ projects injectively onto each target, so its
coordinate labels force many binary components in each target separately.
After regularization and removal of the weak aligned components, let
$m_t$ count the remaining components meeting target $t$, and let $n_{1,t}$
count those using exactly one of its $B=L+1$ coordinates. Then
$n_{1,t}\geq2m_t-B$. Above $d=(1/2+\delta)L$, this forces a positive
proportion of singleton occurrences in both targets, allowing the stronger
Pell or degree-one curve count. The resulting bounds are
$N^{1/2+\varepsilon'}$ target pairs in the lower stratum and
$N^{\varepsilon'}$ in the upper stratum; multiplying by $p_yp_z2^d$
gives $N^{-1+\varepsilon}$ after choosing the internal margins.
Section~\ref{p14:comp:transfer-dense-targets} supplies the separate
component counts, the coefficient enumeration from fixed sources, and
the removal of small aligned curves, including effective local sections.

\begin{lemma}[A dense compressed target]
\label{p13:transfer:compressed-target}
For fixed sources and a fixed channel of good pairs, the number of
compressed centers $X$ for which
$\dim(S(U_X)\cap W)\geq\eta L$ is $O_{s,C,\eta,\varepsilon}(N^\varepsilon)$.
\end{lemma}

\begin{proof}
The compression has fixed width $O(B)$ and an injective even-selection
map. In Proposition~\ref{p1:fixed:targets}, take $H$ larger than this
width. Its regularization loses a fixed small fraction of $\eta L$.
A prime above $H$ has at most one target occurrence, so all other
occurrences in its circuit are source occurrences. The circuit products
are divisors of fixed source values, and the fixed-source CRT and
split-product steps in that proposition are unchanged. The proof uses
the width bound and the target projection rank, not a target space of
dimension exactly $L$. The finitely many channel dilations and
$B^{O(1)}$ offset patterns are absorbed in the margins.
\end{proof}

\subsection{The exact weights of primitive families}

The primitive estimate below combines the dense-host construction of
Section~\ref{p14:comp:confinement}, the homogeneous envelope of
Lemma~\ref{p2:homogeneous:envelope}, and the conditional half-count
through Corollary~\ref{p13:half:connected}.
We first record a separate small-kernel estimate for related counting
arguments; it is not used in the proof of
Proposition~\ref{p13:transfer:primitive}.
For $Y\geq H$, put
\[
 K_Y(n)=\prod_{\substack{\ell>Y\\v_\ell(n)\ \mathrm{odd}}}\ell,\qquad
 a_Y(n)=\prod_{\ell>Y}\ell^{\lfloor v_\ell(n)/2\rfloor}.
\]
Then $n=s_Y(n)a_Y(n)^2K_Y(n)$, where $s_Y(n)$ is $Y$-smooth.

\begin{lemma}[Several small kernels in one window]
\label{p13:transfer:small-kernels}
Fix $A>2$, $0<b,u<1$, and an integer $m$ with $m(1-b)>1$.
For $Y=(\log N)^A$, the number of windows containing $m$ distinct
values with $K_Y(n)\leq N^b$ and $a_Y(n)^2\leq N^u$ is
\begin{equation}
 \ll N^{\max(1-1/A,(1+u)/2)+\varepsilon}.
 \label{p13:transfer:small-kernels-bound}
\end{equation}
Also, with the previously fixed cutoff $H=C_DB$, the set
$\mathcal X_q$ of windows containing distinct $n_1,n_2$
with $K_H(n_1)K_H(n_2)\leq N^q$ has cardinality
$O(N^{q+\varepsilon})$, for fixed $q\geq0$.
\end{lemma}

\noindent The complete proof is given in Section~\ref{p14:comp:transfer-small-kernels}.

\begin{proposition}[Homogeneous mass at fixed primitive arity]
\label{p13:transfer:primitive}
\label{p2:homogeneous:primitive}
Fix an integer $r\ge3$, a critical band, and $\varepsilon>0$.
Let $\mathcal P_{r,N}$ be the primitive $r$-element families of original
windows in $I_N$. With the four weights of
Lemma~\ref{p2:homogeneous:envelope},
\begin{equation}
 \sum_{I\in\mathcal P_{r,N}}q_0(I)
       \ll_{r,C,\varepsilon}N^{-r/2+\varepsilon},
 \qquad
 \sum_{I\in\mathcal P_{r,N}}w(I),\quad
 \sum_{I\in\mathcal P_{r,N}}q(I),\quad
 \sum_{I\in\mathcal P_{r,N}}|c(I)|
       \ll_{r,C,\varepsilon}N^{-r/2+\varepsilon}.
 \label{p13:transfer:primitive-bound}
\end{equation}
For each fixed $\eta>0$, the subfamily
\[
 \mathcal P_{r,N}(\eta)
   =\{I\in\mathcal P_{r,N}:\rho_{\mathrm{rel}}(I)\ge\eta L\}
\]
has $O_{r,C,\eta,\varepsilon}(N^\varepsilon)$ members, and each of
its four total weights is $O_{r,C,\eta,\varepsilon}(N^{1-r+\varepsilon})$.
One scale threshold controls these conclusions and every deterministic
subfamily. No regularity, separation, affine compatibility, or positivity
of the original marginals is required. The arity is fixed before that
threshold is chosen.
\end{proposition}

\begin{proof}
The \hyperref[p18:conf:fixed-primitive]{dense-host construction}
in Section~\ref{p14:comp:confinement} proves the required count.
This part of the construction is geometric: it counts centres before
assigning probability weights, and applies to all true windows.
Primitivity makes each relation-space projection injective, whence
\[
 \rho_{\mathrm{rel}}(I)\le\min_{x\in I}d_x\le L.
\]
Lemma~\ref{p2:homogeneous:envelope} therefore gives
\[
 q_0(I)\le(2p)^r2^L\ll_{r,C}N^{1-r}.
\]
Multiplying by the dense host count proves the dense homogeneous bound.
The other three bounds follow pointwise from the same lemma.

For the full homogeneous sum, choose fixed small $\xi,\delta>0$ and
split at $\rho_{\mathrm{rel}}=\xi L$.
Corollary~\ref{p13:half:connected} counts at most
$O_{r,C,\delta}(N^{r/2+\delta})$ primitive hosts.
On the lower part,
$q_0(I)\ll_{r,C}N^{-r+\xi}$, so their contribution is
$O(N^{-r/2+\xi+\delta})$.
On the upper part, the dense bound just proved with parameter $\xi$
gives $O(N^{1-r+\delta})$.
Because $r\ge3$, $1-r<-r/2$.
Choose $\xi,\delta$ within the requested margin and take the maximum
of the finitely many scale thresholds involved. Pointwise domination
again gives the other three sums, and restriction to any deterministic
subfamily preserves every estimate.
\end{proof}

On the regular set, $q_0(I)=p^r2^{\rho_{\mathrm{rel}}(I)}$.
For ordered lists of distinct starts, the same bounds acquire only the
fixed factor $r!$. Estimates at growing cardinalities will instead use
the independent certificate tail below.

The exact centered expansion is
\eqref{p1:alg:centred-identity}. The retained measure $B_2$ uses its
terms of cardinalities zero and two; the stopping identity controls
the remainder through a positive suffix.

\subsection{An independent extension estimate at all cardinalities}

For a fixed number $s$ of source windows and an effective subspace $W$
of their value space, let
\[
 E_W(u)=\sum_{\substack{U\subset\mathcal I_N\setminus\{\text{sources}\}\\
                      W,(S_x)_{x\in U}\text{ not direct}}}
                 u^{|U|}\prod_{x\in U}p_x,
 \qquad u>0.
\]
The weights here are products of marginal probabilities. They are not
conditional probabilities of dependent extensions.

\begin{lemma}[Uniform independent deficit]
\label{p13:transfer:independent-deficit}
For fixed $s,u,C$ and every $\varepsilon>0$,
\begin{equation}
 E_W(u)\ll_{s,u,C,\varepsilon}N^{-1/2+\varepsilon},
 \label{p13:transfer:independent-bound}
\end{equation}
uniformly in the sources and $W$. The sum includes all cardinalities.
\end{lemma}

\begin{proof}
Set $Y=B^2$ and
\[
 a(n)=\prod_{\substack{\ell>Y\\\ell\mid n}}(1+\ell^{-1/2}),\qquad
 A_x=\prod_{\substack{\ell>Y\\\ell\mid n\text{ for some }n\in V_x}}
                                    (1+\ell^{-1/2}).
\]
H\"older applied to the $B$ positions in a window gives
\[
 \sum_{N\leq x<2N}A_x
 \leq\prod_{i=-1}^{L-1}
          \left(\sum_{N\leq x<2N}a(x+i)^B\right)^{1/B}.
\]
Write $a(n)^B=\sum_{d\mid n}h_B(d)$, where $h_B$ is multiplicative,
supported on squarefree integers with primes exceeding $Y$, and
$h_B(\ell)=(1+\ell^{-1/2})^B-1\ll B\ell^{-1/2}$.
The coefficients are nonnegative, so
\[
 \sum_{n\leq3N}a(n)^B
 \leq3N\prod_{Y<\ell\leq3N}\left(1+\frac{h_B(\ell)}\ell\right)
 \leq3N\exp\left(O\left(B\sum_{m>Y}m^{-3/2}\right)\right)
 \ll N.
\]
Thus $\sum_xA_x\ll N$, with a constant independent of $B$.
The small-prime contribution satisfies
\[
 A_{\leq Y}=\prod_{\ell\leq Y}(1+\ell^{-1/2})
       \leq\exp(O(B/\log B))=N^{o(1)}.
\]
Chebyshev's bound and partial summation suffice for this estimate.

Let $P_0$ contain the small primes and the prime factors of the fixed
sources. Their total logarithmic size is $O_s(B\log N)$.
Using the same $Y=B^2$, we have
\[
 \sum_{\substack{\ell\in P_0\\\ell>Y}}\ell^{-1/2}
 \leq\frac{\sum_{\ell\in P_0}\log\ell}{\sqrt Y\log Y}
       =O_s(B/\log B).
\]
The primes up to $Y$ have the same bound by partial summation.
Consequently $A_0=\prod_{\ell\in P_0}(1+\ell^{-1/2})
=\exp(O_s(B/\log B))=N^{o(1)}$.
If $P_k$ also includes the primes of an
arbitrary list $x_1,\ldots,x_k$, then
\[
 \prod_{\ell\in P_k}(1+\ell^{-1/2})
       \leq A_0A_{\leq Y}\prod_{j=1}^k A_{x_j}.
\]
The elementary proof of the exceptional-target estimate
in Proposition~\ref{p1:arith:fixed-branching}, before restricting the
number of sources, gives
\begin{equation}
 D(x_1,\ldots,x_k)
 \ll B(s+k)+B\sqrt N\prod_{\ell\in P_k}(1+\ell^{-1/2}).
 \label{p13:transfer:explicit-exception}
\end{equation}
Contacts account for the first term. Outside them, a selected target
value whose odd prime factors all belong to $P_k$ has the form $a v^2$,
with $a$ squarefree and supported on $P_k$. Summing
$\sqrt{N/a}$ over these $a$ gives the second term, with $B$ possible
placements. This upper bound also includes local defects.

Put $w_x=up_x$, $w_*\ll N^{-1}$,
$M_0=\sum_xw_x=O_{u,C}(1)$, and
$M_1=\sum_xw_xA_x=O_{u,C}(1)$.
Every non-direct extension of size $h$ has an exceptional exposure
in each of its $h!$ orders. Sum over the possible first exceptional
position, allowing repeated centers for an upper bound. The first term
of \eqref{p13:transfer:explicit-exception} contributes at most
\[
 O(Bw_*)\sum_{h\geq1}\frac1{h!}
              \sum_{i=1}^h(s+i-1)M_0^{h-1}=O(B/N).
\]
The second contributes at most
\[
 O(B\sqrt Nw_*A_0A_{\leq Y})
 \sum_{h\geq1}\frac1{h!}\sum_{i=1}^h M_1^{i-1}M_0^{h-i}
       =N^{-1/2+o(1)}.
\]
The double sum is bounded by $e^{\max(1,M_0,M_1)}$.
The varying number of sources has therefore been averaged explicitly;
no constant from a fixed-order theorem has been used at a growing order.
\end{proof}

\begin{lemma}[A fixed number of extensions of a pair]
\label{p13:transfer:fixed-deficit}
For every fixed $k\geq1$,
\begin{equation}
 \sum_{|e|=2}|c(e)|
 \sum_{\substack{U\cap e=\varnothing,\ |U|=k\\
                  S_e,(S_z)_{z\in U}\text{ not direct}}}
                  \prod_{z\in U}p_z
 \ll_{k,C,\varepsilon}N^{-3/2+\varepsilon},
 \qquad S_e=\sum_{i\in e}S_i.
 \label{p13:transfer:fixed-pair-bound}
\end{equation}
\end{lemma}

\begin{proof}
If the new windows are not direct among themselves, choose a primitive
subfamily. A primitive of fixed size $h\geq2$ has independent mass
$O(N^{-h/2+\eta})$ by Theorem~\ref{p13:half:conditional} with no
prescribed sources. The largest such cost is $N^{-1+\eta}$.
After multiplication by $A_2$ and summation of the remaining independent
windows this is $N^{-5/3+O(\eta)}$.

Otherwise choose a minimal nonempty $A\subseteq U$ with
$S_e\cap\sum_{a\in A}S_a\ne0$.
If $|A|=1$, the total cost is the one-target deficit
of Proposition~\ref{p13:activity:deficit}.
If $h=|A|\geq2$, a relation meeting $S_e$ has a nonzero projection in
each of the $h$ target spaces, by minimality. Conditional on $e$,
Theorem~\ref{p13:half:conditional} gives $N^{h/2+\eta}$ possibilities.
The product of the $h$ target marginals costs $O_h(N^{-h})$; summing
the pair weights therefore gives $N^{-2/3-h/2+O(\eta)}$.
The remaining $k-h$ independent weights have bounded sum. There are
only finitely many choices of $h$ and roles because $k$ is fixed.
\end{proof}

\subsection{Uniform certificate tails and the deficit of all pairs}

We record the part of the prime-certificate argument that is uniform in
the number of blocks. A block may be an original window or one of a
fixed finite collection of geometric compressions of width $O(B)$.
Its center ranges over $O(N)$ values and its independent weight is
bounded by a fixed multiple of $p$. A relation of full support selects
a nonzero even vector in every block.

\begin{lemma}[Independent full-support tails]
\label{p13:transfer:independent-tail}
Fix a critical band, fixed bounds on the block widths and centre ranges,
a weight $v>0$, and an exponent $a<2$.
There exist a fixed integer $s\ge3$ and a scale threshold such that,
for every $N$ above that threshold,
\begin{equation}
 \sum_{\substack{|F|\ge s\\F\text{ has a full-support relation}}}
                  \prod_{x\in F}(vp_x)\le N^{-a}.
 \label{p13:transfer:tail-independent}
\end{equation}
The same conclusion holds with one block of any of the fixed compressed
types, weighted by $vp$, and with the remaining factors $vp_x$.
The cutoff and threshold depend only on the fixed parameters, not on
$N,L$ or the chosen blocks. In particular the cutoff is fixed before
any later exponent margin.
\end{lemma}

\begin{proof}
Here are the parameter calculations in the certificate argument of
Lemmas~\ref{p1:core:moderate}--\ref{p1:core:generator}.
Choose $Y=(\log N)^{A_0}$ and a kernel threshold $T=N^b$, with
$A_0>1$ and $0<b<1$. A block containing a value whose odd kernel above
$Y$ is at most $T$ is marked. If
$1/2<\sigma<1$ and $A_0(1-\sigma)<1$, the Rankin count gives
$N^{1-\delta+o(1)}$ marked centers, where
$\delta=(1-b)(1-\sigma)>0$.
Every unmarked block in a full-support relation has two selected
values of kernel exceeding $T$. Their kernels are coprime, since
$Y$ exceeds the fixed block diameter.

For a certificate in which every receiving modulus is at most $O(NB)$,
the CRT and the exponential sum over cardinalities give independent
mass
\[
 N^{-2b+4/A_0+o(1)}.
\]
Here $m=\lceil2\log(O(N))/\log Y\rceil$ and
\[
 \log(B^m(m+1)!)=(4/A_0+o(1))\log N.
\]
If no such certificate exists, each unmarked block has a saturated
neighbor. Its directed degree is $N^{2/A_0+o(1)}$ in both directions,
by Lemma~\ref{p1:core:degrees}.
When $2/A_0+\delta<1$, the component generator of
Lemma~\ref{p1:core:generator}, tilted by $N^{\delta/2}$, stays bounded.
The mass at cardinality at least $s$ is consequently
$N^{-s\delta/2+o(1)}$.
Choose $A_0$ large and then $b$ close enough to one that
$2b-4/A_0>a$; choose an allowed $\sigma$ and then $s$ with
$s\delta/2>a$. All these choices are made before $N$.

The proof uses the actual prime divisors of selected values and a fixed
bound on the block width. Changing one block to a fixed geometric type
changes only constant factors and $B^{O(1)}$ offset choices. Its two
anchors, receiving congruences, and degree bounds obey the same estimates.
Thus the same parameter choices prove the compressed assertion.

The size cutoff can be chosen before any final $\varepsilon$.
Indeed, fix $a<2$, put $a'=(a+2)/2$ and
$\varepsilon'=(2-a)/4$, and apply the established estimate with
these fixed parameters. Since $-a'+\varepsilon'<-a$, it yields the
pure bound $N^{-a}$ above a suitable threshold, for both versions
with the same fixed cutoff. This argument retains $a<2$ and a fixed
bound on the compressed block width.
\end{proof}

For $e=\{x,y\}$ put $E_e(u)=E_{S_e}(u)$ and
$D_2(u)=\sum_{|e|=2}|c(e)|E_e(u)$.

\begin{proposition}[The pair deficit over all cardinalities]
\label{p13:transfer:pair-deficit}
For fixed $u>0$ and every $\varepsilon>0$,
\begin{equation}
 D_2(u)\ll_{u,C,\varepsilon}N^{-3/2+\varepsilon}.
 \label{p13:transfer:pair-deficit-bound}
\end{equation}
In particular it is smaller than the $N^{-4/3}$ scale required below.
\end{proposition}

\begin{proof}
First consider extensions with an internal primitive family of new
windows. At each fixed size their independent mass is $O(N^{-1+\eta})$
by the half-exponent count; at all larger sizes apply
Lemma~\ref{p13:transfer:independent-tail} with any $a>1$.
Summing free complements costs at most $e^{u\mu}$. Their contribution
to $D_2$ is $O(A_2N^{-1+\eta})=O(N^{-5/3+2\eta})$.

For a direct extension, choose its minimal subfamily $A$ crossing $S_e$.
Use Lemma~\ref{p13:activity:pair-partition}. Weak and exceptional pairs
have total activity $O(N^{-1+\eta})$ and $O(N^{-1+\eta})$,
respectively; Lemma~\ref{p13:transfer:independent-deficit} bounds their
complete contribution by $N^{-3/2+O(\eta)}$.
There remain good pairs in a finite set of fixed channels. The cases
$|A|<s$ are covered by Lemma~\ref{p13:transfer:fixed-deficit}.
For $|A|\geq s$, compress the good pair geometrically. Minimality and
directness of $A$ give a full-support relation on the compressed block
and all blocks of $A$. The independent weight assigned to the
compressed center in Lemma~\ref{p13:transfer:independent-tail} is $p$,
whereas the required pair weight is at most $N^{-\kappa_b+o(1)}$,
$\kappa_b=2-1/b\geq5/3$. The ratio is at most
$N^{1-\kappa_b+o(1)}$. Choosing $a=1$ in that lemma bounds this tail
by $N^{-\kappa_b+o(1)}\leq N^{-5/3+o(1)}$.
Each good pair is represented by a fixed-width pattern and one center;
the $B^{O(1)}$ patterns are absorbed in the margins. Free complements
again cost a constant. Choose the finitely many internal margins after
$\varepsilon$ to conclude.
\end{proof}

\subsection{Every fixed connected order reduces to triples}

\begin{proposition}[Reduction of connected activities]
\label{p13:transfer:fixed-activities}
For every fixed $r\geq4$ and every $\varepsilon>0$,
\begin{equation}
 \sum_{\substack{|I|=r\\I\text{ connected}}}|c(I)|
 \ll_{r,C,\varepsilon}N^\varepsilon A_3+N^{-4/3+\varepsilon}.
 \label{p13:transfer:fixed-activity-bound}
\end{equation}
The incompatible part, for every fixed $r\geq4$, is
$O_{r,C,\varepsilon}(N^{-3/2+\varepsilon})$.
\end{proposition}

\begin{proof}
We first bound compatible families by their positive probabilities.
Let $T_3^+$ denote the sum of $q(T)$ over connected compatible triples.
For a primitive triple, $q(T)\leq2c(T)$. For a nonprimitive compatible
triple,
\[
 q(T)=c(T)+\sum_{e\subset T,\ |e|=2}c(e)p_{T\setminus e}
                         +\prod_{i\in T}p_i.
\]
The pair terms sum to the one-target deficit, and the independent term
has mass $O(N^{-3/2+\eta})$ by the half-exponent count. Therefore
\begin{equation}
 T_3^+\leq2A_3+O(N^{-3/2+\eta}).
 \label{p13:transfer:positive-triples}
\end{equation}
Families containing such a triple have mass $N^\eta T_3^+$ after
positive propagation~\eqref{p13:exact:propagation}.
Families containing a primitive of size at least four have mass
$N^{-4/3+\eta}$, by Proposition~\ref{p13:transfer:primitive} and the
same propagation. All seed sizes here are bounded by the fixed $r$.

Consider a remaining compatible connected family. It contains a
dependent pair $e$; otherwise a minimal dependent subfamily would be
one of the seeds just treated. Put $U=S_e$ and choose a nonempty
$A\subset I\setminus e$ minimal with
$U\cap\sum_{a\in A}S_a\ne0$. A single target gives a connected triple,
so $h=|A|\geq2$. If $A$ contains a proper primitive $P$, then
$U\cap\sum_{i\in P}S_i=0$ by minimality. Thus
$q(e\cup P)=q(e)q(P)$. Only $|P|=2$ remains, since larger primitives
were already treated. Compatible dependent pairs satisfy $q(e)\leq2c(e)$,
so the total seed mass is at most $4A_2^2$.
Propagate it to $I$.

Suppose next that $A$ is direct. The nullity $d$ of the compressed
family $U,(S_a)_{a\in A}$ is at most $L$, and
\[
 q(e\cup A)=q(e)\Bigl(\prod_{a\in A}p_a\Bigr)2^d.
\]
For $d<\eta L$, the conditional half-exponent count of the $h$ targets
gives a cost at most $A_2N^{-h/2+O(\eta)}$, hence
$N^{-5/3+O(\eta)}$. For $d\geq\eta L$, fix $h-2$ members of $A$.
The last two targets are each direct from the sum of $U$ and these
fixed targets, and are direct from one another. Otherwise there would
be an internal dependence in $A$ or an earlier crossing of $U$.
Lemma~\ref{p13:transfer:dense-targets} gives conditional weighted cost
$N^{-1+\eta}$. The independent weights of the $h-2$ additional sources
sum to a constant; multiplication by the pair mass gives
$N^{-5/3+O(\eta)}$ again. If $A$ is itself primitive of size at least
three, it was already one of the excluded seeds.

It remains that $A=f=\{y,z\}$ is a dependent pair. By minimality,
$U\cap S_y=U\cap S_z=0$. Put
\[
 d_e=\dim(S_x\cap S_{x'}),\quad d_f=\dim(S_y\cap S_z),\quad
 \delta=\dim(U\cap S_f),\qquad e=\{x,x'\}.
\]
If $\delta<\eta L$, then
$q(e\cup f)=q(e)q(f)2^\delta$, and the total is
$O(N^\eta A_2^2)$.
For $\delta\geq\eta L$, choose $\theta$ from the dense-target lemma.
If $f$ is nonaligned or $d_f\leq\theta L$, that lemma gives
$N^{-5/3+O(\eta)}$ after summing $e$.
If $f$ is a good pair of a fixed channel, fix $e$ and use
Lemma~\ref{p13:transfer:compressed-target}; there are only
$N^\eta$ choices for the compressed center of $f$. Linear algebra gives
\begin{equation}
 d_f+\delta\leq L,
 \qquad q(e\cup f)\leq p_*q(e).
 \label{p13:transfer:two-pair-rank}
\end{equation}
Indeed the projection of $U\cap(S_y+S_z)$ modulo $S_y$ is injective,
and its image has dimension at most $\dim S_z-d_f$.
This case also costs $N^{-5/3+O(\eta)}$.

Every aligned pair with rank greater than $\theta L$ has bounded
channel height, by Lemma~\ref{p1:arith:alignedrank}. Outside the good
pairs at those finitely many heights, the normalization estimates in
Theorem~\ref{p1:arith:pairs} and
 Lemma~\ref{p1:arith:fixed-channel-mass} give at most
$N^{1/2+\eta}$ exceptional aligned pairs. The endpoint pairs of height
two and the pairs meeting an irregular window satisfy the same bound;
height one has rank $o(L)$ when compatible.
Call this exceptional collection $\mathcal B$.
If only $f$ belongs to $\mathcal B$, exchange $e$ and $f$ and use one
of the preceding cases. This exchange is valid because a target in
$e$ intersecting $S_f$ would form a connected triple, already removed.
If both belong to $\mathcal B$, there are at most $N^{1+2\eta}$ hosts.
The symmetric forms of \eqref{p13:transfer:two-pair-rank} give
\[
 d_e+d_f+\delta\leq L+\min(d_e,d_f)\leq\tfrac32L+o(L),
\]
where the final inequality uses
Theorems~\ref{p13:rig:nonaligned} and~\ref{p13:rig:aligned}.
The joint probability is at most $N^{-5/2+o(1)}$, so this contribution
is $N^{-3/2+O(\eta)}$. These cases exhaust the possible minimal sets
$A$. Positive propagation adds the remaining windows, proving the
compatible part of \eqref{p13:transfer:fixed-activity-bound}.

For incompatible families we use induction on $r$, starting with the
triple estimate. The exact identity is
\begin{equation}
 c(I)=-\prod_{i\in I}p_i-
          \sum_{\substack{J\subsetneq I\\|J|\geq2}}
                     c(J)\prod_{i\in I\setminus J}p_i.
 \label{p13:transfer:incompatible-expansion}
\end{equation}
The independent term over connected $r$-tuples is
$O(N^{-r/2+\eta})$. The pair terms cost $O(N^{-3/2+\eta})$ by
Lemma~\ref{p13:transfer:fixed-deficit}.
For a fixed proper $J$ of size at least three, connectedness of $I$
requires a non-direct extension of its total space; its independent
cost is $N^{-1/2+\eta}$ by
Lemma~\ref{p13:transfer:independent-deficit}.
Canonical factorization of $c(J)$ has no singleton factors.
By induction a factor of size at least three costs
$N^\eta A_3+N^{-4/3+\eta}$; a decomposition consisting only of pairs
has at least two of them and costs $O(A_2^2)$.
There are finitely many partitions at each fixed size. Multiplying by
the independent extension cost proves
\eqref{p13:transfer:fixed-activity-bound} at order $r$.
Inserting the arithmetic bound $A_3\ll N^{-41/30+\eta}$ from
Corollary~\ref{p13:third:activity} into the same induction gives the
stated $N^{-3/2+\varepsilon}$ incompatible activity. No law
approximation or lower bound has been used in this induction.
\end{proof}

\subsection{A uniform tail after 256 blocks}

The preceding proposition has constants depending on its fixed order.
We now use the certificate generator to handle all larger orders in
the stopped expansion. The number $256$ is a sufficient fixed cutoff,
not an optimal threshold.

\begin{lemma}[Certificate budgets with several anchors]
\label{p13:transfer:anchor-budgets}
Choose an even integer $t\geq2$, $A_0>1$, $0<b<1$, and
$1/2<\sigma<1$ with $A_0(1-\sigma)<1$. Put
\[
 \delta=(1-b)(1-\sigma),\qquad \theta=t/A_0.
\]
Suppose each unmarked block in a family has a relation selecting at
least $t$ values in that block; the relation may depend on the block.
Mark a block when some value has odd kernel above
$Y=(\log N)^{A_0}$ at most $N^b$.
Under any fixed independent weight per block, the moderate certificates
have total mass
\begin{equation}
 N^{-tb+2t/A_0+o(1)}.
 \label{p13:transfer:moderate-budget}
\end{equation}
If $\theta+\delta<1$, the saturated families of size at least $s$
have total independent mass
\begin{equation}
 N^{-s\delta/2+o(1)}.
 \label{p13:transfer:saturated-budget}
\end{equation}
\end{lemma}

\begin{proof}
This is the calculation in Lemma~\ref{p13:transfer:independent-tail}
with $t$ anchors. Their pairwise coprime kernels have product exceeding
$N^{tb}$ and at most
$m_t=\lceil t\log(O(N))/\log Y\rceil$ prime factors.
The CRT bound and exponential cardinality sum have combinatorial cost
$B^{m_t}(m_t+1)!=N^{2t/A_0+o(1)}$, proving
\eqref{p13:transfer:moderate-budget}.
The saturated graph has degree $N^{\theta+o(1)}$ in both directions;
the number of marked vertices is $N^{1-\delta+o(1)}$.
After tilting by $N^{\delta/2}$, the three terms of the component
generator of Lemma~\ref{p1:core:generator} are
\[
 N^{-\delta/2+o(1)},\quad
 N^{-1+\theta+\delta/2+o(1)},\quad
 N^{-1+\theta+\delta+o(1)}.
\]
They remain bounded, and in fact tend to zero, under the stated
condition. Removing the tilt proves
\eqref{p13:transfer:saturated-budget}. The inequality $p_x\leq2p$
is absorbed by doubling the fixed weight. The arguments concern true
prime factors and permit contacts and irregular source windows.
\end{proof}

For a family $D$, let $\mathcal K(D)$ be the kernel of the sum map
$\bigoplus_{x\in D}S_x\to\sum_{x\in D}S_x$, and set
\[
 d_x(D)=\dim\operatorname{proj}_{S_x}\mathcal K(D)
       =\rho(D)-\rho(D\setminus\{x\}).
\]
Call $D$ a $10$-core when each $d_x(D)\geq9$.
The effective projection admits a linear section in the formal even
coordinates. Setting nine pivot coordinates to one gives a word of
weight at least nine; even parity makes its weight at least ten.
Thus the preceding budgets apply with $t=10$.
For a compatible family Fourier expansion gives exactly
\begin{equation}
 \frac{c(D)}{q(D)}
 =\P_{v\ \mathrm{uniform\ in}\ \mathcal K(D)}
       (\operatorname{proj}_{S_x}v\ne0\text{ for every }x\in D)
 \geq1-|D|2^{-9}.
 \label{p13:transfer:core-ratio}
\end{equation}
In particular $q(D)\leq2c(D)$ for $|D|<256$.

\begin{proposition}[Uniform connected and primitive tails]
\label{p13:transfer:uniform-tail}
For fixed $w>0$, every $\varepsilon>0$, and every $K_N=o(L)$,
\begin{align}
 \sum_{\substack{I\text{ connected},\ 256<|I|\leq K_N\\
                         \rho_*(I)\leq2L}}
              w^{|I|}|c(I)|&\ll N^{-4/3+\varepsilon},
                    \label{p13:transfer:connected-tail}\\
 \sum_{\substack{P\text{ primitive}\\|P|>256}}
              w^{|P|}|c(P)|&\ll N^{-4/3+\varepsilon}.
                    \label{p13:transfer:primitive-tail}
\end{align}
The second sum includes all cardinalities. Here
$\rho_*(I)=\max\{\rho(A):A\subseteq I,\ q(A)>0\}$.
\end{proposition}

\begin{proof}
For compatible $10$-cores of nullity at most $2L$, choose
\[
 t=10,\quad A_0=12,\quad b=31/60,\quad
 \sigma=23/25,\quad\delta=29/750,\quad\theta=5/6.
\]
The condition $\theta+\delta<1$ is strict. Multiplying the independent
budgets by $2^{2L}=O_C(N^2)$ gives, at sizes at least $256$,
\begin{equation}
 \sum_D w^{|D|}q(D)
 \ll N^{-3/2+o(1)}+N^{-1106/375+o(1)}.
 \label{p13:transfer:large-core}
\end{equation}
Indeed $2-10(31/60)+20/12=-3/2$ and
$2-256(29/1500)=-1106/375$.

If $\rho_*(I)\leq L/60$, the centered expansion gives
\[
 |c(I)|\leq2^{|I|}\Bigl(\prod_{x\in I}p_x\Bigr)2^{L/60}.
\]
A nonzero centered coefficient has a full-support Fourier relation,
so two anchors are available in every block. Use
\[
 t=2,\quad A_0=12,\quad b=17/20,\quad
 \sigma=23/25,\quad\delta=3/250,\quad\theta=1/6.
\]
Starting at cardinality $256$, the two costs after the rank factor are
\begin{equation}
 N^{-27/20+o(1)}+N^{-2279/1500+o(1)}.
 \label{p13:transfer:low-rank-tail}
\end{equation}
The four costs in \eqref{p13:transfer:large-core} and
\eqref{p13:transfer:low-rank-tail} leave the exact margins
\[
 \begin{aligned}
 \frac32-\frac43&=\frac16,&
 \frac{1106}{375}-\frac43&=\frac{202}{125},\\
 \frac{27}{20}-\frac43&=\frac1{60},&
 \frac{2279}{1500}-\frac43&=\frac{93}{500}.
 \end{aligned}
\]
Thus the smallest margin is $1/60$. For the fixed certificate parameters
and fixed weight $w$, every displayed $o(1)$ loss is less than $1/120$
for sufficiently large $N$; no certificate parameter is allowed to vary
with $N$.

For the remaining connected $I$, choose deterministically a compatible
$A\subseteq I$ attaining $\rho_*(I)>L/60$. Delete blocks of projection
dimension at most eight until a $10$-core $D$ remains. Since
$8K_N=o(L)$, its nullity exceeds $L/120$ for large $N$, so $|D|\geq2$.
With $r=|I|$ and $h=|D|$, the centered expansion and maximality of
$\rho_*(I)$ imply
\begin{equation}
 |c(I)|\leq2^r2^{8(r-h)}
               \Bigl(\prod_{x\in I\setminus D}p_x\Bigr)q(D).
 \label{p13:transfer:peeling}
\end{equation}
The elements outside $A$ are already in this product; there is no
enumeration of deletion orders. All fixed powers of two can be absorbed
in the independent weight of the complements.

If $h\geq256$, sum the complements freely and apply
\eqref{p13:transfer:large-core}. If $3\leq h<256$, then
$q(D)\leq2c(D)$ by \eqref{p13:transfer:core-ratio}.
Proposition~\ref{p13:transfer:fixed-activities}, the arithmetic triple
bound, and canonical factorization show that the sum of $|c(D)|$ at
each such fixed size is $O(N^{-1+\eta})$. Because $D$ is proper in
the connected $I$, its complement is a non-direct independent extension.
Lemma~\ref{p13:transfer:independent-deficit} adds $N^{-1/2+\eta}$.
If $h=2$, then $D=e$ is a compatible dependent pair and $q(e)\leq2c(e)$;
the complement is exactly the pair deficit of
Proposition~\ref{p13:transfer:pair-deficit}. These bounds prove
\eqref{p13:transfer:connected-tail}.

A primitive family has nullity at most $L$. If it is incompatible,
$|c(P)|=\prod_Pp_x$ and the independent two-anchor budgets suffice.
If it is compatible with nullity at most $L/60$, use
\eqref{p13:transfer:low-rank-tail}. Otherwise each projection has
dimension $\rho(P)>L/60$, so it is itself a $10$-core for large $N$.
Apply \eqref{p13:transfer:large-core} directly, without an upper
cardinality cutoff. This proves \eqref{p13:transfer:primitive-tail}.
\end{proof}

\subsection{Conditional dense targets and small-kernel counts}
\label{p14:comp:transfer}

We prove the conditional dense-pair estimate of
Lemma~\ref{p13:transfer:dense-targets} and then the separate auxiliary
small-kernel estimate of Lemma~\ref{p13:transfer:small-kernels}.
The first supplies a fixed-source input to the reconstruction;
the second completes the auxiliary statement recorded above.
All source counts, widths, and rank thresholds are fixed before
$N$ tends to infinity. Neither proof uses the finite-transfer theorem
or the law approximation.

\subsubsection{Proof of Lemma~\ref{p13:transfer:dense-targets}}
\label{p14:comp:transfer-dense-targets}

\begin{proof}
We first count target pairs, keeping the number of binary components in
\emph{each} target explicit. All component counts below include isolated
active coordinates.

\paragraph{The two injective projections.}
Put
\[
 R=\ker\bigl(W\oplus S_y\oplus S_z\longrightarrow W+S_y+S_z\bigr),
 \qquad \dim R=d.
\]
If an element of $R$ has zero $y$-projection, its other two entries
belong to $W\cap S_z=0$. Hence the projection $R\to S_y$ is
injective; the other projection is injective by $W\cap S_y=0$.
In particular $d\leq\min(\dim S_y,\dim S_z)\leq L$.
Represent $W$ by a linear section in the physical source coordinates,
and each target space by a section in its formal even-selection space.
These sections preserve both injective target projections and all actual
prime-valuation equations, including on an irregular window.

Fix $0<\delta<1/2$, to be chosen inside the final exponent margin,
and choose fixed positive $\xi,\theta$ with
\[
 \xi\leq\tfrac14\min(\eta,\delta),\qquad
 \theta\leq\tfrac18\min(\eta,\delta).
\]
Apply Lemma~\ref{p1:fixed:recovery} to obtain $R'\subseteq R$ with
$d':=\dim R'\geq d-\xi L$. Choose its recovery parameter large
enough to give this loss and to control circuits in the $s+2$ physical
blocks. Every nonzero coordinate label on $R'$ then has a fixed
bounded multiplicity $K$.

For each prime $\ell>H\asymp B$, pair equal active labels in its
row. All edges of the resulting binary graph join equal nonzero
labels, so every component lies within one label class and has at
most $K$ vertices. The coordinate labels in either target span
$(R')^*$, since its projection is injective. A component contributes
only one label to this span, even if it meets that target several times.
Consequently each target meets at least $d'$ binary components.
This is a separate lower bound for each target, not just for their union.

\paragraph{Enumerating coefficients from the fixed sources.}
After the equal labels have been paired, the remaining distinct labels
in a prime row split into minimal circuits. Each such circuit uses at
least three physical blocks: $\ell>H$ has at most one occurrence in
any block. Since only two blocks are free, every circuit contains a
source occurrence. The product of primes assigned to a circuit support
therefore divides a fixed source value.
The recovery bound gives a fixed bound on the number of circuit supports
incident to any selected coordinate. For a fixed number of selected
binary components, enumerate their positions, these circuit supports,
one source occurrence on each support, and divisors of the corresponding
source values. The cost is
$B^{O(1)}N^{o(1)}=N^{o(1)}$. Small-prime parities cost
$2^{O(\pi(H))}=N^{o(1)}$ as well. Thus the squarefree coefficients
of their component equations have $N^{o(1)}$ choices and height
$N^{A_0}$ for a fixed $A_0$. The height bound per component is fixed
once $s$, the recovery parameters and the width multiplier are fixed;
it does not increase when more disjoint component equations are selected.
The number of equations required by Lemma~\ref{p1:arith:geometric}
is chosen afterwards. No subspace or full deletion pattern is enumerated.

\paragraph{Removing the small aligned curves.}
Two exact units between the targets determine a reduced alignment of
height $O(B)$. Two distinct alignments of this height would force
$y,z=O(B^3)$, impossible in the critical range. If there are fewer than
two exact units, no removal is needed. Otherwise let $u\geq2$ be the
number of units on the unique alignment. Their even selections have dimension
$u-1$ before passage to square classes, and a target has at most one
local rank defect. Their common image therefore gives
\[
 u-2\leq\dim(S_y\cap S_z)\leq\theta L
\]
in the weak aligned case. Keep at most one of these units and exclude
from selection every binary component meeting an endpoint of another
unit. At most $2(u-1)\leq2\theta L+2$ components are excluded.
This deletes components from the selectable collection; it does not
restrict $R'$ again. The surviving positions contain no two exact units
on an alignment, which excludes the small-curve alternatives in the
proof of Lemma~\ref{p1:arith:geometric}. No removal is needed for a
nonaligned pair.

For $t=y,z$, write $m_t$ for the number of selectable components
meeting target $t$. The separate projection bounds now give
\begin{equation*}
 m_t\geq d'-2\theta L-2
      \geq d-(\xi+2\theta)L-2.
\end{equation*}
Thus $m_t\geq\eta L/3$ for large $N$ whenever $d\geq\eta L$;
if $d>(1/2+\delta)L$, then
$m_t>(1/2+\delta/3)L$ for both targets.

\paragraph{The first stratum: a positive rank proportion.}
A component type records its number of coordinates in each physical
block. There are finitely many types, because the component size is at
most $K$. If a type meeting both targets occurs sufficiently often,
select the fixed number of its components required by the two-variable
geometric count. With the small curves excluded above and coefficients
of height $N^{A_0}$, the proof of Lemma~\ref{p1:arith:geometric}
gives $N^{1/2+\varepsilon'}$ target pairs, including the
$N^{o(1)}$ pattern and coefficient choices.

Otherwise only a bounded number of components meet both targets.
Each target still has a positive proportion of $L$ components avoiding
the other target. In each target choose a univariate type occurring with
positive frequency, and then the fixed number of its components needed
by the one-variable part of Lemma~\ref{p1:arith:geometric}, taking
at least two. Their component equations form a one-variable system
with fixed coefficients and at least two distinct selected offsets;
different components have disjoint vertices. In the degree-one case,
these are precisely the two linear factors for
Lemma~\ref{p1:arith:pell}. The one-variable count gives
$N^{\varepsilon'}$ target pairs after allocating the margin between
the two centers and the coefficient choices. Every selected set has fixed size, so its even-selection
square-class map is injective for large $N$ by
Lemma~\ref{p1:arith:runge}; irregularity of the entire window is
irrelevant to this local use. We have proved
\[
 \#\{(y,z):d\geq\eta L\}\ll N^{1/2+\varepsilon'}.
\]
Both counts here and below impose the pair restriction in the lemma.

\paragraph{The second stratum: rank greater than half a window.}
Suppose $d>(1/2+\delta)L$. Let $n_{1,t}$ be the number of selectable
components using exactly one coordinate in target $t$. Every other
component meeting that target uses at least two of its $B=L+1$
coordinates. Hence, separately for $t=y,z$,
\[
 B\geq n_{1,t}+2(m_t-n_{1,t}),\qquad
 n_{1,t}\geq2m_t-B>\frac{2\delta}{3}L-1.
\]
If a mixed type with one coordinate in either target occurs sufficiently
often, the degree-one case of the geometric count gives
$N^{\varepsilon'}$ pairs directly. Otherwise only boundedly many of
the $n_{1,t}$ components are mixed. The displayed inequality then
provides two components for each target, each using one coordinate of
that target and no coordinate of the other. The resulting two distinct
linear factors give the uniform two-value Pell count for each center.
Thus
\[
 \#\{(y,z):d>(1/2+\delta)L\}\ll N^{\varepsilon'}.
\]
This explains the threshold $L/2$: above it, the coordinate budget
forces singleton occurrences in each target.

Finally $p_y,p_z\ll N^{-1}$ and $2^L\asymp_C N$.
The stratum $\eta L\leq d\leq(1/2+\delta)L$ has weighted cost
$N^{1/2+\varepsilon'}N^{-2+1/2+\delta}$, and the stratum above it
has cost $N^{\varepsilon'}N^{-2+1}$. Choose $\delta>0$ and then
$\varepsilon'>0$ so that $\delta+\varepsilon'<\varepsilon$;
all preceding choices are fixed before $N$. This proves
\eqref{p13:transfer:dense-target-bound}.
In a primitive family, each target is direct from the prescribed
$r-2$ sources separately, as well as from the other target; the full
nullity is at most $L$. Multiplication by the $r-2$ source marginals
and summation over the prescribed source collection gives
\eqref{p13:transfer:restricted-dense}, after dividing the final exponent
margin between the source count and the conditional estimate.
\end{proof}

\subsubsection{Proof of Lemma~\ref{p13:transfer:small-kernels}}
\label{p14:comp:transfer-small-kernels}

\begin{proof}
For the first assertion fix the $m$ offsets, at a polylogarithmic cost,
and write $d_i=n_i/K_Y(n_i)=s_i a_i^2$. Since
$d_i\gg N^{1-b}$ and $\gcd(d_i,d_j)\ll B$,
\[
 \operatorname{lcm}(d_1,\ldots,d_m)
 \geq\frac{\prod_i d_i}{\prod_{i<j}\gcd(d_i,d_j)}
 \geq N^{m(1-b)-o(1)}>N.
\]
The $a_i$ are pairwise coprime. If $\prod_i a_i^2>N$, multiply the
square factors in a fixed order until their product first exceeds $N$.
The resulting square $D$ lies between $N$ and $N^{1+u}$, so it has
at most $N^{(1+u)/2}$ possible roots. Assign its complete prime powers
to the $m$ offsets; the number of assignments is
$m^{\omega(D)}=N^{o(1)}$. The CRT leaves at most one center modulo
$D>N$ in the interval.

If $\prod_i a_i^2\leq N$, start with this product and add the small
prime factors from the least common multiple until the first crossing
of $N$. Now $N<D\leq NY$ and $D=sa^2$ with $s$ $Y$-smooth.
For fixed $\sigma>\max(1/2,1-1/A)$, the number of such modules is at most
\[
 (NY)^\sigma\sum_{a\geq1}a^{-2\sigma}
       \prod_{\ell\leq Y}(1-\ell^{-\sigma})^{-1}
       =N^{\sigma+o(1)}.
\]
Choose $\sigma$ just above $1-1/A$. Assigning the complete prime powers
again costs $N^{o(1)}$ and the CRT gives at most one center. This proves
\eqref{p13:transfer:small-kernels-bound}.

For the second assertion, use $H=C_DB$ as in
Lemma~\ref{p13:half:small-kernels}.
That lemma gives the result for $q>0$.
For $q=0$, use $\mathcal X_0\subseteq\mathcal X_{\varepsilon/2}$
and apply the lemma with error margin $\varepsilon/2$.
\end{proof}

\section{Uniform independent support counts}
\label{p1:uniform:appendix}

\subsection{Full-support relations at all cardinalities}

For $G\subseteq G_N$ and $r\ge2$, let $\mathcal H_{r,N}(G)$ consist
of the ordered lists of $r$ distinct starts in $G$, with pairwise
distances greater than $L$, for which there exist
\[
 s_i\in S_{x_i}\setminus\{0\},\qquad s_1+\cdots+s_r=0.
\]
The projections are nonzero in their effective square-class spaces.
Minimality and affine compatibility are not required.

\begin{proposition}[A uniform weighted count of full supports]
\label{p1:uniform:full-support}
For a fixed critical band, fixed $u>0$ and $\varepsilon>0$, uniformly
in deterministic $G\subseteq G_N$ and integers $s\ge2$,
\begin{equation}
 \sum_{r=s}^{|G|}\frac{u^r}{r!}
     \sum_{\boldsymbol x\in\mathcal H_{r,N}(G)}p^r
       \ll_{u,C,\varepsilon}N^{-\min\{s/2,2\}+\varepsilon}.
 \label{p2:uniform:full-support-bound}
\end{equation}
The scale threshold and implicit constant are independent of $s$ and $G$.
Empty sums are zero.
\end{proposition}

\begin{proof}
Fix $0<\eta<\min\{1,\varepsilon\}$.
Lemma~\ref{p13:transfer:independent-tail}, applied with $v=u$ and
$a=2-\eta$, gives a fixed cutoff. Increase it to $R\ge4$, still
independent of $s,G$. On $G_N$ the exact marginals equal $p$, and each
unordered family of $r$ distinct starts has exactly $r!$ orderings.
Thus all terms with $r\ge R$, and any positive subfamily of them,
have total mass at most $N^{-2+\eta}$.

For each of the finitely many $2\le r<R$,
Proposition~\ref{p1:arith:fixed-support}, with all $r$ effective
projections nonzero, gives
\[
 |\mathcal H_{r,N}(G)|\ll_{r,C,\eta}N^{r/2+\eta}.
\]
Since $p\ll_C N^{-1}$, the corresponding weighted layer is
$O_{r,u,C,\eta}(N^{-r/2+\eta})$.
Take the maximum of these finitely many thresholds and sum their
constants before varying $s$ or $G$.
For $s=2$, $s=3$, and $4\le s<R$, the small layers are respectively
$O(N^{-1+\eta})$, $O(N^{-3/2+\eta})$, and $O(N^{-2+\eta})$.
For $s\ge R$ only a subfamily of the same tail remains.
These bounds prove the assertion with a constant independent of $s,G$.
\end{proof}

The fixed cutoff may depend on the requested exponent margin.
Accordingly the proposition gives the exponent $2-\varepsilon$ in
its saturated range, without asserting the endpoint $N^{-2}$.

\section{Poisson differences and reference coefficients}
\label{p2:poisson-calculus}

\subsection{Computing the correction coefficient}
\label{p1:discussion:charlier}

The coefficient in the total variation equivalent can be
evaluated from four Poisson masses.  We record the elementary
Poisson--Charlier calculation, together with a bound for every
order. These are standard identities for signed Poisson
approximations. The orthogonality bound and the exact
second-difference norm appear in Zacharovas and
Hwang~\cite[(2.13), Remark~4.4]{zacharovashwang2010}; see also
\cite{bkn2014} for the Poisson--Charlier expansion framework.
We include the calculation to fix the normalization of
\(\Delta\), the endpoint conventions, and the factor relating
the \(\ell^1\) norm to total variation.

\begin{proposition}[Norms of Poisson differences]
\label{p1:discussion:charlier-norm}
For $\mu>0$, put $\pi_\mu(k)=e^{-\mu}\mu^k/k!$ when $k\ge0$
and $\pi_\mu(k)=0$ when $k<0$.  Define
\[
 u_\pm=\mu+\frac12\pm\frac{\sqrt{4\mu+1}}2,\qquad
 a=\lfloor u_-\rfloor+1,\qquad b=\lceil u_+\rceil-1.
\]
Then
\begin{equation}
 \|\Pi_\mu*\Delta^{*2}\|_1
 =2\bigl\{\pi_\mu(a-1)-\pi_\mu(a-2)
             +\pi_\mu(b-1)-\pi_\mu(b)\bigr\}.
 \label{p1:discussion:finite-norm}
\end{equation}
More generally, for every integer $r\ge0$,
\begin{equation}
 \|\Pi_\mu*\Delta^{*r}\|_1
       \le\min\left\{2^r,\frac{\sqrt{r!}}{\mu^{r/2}}\right\}.
 \label{p1:discussion:general-norm}
\end{equation}
In particular,
\begin{equation}
 \|\Pi_2*\Delta^{*2}\|_1=\frac{10}{3e^2},
 \qquad \mathcal C(2)=\frac{5}{6e^2}.
 \label{p1:discussion:lambda-two}
\end{equation}
\end{proposition}

The proof, including the normalization of the Charlier polynomials and
the telescoping at integer roots, is given in
Section~\ref{p14:comp:poisson-differences}.

The function $\mathcal C$ is continuous and strictly positive
on $(0,\infty)$.  Indeed, coupling two Poisson variables by
an independent increment gives
$\|\Pi_\mu-\Pi_\nu\|_1\le2(1-e^{-|\mu-\nu|})$.
Convolving with $\Delta^{*2}$ proves continuity; the mass
at zero gives positivity, as in
\eqref{p1:close:constant-bounds}.  Thus the finite formula
remains continuous when one of its two roots crosses an integer.

For completeness, let
$H_{\mu,\theta}=\Law(\Pois(\mu-\theta)+2\Pois(\theta/2))$,
with independent summands and $0\le\theta<\mu$.
The expansion of its convolution exponential gives the
parameter-uniform estimate
\begin{equation}
 \left|\TV(H_{\mu,\theta},\Pi_\mu)
                     -\theta\mathcal C(\mu)\right|
       \le\theta^2e^{2\theta}.
 \label{p1:discussion:compound-coefficient}
\end{equation}
To verify the constant, write
$H_{\mu,\theta}
 =\Pi_\mu*\exp_*(\theta\Delta^{*2}/2)$.
The $\ell^1$ norm of the exponent is at most $2\theta$,
so the remainder after its linear term has norm at most
$2\theta^2e^{2\theta}$.
The reverse triangle inequality and
$\TV=\|\cdot\|_1/2$ prove
\eqref{p1:discussion:compound-coefficient}.
In particular, the factor $1/4$ in $\mathcal C$ consists
of the factor $1/2$ in the quadratic correction and the
factor $1/2$ in the total variation convention.
Neither \eqref{p1:discussion:general-norm} nor the remainder
constant in \eqref{p1:discussion:compound-coefficient} is
asserted to be optimal.

\subsection{Norms of Poisson differences}
\label{p14:comp:poisson-differences}

The following calculation proves Proposition~\ref{p1:discussion:charlier-norm}.
It fixes both the signed-difference convention and the factor of two between
$\ell^1$ distance and total variation.

\begin{proof}[Proof of Proposition~\ref{p1:discussion:charlier-norm}]
Write $v_k=(\Pi_\mu*\Delta^{*2})\{k\}$.  Direct calculation gives
\[
 v_k=\pi_\mu(k)-2\pi_\mu(k-1)+\pi_\mu(k-2)
     =\frac{\pi_\mu(k)}{\mu^2}\bigl((k-\mu)^2-k\bigr).
\]
The quadratic has roots $u_-,u_+$ and is strictly negative
exactly at the integers $a,\ldots,b$.  These form a nonempty
interval; integer roots contribute zero and are excluded by
the definitions of $a,b$.  Since $\sum_kv_k=0$,
\[
 \begin{aligned}
 \sum_k|v_k|
   &=-2\sum_{k=a}^b v_k\\
   &=2\bigl\{\pi_\mu(a-1)-\pi_\mu(a-2)
                 +\pi_\mu(b-1)-\pi_\mu(b)\bigr\},
 \end{aligned}
\]
by telescoping.  This proves \eqref{p1:discussion:finite-norm}.
For $\mu=2$, the quadratic is $(k-1)(k-4)$: the negative
masses are $v_2=-e^{-2}$ and $v_3=-2e^{-2}/3$.
Their sum, multiplied by $-2$, gives
\eqref{p1:discussion:lambda-two}.  The same calculation at
$\mu=1$ gives the value $3/e$ used in
\eqref{p1:close:dyadic-example}.

For the general bound, define the normalized Charlier polynomials
\[
 C_r(k;\mu)=\sum_{j=0}^r
       \binom rj(-1)^{r-j}\frac{(k)_j}{\mu^j}.
\]
Then $(\Pi_\mu*\Delta^{*r})\{k\}=\pi_\mu(k)C_r(k;\mu)$.
Their exponential generating function is
\[
 \sum_{r\ge0}C_r(k;\mu)\frac{t^r}{r!}
       =e^{-t}(1+t/\mu)^k.
\]
For $P\sim\Pois(\mu)$, the expectation of the product of
the generating functions with variables $s,t$ is
\[
 \E\!\left[e^{-s-t}(1+s/\mu)^P(1+t/\mu)^P\right]
       =e^{st/\mu}.
\]
Coefficient comparison, justified in a neighborhood of
$(s,t)=(0,0)$ by the Poisson exponential moments, yields
\[
 \E[C_r(P;\mu)C_\ell(P;\mu)]
       =\ind_{\{r=\ell\}}\,\frac{r!}{\mu^r}.
\]
Cauchy--Schwarz now gives the second bound in
\eqref{p1:discussion:general-norm}.  The first follows from
$\|\Pi_\mu\|_1=1$, $\|\Delta\|_1=2$, and submultiplicativity
of the convolution norm.
\end{proof}

\section{Fixed moments do not give a polynomial rate}
\label{p1:moment-obstruction}

This example isolates the logical role of the growing-order
estimate. It is a family of probability laws, with no claimed
multiplicative realization.

\begin{proposition}[A perturbation invisible at each fixed order]
\label{p1:obstruction:fixed}
For \(0\le a\le1\) put
\[
 Q_a=\Pi_1+\frac a2\Pi_1*\Delta^{*2}.
\]
For every integer \(m\ge3\), define
\[
 \epsilon_{m,a}=\frac{(1-a/2)e^{-1}}{2m!},
 \qquad
 P_{m,a}=Q_a+\epsilon_{m,a}\Delta^{*m}.
\]
Then \(P_{m,a}\) is a probability measure satisfying
\(\frac12Q_a\le P_{m,a}\le\frac32Q_a\) pointwise.
Its factorial moments agree exactly with those of \(Q_a\)
at every order other than \(m\), and
\[
 \TV(P_{m,a},Q_a)
       =\frac{(1-a/2)2^{m-2}}{e\,m!}.
\]
For every fixed \(t\ge0\), its exponential moment
\(\E_{P_{m,a}}e^{tX}\) is bounded uniformly in \(m,a\).
\end{proposition}

\begin{proof}
The second Charlier polynomial at mean one is
\(k^2-3k+1\), whose minimum on \(\N\) is \(-1\).
Thus
\[
 Q_a\{k\}\ge(1-a/2)e^{-1}/k!.
\]
For \(0\le k\le m\),
\[
 \frac{\epsilon_{m,a}\binom mk}{Q_a\{k\}}
       \le\frac1{2(m-k)!}\le\frac12 .
\]
Outside this range the perturbation is zero. Positivity
and the two pointwise bounds follow. The perturbation
has total mass zero, so \(P_{m,a}\) has mass one.

The probability generating function of \(\Delta^{*m}\)
is \((z-1)^m\). Its derivatives at \(z=1\) vanish at
every order other than \(m\), where the derivative is
\(m!\). This proves the factorial-moment statement.
Its \(\ell^1\) norm is \(2^m\), yielding the exact
total variation distance. Finally,
\[
 \E_{P_{m,a}}e^{tX}
 \le\frac32
       \exp(e^t-1)\left(1+\frac12(e^t-1)^2\right),
\]
which is independent of \(m,a\).
\end{proof}

Take \(m_N=\lfloor\sqrt{\log N}\rfloor\) and
\(a_N^\circ=(\log N)N^{-2/3}\), for \(N\) sufficiently
large. At every fixed order \(r\), the factorial
moments of \(P_{m_N,a_N^\circ}\) eventually equal
\(1+\binom r2a_N^\circ\) exactly. Nevertheless,
Stirling's formula gives
\[
 \log\TV(P_{m_N,a_N^\circ},Q_{a_N^\circ})
   =-\tfrac12\sqrt{\log N}\log\log N
                   +O(\sqrt{\log N}).
\]
This distance exceeds \(N^{-\gamma}\) for every fixed
\(\gamma>0\), eventually. Fixed-order information,
even with the displayed exponential-moment control,
therefore cannot replace the uniform estimate on the
boundary of the stopped expansion.

\section*{Formal proofs and reproducibility}
\addcontentsline{toc}{section}{Formal proofs and reproducibility}
The accompanying
\href{https://github.com/Vulkin-prog/paper-p1-lean}{Lean development}
provides proofs for the 118 numbered results in the article and companion
(26 and 92, respectively). Its
\href{https://github.com/Vulkin-prog/paper-p1-lean/blob/e564207ab543c7c0967e34b52f3d456d7a8f302c/docs/manuscript-results-publication-2026-11-12.json}{statement index}
records the correspondence of clauses, definitions and inherited
hypotheses, including the conditional premise of
Theorem~\ref{p13:transfer:finite}.
The documentation of the recorded replay is fixed at commit
\href{https://github.com/Vulkin-prog/paper-p1-lean/tree/a1c8092f7e25acf7f3b78283039cfbd69491f88e}{\texttt{a1c8092f7e25}}.
The linked
\href{https://github.com/Vulkin-prog/paper-p1-lean/blob/a1c8092f7e25acf7f3b78283039cfbd69491f88e/docs/validation/v2.0/proof-source-manifest.json}{source manifest}
and
\href{https://github.com/Vulkin-prog/paper-p1-lean/blob/a1c8092f7e25acf7f3b78283039cfbd69491f88e/docs/validation/v2.0/validation.json}{validation record}
identify the proof source used for the recorded full replay as
\href{https://github.com/Vulkin-prog/paper-p1-lean/tree/aa12e797ce895f6b7aef6e4f1f0c6e5e9a58aab4}{\texttt{aa12e797ce89}}.
That record specifies Lean~4.36.0-rc2 and Mathlib commit
\href{https://github.com/leanprover-community/mathlib4/tree/9d581dfff2e41de989072ea63abf3daf69311520}{\texttt{9d581dfff2e4}},
and includes compilation results, extracted statement types and the
kernel-axiom audit. The documentation snapshot and the replayed proof
source have distinct roles.

The correspondence between the written and formal statements was
examined with AI assistance. It is not a machine translation of the
written proofs or a substitute for independent human review.
The conditional-sum and propagation clauses of
Proposition~\ref{p1:fixed:propagation} allow homogeneous prescriptions;
its small-contact clause uses the original run-start events. The formal
interfaces distinguish these scopes as well.

\Needspace{14\baselineskip}
The final five-dossier allocation selects 42 formal statements covering every
clause of the article's 26 numbered results. It preserves the four issued
registrations and merges the two previously unregistered remainder scopes.
The allocation is as follows, with numbers referring to the article:
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}Xlr@{}}
\toprule
Dossier & Main results & Statements\\
\midrule
Quadratic approximation and Poisson scales & 1.1--1.2, 7.2--7.4 & 10\\
Cumulants and optimality & 3.3--3.4, 6.1--6.2 & 8\\
Pair profiles and channel hierarchy & 3.1--3.2, 8.1--8.3 & 13\\
Stopping, conversion and reconstruction & 4.1--4.2, 5.1--5.3 & 8\\
Uniform support and positive reference limits & 2.1--2.5, 7.1, 8.4 & 3\\
\bottomrule
\end{tabularx}
\end{center}
The last dossier uses three compound statements, retaining all thirteen
remaining main-result clauses and directly selecting companion
Propositions~T13.1 and~T15.1, with
the latter's displayed sequence corollary. The former controls the weighted
full-support sum at all cardinalities with one threshold before every subset
and minimum size. The latter shows that fixed factorial moments and uniform
exponential-moment control cannot replace growing-order estimates for a
polynomial total-variation rate; no multiplicative realization of that
counterexample is claimed. The other companion results supply proof
dependencies, without being claimed as all directly registered.
The \href{https://github.com/Vulkin-prog/paper-p1-lean/blob/eeda0e055bc16afa6bb6402727afe733ace9961e/palomar/REGISTRATION_PLAN_FINAL.json}{exact clause allocation} fixes these scopes.

\Needspace{6\baselineskip}
As of 13 November 2026, all five entries are published, in table order:
\par\smallskip\noindent
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-12-000013\&version=1}{\texttt{PALOMAR-2026-11-12-000013}};\quad \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-13-000001\&version=1}{\texttt{PALOMAR-2026-11-13-000001}};\\
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-13-000002\&version=1}{\texttt{PALOMAR-2026-11-13-000002}};\quad \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-13-000008\&version=1}{\texttt{PALOMAR-2026-11-13-000008}};\\
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-13-000020\&version=1}{\texttt{PALOMAR-2026-11-13-000020}}.

The first entry fixes source \href{https://github.com/Vulkin-prog/paper-p1-lean/tree/f9a2d213265a6833318745dd7f2d74c02090ab19}{\texttt{f9a2d213265a}}; entries 2--4 fix \href{https://github.com/Vulkin-prog/paper-p1-lean/tree/d6a0f6c5109886127526677603eb6b74e8c0cd82}{\texttt{d6a0f6c51098}}; the final dossier fixes \href{https://github.com/Vulkin-prog/paper-p1-lean/tree/eeda0e055bc16afa6bb6402727afe733ace9961e}{\texttt{eeda0e055bc1}}.
The final interface has a separate audit of 111 declarations and fresh statement comparison under the same Lean and Mathlib pins. Individual public entries provide the actual mechanical reports, rendered statements, preserved sources and published warnings.

\Needspace{11\baselineskip}

\section*{Statement on AI assistance}
\addcontentsline{toc}{section}{Statement on AI assistance}
ChatGPT (GPT-6 Astra) was used to organize the research material,
develop and rewrite mathematical arguments, inspect references,
and prepare the article and its technical companion.
Parallel AI-assisted reviews examined selected identities, constants,
proof dependencies and the exposition. The associated
Lean development also used AI assistance for proof construction and
statement comparison. AI-assisted review and machine checking are
distinct from independent human verification. The author remains
responsible for the mathematical claims, their correspondence with
the formal statements, and any submission.

\Needspace{6\baselineskip}

\end{document}